\documentclass[a4paper,11pt]{article}
\usepackage{jheppub}
\makeatletter\gdef\@fpheader{\relax}\makeatother
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{cubetop}{HTML}{C9CFD7}
\definecolor{cubeleft}{HTML}{E6E9ED}
\definecolor{cuberight}{HTML}{D9DEE3}
\definecolor{slicel}{HTML}{8FB3D5}
\definecolor{slicer}{HTML}{6998C5}
\definecolor{clutop}{HTML}{D6921E}
\definecolor{cluleft}{HTML}{C18D2C}
\definecolor{cluright}{HTML}{D39A31}
\definecolor{figink}{HTML}{1B1E23}
\definecolor{figblue}{HTML}{1F6FB8}
\definecolor{figred}{HTML}{E6AAA3}
\definecolor{figgreen}{HTML}{A3D3B0}
\definecolor{figmute}{HTML}{68707A}
\usepackage{mdframed}
\usepackage{enumitem}
\usepackage{float}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ID}{\mathrm{ID}}
\newcommand{\MK}{\mathrm{MK}}

\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Alt}{\mathrm{Alt}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\wt}[1]{\widetilde{#1}}

\newcommand{\cU}{\mathcal{U}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\cG}{\mathcal{G}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\pre}{\mathrm{pre}}
\newcommand{\post}{\mathrm{post}}
\newcommand{\pad}{\mathrm{pad}}
\newcommand{\Fire}{\mathrm{Fire}}
\newcommand{\Step}{\mathrm{Step}}
\newcommand{\Walk}{\mathrm{Walk}}

\newcommand{\RowGroup}{\mathrm{RowGroup}}
\newcommand{\col}{\mathrm{col}}
\newcommand{\Wco}{W_{\mathrm{co}}}

\newcommand{\sfb}{\mathsf{b}}

\newcommand{\blank}{\bot}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\sft}{\mathsf{t}}
\newcommand{\sfT}{\mathsf{T}}

\title{The diameter of the $n\times n\times n$ Rubik's cube:\\ exact leading constants}
\author{Andrea Guerrieri}
\affiliation{Department of Mathematics, City St.~George's, University of London,\\ Northampton Square, EC1V 0HB, London, UK}
\emailAdd{andrea.leonardo.guerrieri@gmail.com}

\abstract{%
The diameter of the $n\times n\times n$ Rubik's cube grows as $\Theta(n^2/\log n)$, by a theorem of Demaine, Demaine, Eisenstat, Lubiw and Winslow, whose counting argument gives the lower bound with an explicit constant. A recent preprint of Mrzyglocki, Rokicki, Perroni-Scharf and Demaine gives an upper bound with a constant $1.15$ times larger and asks what the correct leading constant is. We prove that it is the counting constant. Let $D(n)$ be the diameter when a move is a quarter turn of one slice. For identical centres $\lim D(n)\ln n/n^2=\frac14\ln(24!/24^6)\approx8.929$, and for labelled centres the limit is $\frac14\ln(24!/2)\approx13.523$; both hold as well when a slice may be turned by any multiple of $90^\circ$. The upper bounds rest on two ideas: each slice is turned once instead of being turned and turned back, and the choices offered at each step are in bijection with the states they solve. For identical centres the optimal algorithm uses lists that are computable but that we cannot print; with lists given by explicit rules we reach the constant $10.062$. The bounds are finite inequalities with explicit constants, valid only for astronomically large $n$. The two limits have proofs checked in the Lean proof assistant. On a web page the cube can be played, and steps of the proof can be watched as they happen on the puzzle. A companion paper treats the $n\times n\times1$ Rubik's Square.
}

\begin{document}
\setcounter{tocdepth}{1}
\maketitle
\flushbottom

\section{Introduction}
\label{sec:intro}
\suppressfloats[t]

How many moves does it take to solve the hardest position of a Rubik's cube with $n$ cubies along each edge? For the ordinary $3\times3\times3$ cube the answer is a single number, found by a large computer search~\cite{RKDD}. For general $n$ one asks how this number, $D(n)$, grows. It is called the diameter of the puzzle: it is the largest distance from a position to a solved one in the graph whose vertices are the positions and whose edges are single moves. The natural move is a quarter turn of one slice of $n^2$ cubies, a face or an inner layer, so the graph has degree $6n$. This is the model of Demaine, Demaine, Eisenstat, Lubiw and Winslow~\cite{DDELW}; the name slice quarter-turn metric for it is the one used by Demaine, Eisenstat and Rudoy~\cite{DER}.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[scale=0.32,line join=round,line cap=round]
\def\n{12}
\begin{scope}[cm={0.866,0.5,-0.866,0.5,(0,\n)}]
\fill[cubetop] (0,0) rectangle (\n,\n);
\foreach \p/\q in {4/9,2/4,7/2,9/7} \fill[clutop] (\p,\q) rectangle ++(1,1);
\draw[white,line width=0.6pt] (0,0) grid (\n,\n);
\end{scope}
\begin{scope}[cm={-0.866,0.5,0,1,(0,0)}]
\fill[cubeleft] (0,0) rectangle (\n,\n);
\fill[slicel] (0,9) rectangle (\n,10);
\foreach \p/\q in {2/7,9/4,4/2,7/9} \fill[cluleft] (\p,\q) rectangle ++(1,1);
\draw[white,line width=0.6pt] (0,0) grid (\n,\n);
\end{scope}
\begin{scope}[cm={0.866,0.5,0,1,(0,0)}]
\fill[cuberight] (0,0) rectangle (\n,\n);
\fill[slicer] (0,9) rectangle (\n,10);
\foreach \p/\q in {9/7,2/4,7/2,4/9} \fill[cluright] (\p,\q) rectangle ++(1,1);
\draw[white,line width=0.6pt] (0,0) grid (\n,\n);
\end{scope}
\draw[figink,line width=1.2pt,-{Stealth[length=2.6mm,width=2mm]}] (-5.80,12.85) -- (0,9.5) -- (3.20,11.35);
\fill[clutop] (13.4,14.2) rectangle ++(1,1);
\node[anchor=west,font=\small,align=left] at (14.9,14.7) {one cluster: $24$ centre stickers,\\ four on each face};
\fill[slicer] (13.4,10.2) rectangle ++(1,1);
\node[anchor=west,font=\small,align=left] at (14.9,10.7) {one slice of $n^2$ cubies;\\ a move turns it by $90^\circ$};
\end{tikzpicture}
\caption{The cube for $n=12$, seen from the front, the right and above. A move is a quarter turn of one slice; there are $3n$ slices and $6n$ moves. The orange stickers, twelve of which are visible, are one cluster: every move maps the cluster to itself, and the turn drawn carries its sticker on the front face to its place on the right face. The centre cubies fall into about $n^2/4$ clusters.}
\label{fig:cube}
\end{figure}

A counting argument gives a lower bound. The centre cubies of an $n\times n\times n$ cube fall into about $n^2/4$ orbits of $24$ positions each, which we call clusters, and the clusters can be arranged independently. Figure~\ref{fig:cube} shows a slice and a cluster. With identical centres of one colour, a cluster has $24!/(4!)^6=24!/24^6\approx3.2\cdot10^{15}$ colourings, so there are at least $(24!/24^6)^{n^2/4\,(1+o(1))}$ positions. A ball of radius $k$ in a graph of degree $6n$ has at most $(6n)^{k+1}$ points, and therefore
\begin{equation}
D(n)\ \ge\ \bigl(c-o(1)\bigr)\,\frac{n^2}{\ln n}\,,\qquad c=c_\ID:=\tfrac14\ln\frac{24!}{24^6}\approx 8.9291\,.
\label{eq:counting}
\end{equation}
This inequality is in~\cite{DDELW}, and it is written out explicitly by Salkinder~\cite{Salkinder}. Demaine et al.\ also proved the matching upper bound $D(n)=O(n^2/\log n)$. The idea of Demaine et al.\ is to solve many clusters at once: a single long move sequence, played on a set of rows and columns of clusters, solves every cluster of a chosen block that is in one given configuration. The logarithm comes from grouping the rows by their pattern of states on a strip of about $\log n$ columns.

The upper bound of Demaine et al., as proved there, has no explicit constant. Explicit upper constants are now stated in the literature, in the preprint of Mrzyglocki, Rokicki, Perroni-Scharf and Demaine~\cite{MRPD}, posted on 7 November 2026 and revised on 10 December 2026. Its metric is the \emph{slice turn metric}: a move turns one slice by any multiple of $90^\circ$, so there are $9n$ moves, where the slice quarter-turn metric has $6n$. Its cube is the ordinary cube, with identical centres. Its first version states an algorithm that solves every position in at most $30.5\,n^2/\lg n+o(n^2/\lg n)$ moves, where $\lg=\log_2$, and its second version one with $14.75\,n^2/\lg n+o(n^2/\lg n)$ moves, against the counting constant $\frac14\lg(24!/(4!)^6)\approx12.88$. Both versions ask ``what is the correct leading constant?''. A repository of formal proofs that accompanies the second version~\cite{MRPDlean} states smaller constants still; when we read it, on 13 December 2026, the smallest was $13.51861$. The preprint is a different kind of contribution from the present paper: it gives a practical solver and tables of worst-case bounds at finite $n$, and we give neither.

In the units of the preprint, $n^2/\lg n$, our constants are divided by $\ln2$. Our limit for identical centres is then $\frac14\lg(24!/24^6)\approx12.882$, the lower constant of the preprint, so the answer to its question is the counting constant; our limit for labelled centres is about $19.509$. Our theorems are stated in the slice quarter-turn metric, but the two limits hold in the slice turn metric of the preprint as well (Corollary~\ref{cor:metrics}), and they are the same with one solved position or with the $24$ rotated ones (Remark~\ref{rem:metrics}). In these units our constants with explicit lists are $14.610$, $14.589$ and $14.516$: below the $14.75$ of the preprint and above the $13.52$ of its repository, as shown in Figure~\ref{fig:scale}. The $n\times n\times1$ puzzle of the preprint is the subject of the companion paper~\cite{Sq}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=3.3cm,y=1cm,font=\small]
\draw[figred,line width=5pt,line cap=round] (12.33,0) -- (12.88,0);
\draw[figgreen,line width=5pt,line cap=round] (12.88,0) -- (15.22,0);
\draw[figgreen,line width=5pt,line cap=round] (15.52,0) -- (16.05,0);
\node[figmute] at (15.37,0) {$\cdots$};
\fill[figblue] (12.88,0) circle (4pt);
\fill[figink] (14.516,0) circle (3pt);
\draw[figmute,line width=1pt,fill=white] (13.519,0) circle (3pt);
\draw[figmute,line width=1pt,fill=white] (14.75,0) circle (3pt);
\draw[figmute,line width=1pt,fill=white] (15.80,0) circle (3pt);
\node[above,align=center,figblue] at (12.88,0.22) {$\mathbf{12.88}$\\ the limit};
\node[above,align=center] at (14.516,0.22) {$\mathbf{14.52}$\\ explicit lists};
\node[below,align=center,figmute] at (13.519,-0.22) {$13.52$\\ repository~\cite{MRPDlean}};
\node[below,align=center,figmute] at (14.75,-0.22) {$14.75$\\ \cite{MRPD}, second version};
\node[below,align=center,figmute] at (15.80,-0.22) {$30.5$\\ \cite{MRPD}, first version};
\node[below,align=center,figred!65!black] at (12.58,-0.22) {too few\\ moves};
\node[anchor=east,figmute] at (16.08,0.85) {in units of $n^2/\log_2 n$};
\end{tikzpicture}
\caption{Leading constants for the cube with identical centres. Below the counting bound $12.88$ the words are too few for the positions. The filled dots are results of this paper: the limit, which equals the counting bound (Theorem~\ref{thm:IDLIM}), and the best constant with lists given by rules (Theorem~\ref{thm:ID5}). The open dots are the constants stated in the two versions of~\cite{MRPD} and, when we read it on 13 December 2026, in the repository~\cite{MRPDlean}.}
\label{fig:scale}
\end{figure}

The preprint and the present paper share one idea. In the first version of the preprint each stage is a commutator, in which a slice is turned and later turned back, so that nothing outside the chosen clusters changes; its $61$ stages give the constant $61/2$. The second version drops the second turn (its Section~4.11), which halves the constant, and it shortens the schedule to $59$ stages, which gives $59/4$. Turning a slice once, and accounting for what the turn leaves behind, is the first of our two ideas, the carry-over described below. We found it independently: it is in the first version of the present paper, of 10 November 2026, whose record is described below. Our second idea concerns the number of options. Each stage of the preprint offers two, while a cluster has $2^{51.53}$ colourings. We choose the rounds so that no sequence of options is wasted, and this gives the counting constant, $51.53/4$ in these units. The repository~\cite{MRPDlean} lowers the constant of the preprint further. By its description, the gain comes from stages in which one of the two choices is much more frequent than the other, so that more rows can be treated together, and from a lookahead in the choice of routes. We have read this description and not the proofs.

\emph{An independent determination of the two limits.} In December 2026, after the proofs below were complete, we found a repository of S.~M.~Phal, with the AI system Gemini named as second author, whose single commit is dated 3 December 2026~\cite{Phal}. By its description, it contains a Lean~4 formalization and a twelve-page paper of the same two limits as ours: $\frac14\ln(24!/24^6)$ for identical centres, and $\frac14\ln(24!/2)$ for what it calls the supercube, which we take to be the cube with labelled centres, both in the slice turn metric and in the slice quarter-turn metric. That paper rests on the same two ideas as ours. It turns each column slice once per pass, while the rows run through a sequence of settings, and it chooses the options so that none is wasted in the limit. For the second point it proves, by a probabilistic argument with the Paley--Zygmund inequality, that a suitable table of row settings exists, for both puzzles. The table is not exhibited, and the upper bounds hold for all sufficiently large $n$, with no explicit threshold; in the present paper the scheme for labelled centres is written down, and every upper bound is a finite inequality valid from a stated $n$. We have read that paper and its formal statements, and we have not checked its proofs.

The two works are independent. Our statements of the two limits are in the first version of this paper, of 10 November 2026, for the slice quarter-turn metric, and in its second version, of 11 November 2026, for the slice turn metric as well. Neither version was public. The file of the first version, with SHA-256 \texttt{fc28605ea77801bc9c8cbda4356d99ff\allowbreak 6013521836e5633816ab8b7992a685c2}, and that of the second have been stored on Anthropic's service claude.ai since 12 November 2026 (13:58 UTC) at the latest, according to the record of that server. The limit for identical centres, with our constant $14.52$ for explicit lists, was shown in a seminar at the University of Porto on 3 December 2026; the slides have been online since 8 December 2026~\cite{Porto}.

There is also a conjecture: the formula $a(n)\sim\frac14\log(24!/4!^6)\,n^2/\log n$, with the counting constant, entered by Whitmore in the OEIS entry A257401~\cite{OEIS} for a metric that the entry does not fix for $n\ge4$; we come back to this below. This leaves a plain question, which we ask in the slice quarter-turn metric.

\begin{center}
\emph{Does $D(n)\,\ln n/n^2$ have a limit, and is it the counting constant?}
\end{center}

In short: yes, in both cases that we treat. For the cube whose centre cubies all carry labels, the limit exists and equals the counting constant. For the cube with identical centres, the case of~\cite{DDELW}, the limit also exists and equals the counting constant, but the scheme is not explicit in one point: its option lists are the output of a finite greedy procedure, so they are computable, but they are not printed and not given by a rule. With explicit lists we give algorithms for identical centres with the constants $10.126701$, $10.112323$ and $10.061553$; the last is $1.127$ times the counting constant. Both limits hold as well for other sets of moves, among them the slice turn metric. The table lists the theorems.

\begin{mdframed}[backgroundcolor=blue!6,topline=false,bottomline=false,leftline=false,rightline=false]
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{lllll}
case & constant & what it is & proved in & valid for\\\midrule
labelled centres & $\frac14\ln\frac{24!}{2}\approx 13.522896$ & limit & Corollary~\ref{cor:MKlim} & $n\ge 11\,244\,290$\\[2pt]
identical centres & $\frac14\ln\frac{24!}{24^6}\approx 8.929102$ & limit$^\dagger$ & Theorem~\ref{thm:IDLIM} & $n\ge 2^{51}+2$\\[2pt]
\quad explicit lists & $10.126701$ & upper bound & Theorem~\ref{thm:ID} & $n\ge 1\,547\,476\,985\,184\,258$\\
 & $10.112323$ & upper bound & Theorem~\ref{thm:ID4} & $n\ge 1\,036\,371\,356\,024\,834$\\
 & $10.061553$ & upper bound & Theorem~\ref{thm:ID5} & $n\ge 1\,036\,371\,356\,024\,834$
\end{tabular}
\end{center}
\smallskip
Leading constants of the diameter $D(n)$ in units of $n^2/\ln n$, for quarter turns of single slices; divide by $\ln2$ for units of $n^2/\log_2n$. The first two rows are limits of $D(n)\ln n/n^2$; the last three are upper bounds on its limsup for identical centres, from explicit algorithms. Each upper bound comes from a finite inequality valid from the $n$ in the last column. $^\dagger$With lists that are computable but not printed.
\end{mdframed}

The counting bound has a plain reading in terms of information. To single out one of $M$ positions takes $\lg M$ bits. A move is one choice among the $6n$ slice quarter turns, so it carries at most $\lg(6n)$ bits, and the words of $k$ moves name at most $(6n)^k$ positions; hence some position needs about $\lg M/\lg(6n)$ moves. For identical centres, the positions counted in Theorem~\ref{thm:LB} carry $12.882\,n^2$ bits to leading order, all of them in the centre clusters: about $n^2/4$ clusters, each with $24!/(4!)^6\approx3.2\cdot10^{15}$ colourings, that is about $51.528$ bits per cluster, and $\frac14\cdot51.528\approx12.882$ is the counting constant in units of $n^2/\lg n$. For labelled centres a cluster has $24!/2$ arrangements in that count, and the constant is $19.509$. The limits of the table say that this count is the truth to leading order: the diameter is, to leading order, the number of bits counted in Theorem~\ref{thm:LB} divided by $\lg(6n)$, so that the words no longer than the diameter are, in bits, only just enough to name the positions counted: to leading order, no part of a move is wasted. Like the limits of the table, this speaks of the leading constant only, not of the diameter at any given $n$.

Let us say at once what was known and what this paper adds. The lower bounds are counting bounds. For identical centres the bound is that of Demaine et al.~\cite{DDELW}, written out in this metric by Salkinder~\cite{Salkinder}; for labelled centres it is the same counting argument applied to the positions of that puzzle; a counting bound of the same order is older~\cite{Hoey}. We write the bounds out with their proofs, to have them in explicit form and for the same quantity as the upper bounds. What this paper adds is the upper bounds, which have the same leading constant. To our knowledge, and apart from the independent work~\cite{Phal} described above, no proof that any constant is the right one is in the literature.

The formula with the counting constant is the conjecture recorded in the OEIS entry A257401~\cite{OEIS}. Our Theorem~\ref{thm:IDLIM} proves that the leading constant for identical centres, in the single-slice quarter-turn metric of this paper, equals the counting constant, which is the constant of that formula. How this relates to the conjecture itself depends on what the entry means by a move. Its only definition is ``a $90$- or $180$-degree turn of any side'', and for $n\ge4$ it does not say whether turns of inner slices, or wide turns, count. If a move is a turn of any single slice by any angle, and the cube is the cube with identical centres, the formula is proved (Corollary~\ref{cor:metrics}). If the moves are wide turns only, we prove no more than that the diameter, multiplied by $\ln n/n^2$, lies in the limit between the counting constant and twice the counting constant (Remark~\ref{rem:metrics}). So we do not claim to have proved the conjecture as it is stated.

These are statements about the leading constant, and nothing more. They say nothing about physical cubes. Every upper bound below is an explicit finite inequality, but the thresholds are astronomical and the convergence is slow: for labelled centres the leading sum of Theorem~\ref{thm:MK}, divided by $n^2/\ln n$, is still $14.92$ at $N=2^{400}$, where $N=\lfloor n/2\rfloor-1$, against the limit $13.52$, and the lower-order terms dominate at every $n$ one could write down. At finite $n$ the statements to quote are the finite forms~\eqref{eq:MK} and~\eqref{eq:ID3}, and for the limit with identical centres~\eqref{eq:IDLIMi} and~\eqref{eq:U1}.

\paragraph{The first idea: carry-over.}
The idea is easiest to see on the $n\times n\times1$ version of the puzzle, the Rubik's Square, which is treated completely in the companion paper~\cite{Sq}. Its moves are the $2n$ half turns (flips) of a row or of a column. Four cells, the images of one cell under the two mirror symmetries of the square, form a cluster, and a cluster has $6$ reachable states. Take a strip of $\ell$ columns and all rows. A row carries a pattern of $\ell$ cluster states, which is $\ell\ln6$ nats of information. In a parallel sweep, as in~\cite{DDELW}, all rows with the same pattern are flipped together, the columns of the strip are flipped in a way that depends on the pattern, and then the same rows are flipped back, so that the clusters of these rows outside the strip are left as they were. A row pays two flips per strip, and the cost is twice the counting bound, which corresponds to one flip per row and strip. The sweep is drawn in Figure~\ref{fig:carry}, above the procedure that we use instead.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.25cm,y=0.34cm,font=\small,line cap=round]
\begin{scope}
\node[anchor=west] at (0.1,7.4) {(a) parallel sweep: two flips per row and strip};
\foreach \y in {0,...,5} \draw[figmute!45,line width=0.5pt] (0.3,\y) -- (8.6,\y);
\foreach \x/\ya/\yb in {1.0/5/2,3.6/4/0,6.2/3/1} {
  \fill[cubetop,rounded corners=1.5pt] (\x+0.55,-0.7) rectangle (\x+1.05,5.7);
  \foreach \y in {\ya,\yb} {
    \draw[clutop,line width=2.2pt] (\x,\y) -- (\x+1.6,\y);
    \fill[figink] (\x,\y) circle (2.4pt);
    \draw[figink,line width=0.8pt,fill=white] (\x+1.6,\y) circle (2.4pt);
  }
}
\end{scope}
\begin{scope}[yshift=-3.7cm]
\node[anchor=west] at (0.1,7.4) {(b) carry-over: one flip per row and strip};
\foreach \y in {0,...,5} \draw[figmute!45,line width=0.5pt] (0.3,\y) -- (8.6,\y);
\foreach \x in {0.6,2.0,3.4,4.8} \fill[cubetop,rounded corners=1.5pt] (\x,-0.7) rectangle (\x+0.5,5.7);
\foreach \x/\ya/\yb in {1.5/5/2,2.9/4/0,4.3/3/1} {
  \foreach \y in {\ya,\yb} {
    \draw[clutop,line width=2.2pt,-{Stealth[length=2.2mm,width=1.8mm]}] (\x,\y) -- (8.6,\y);
    \fill[figink] (\x,\y) circle (2.4pt);
  }
}
\draw[figmute,line width=0.6pt,-{Stealth[length=2mm]}] (0.3,-2.2) -- (8.6,-2.2) node[midway,below,figmute] {order of the moves};
\end{scope}
\begin{scope}[xshift=11.6cm,yshift=0.6cm]
\fill[figink] (0,5) circle (2.4pt); \node[anchor=west] at (0.2,5) {a row is flipped};
\draw[figink,line width=0.8pt,fill=white] (0,2.6) circle (2.4pt); \node[anchor=west] at (0.2,2.6) {it is flipped back};
\fill[cubetop,rounded corners=1.5pt] (-0.12,-0.9) rectangle (0.12,1.1); \node[anchor=west,align=left] at (0.2,0.1) {flips of the columns\\ of the strip};
\draw[clutop,line width=2.2pt] (-0.25,-3.1) -- (0.12,-3.1); \node[anchor=west] at (0.2,-3.1) {the row is flipped};
\end{scope}
\end{tikzpicture}
\caption{One strip of columns of the Rubik's Square and six rows, treated in two ways; the moves are played from left to right. (a)~Parallel sweep: the rows with one pattern are flipped, the columns of the strip are flipped in the way that this pattern asks for, and the same rows are flipped back; then the next pattern follows. (b)~Carry-over: the columns run once through a fixed closed walk, and each row is flipped once, at the step that suits its pattern. The row stays flipped: outside the strip its flip is a known transposition, which the later strips take into account.}
\label{fig:carry}
\end{figure}

The second flip of a row carries no information: it only undoes. \emph{Carry-over} deletes it. Each row is flipped exactly once per strip, at a moment chosen by its pattern, while the columns of the strip run through a fixed closed walk. A cluster in the strip sees its row flip conjugated by the column flips that came before it, which is one of four transpositions, chosen by the row. A cluster of the same row outside the strip sees the bare row flip, a \emph{known} transposition. We do not undo it. It is carried over, and the strips that come later take it into account when they choose their own transpositions.

\paragraph{The second idea: exactness.}
Once every row is flipped once per strip, the cost of a round on the Square, which has $N\approx n/2$ rows and columns of clusters, is about $N^2/\ell$ with $\ell\approx\log_qN$, where $q$ is the number of options the round offers; so a sequence of rounds with $q_1,q_2,\dots$ options costs about $\frac14\sum_r\ln q_r\cdot n^2/\ln n$. The counting constant is reached when $\sum_r\ln q_r$ is the logarithm of the number of states, that is, when the sizes of the alphabets multiply to the number of states and no sequence of options is wasted. This is what we mean by \emph{exact}, or by \emph{no redundancy}: the sequences of options are in bijection with the states they solve.

For the Square the two ideas give the limit $\frac14\ln6$, the counting constant of that puzzle~\cite{Sq}. The present paper does not use that result; it uses the same two ideas on the cube.

On the cube a row slice is turned by a quarter turn, and a cluster $P$ of $24$ centre stickers comes with a mirror cluster $P'$ that sees the same row and column slices with the two roles exchanged. One row turn, seen through the column and face moves that precede it, acts on the pair $(P,P')$ as a pair of four-cycles with disjoint supports. With labelled centres we choose these four-cycles in $43$ rounds. In the first $38$ each round brings one more sticker home without moving those already home, first sixteen stickers of $P$, then sixteen of $P'$, then six more, alternating between the two clusters, in an order that always leaves room for both four-cycles. Two more rounds finish the mirror cluster down to the four points of one row turn, and the last three rounds solve what is left, a pair of permutations of four points of prescribed sign, as a product of three four-cycles chosen among $2$, $2$ and $3$ in each cluster. The alphabets have sizes $24,23,\dots,9$ twice, then $8,8,7,7,6,5$, then $6,5,4,4,9$, and their product is exactly $(24!/2)^2$, the number of even states of a pair. We prove that for every pair, and whatever known turns are interleaved, the sequences of options are in bijection with these states (Lemma~\ref{lem:sift43}). Since one row turn serves both clusters of a pair, the constant is $\frac18\sum_r\ln q_r=\frac14\ln\frac{24!}2$.

Two things had to be removed to get there. In the natural form of the carry-over word every column walk starts and ends with the empty word, so the empty word is an option of every round, used or not; three of the last five rounds have no use for it, and keeping it gives $13.592848$ instead of $13.522896$ (Remark~\ref{rem:fallback}). We let the walk start and end at a blank pattern that is not an option (Section~\ref{sec:CO}). And the known turns that a pair receives between its own rounds do not commute with the last three choices; the factorization of a sign class of $\Sym(4)$ that we use is built to stay a bijection whatever powers of the row turn are inserted (Lemma~\ref{lem:A4}).

With identical centres the same frame gives less, as long as the lists are explicit. A round now asks where a sticker of the right colour is, and there are several answers; a list of options fixed in advance must contain one of them for the worst state, and so it is longer than the number of states it distinguishes. We reduce this covering loss by rounds that place two stickers of a face at once, by lists for blocks of columns built from the Cauchy--Davenport inequality, and we remove every other loss; the result is the constant $10.126701$ (Theorem~\ref{thm:ID}), and the whole gap to counting sits in ten lossy rounds per cluster. (A sharper count of the same lists, with two new lists for short blocks, gives $10.112323$, Theorem~\ref{thm:ID4}; lists given by congruences give $10.061553$, Theorem~\ref{thm:ID5}.) The gap can be closed, but not with lists that we can print. If the options of a block of columns are chosen jointly and the block grows, a counting argument shows that there exist lists whose loss per column tends to zero, and this gives the limit $c_\ID$ (Theorem~\ref{thm:IDLIM}). Such lists can be named: a greedy procedure, which takes at each step the first option, in a fixed order, that serves the largest number of states not yet served, produces them in finitely many steps (Theorem~\ref{thm:IDnamed}).

Two technical ingredients make this work on the cube. The first is a hand proof that the column moves, conjugated by face turns, generate the full symmetric group of a cluster, with an explicit word-length bound; this provides the conjugating words. The second is the cleanup of everything that the carry-over word does not treat (corners, edges, and a lower-order set of centre clusters), which follows~\cite{DDELW} with explicit words; the corners and middle edges are handled by an orbit-size bound, so that no computed God's number and no other computer result enters the proof.

\paragraph{How the paper is organized.}
Section~\ref{sec:model} fixes the model, the distance and the clusters, and proves the counting lower bounds. Section~\ref{sec:machinery} builds the tools for the cube. Section~\ref{sec:CO} defines the carry-over word and proves the carry-over lemma. Section~\ref{sec:sift} constructs the exact sift for labelled centres. Section~\ref{sec:main} proves the main theorem for labelled centres, with all constants, and the limit. Section~\ref{sec:ID} treats identical centres: first the explicit algorithm with printed lists, then the limit, whose option lists are not printed, then the lists as outputs of a greedy procedure, a sharper count of the printed lists, other sets of moves (Section~\ref{sec:named}), the correction term of the counting bound (Section~\ref{sec:correction}), and lists given by rules (Section~\ref{sec:rules}). Section~\ref{sec:remains} lists what remains open. Appendix~\ref{app:inputs} prints the tabulated inputs. Figure~\ref{fig:roadmap} shows how the main results depend on each other. A reader who wants only the mechanism can read this introduction and the openings of Sections~\ref{sec:CO}, \ref{sec:sift} and~\ref{sec:ID}.

\paragraph{An experiment: the proof on the puzzle.}
The cube can also be played, for $2\le n\le6$ and with the moves and the two conventions of Section~\ref{sec:model}, on a web page~\cite{Play}. The page is also an experiment in making a long and technical proof visible. It quotes statements of this paper and plays the corresponding moves on a $12\times12\times12$ cube, so that one can read a step of the proof and watch it happen on the puzzle; for example, a small carry-over word (Definition~\ref{def:Wco}) can be played one letter at a time and compared with what Lemma~\ref{lem:CO} says about it.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners,align=center,font=\small,inner sep=4pt,fill=gray!6},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[box] (lab) at (4.6,0) {label model,\\ three-cycle words\\ (Lem.~\ref{lem:labelmodel}, \ref{lem:singleton})};
\node[box] (sym) at (4.6,-2.8) {column moves give\\ $\Sym(P)$, $\le2145$ letters\\ (Thm.~\ref{thm:Q1}, Lem.~\ref{lem:C})};
\node[box] (clean) at (4.6,-5.6) {signs, corner orbit\\ bound, cleanup\\ (Lem.~\ref{lem:signs}, \ref{lem:Q})};
\node[box] (id) at (4.6,-8.4) {identical centres:\\ Theorem~\ref{thm:ID}, $10.126701$};
\node[box] (co) at (9.2,0) {carry-over lemma\\ (Lem.~\ref{lem:CO})};
\node[box] (sift) at (9.2,-2.1) {rounds $1$--$38$: room, sift\\ (Lem.~\ref{lem:room}, \ref{lem:siftMK})};
\node[box] (bot) at (9.2,-4.2) {rounds $39$--$43$\\ (Lem.~\ref{lem:EXT}, \ref{lem:A4}, \ref{lem:sift43})};
\node[box] (main) at (9.2,-6.3) {labelled centres: Thm.~\ref{thm:MK},\\ limit $\frac14\ln\frac{24!}2$ (Cor.~\ref{cor:MKlim})};
\draw[arr] (lab) -- (sym); \draw[arr] (lab.west) to[out=200,in=160,looseness=0.5] (clean.west);
\draw[arr] (sym) -- (co); \draw[arr] (sym) -- (sift); \draw[arr] (co) -- (sift);
\draw[arr] (sift) -- (bot); \draw[arr] (bot) -- (main); \draw[arr] (clean) -- (main);
\draw[arr] (clean) -- (id); \draw[arr] (bot.west) to[out=185,in=60] (id.north east);
\end{tikzpicture}
\caption{Dependency sketch of the proof. Arrows point from a result to the results that use it. The left column is the machinery of Sections~\ref{sec:model} and~\ref{sec:machinery}: the words that realize permutations of a cluster, and the cleanup. The right column is the carry-over argument for labelled centres. The theorem for identical centres uses the same machinery and the last three rounds of the labelled sift. Each final result also uses the counting bound (Theorem~\ref{thm:LB}). The limit for identical centres (Theorem~\ref{thm:IDLIM}) is not drawn.}
\label{fig:roadmap}
\end{figure}

\paragraph{AI assistance.}
The proofs of this paper were found and written by AI: Claude (Anthropic), working as a \emph{lab of agents} under the author's direction. The lab keeps apart four acts that a single session tends to blur. A lead session for the problem proposes and proves, with agents that it starts. Every proof is then checked by a fresh referee, which writes its own test programs from the definitions, and by a separate auditor of hypotheses and ranges; neither wrote the proof. A curator session alone records a result as established, after reading the reviews. The rules of the lab are written down as a reusable set of instructions for Claude Code, a skill (\texttt{proof-lab}). The author chose the problem, directed the work and approved every finite input. As far as we know, no human has completed a check of all the proofs printed here. The two limits also have proofs checked in the Lean proof assistant, which were written apart from this paper. Appendix~\ref{app:checked} says what was checked and how.

\section{The model, the distance, and the counting lower bounds}
\label{sec:model}

This section fixes the cube, its moves and its positions, and defines the distance. It then introduces the clusters, the orbits of cubie positions on which all later arguments act, and proves the counting lower bounds. The counting bound in the identical-centres case is that of~\cite{DDELW}; we re-derive it because we need the explicit form, and because the independence of the clusters, which~\cite{DDELW} obtains from a computer-algebra (GAP) check that the conjugates of one three-cycle generate the alternating group of a cluster, follows here from words written by hand.
A counting bound of the order $n^2/\log n$ for the cube of side $n$ is older than~\cite{DDELW}: Hoey gave it in a message dated 24 June 1987~\cite{Hoey}, where turns of the whole cube are not charged (for odd side only $n-1$ slices of each axis are turned); that message gives the order of the bound and a table of values for sides up to $10$.

\subsection{Cubies, stickers and moves}

Fix $n\ge2$ and put $h:=n-1$. We use centred, doubled coordinates: the cubie in layer $(i,j,k)\in\{0,\dots,n-1\}^3$ has coordinates $(2i-h,\,2j-h,\,2k-h)$, so every coordinate lies in $\{-h,-h+2,\dots,h\}$. The axes are $x$ (left $-$, right $+$), $y$ (front $-$, back $+$) and $z$ (down $-$, up $+$), and the six faces are $\mathrm{R},\mathrm{L},\mathrm{B},\mathrm{F},\mathrm{U},\mathrm{D}$ at $x=\pm h$, $y=\pm h$, $z=\pm h$. A \emph{sticker} is a pair $(c,\nu)$ of a cubie $c$ with some coordinate $c_a=\pm h$ and an outward unit normal $\nu=\pm e_a$ with $c_a=\nu_a h$. Corners carry three stickers, edge cubies two, and the other surface cubies one.

Let $R_1,R_2,R_3$ be the quarter turns about the three axes by the right-hand rule,
\begin{equation}
R_1(x,y,z)=(x,-z,y)\,,\qquad R_2(x,y,z)=(z,y,-x)\,,\qquad R_3(x,y,z)=(-y,x,z)\,.
\label{eq:rotations}
\end{equation}
A \emph{move} is a triple $M=(a,s,d)$ with axis $a\in\{1,2,3\}$, slice coordinate $s\in\{-h,-h+2,\dots,h\}$ and sense $d=\pm1$. It acts on stickers by
\begin{equation}
M(c,\nu)=\begin{cases}(R_a^d c,\;R_a^d\nu) & \text{if } c_a=s\,,\\ (c,\nu) & \text{otherwise.}\end{cases}
\label{eq:move}
\end{equation}
There are $3n$ slices and $6n$ moves. A word is \emph{legal at $n$} if each of its letters is one of these $6n$ moves. A move with $s=\pm h$ is a face turn; for example the up face turn $U:=(3,+h,+1)$ is counterclockwise seen from above. A half turn costs two moves. This is the slice quarter-turn metric (the model of~\cite{DDELW}). Slices of one axis are disjoint, so moves of one axis commute. The inverse of $(a,s,d)$ is $(a,s,-d)$, so the set of moves is closed under inverses; naming the senses the other way round gives the same move set, the same graph and hence the same distance and diameter. No statement of this paper therefore depends on the convention for the sense of a turn.

A \emph{word} is a finite sequence of moves, read from left to right: the first letter is played first. Its permutation of the stickers is $\wt w:=\wt w_k\circ\dots\circ\wt w_1$ for $w=w_1\cdots w_k$, with $(f\circ g)(p)=f(g(p))$. The formal inverse $w^{-1}$ is the reversed word with every sense inverted; $\wt{w^{-1}}=\wt w^{-1}$. A word \emph{reduces freely} if deleting adjacent pairs $MM^{-1}$ repeatedly leaves the empty word; such a word is the identity on every sticker. The rotations of the whole cube are products of moves, namely all $n$ slices of one axis turned together, so the rotation group $\cO$, of order $24$, acts on stickers by moves.

\subsection{Positions, solved set and distance}

The start position colours each sticker by its face. A \emph{position} is the arrangement of the visible cubies obtained from the start by a word; the interior of the cube is ignored. We use two conventions.
\begin{itemize}[leftmargin=2em]
\item \emph{Identical centres} (ID), the convention of~\cite{DDELW}: centre cubies of one colour are indistinguishable, and a position is a sticker colouring.
\item \emph{Labelled centres} (abbreviated MK, for marked centres): every cubie carries a label, so a position is the colouring together with the location of every labelled centre cubie. For odd $n$ the orientation of the six fixed centre cubies (those in the middle of a face) is ignored.
\end{itemize}
Corners, edge cubies and wings are distinguishable by their colours in both conventions. The orientation of a non-fixed centre cubie is determined by its location (the rotation group acts freely on each centre orbit, Section~\ref{sec:machinery}), so in MK a position is determined by where each cubie is, together with the orientations of the corners and (for odd $n$) of the middle edges; the orientation of a wing is determined by its location.

The \emph{solved set} is the set of positions obtained from the start by the $24$ rotations of the whole cube; in ID this is the position in which every face shows one colour (Demaine et al.'s solved state), taken up to rotation. In both conventions it has at most $24$ elements. For a position $p$ let $d(p)$ be the least number of moves of a word carrying $p$ into the solved set, with $d(p)=\infty$ if no word does. The diameters are
\begin{equation}
D_\ID(n):=\max_p d(p)\,,\qquad D_\MK(n):=\max_p d(p)\,,
\end{equation}
the maxima over the positions of the respective convention. Every position is reachable by definition, so the maxima are finite. The position graph is a Schreier graph of the group generated by the moves, not a Cayley graph, because a position records only part of a group element.

\subsection{Indices and clusters}

Put
\begin{equation}
N:=\lfloor n/2\rfloor-1\,,\qquad [1,N]:=\{1,\dots,N\}\,,\qquad m:=(n-1)/2\ \text{ for odd } n\,.
\end{equation}
For an index $i\in[1,N]$ write $X_i:=h-2i$. Then $0<X_i<h$, and the layers $i$ and $n-1-i$ of any axis are the slices with coordinate $-X_i$ and $+X_i$. We call them \emph{the layers of $i$}. For odd $n$ the middle layer $m$ has coordinate $0$. Since $x\le N<(n-1)/2$, the numbers $X_x$ for $x\in[1,N]$ are distinct, positive and smaller than $h$.

\begin{definition}[Centre clusters]\label{def:clusters}
Let $x\neq y$ in $[1,N]$, and write $X:=X_x$, $Y:=X_y$, $H:=h$. A \emph{point} of the pair $(x,y)$ is a triple whose entries are $\pm X$, $\pm Y$, $\pm H$, one of each, in some order. It names the sticker on the cubie with these coordinates whose normal points along the $\pm H$ coordinate. For such a point $p$ let
\[
\chi(p):=\sgn(\text{the arrangement as a permutation of }(X,Y,H))\cdot(\text{product of the three signs})\,.
\]
The \emph{cluster} $P=P(x,y)$ is the set of the $24$ points with $\chi=+1$; its \emph{mirror} $P'=P(y,x)$ is the set of the $24$ points with $\chi=-1$. With $X=X_x$, the \emph{diagonal cluster} of $x\in[1,N]$ is the set of $24$ centre stickers whose cubie coordinates are a signed arrangement of $(X,X,H)$. For odd $n$ the \emph{plus-centre cluster} of $x$ is the set of $24$ centre stickers with coordinates a signed arrangement of $(X,0,H)$. The \emph{wing orbit} of $x$ is the set of $24$ edge cubies whose coordinates are a signed arrangement of $(H,H,X)$.
\end{definition}

For example $\alpha:=(-X,-Y,H)$ is the up-sticker of the cubie in layers $(x,y,n-1)$, and $\chi(\alpha)=+1$. The four points of $P$ on the up face are $(-X,-Y,H)$, $(Y,-X,H)$, $(X,Y,H)$ and $(-Y,X,H)$, the four quarter turns of $\alpha$ about the $z$ axis; the up-face points of $P'$ are their reflections in the diagonal, $(-Y,-X,H)$ and so on. Figure~\ref{fig:cluster} shows both. A rotation is a signed permutation matrix of determinant $1$, so it preserves $\chi$ and maps $P$ to itself. A rotation fixing $\alpha$ fixes the up face, so it is a turn about the $z$ axis, which moves $\alpha$; hence $\cO$ acts freely on $P$, and since $|P|=|\cO|=24$ also transitively: $P=\cO\cdot\alpha$.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[scale=0.42]
\draw[step=1,gray!40] (0,0) grid (12,12);
\draw[thick] (0,0) rectangle (12,12);
\foreach \c/\r in {2/4,7/2,9/7,4/9} {\fill[clutop] (\c,\r) rectangle ++(1,1);}
\foreach \c/\r in {4/2,9/4,7/9,2/7} {\fill[figblue!70] (\c,\r) rectangle ++(1,1);}
\draw[very thick,dashed] (0,0)--(12,12);
\node[below] at (6,-0.3) {\small front edge ($y=-h$)};
\node[left] at (-0.2,6) {\small L};
\node[right] at (12.2,6) {\small R};
\node at (2.5,4.5) [white,font=\scriptsize] {$\alpha$};
\draw[-{Stealth},thick] (3.2,4.3) to[bend right=30] node[below,font=\scriptsize]{$U$} (7.0,2.6);
\end{tikzpicture}
\caption{The up face of the cube of Figure~\ref{fig:cube}, seen from above, with the four points of the cluster $P(2,4)$ (orange), which is the cluster of that figure, and of its mirror $P(4,2)$ (blue). The up face turn $U$ permutes the orange cells in one four-cycle, starting from $\alpha$, and the blue cells in another. The dashed diagonal exchanges the two clusters. On each of the six faces the cluster has four points, so $|P|=24$.}
\label{fig:cluster}
\end{figure}

The surface cubies split as follows: corners; for odd $n$ the middle edges and the six fixed centres; the wing orbits of $x\in[1,N]$; the pairs $P(x,y),P(y,x)$ for $x\ne y$; the diagonal clusters; and for odd $n$ the plus-centre clusters. A centre sticker has two face coordinates in $\{1,\dots,n-2\}$, and the list above exhausts them. The pairs $P(x,y),P(y,x)$ exist only for $N\ge2$, that is for $n\ge6$; for $n=4$ and $n=5$ the statements about them below are empty.

\begin{lemma}[Touch lemma]\label{lem:touch}
Let $n\ge 4$. A move $(a,s,d)$ maps each cluster, each diagonal and plus-centre cluster and each wing orbit onto itself. It moves some point of a set listed above only if $|s|$ is one of the absolute coordinates occurring in that set: for $P(x,y)\cup P(y,x)$ only faces and layers of $x$ and $y$; for the diagonal cluster and the wing orbit of $x$ only faces and layers of $x$; for the plus-centre cluster of $x$ only faces, layers of $x$ and the middle layer. Consequently the state of a cluster after a word depends only on the subsequence of moves that touch it, played in order.
\end{lemma}

\begin{proof}
A move acts on a cubie by a proper rotation, which permutes the coordinates with signs. It therefore preserves the multiset of absolute values of the coordinates and, for the clusters, the sign $\chi$. A move $(a,s,d)$ fixes every cubie with $c_a\ne s$, and every cubie of the sets above has $|c_a|$ among the listed absolute values. Each move permutes stickers, and its restriction to a set it does not touch is the identity, so the restriction of $\wt w$ to a cluster is the product, in order, of the restrictions of the touching letters.
\end{proof}

Because the rule~\eqref{eq:move} only compares $c_a$ with $s$, the action of a move on the $48$ points of $P\sqcup P'$ is given symbolically: a letter is $(a,s,d)$ with $s\in\{\pm H,\pm X,\pm Y\}$, and the same symbolic letter acts in the same way for every $n$ and every pair $x\ne y$ in $[1,N]$. We call letters with $s=\pm H$ \emph{face letters}, those with $s=\pm X$ \emph{column letters} (layers of $x$) and those with $s=\pm Y$ \emph{row letters} (layers of $y$). In a cluster $P(x,y)$ we call $x$ the column index and $y$ the row index.

\begin{lemma}[Signed-coordinate label model]\label{lem:labelmodel}
Let $x\ne y$ in $[1,N]$.
\begin{enumerate}[label=(\roman*)]
\item For $a\in\{1,2,3\}$ and $\varepsilon=\pm1$, the block $B_{a,\varepsilon}:=\{p\in P:p_a=\varepsilon X\}$ has four points, and the six blocks partition $P$. The column letter $(a,\varepsilon X,d)$ moves exactly $B_{a,\varepsilon}$, in one four-cycle; in particular it is an odd permutation of $P$.
\item A face letter $(a,\varepsilon H,d)$ is one four-cycle on the four points of $P$ with $p_a=\varepsilon H$, which lie in four distinct blocks. A row letter $(a,\varepsilon Y,d)$ is one four-cycle on the four points with $p_a=\varepsilon Y$.
\item For a rotation $g$ with $ge_a=\sigma e_{a'}$ and a move $L=(a,s,d)$ put $L^g:=(a',\sigma s,\sigma d)$, again a move. Then $\wt{L^g}=g\circ\wt L\circ g^{-1}$ on all stickers of the cube. Face, column and row letters are mapped to letters of the same kind, and for a word $w$ the letterwise conjugate $w^g$ acts as $g\circ\wt w\circ g^{-1}$.
\item Under $g\mapsto g\alpha$ the set $P$ is identified with $\cO$, and a rotation acts on these labels by left multiplication.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) There are $8$ signed arrangements with $X$ in place $a$ with sign $\varepsilon$, half of them with $\chi=+1$. Each point has exactly one $\pm X$ entry, so the blocks partition $P$. $R_a$ fixes coordinate $a$ and has no fixed point on these points, since a fixed point of $R_a$ would have zero entries off axis $a$; nor has $R_a^2$, which negates the two entries off axis $a$, and these are non-zero; so its orbits there have length $4$. (ii) The same count applies; the four points with $H$ in place $a$ have their $X$ entry in the four signed places of the other two axes. (iii) For a sticker $q=(c,\nu)$ we have $(g^{-1}c)_a=\sigma c_{a'}$, so $g^{-1}q$ lies in the slice of $L$ exactly when $c_{a'}=\sigma s$; and $gR_ag^{-1}=R_{a'}^\sigma$. (iv) holds because $\cO$ acts freely and transitively on $P$.
\end{proof}

The model is a hand derivation from the rule~\eqref{eq:move}; it was also compared, as a test, with an independent sticker simulation of a $15\times15\times15$ cube (the role of such tests is stated once, in the paragraph ``How the results were checked'' of Section~\ref{sec:intro}). Let us stress what it says in words: the state of a cluster is a permutation of $24$ labels, and the effect of a move on it depends only on the kind of the move (face, column layer or row layer, its axis, which of the two layers, its sense), never on $n$, $x$ or $y$.

Table~\ref{tab:notation} collects the notation used from here on.

\begin{table}[t!]
\centering\small
\begin{tabular}{p{3.6cm}p{10.9cm}}
\toprule
symbol & meaning\\\midrule
$n$, $h=n-1$ & size of the cube; coordinates are doubled and centred, in $\{-h,-h+2,\dots,h\}$\\
$N=\lfloor n/2\rfloor-1$, $[1,N]$ & number of inner indices; the index set of clusters\\
$m=(n-1)/2$ & middle layer (odd $n$), coordinate $0$\\
$X_i=h-2i$ & coordinate of layer $n-1-i$; layer $i$ has coordinate $-X_i$\\
$(a,s,d)$, $R_1,R_2,R_3$ & move: axis $a$, slice coordinate $s$, sense $d$; quarter turns~\eqref{eq:rotations}\\
$\wt w$, $w^{-1}$ & permutation of a word (first letter first), formal inverse\\
ID, MK & identical centres; labelled centres\\
$d(p)$, $D(n)$ & distance to the solved set ($\infty$ if none), diameter\\
$P=P(x,y)$, $P'=P(y,x)$ & a cluster and its mirror, $x\ne y$ in $[1,N]$ (Definition~\ref{def:clusters})\\
$X,Y,H$; $\chi$ & $X_x,X_y,h$ for the pair $(x,y)$; the chirality sign of a point\\
$\alpha$ & the point $(-X,-Y,H)$ of $P$\\
$\cO$; $s=R_3$, $u=R_1$ & rotation group of the cube; two of its elements used for labels\\
face, column, row letter & move of a face, of a layer of $x$, of a layer of $y$\\
$\kappa$, $\omega$, $t'$ & centre, wing and column three-cycle words~\eqref{eq:kappa}, \eqref{eq:omega}, Lemma~\ref{lem:tprime}\\
$N_B$ & group generated on $P$ by column letters conjugated by face words\\
$\rho$, $\bar\rho$, $\iota$ & the row letter $(1,+Y,+1)$, its mirror $(1,-Y,+1)$, the mirror map (Lemma~\ref{lem:iota})\\
$\lambda$, $\mu$, $\cG_i$, $k$ & $\lfloor\log_2N\rfloor$; group size $\lceil N/\lambda^2\rceil$; groups of indices; number of groups\\
$\ell_q$ & strip width $\max\{l\ge0:q^l\lambda^4\le N\}$ of a round with $q$ options\\
$S$, $\bar S$, $\Omega$, $Z$ & $\supp\wt\rho=\{1,2,3,4\}$, $\supp\wt{\bar\rho}=\{5,6,7,8\}$, $S\sqcup\bar S$, $P\setminus\Omega$, in the numbering of Tables~\ref{tab:NUa}, \ref{tab:NUb}\\
$\zeta_0$ & the inert letter $(\wt\rho,\wt{\bar\rho})=((1\,2\,3\,4),(5\,6\,7\,8))$\\
$\Wco$ & the carry-over word (Definition~\ref{def:Wco})\\
$\blank$ & the blank symbol of a column walk: ``no word on this column''\\
$\varphi_r$, $j_r(x)$, $J_{j,r}$ & firing map, position of the strip of $x$, number of strips before group $j$ (Section~\ref{sec:CO})\\
$\pre_r$, $\post_r$, $\pad_j$ & numbers of inert letters before and after the active one in round $r$; pad\\
$\cF_P$, $\cF_{P'}$, $\cU_P$, $\cU_{P'}$ & fixed and unfixed sets of the two clusters during a sift\\
$\cU'$ & $\{1,2,5,6,7,8\}$, the unfixed set of $P'$ after round $38$ (Section~\ref{sec:sift})\\
$x_1,x_2,x_3$; $v_i$; $\cK_4$ & the four-cycles $(1\,2\,3\,4)$, $(1\,3\,2\,4)$, $(1\,2\,4\,3)$; $v_i=x_i^2$; $\{e,v_1,v_2,v_3\}$; a bar shifts all points by $4$\\
$\vartheta$; $\psi_+$, $\psi_-$ & the filler cycle $(9\,10\,11\,12)$; the parking cycles $(21\,22\,23\,24)$, $(17\,18\,19\,20)$\\
$\col$ & the colour (face) of a point; a colouring is a map $\col\circ g$ (Section~\ref{sec:ID})\\
$Q$, $D_Q$ & corners, middle edges and fixed centres; the orbit bound of Lemma~\ref{lem:Q}\\
$L$, $c_\ID$, $c_\MK$ & $\ln(24!/24^6)$; counting constants $L/4$, $\frac14\ln(24!/2)$\\\bottomrule
\end{tabular}
\caption{Notation for the cube.}
\label{tab:notation}
\end{table}

\subsection{The counting lower bounds}

\begin{theorem}[Counting lower bounds]\label{thm:LB}
For every $n\ge4$, with $N=\lfloor n/2\rfloor-1$ and $L:=\ln(24!/24^6)\approx35.7164$,
\begin{align}
D_\ID(n)&\ \ge\ \frac{N^2 L-\ln 24}{\ln(6n)}-1\,,\label{eq:LBID}\\
D_\MK(n)&\ \ge\ \frac{N^2\ln(24!/2)-\ln 24}{\ln(6n)}-1\,.\label{eq:LBMK}
\end{align}
Hence
\[
\liminf_{n\to\infty}\frac{D_\ID(n)\ln n}{n^2}\ge c_\ID=\frac L4\approx8.9291\,,\qquad\liminf_{n\to\infty}\frac{D_\MK(n)\ln n}{n^2}\ge c_\MK:=\frac14\ln\frac{24!}2\approx13.5229\,.
\]
\end{theorem}

Read as information, the theorem compares two logarithms: the logarithm of the number of positions is the entropy, in nats, of a position drawn uniformly at random, and a word of $k$ moves is a string of $k$ digits in base $6n$, which carries at most $k\ln(6n)$ nats; Step~4 of the proof below compares a lower bound of the first, the logarithm of the count of Step~3, with the second.

The bound~\eqref{eq:LBID}, for identical centres, is the counting bound of Demaine, Demaine, Eisenstat, Lubiw and Winslow~\cite{DDELW}, written out in this metric by Salkinder~\cite{Salkinder}; the term $-\ln 24$ accounts for a solved set of up to $24$ positions. The bound~\eqref{eq:LBMK}, for labelled centres, is the same counting argument applied to labelled positions; it is written out here with its proof. We give the proof in full because the two limits of this paper are obtained by matching these inequalities from above, so it matters that both sides speak of the same positions, the same moves and the same solved set. The leading constant for labelled centres is $\frac14\ln(24!/2)$, not $\frac14\ln 24!$: the proof below produces only even permutations of each cluster, and this cannot be improved at leading order, since the signs of all centre clusters are determined by at most $N+1$ parities (Lemma~\ref{lem:signs}), while there are $N^2$ clusters. The proof has four steps: a ball has few points; the clusters are independent; many positions exist; compare.

\begin{proof}
\emph{Step 1: balls.} Let $p$ be a position with $d(p)\le k$. Then some word $w$ of length $j\le k$ carries $p$ to an element $p_0$ of the solved set, and the formal inverse $w^{-1}$, a word of the same length since the set of moves is closed under inverses, carries $p_0$ to $p$. The solved set has at most $24$ elements and there are $(6n)^j$ words of length $j$. So the number of positions at distance at most $k$ is at most
\[
24\sum_{j=0}^k(6n)^j\ \le\ 24\,(6n)^{k+1}\,.
\]
This holds in both conventions.

\emph{Step 2: independent clusters.} Let $\mathcal C$ be the set of the $N(N-1)$ clusters $P(x,y)$ with $x\ne y$ in $[1,N]$ together with the $N$ diagonal clusters; so $|\mathcal C|=N^2$, and the clusters of $\mathcal C$ are pairwise disjoint sets of $24$ centre stickers. By Lemma~\ref{lem:singleton}, which is proved in Section~\ref{sec:machinery} by explicit words and does not use the present theorem, for every $C\in\mathcal C$ and every even permutation $\theta$ of $C$ there is a word, legal at $n\ge4$, that acts on $C$ as $\theta$ and fixes every other sticker of the cube. Given a family $(\theta_C)_{C\in\mathcal C}$ of even permutations, play these words one after the other, starting from the start position. Each word moves the stickers of its own cluster only, so the resulting position $p(\theta)$ has, for every $C\in\mathcal C$, the sticker that started at the point $q\in C$ sitting at $\theta_C(q)$, and every other sticker where it started. All these positions are reachable.

\emph{Step 3a: labelled centres.} A centre cubie carries one sticker, so in the labelled convention the position records, for every point $q$ of every cluster, where the cubie that started at $q$ is. Hence $p(\theta)$ determines every $\theta_C$, and the map $\theta\mapsto p(\theta)$ is injective. There are $(24!/2)^{N^2}$ families $\theta$, so there are at least $(24!/2)^{N^2}$ positions in the labelled convention.

\emph{Step 3b: identical centres.} Here a position records only the colouring. The colouring of $C$ in $p(\theta)$ is $f\circ\theta_C^{-1}$, where $f$ is the start colouring of $C$, which has four points of each of the six colours. Every colouring of $C$ with four points of each colour is $f\circ\pi^{-1}$ for some permutation $\pi$ of $C$, and $\pi$ may be taken even: if it is odd, replace it by $\pi\circ\tau$ with $\tau$ a transposition of two points of one face, which does not change $f\circ\pi^{-1}$ because $f\circ\tau=f$. So every family of such colourings of the clusters of $\mathcal C$ occurs in some $p(\theta)$, and different families are different positions. A cluster has $24!/(4!)^6=24!/24^6$ such colourings, so there are at least $(24!/24^6)^{N^2}$ positions with identical centres.

\emph{Step 4: comparison.} Let $D$ be the diameter and $A=24!/2$ (labelled) or $A=24!/24^6$ (identical). Every position lies in the ball of radius $D$, so by Steps~1 and~3, $A^{N^2}\le24\,(6n)^{D+1}$, that is $D\ge(N^2\ln A-\ln24)/\ln(6n)-1$. This is~\eqref{eq:LBID} and~\eqref{eq:LBMK}. For the limits, $N\ge(n-3)/2$ gives $N^2/n^2\to\frac14$, and $\ln n/\ln(6n)\to1$, $\ln n/n^2\to0$.
\end{proof}

Three remarks on this proof. It is not pure counting: Step~2 rests on the explicit words of Lemma~\ref{lem:singleton}, whose proof needs the label computation of Lemma~\ref{lem:kappa} on the clusters $P(x,y)$ and on the diagonal clusters. The plus-centre clusters of an odd cube are not used; including them would not change the leading constant. And the range is $n\ge4$: for $n=4,5$ we have $N=1$ and $\mathcal C$ consists of the one diagonal cluster.

\section{Machinery for the cube}
\label{sec:machinery}

A cluster has $24!/2$ or $24!/24^6$ states, and the column moves alone are far too weak to reach them: the six column layers of $x$ split a cluster into six blocks of four points, so they generate only $\mathbb Z_4^6$ (Lemma~\ref{lem:labelmodel}(i)). The face turns must carry the conjugation. This section builds the tools that the carry-over argument uses, in this order. First, exact three-cycle words and the bookkeeping of signs, which run the cleanup of all clusters that the carry-over word does not treat, and which also gave the counting bound of Theorem~\ref{thm:LB}. Second, the fact that column moves conjugated by face turns generate the full symmetric group of a cluster, with an explicit length bound; these words will conjugate the row turns of the carry-over word. Third, the mirror symmetry between a cluster and its mirror. Fourth, the groups and strips of indices and their sizes. A reader interested in the mechanism may read the statements and skip the proofs on first reading.

\subsection{Exact three-cycles by commutators}

\begin{lemma}[Commutator three-cycles]\label{lem:comm}
Let $a,b$ be permutations of a finite set $\Omega$ and $I:=\supp a\cap\supp b$. Suppose $a^{\pm1}(I)\cap I=\emptyset$ and $b^{\pm1}(I)\cap I=\emptyset$. Then the word $a,b,a^{-1},b^{-1}$, applied from left to right, acts as
\[
\prod_{i\in I}\bigl(i\mapsto b^{-1}i\mapsto a^{-1}i\mapsto i\bigr),
\]
a product of pairwise disjoint three-cycles, and fixes every other point. When $|I|=1$ the hypotheses say only that $a$ and $b$ both move the point of $I$.
\end{lemma}

\begin{proof}
The word acts as $\pi=b^{-1}a^{-1}ba$. Points outside $\supp a\cup\supp b$ are fixed. Let $x\in\supp a\setminus\supp b$ with $ax\notin I$: then $b$ fixes $ax$, $a^{-1}$ returns $x$, and $b^{-1}$ fixes $x$. Let $x\in\supp b\setminus\supp a$ with $bx\notin I$: then $a$ fixes $x$, $bx\notin\supp a$ is fixed by $a^{-1}$, and $b^{-1}$ returns $x$. For $i\in I$: $ai\in\supp a\setminus I$, so $b$ fixes it, $a^{-1}$ returns $i$ and $\pi(i)=b^{-1}i$; next $b^{-1}i\in\supp b\setminus I$ is fixed by $a$, $b$ sends it to $i$, and $\pi(b^{-1}i)=a^{-1}i$, since $a^{-1}i\notin\supp b$; finally $a$ sends $a^{-1}i$ to $i$, $b$ sends $i$ to $bi\notin\supp a$, and $\pi(a^{-1}i)=b^{-1}bi=i$. The points $i$, $b^{-1}i$, $a^{-1}i$ lie in the disjoint sets $I$, $\supp b\setminus I$, $\supp a\setminus I$.
\end{proof}

The standard eight-move centre three-cycle of cubing practice is an instance. Fix the letters
\[
r:=(1,+X_y,+1)\,,\qquad l:=(1,-X_x,+1)\,,\qquad U:=(3,+h,+1)\,,
\]
that is, $r$ turns the $x$-axis layer $n-1-y$, $l$ turns the $x$-axis layer $x$, and $U$ turns the up face, each by $R_1$ or $R_3$. Put
\begin{equation}
\kappa=\kappa(x,y):=r\,U\,l^{-1}\,U^{-1}\,r^{-1}\,U\,l\,U^{-1}\,,
\label{eq:kappa}
\end{equation}
which is the commutator of $a=\wt r$ and the permutation $b$ of the subword $U\,l^{-1}\,U^{-1}$. For odd $n$ we also allow $y=m$, and then $r=(1,0,+1)$ is the middle slice. Similarly, for $x\in[1,N]$ let $r_x:=(1,+X_x,+1)$, let $R:=(1,+h,+1)$ be the right face turn, and put
\begin{equation}
\omega=\omega(x):=r_x\,U\,R^{-1}\,U^{-1}\,r_x^{-1}\,U\,R\,U^{-1}\,.
\label{eq:omega}
\end{equation}

\begin{lemma}[Centre and wing three-cycles]\label{lem:kappa}
Let $n\ge4$.
\begin{enumerate}[label=(\roman*)]
\item For $x,y\in[1,N]$ ($x=y$ allowed), and for odd $n\ge5$ also for $x\in[1,N]$, $y=m$, the word $\kappa(x,y)$ is legal at $n$ and acts on the stickers of the whole cube as one three-cycle $(p\mapsto R_1R_3\,p\mapsto R_1^{-1}p)$, where $p$ is the up-sticker of the centre cubie $(X_y,X_x,h)$, and as the identity on every other sticker.
\item For $x\ne y$ the point $p$ lies in the mirror cluster $P(y,x)$ of the pair $(x,y)$, so $\kappa(x,y)$ is a three-cycle on $P(y,x)$ and $\kappa(y,x)$ is one on $P(x,y)$. For $y=x$ it is a three-cycle on the diagonal cluster of $x$, and for $y=m$ on the plus-centre cluster of $x$.
\item For $x\in[1,N]$, $\omega(x)$ is legal at $n$ and acts as one three-cycle of wing pieces of the wing orbit of $x$, $(w\mapsto R_1R_3w\mapsto R_1^{-1}w)$, where $w$ is the wing cubie $(X_x,-h,h)$, and as the identity on every other sticker. In particular it does not move corners, middle edges, other wing orbits or centres.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The layers of $r$ and $l$ are distinct, since $X_y>0$ and $-X_x<0$ (for $y=m$, $0\ne-X_x$). $\supp a$ consists of the stickers of cubies with $c_1=X_y$. $\supp b=\wt U^{-1}(\supp l)$, and since $U^{-1}(c_1,c_2,c_3)=(c_2,-c_1,c_3)$ this is the set of stickers of cubies with $c_1=-X_x$, $c_3\ne h$, together with those of top-layer cubies with $c_2=X_x$. The intersection with $\supp a$ is the single sticker $p$ of the centre cubie $(X_y,X_x,h)$, which has $|X_y|,|X_x|<h$. Both $a$ and $b$ move $p$: $R_1p=(X_y,-h,X_x)$, and $bp=U^{-1}(l^{-1}(Up))$ with $Up=(-X_x,X_y,h)$ and $R_1^{-1}Up=(-X_x,h,-X_y)$ off the top layer, so $bp=(-X_x,h,-X_y)\ne p$. Lemma~\ref{lem:comm} gives the three-cycle $(p\mapsto b^{-1}p\mapsto a^{-1}p)$, and $b^{-1}p=U^{-1}(l(Up))=R_1R_3p$ because $R_1R_3p=(-X_x,-h,X_y)$ is off the top layer, while $a^{-1}p=R_1^{-1}p$. (ii) $p=(Y,X,H)$ is an arrangement given by a transposition, with all signs positive, so $\chi(p)=-1$. (iii) Here $\supp b=\wt U^{-1}(\supp R)$ consists of the stickers of right-layer cubies off the top layer and of the top-front row $c_2=-h$, $c_3=h$. Its intersection with the layer $c_1=X_x$ is the two stickers of the wing $w=(X_x,-h,h)$. Both $a^{\pm1}$ and $b^{\pm1}$ carry $w$ to other cubies, because $w$ is on no rotation axis, so Lemma~\ref{lem:comm} gives two disjoint sticker three-cycles that form one three-cycle of wing pieces; the labels are computed as in (i).
\end{proof}

For a rotation $g$ the letterwise conjugates $\kappa^g$ and $\omega^g$ are again words of the same shape, by Lemma~\ref{lem:labelmodel}(iii): a row or middle layer, a column layer and a face, or a column layer, a face and a face. They act as $g\circ\wt\kappa\circ g^{-1}$ and $g\circ\wt\omega\circ g^{-1}$. The rotation group acts freely on each orbit of Lemma~\ref{lem:kappa}: a rotation fixing a centre point fixes its face, so it is a turn about that face's axis, which moves the point because its two face coordinates are not both zero; a rotation fixing a wing piece fixes its edge, and the half turn about the edge swaps the two offsets $x$ and $n-1-x$. Each orbit has $24$ elements, so it is a regular $\cO$-set, and we may label its points $g\cdot p$ (or $g\cdot w$) by $g\in\cO$, where the base point $p$ (or $w$) is the sticker named in Lemma~\ref{lem:kappa} for the instantiation used. With $u:=R_1$ and $s:=R_3$ the conjugate $\kappa^g$ then acts as the oriented three-cycle
\begin{equation}
t_g:=\bigl(g\mapsto g\,u\,s\mapsto g\,u^{-1}\mapsto g\bigr)\,,\qquad g\in\cO\,,
\label{eq:tg}
\end{equation}
and so does $\omega^g$ on a wing orbit. The inverse words act as $t_g^{-1}$. These $48$ three-cycles are the same abstract family on every cluster, diagonal and plus-centre cluster and wing orbit, for every $n$. In particular a wing piece at its home place is not flipped: every move carries a cubie, with both its stickers, by one rotation, so a piece that sits at the place $g\cdot w$ was carried there by a rotation $r$ that takes its home place to $g\cdot w$, and $r$ is unique because the action is free.

To make the family concrete we number $\cO$ by $\{1,\dots,24\}$ as in Appendix~\ref{app:inputs}: $g$ gets the number of the flag (face, nearest corner) of the sticker $g\alpha$, with $\alpha=(-X,-Y,H)$ the flag U.LF. Right multiplication by $s$ and by $u$ are then the permutations $\tilde s$ and $\tilde u$ of Table~\ref{tab:su}, and $t_g$ is the row $(k,\ \tilde s(\tilde u(k)),\ \tilde u^{-1}(k))$ with $k$ the number of $g$. We call these the rows of the \emph{commutator-label table} (Tables~\ref{tab:T4} and~\ref{tab:T4b}). On an orbit the rows describe $\kappa^g$ in the numbering $g\cdot p_0\mapsto\#g$, with $p_0$ the base point of the instantiation used. For the cluster $C=P(x,y)$ this instantiation is $\kappa(y,x)$ (Lemma~\ref{lem:kappa}(ii)), whose base point is $p_0=(X,Y,H)=s^2\alpha$, not $\alpha$. So on $P(x,y)$ the rows describe the conjugates of $\kappa(y,x)$ in the numbering $g\cdot(X,Y,H)\mapsto\#g$; in the flag numbering $g\alpha\mapsto\#g$ they describe a different, conjugate family.

\begin{lemma}[Three-cycle count]\label{lem:mo}
Every even permutation $\pi$ of $m$ points is a product of at most $(m-o(\pi))/2$ three-cycles, where $o(\pi)$ is the number of cycles of odd length, fixed points included. For $m=24$ this is at most $12$.
\end{lemma}

\begin{proof}
An odd cycle of length $2i+1$ is a product of $i$ three-cycles: $(1\,2\,3)(3\,4\,5)\cdots=(1\,2\,\cdots\,k)$, applying the right factor first. Even cycles come in pairs because $\pi$ is even. For a pair $\sigma=(a_1\cdots a_k)$, $\tau=(b_1\cdots b_l)$ write $\sigma=\sigma'(a_{k-1}\,a_k)$ and $\tau=\tau'(b_{l-1}\,b_l)$ with odd cycles $\sigma',\tau'$, and use $(p\,q)(r\,t)=(p\,q\,r)(q\,r\,t)$. The pair costs $(k-2)/2+(l-2)/2+2=(k+l)/2$, and summing gives $(m-o)/2$.
\end{proof}

The naive version, with $m-c$ in place of $m-o$ ($c$ the number of cycles), is false: $(1\,2)(3\,4)$ has $m-c=2$ and is not a three-cycle. Lemma~\ref{lem:mo} is not used later: the sorting below gives its own count.

\begin{lemma}[Sorting by the commutator family]\label{lem:sorting}
Every even permutation of $\{1,\dots,24\}$ is a product of at most $268$ rows of the commutator-label table and their inverses.
\end{lemma}

\begin{proof}
Take the base pair $(11,13)$, which lies in row $1=(1\,11\,13)$. A row avoiding $11$ and $13$ that contains $c$ and $c'$ is, up to inversion, a three-cycle $w$ with $w(c)=c'$, and $w(11\,13\,c)w^{-1}=(11\,13\,c')$. So if $(11\,13\,c)^{\pm1}$ is a product of $k$ rows, then $(11\,13\,c')^{\pm1}$ is a product of $k+2$. The \emph{sorting-distance table} (Tables~\ref{tab:T5} and~\ref{tab:T5b}) reaches every point $q\notin\{11,13\}$ in this way from $q=1$, with cost $\rho_q\in\{1,3,5,7,9\}$ and $\sum_q\rho_q=1+3\cdot3+6\cdot5+7\cdot7+5\cdot9=134$. Now process the $22$ points $i\notin\{11,13\}$ in decreasing order of $\rho_i$. If the element that belongs at $i$ is at $j$: do nothing if $j=i$; if $j\in\{11,13\}$, one $(11\,13\,i)^{\pm1}$ brings it to $i$ at cost $\rho_i$; otherwise $j$ is not yet processed, so $\rho_j\le\rho_i$, and $(11\,13\,j)^{\pm1}$ followed by $(11\,13\,i)^{\pm1}$ brings it to $i$ at cost at most $2\rho_i$. Processed points are never touched again. At the end an even permutation supported on $\{11,13\}$ remains, which is the identity. The total is at most $2\cdot134=268$.
\end{proof}

The sorting construction produces every even permutation directly, so it also proves that the family generates the alternating group on each orbit; no separate generation argument is needed here.

\begin{lemma}[Exact words on one orbit]\label{lem:singleton}
Let $n\ge4$, and let $C$ be one of: a cluster $P(x,y)$ with $x\ne y$ in $[1,N]$; the diagonal cluster of $x\in[1,N]$; for odd $n\ge5$ the plus-centre cluster of $x\in[1,N]$; the wing orbit of $x\in[1,N]$. For every even permutation $\theta$ of $C$ there is a word, legal at $n$, of at most $268$ conjugates $\kappa^{g}$, $(\kappa^{g})^{-1}$ (respectively $\omega^g$, $(\omega^g)^{-1}$ for the wing orbit), hence of at most $8\cdot268=2144$ moves, that acts on $C$ as $\theta$ and as the identity on every other sticker.
\end{lemma}

\begin{proof}
Take the instantiation of Lemma~\ref{lem:kappa} whose three-cycle lies in $C$ (for $P(x,y)$ this is $\kappa(y,x)$), and number $C$ by $g\cdot p_0\mapsto\#g$, with $p_0$ the base point of that instantiation (for $P(x,y)$, $p_0=(X,Y,H)$). In this numbering its conjugates act on $C$ exactly as the rows of the commutator-label table, and as the identity elsewhere. Apply Lemma~\ref{lem:sorting}.
\end{proof}

\subsection{Signs of orbits}

\begin{lemma}[Orbit signs]\label{lem:signs}
Let $n\ge4$. For a word $w$ let $f(w)$ be its number of face moves and $s_i(w)$ its number of moves of the layers of $i\in[1,N]$, both modulo $2$. The sign of the permutation that $w$ induces is
\begin{itemize}[leftmargin=2em]
\item $f+s_x+s_y$ on a cluster $P(x,y)$, $x\ne y$;
\item $f$ on the diagonal cluster of $x$;
\item $f+s_x$ on the plus-centre cluster of $x$ (odd $n$);
\item $s_x$ on the wing orbit of $x$;
\item $f$ on the corners.
\end{itemize}
\end{lemma}

\begin{proof}
The sign is a homomorphism, so it suffices to look at one move. On $P(x,y)$ a face letter, a column letter and a row letter are each one four-cycle (Lemma~\ref{lem:labelmodel}), hence odd, and other moves fix $P(x,y)$. On the diagonal cluster, a signed arrangement of $(X,X,H)$, a face letter moves the $4$ points with $H$ in its place (one four-cycle), and a layer of $x$ moves the $8$ points with $-X$ (or $+X$) in its place (two four-cycles, even). On the plus-centre cluster, $(X,0,H)$, a face letter and a layer of $x$ each move $4$ points, while the middle layer moves $8$. On the wing orbit, $(H,H,X)$, a face turn moves $8$ pieces in two four-cycles and a layer of $x$ moves $4$ pieces in one. A face turn moves $4$ corners in one four-cycle, and inner layers fix the corners.
\end{proof}

In words: one quarter turn of a layer of $x$ changes the parity of the wing orbit of $x$ and of no other wing orbit, so wing parities can be fixed with at most $N$ moves; face turns never change them. The same lemma shows that the reachable sign patterns of the centre clusters form a space of dimension only $N+1$ (odd $n$) or $N$ (even $n$), which is why the labelled counting constant is $\frac14\ln(24!/2)$.

\begin{lemma}[Parity after the edges]\label{lem:MK}
Let $n\ge4$. In convention MK, whenever the corners and every wing orbit are in their start state, every centre cluster (each $P(x,y)$, each diagonal and each plus-centre cluster) carries an even permutation relative to the start.
\end{lemma}

\begin{proof}
Let $w$ be any word leading to the current position. Lemma~\ref{lem:signs} applied to $w$: the corners are solved, so their sign is $+1$ and $f(w)\equiv0$; the wing orbit of $x$ is solved, so $s_x(w)\equiv0$ for every $x$. Every centre sign is then $+1$.
\end{proof}

\subsection{The corners and middle edges}

\begin{lemma}[Corner-subsystem orbit bound]\label{lem:Q}
Let $n\ge2$ and let $Q$ be the subsystem made of the $8$ corner cubies and, for odd $n$, the $12$ middle edge cubies and the $6$ fixed centres (in MK their orientation is ignored). Let $O_Q$ be the orbit of the start state of $Q$ under the moves. Then
\[
|O_Q|\le 8!\cdot3^8\cdot12!\cdot2^{12}\cdot24\ \ (n\text{ odd})\,,\qquad |O_Q|\le8!\cdot3^8\ \ (n\text{ even})\,,
\]
and from every position there is a word of at most $|O_Q|-1$ face and middle-slice moves that brings $Q$ to its start state. We write $D_Q$ for the bound just displayed minus one, that is $D_Q:=8!\cdot3^8\cdot12!\cdot2^{12}\cdot24-1$ for odd $n$ and $D_Q:=8!\cdot3^8-1$ for even $n$; so $|O_Q|-1\le D_Q$, and the word has at most $D_Q$ moves.
\end{lemma}

\begin{proof}
A slice with coordinate strictly between $-h$ and $h$ contains no corner, contains a middle edge or a fixed centre only if its coordinate is $0$ (odd $n$), and then moves the fixed centres as a whole-cube quarter turn does. So inner slices other than the middle one act trivially on $Q$, and the state of $Q$ after any word is a point of $O_Q$. In the Schreier graph on $O_Q$ whose edges are the $6n$ moves, every move is invertible and $O_Q$ is one orbit, so the graph is connected and has diameter at most $|O_Q|-1$. A shortest path uses no loop, and the moves acting trivially on $Q$ are loops, so it uses only face and middle-slice moves. (This refinement is used in Lemma~\ref{lem:correct}: such moves do not change the wing parities fixed before.) The size bound counts $8$ corners with $3$ orientations each, $12$ middle edges with $2$ orientations each, and the $24$ rotations of the fixed centres.
\end{proof}

This replaces the computed God's numbers of the $3\times3\times3$ and $2\times2\times2$ cubes, which would otherwise enter the cleanup. It changes only the additive constant: $D_Q=8!\cdot3^8\cdot12!\cdot2^{12}\cdot24-1=12\,456\,576\,943\,053\,078\,527\,999\approx2^{73.4}$ for odd $n$ and $D_Q=8!\cdot3^8-1=264\,539\,519$ for even $n$. Every later word preserves $Q$. Each word of Lemma~\ref{lem:singleton} is a product of commutators $[A,B]$ in which one factor acts trivially on $Q$: usually $A$ is an inner slice other than the middle one; for the plus-centre words $A$ is the middle slice, but then $B=U\,l^{-1}U^{-1}$ acts on $Q$ as $UU^{-1}=e$. The carry-over word of Section~\ref{sec:CO} uses only faces and layers of indices in $[1,N]$, and it fixes $Q$ (Lemma~\ref{lem:CO}(2)).

\subsection{Column moves conjugated by faces give the full symmetric group}

Throughout this subsection and the next, $n\ge6$ (so that $N\ge2$) and $x\ne y$ are fixed in $[1,N]$; all words are made of the letters of Lemma~\ref{lem:labelmodel} instantiated at $x$ and $y$, and are legal at $n$.

Fix $x\ne y$ in $[1,N]$ and work on $P=P(x,y)$ with the symbolic letters of Lemma~\ref{lem:labelmodel}. Let $N_B$ be the group of permutations of $P$ generated by the words $f\beta f^{-1}$ with $f$ a word of face letters (possibly empty) and $\beta$ a column letter. Words of this shape are what a column may play without disturbing the clusters of other columns, because their face letters cancel. The point of this subsection is that $N_B$ is all of $\Sym(P)$, with an explicit length bound. Two column layers on the same axis do not suffice for this, because conjugation by $U$ carries the up-point of a block of one axis into a block of a different axis; one layer must be perpendicular to the other.

\begin{lemma}[A column three-cycle]\label{lem:tprime}
Let $\beta_1:=(1,-X,+1)$ and $\beta_2:=(2,-X,+1)$ (the $x$- and $y$-axis layers $x$) and $U=(3,+H,+1)$. The word
\[
t':=\beta_1\,U\,\beta_2^{-1}\,U^{-1}\,\beta_1^{-1}\,U\,\beta_2\,U^{-1}
\]
(four face letters, four column letters) acts on $P$ as the three-cycle
\[
\alpha\mapsto(H,-X,-Y)\mapsto(-X,H,Y)\mapsto\alpha\,,
\]
and its permutation lies in $N_B$.
\end{lemma}

\begin{proof}
$t'$ is $\beta_1\cdot(U\beta_2^{-1}U^{-1})\cdot\beta_1^{-1}\cdot(U\beta_2U^{-1})$, a product of generators of $N_B$, and it is the commutator of $a:=\wt\beta_1$ and the permutation $b$ of $U\beta_2^{-1}U^{-1}$. By Lemma~\ref{lem:labelmodel}(i), $\supp a=B_{1,-}=\{\alpha,\allowbreak(-X,Y,-H),\allowbreak(-X,H,Y),\allowbreak(-X,-H,-Y)\}$. A point is moved by $b$ exactly when $U$ carries it into $B_{2,-}=\{(Y,-X,H),\allowbreak(-Y,-X,-H),\allowbreak(H,-X,-Y),\allowbreak(-H,-X,Y)\}$; $U$ moves only the four up-points, and $U^{-1}(Y,-X,H)=\alpha$, so $\supp b=\{\alpha,\allowbreak(-Y,-X,-H),\allowbreak(H,-X,-Y),\allowbreak(-H,-X,Y)\}$. Hence $I=\{\alpha\}$, and both $a$ and $b$ move $\alpha$. By Lemma~\ref{lem:comm} the word acts as $(\alpha\mapsto b^{-1}\alpha\mapsto a^{-1}\alpha)$ with $b^{-1}\alpha=U^{-1}(R_2(U\alpha))=U^{-1}(R_2(Y,-X,H))=U^{-1}(H,-X,-Y)=(H,-X,-Y)$, the last point being off the top, and $a^{-1}\alpha=R_1^{-1}(-X,-Y,H)=(-X,H,Y)$.
\end{proof}

In labels, $(H,-X,-Y)=A\alpha$ and $(-X,H,Y)=B\alpha$, where $A$ is the $120^\circ$ turn $e_x\mapsto e_y\mapsto e_z\mapsto e_x$ (order $3$), $B=R_1^{-1}$ (order $4$), and $A^{-1}B$ is a half turn (order $2$). For $g\in\cO$ let $t'_g:=(t')^g$ be the letterwise conjugate. By Lemma~\ref{lem:labelmodel}(iii) it acts on $P$ as $(g\mapsto gA\mapsto gB)$ in labels; it has letters of two column layers, a face letter of the face with outward normal $ge_z$ and its inverse, and it lies in $N_B$.

\begin{lemma}[Connected three-cycles generate the alternating group]\label{lem:conn}
Let $\mathcal T$ be a set of three-cycles on a finite set $\Omega$ whose support hypergraph is connected and covers $\Omega$. Then $\langle\mathcal T\rangle=\Alt(\Omega)$.
\end{lemma}

\begin{proof}
Three-cycles are even, so $\langle\mathcal T\rangle\le\Alt(\Omega)$. Order $\mathcal T$ as $t_1,t_2,\dots$ so that each $t_k$ meets the union $U$ of the earlier supports, and show by induction that the group generated so far contains $\Alt(U)$; the base case is $\langle t_1\rangle=\Alt(\supp t_1)$. In the step $|U|\ge3$. (A) If $t$ meets $U$ in two points, $t=(a\,b\,c)^{\pm1}$ with $a,b\in U$, $c\notin U$. Every three-cycle on $U\cup\{c\}$ lies in $\Alt(U)$ or has the form $(p\,q\,c)$. If $|U|\ge4$, $\Alt(U)$ is $2$-transitive, so some $\pi\in\Alt(U)$ has $\pi(a)=p$, $\pi(b)=q$, and $\pi t\pi^{-1}=(p\,q\,c)$. If $|U|=3$, the powers of $(a\,b\,z)$ carry the ordered pair $(a,b)$ to $(b,z)$ and $(z,a)$, and inverses give the other three pairs. (B) If $t=(a\,b\,c)$ meets $U$ only in $a$, take $q\in U\setminus\{a\}$ and $\pi\in\Alt(U)$ with $\pi(a)=q$; then $(q\,b\,c)=\pi t\pi^{-1}$, and applying $(a\,b\,c)$ first and $(q\,c\,b)$ second gives $(a\,q\,c)$. Now (A) adds $c$, and (A) applied to $(a\,b\,c)$ adds $b$. (C) If $\supp t\subseteq U$ there is nothing to do.
\end{proof}

\begin{theorem}[Column moves give $\Sym(P)$]\label{thm:Q1}
For $x\ne y$ in $[1,N]$, $N_B=\Sym(P)\cong S_{24}$.
\end{theorem}

\begin{proof}
The supports $\{g,gA,gB\}$ of the $24$ three-cycles $t'_g$ contain the edges $g$--$gA$ and $g$--$gB$, so the point graph of the support hypergraph contains the Cayley graph of $\cO$ with respect to $\{A,B\}$. The subgroup $\langle A,B\rangle$ contains elements of orders $3$ and $4$, so its order is divisible by $12$; the only subgroup of order $12$ of $\cO\cong S_4$ is the tetrahedral group $A_4$, which has no element of order $4$. Hence $\langle A,B\rangle=\cO$, the hypergraph is connected and covers $P$, and Lemma~\ref{lem:conn} gives $\Alt(P)\le N_B$. Finally $\wt\beta_1\in N_B$ is a four-cycle, which is odd.
\end{proof}

\begin{lemma}[Explicit length bound]\label{lem:C}
For $x\ne y$ in $[1,N]$, every even permutation of $P$ is the permutation of a product of at most $268$ words $(t'_g)^{\pm1}$, that is, of a word of at most $2144$ letters (at most $1072$ faces and at most $1072$ column letters) whose face letters reduce freely. Every odd permutation is reached with one more letter, $\beta_1$.
\end{lemma}

\begin{proof}
The rows of the commutator-label table are the triples $(k,kA',kB')$ with $A'=us$ and $B'=u^{-1}$ acting on the right in a regular action. From the printed table (Appendix~\ref{app:inputs}) the map from the first to the second entry has order $3$, for example $1\mapsto11\mapsto20\mapsto1$; the map from the first to the third entry has order $4$, for example $1\mapsto13\mapsto6\mapsto10\mapsto1$; and the map from the second to the third entry is a fixed-point-free involution. In a regular action all cycles of such a map have the order of the element, so $|A'|=3$, $|B'|=4$ and $|A'^{-1}B'|=2$, as for $(A,B)$.

\emph{Class lemma.} In $\cO\cong S_4$ the pairs $(A,B)$ with $|A|=3$, $|B|=4$, $|A^{-1}B|=2$ form one orbit under simultaneous conjugation. Indeed, put $C:=A^{-1}B$, an involution with $A=BC$. $B$ is a four-cycle, hence odd, and $BC$ is a three-cycle, hence even, so $C$ is odd, that is a transposition. For $B=(1\,2\,3\,4)$, applying the right factor first, $B(1\,2)=(1\,3\,4)$, $B(2\,3)=(1\,2\,4)$, $B(3\,4)=(1\,2\,3)$, $B(4\,1)=(2\,3\,4)$, while $B(1\,3)$ and $B(2\,4)$ are double transpositions. So there are $4$ choices of $C$ for each of the $6$ four-cycles $B$, that is $24$ pairs. A conjugator fixing $(A,B)$ centralizes $\langle A,B\rangle=S_4$, whose centre is trivial, so the $24$ pairs form one orbit.

Take $k\in\cO$ with $kAk^{-1}=A'$ and $kBk^{-1}=B'$. The bijection $g\alpha\mapsto(\text{number of }kgk^{-1})$ carries the triple $(g,gA,gB)$ to $(kgk^{-1},kgk^{-1}A',kgk^{-1}B')$, a row of the table. So the three-cycles $\wt{t'_g}$ are the rows of the commutator-label table after relabelling, and Lemma~\ref{lem:sorting} applies to them. Each factor costs $8$ letters.
\end{proof}

\subsection{The mirror cluster}

A row slice of the pair $(x,y)$ meets both clusters $P(x,y)$ and $P(y,x)$. The question is what a word does to the mirror $P'$, which sees the same moves with the two roles exchanged. The answer is a symmetry: the mirror sees the same word with each row layer replaced by the opposite layer of the same row index.

\begin{lemma}[Mirror symmetry]\label{lem:iota}
Let $\iota$ replace the symbol $Y$ by $-Y$ in a point. Then $\iota$ is an involution mapping $P$ onto $P'$; it commutes with every face and column letter on $P\sqcup P'$; and for a row letter $\rho=(a,\varepsilon Y,d)$, $\rho\circ\iota=\iota\circ\bar\rho$, where $\bar\rho:=(a,-\varepsilon Y,d)$ is the mirror layer (layer $y$ replaced by $n-1-y$), on the same axis and in the same sense. Moreover $\supp\rho\cap\supp\bar\rho=\emptyset$ on $P$.
\end{lemma}

\begin{proof}
Flipping one sign changes $\chi$. $R_a^d$ permutes coordinates with signs, which commutes with substituting a symbol; the test $p_a=s$ is unchanged by $\iota$ for $s\in\{\pm H,\pm X\}$ and becomes $p_a=-s$ for $s=\pm Y$. A point has only one $Y$ coordinate.
\end{proof}

From now on the row letter is fixed: $\rho:=(1,+Y,+1)$, the quarter turn in the sense $+1$ of the $x$-axis layer $n-1-y$, and $\bar\rho=(1,-Y,+1)$ is its mirror, the $x$-axis layer $y$.

\begin{corollary}[A word seen from the mirror]\label{cor:iota}
Let $n\ge6$ and $x\ne y$ in $[1,N]$, and let $w$ be a word in face letters, column letters and $\rho^{\pm1}$. Let $\bar w$ be $w$ with $\rho$ replaced by $\bar\rho$. Then the permutation of $P'$ induced by $w$ is $\iota\circ\wt{\bar w}\circ\iota^{-1}$, where $\wt{\bar w}$ is the permutation of $P$ induced by $\bar w$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:iota}, for a face or column letter $M$ we have $\wt M|_{P'}=\iota\circ\wt M|_P\circ\iota^{-1}$, and for the row letter $\wt\rho|_{P'}=\iota\circ\wt{\bar\rho}|_P\circ\iota^{-1}$, because $\rho\circ\iota=\iota\circ\bar\rho$. Compose over the letters of $w$.
\end{proof}

In words: to know what a word does to the mirror cluster, replace $\rho$ by $\bar\rho$, compute on $P$, and transport by $\iota$. Since $\supp\wt\rho$ and $\supp\wt{\bar\rho}$ are disjoint, one row turn acts on the two clusters of a pair, in these coordinates, as two four-cycles with disjoint supports. This is the cube's version of the prefix identity of the Rubik's Square~\cite[Lemma~2.9]{Sq}: in Section~\ref{sec:CO} every row letter will act on a pair as a pair of four-cycles conjugated by the column and face moves that precede it.

\subsection{Groups and strips}

The index set $[1,N]$ is cut into groups, and each group into strips. Clusters whose two indices lie in different groups are treated in parallel; those with both indices in one group are few and are solved one at a time.

\begin{definition}[Groups and strip widths]\label{def:groups}
Let $n\ge6$, so that $N\ge2$ and $\lambda:=\lfloor\log_2N\rfloor\ge1$. Put $\mu:=\lceil N/\lambda^2\rceil$, and cut $[1,N]$ into consecutive groups $\cG_1,\dots,\cG_k$ of size $\mu$ (the last possibly smaller), $k=\lceil N/\mu\rceil$; write $\mu_i:=|\cG_i|$. A cluster $P(x,y)$ is \emph{cross-group} if $x$ and $y$ lie in different groups and \emph{same-group} otherwise. For an integer $q\ge2$ put $\ell_q:=\max\{l\ge0:q^l\lambda^4\le N\}$; the set is non-empty exactly when $N\ge\lambda^4$, and $\ell_q$ is used only when $N\ge q\lambda^4$.
\end{definition}

\begin{lemma}[Strip widths]\label{lem:widths}
Let $n\ge6$, $q\ge2$ and $N\ge q\lambda^4$. Then $\ell_q\ge1$, $q^{\ell_q}\le N/\lambda^4$, $k\le\lambda^2$, $\ell_q\le\lambda$, and $\ell_q>(\ln N-4\ln\lambda-\ln q)/\ln q$.
\end{lemma}

\begin{proof}
The first two facts hold by definition of $\ell_q$. Since $\mu\ge N/\lambda^2$, $k=\lceil N/\mu\rceil\le\lambda^2$. Since $q\ge2$ and $q^{\ell_q}\le N$, $\ell_q\le\log_2N<\lambda+1$. Maximality gives $q^{\ell_q+1}\lambda^4>N$.
\end{proof}

\begin{lemma}[Threshold]\label{lem:threshold}
Let $q^*\ge2$, let $L^*$ be the least $L\ge7$ with $2^L\ge q^*L^4$, and put $N_0:=q^*(L^*-1)^4$. If $2^{L^*-1}\le N_0<2^{L^*}$, then $N\ge q^*\lambda(N)^4$ for every $N\ge N_0$.
\end{lemma}

\begin{proof}
For $N_0\le N<2^{L^*}$ we have $\lambda=L^*-1$ and $N\ge N_0$. For $N\ge2^{L^*}$, $\lambda\ge L^*$ and $N\ge2^\lambda\ge q^*\lambda^4$, since $2^\lambda/\lambda^4$ increases for $\lambda\ge6$ (consecutive ratios $2(\lambda/(\lambda+1))^4>1$).
\end{proof}

We use this with three values of $q^*$, the largest alphabet of a scheme. For $q^*=24$ (labelled centres), $L^*=23$: $2^{22}=4\,194\,304<24\cdot22^4=5\,622\,144<2^{23}=8\,388\,608$, and $2^{23}\ge24\cdot23^4=6\,716\,184$; so $N_0=5\,622\,144$. For $q^*=231$ (identical centres, first two forms), $L^*=27$: $231\cdot26^4=105\,561\,456$ lies between $2^{26}=67\,108\,864$ and $2^{27}=134\,217\,728$, and $2^{27}\ge231\cdot27^4=122\,762\,871$; so $N_0=105\,561\,456$. For $q^*=2^{27}$ (identical centres, third form), $L^*=50$: $2^L\ge2^{27}L^4$ means $2^{L-27}\ge L^4$, which fails at $L=49$ ($2^{22}=4\,194\,304<49^4=5\,764\,801$) and holds at $L=50$ ($2^{23}=8\,388\,608\ge50^4=6\,250\,000$); and $N_0=2^{27}\cdot49^4=773\,738\,492\,592\,128$ lies between $2^{49}$ and $2^{50}$ because $2^{22}\le49^4<2^{23}$. In each case the failures for smaller $L\ge7$ follow from the fact that $2^L/L^4$ increases for $L\ge6$. Since $N\ge N_0$ exactly when $n\ge2N_0+2$, the condition $N\ge q\lambda^4$ holds for all $q\le24$ when $n\ge11\,244\,290$, for all $q\le231$ when $n\ge211\,122\,914$, and for all $q\le2^{27}$ when $n\ge1\,547\,476\,985\,184\,258$.

\section{The carry-over word}
\label{sec:CO}

Having the conjugating words of Lemma~\ref{lem:C}, we now build the cube's analogue of the single-flip round of the Rubik's Square~\cite{Sq}. The rows of one group are turned once per strip of columns, always by the same letter $\rho$, a quarter turn of one layer of the row. The columns of the strip run through a closed walk in which each column passes through all its \emph{option words}; a row is turned at the moment when every column of the strip shows the option that this row wants. A cluster in the strip then sees $w\,\rho\,w^{-1}$, with $w$ its column's option word, and a cluster of the same row outside the strip sees the bare letter $\rho$, which is carried over. Three things differ from the Square. A quarter turn has order four, so the bare letters cancel only in multiples of four, and we pad. The mirror cluster $P(y,x)$ sees the same word with the mirror letter $\bar\rho$ in place of $\rho$ (Corollary~\ref{cor:iota}), so one row turn acts on both clusters of a pair at once. And an index is a row of some clusters and a column of others, so the groups must be taken in a triangular order. The result, Lemma~\ref{lem:CO}, says that the word does to each pair of clusters exactly what these three sentences describe, and nothing else to anything outside the groups.

One point of the construction matters for exactness. A column walk must be closed: it starts with no word on the column and must end with none. The simplest way is to make the empty word the first option of every round, so that the walk starts and ends at the pattern ``option $0$ everywhere''. But then every round has the empty word among its options, whether the sift has a use for it or not, and an unused option costs: the price of a round depends on the size of its list. We therefore let every walk start and end at a \emph{blank pattern}, in which no column carries a word and which is not an option. The option lists are then arbitrary. The price is two extra half-length steps per column and walk, which is of lower order, and a small change in what the word does inside a strip (Remark~\ref{rem:same}).

\subsection{The word}

\begin{definition}[Option words and carry-over schemes]\label{def:scheme}
An \emph{option word} is a word in face letters $(a,\pm H,d)$ and column letters $(a,\pm X,d)$ whose \emph{face projection}, the word obtained by deleting its column letters, reduces freely to the empty word. For $x\in[1,N]$, $w(x)$ is its instantiation at column $x$: $-X$ becomes the layer $x$ and $+X$ the layer $n-1-x$. A \emph{carry-over scheme} at $n\ge4$ consists of:
\begin{enumerate}[label=(D\arabic*)]
\item groups $\cG_1,\dots,\cG_k$, $k\ge1$: consecutive non-empty intervals that partition $[1,N]$, in increasing order;
\item a number $R\ge0$ of rounds; round $r$ has an integer width $\ell^{(r)}\ge1$ and an \emph{option list} $(w_{r,0},\dots,w_{r,q_r-1})$ of $q_r\ge1$ option words, one list per round for the whole scheme; nothing is required of $w_{r,0}$, or of any other word of the list;
\item a \emph{firing map} $\varphi_r(x,y)\in\{0,\dots,q_r-1\}$ for every round $r$ and every $x\in\cG_i$, $y\in\cG_j$ with $i<j$.
\end{enumerate}
\end{definition}

\begin{definition}[The carry-over word]\label{def:Wco}
Let a carry-over scheme at $n$ be given.
\begin{itemize}[leftmargin=2em]
\item \emph{Strips.} In round $r$ each group $\cG_i$ is cut into consecutive strips of $\ell^{(r)}$ indices, the last possibly shorter: $\lceil|\cG_i|/\ell^{(r)}\rceil$ strips. The strips are ordered by group, and from left to right inside a group. For $x\in\cG_i$, $j_r(x)\in\{1,2,\dots\}$ is the position of the strip of $x$ in this order, and $J_{j,r}:=\sum_{i<j}\lceil|\cG_i|/\ell^{(r)}\rceil$ is the number of strips of $\cG_1,\dots,\cG_{j-1}$. A strip always lies inside one group.
\item \emph{Fire block.} For $Y'\subseteq\cG_j$, $\Fire(Y'):=\prod_{y\in Y'}\rho(y)$, in increasing $y$, where $\rho(y)$ is the move $(1,+X_y,+1)$: the quarter turn, in the sense $+1$, of the layer $n-1-y$ of axis $1$. It is empty if $Y'$ is empty.
\item \emph{Extended patterns.} For a strip $X=\{x_1<\dots<x_t\}$, an \emph{extended pattern} is an element of $(\{\blank\}\cup\{0,\dots,q_r-1\})^t$, where $\blank$ is a symbol different from every option index; we put $w_{r,\blank}:=$ the empty word. The \emph{blank pattern} is $(\blank,\dots,\blank)$: no word on any column.
\item \emph{Step.} For extended patterns $p,p'$,
\[
\Step_r(p\to p'):=\prod_{c\,:\,p_c\ne p'_c,\ c\text{ increasing}}\bigl[w_{r,p_c}(x_c)\bigr]^{-1}\cdot w_{r,p'_c}(x_c)\,,
\]
written out letter by letter, with formal inverses and without any reduction. Each factor $[w_{r,a}(x_c)]^{-1}\cdot w_{r,b}(x_c)$ is a \emph{single-column step}. Since $\blank$ differs from every option index, a step from $\blank$ to $a$ or from $a$ to $\blank$ is always a factor, even if $w_{r,a}$ happens to be empty.
\item \emph{Walk.} List the $Q:=q_r^t$ patterns of $\{0,\dots,q_r-1\}^t$ in lexicographic order, $p^0=(0,\dots,0)$, $p^1,\dots,p^{Q-1}=(q_r-1,\dots,q_r-1)$, the last column changing fastest, like an odometer. For a row group $j$ put $Y^u:=\{y\in\cG_j:(\varphi_r(x_c,y))_{c=1,\dots,t}=p^u\}$ and
\begin{align*}
\Walk(j,r,X):={}&\Step_r(\blank\to p^0)\,\Fire(Y^0)\,\Step_r(p^0\to p^1)\,\Fire(Y^1)\cdots\\
&\cdots\Step_r(p^{Q-2}\to p^{Q-1})\,\Fire(Y^{Q-1})\,\Step_r(p^{Q-1}\to\blank)\,,
\end{align*}
where $\blank$ stands for the blank pattern. The walk starts and ends at the blank pattern. The sets $Y^0,\dots,Y^{Q-1}$ partition $\cG_j$, so each row of $\cG_j$ occurs in exactly one Fire block.
\item \emph{Rounds, row groups, the word.} $\mathrm{Rnd}_r(j):=\prod_X\Walk(j,r,X)$, over the strips $X$ of $\cG_1,\dots,\cG_{j-1}$ in their order. Let $\pad_j\in\{0,1,2,3\}$ be the number with $\pad_j\equiv-\sum_{r=1}^RJ_{j,r}\pmod4$. Then
\begin{align*}
\RowGroup(j)&:=\mathrm{Rnd}_1(j)\cdots\mathrm{Rnd}_R(j)\cdot\Fire(\cG_j)^{\pad_j}\,,\\
\Wco&:=\RowGroup(2)\,\RowGroup(3)\cdots\RowGroup(k)\,.
\end{align*}
The first group is never a row group, and $\Wco$ is empty if $k=1$ or $R=0$.
\end{itemize}
\end{definition}

For example, let a strip have two columns $x_1<x_2$ and let the round have two options, with words $w_0$ and $w_1$. The patterns are $(0,0),(0,1),(1,0),(1,1)$, and the walk is
\begin{align*}
&w_0(x_1)\,w_0(x_2)\cdot\Fire(Y^0)\cdot w_0(x_2)^{-1}w_1(x_2)\cdot\Fire(Y^1)\cdot w_0(x_1)^{-1}w_1(x_1)\;w_1(x_2)^{-1}w_0(x_2)\\
&\qquad\cdot\Fire(Y^2)\cdot w_0(x_2)^{-1}w_1(x_2)\cdot\Fire(Y^3)\cdot w_1(x_1)^{-1}\,w_1(x_2)^{-1}\,.
\end{align*}
A cluster $P(x_1,y)$ sees the letters of the words at $x_1$, the faces, and the one letter $\rho(y)$; the letters of column $x_2$ it sees only through their face letters, which cancel. If $y$ fires in $Y^0$ or $Y^1$ it sees, up to free reduction, $w_0\,\rho\,w_0^{-1}$, and if $y$ fires in $Y^2$ or $Y^3$ it sees $w_1\,\rho\,w_1^{-1}$. If $w_0$ is the empty word this is the walk of the simplest construction, which starts and ends at the pattern $(0,0)$.

\emph{Legal at $n$.} Every letter of $\Wco$ is a quarter turn of a face, of a layer $x$ or $n-1-x$ with $x\in[1,N]$, or of the layer $n-1-y$ of axis $1$ with $y\in[1,N]$; all of these are slices of the cube of size $n$. The middle layer of an odd cube never occurs. \emph{Row letters.} Let $n_y$ be the number of letters $\rho(y)$ in $\Wco$. Row letters occur only in the Fire blocks and in the pad blocks; the boundary steps from and to the blank pattern contain none.

\begin{lemma}[Steps of one column]\label{lem:STEP}
Let $t\ge1$, $q\ge1$ and $1\le c\le t$, so that $x_1$ is the slowest column of a strip of $t$ columns. In $\Walk(j,r,X)$, with $q=q_r$:
\begin{enumerate}[label=(S\arabic*)]
\item the single-column steps of the column $x_c$ are, in time order, $[w_{a_0}]^{-1}w_{a_1}$, $[w_{a_1}]^{-1}w_{a_2}$, \dots, $[w_{a_{T-1}}]^{-1}w_{a_T}$, all at $x_c$, with $a_0=a_T=\blank$, $a_1=0$, $a_{T-1}=q-1$, and $a_s\in\{0,\dots,q-1\}$ for $0<s<T$;
\item $T=q^c+1$;
\item just before the block $\Fire(Y^u)$, the last step of the column $x_c$ made so far ended at the value $(p^u)_c$;
\item no Fire block and no letter of another column lies inside a single-column step.
\end{enumerate}
Consequently, if every option word of the round has at most $M$ letters and $q\ge2$, a walk on a strip of $t$ columns has exactly $q(q^t-1)/(q-1)+t$ single-column steps and at most $4M\,q^t$ letters outside its Fire blocks.
\end{lemma}

\begin{proof}
(S4) A Step is a concatenation of whole single-column steps, and the Fire blocks stand between Steps. (S1), (S3) The walk passes through the patterns blank, $p^0,p^1,\dots,p^{Q-1}$, blank. The column $x_c$ steps exactly at the transitions where its entry changes, and a step goes from the old entry to the new one, so consecutive steps chain; the first transition changes $\blank$ to $0$ and the last changes $q-1$ to $\blank$. (S2) The two boundary transitions change every column. A transition $p^u\to p^{u+1}$, $0\le u\le Q-2$, is the odometer increment; it changes the entry of the column $x_c$ exactly when the entries $c+1,\dots,t$ of $p^u$ all equal $q-1$, that is when $u+1$ is a multiple of $q^{t-c}$, and there are $q^c-1$ such multiples in $[1,Q-1]$. So $T=(q^c-1)+2$; for $q=1$ there is no increment and $T=2$. For the count: the column at depth $c$ makes $q^c-1$ steps between two option words, of at most $2M$ letters each, and two boundary steps, of at most $M$ letters each, so at most $2M\,q^c$ letters; and $\sum_{c=1}^tq^c\le2q^t$ for $q\ge2$.
\end{proof}

\begin{lemma}[Row letters come in multiples of four]\label{lem:four}
Let a carry-over scheme at $n\ge4$ be given. For $y\in\cG_1$, $n_y=0$. For $y\in\cG_j$ with $j\ge2$, $n_y=\sum_{r=1}^RJ_{j,r}+\pad_j\equiv0\pmod4$.
\end{lemma}

\begin{proof}
The first group is never a row group. For $y\in\cG_j$, $j\ge2$: in $\mathrm{Rnd}_r(j)$ the row $y$ lies in exactly one Fire block of each of the $J_{j,r}$ walks, because the sets $Y^u$ partition $\cG_j$; then it lies in each of the $\pad_j$ pad blocks; and it lies in no Fire block of any other row group. The sum is $\equiv0$ modulo $4$ by the definition of $\pad_j$. This holds also for a row group with one element and for strips shorter than $\ell^{(r)}$.
\end{proof}

All letters $\rho(y)$ are the same move, so their net effect is that of $\rho(y)^{n_y}$. To follow what one cluster sees, we use the following notion. For a set $I$ of indices and a word $w$, the \emph{visible word} $V_I(w)$ is $w$ with every letter deleted that is neither a face letter nor a move of a layer of some $i\in I$. By the touch lemma (Lemma~\ref{lem:touch}) a part of the cube whose indices form the set $I$ undergoes the permutation of $V_I(\Wco)$; for the corners, middle edges and fixed centres $I$ is empty, since the middle layer does not occur. A word is \emph{freely trivial} if it reduces freely to the empty word; such a word fixes every sticker.

\begin{lemma}[Visible words]\label{lem:V}
Let a carry-over scheme at $n\ge4$ be given, and let $\sigma=[w_a(x)]^{-1}\cdot w_b(x)$ be a single-column step of the column $x$, with $a,b\in\{\blank,0,\dots,q-1\}$.
\begin{enumerate}[label=(V\arabic*)]
\item For an index set $I\not\ni x$, $V_I(\sigma)$ is the face projection of $\sigma$, and it is freely trivial.
\item If $x\in I$ then $V_I(\sigma)=\sigma$.
\item Within one walk, the product of the first $s$ steps of a fixed column $x$ reduces freely to $w_{a_s}(x)$, in the notation of Lemma~\ref{lem:STEP}{\rm(S1)}, and the product of all its steps is freely trivial.
\item Let $I$ contain exactly one column $x=x_c$ of the strip of a walk, and delete the row letters from the visible word of the walk. Then the part before the block $\Fire(Y^u)$ reduces freely to $w_{r,(p^u)_c}(x)$, the whole is freely trivial, and hence the part after $\Fire(Y^u)$ is freely equal to $[w_{r,(p^u)_c}(x)]^{-1}$. If $I$ contains no column of the strip, the whole, and the part between any two consecutive Fire blocks, are freely trivial.
\end{enumerate}
\end{lemma}

\begin{proof}
(V1), (V2): a step of the column $x$ contains only face letters and letters of layers of $x$. Both $w_a$ and $w_b$ are option words or the empty word, so each has a freely trivial face projection; the formal inverse of a freely trivial word is freely trivial, and so is a concatenation of two such words. (V3): by (S1) the product of the first $s$ steps is $[w_{a_0}]^{-1}w_{a_1}[w_{a_1}]^{-1}w_{a_2}\cdots[w_{a_{s-1}}]^{-1}w_{a_s}$; $w_{a_0}=w_\blank$ is empty, and each $w\,w^{-1}$ reduces freely to the empty word, cancelling from the middle outwards. For $s=T$ the result is $w_{a_T}=w_\blank$, the empty word. (V4): by (S4) each step of another column of the strip is a contiguous block of the walk; in $V_I$ it leaves the contiguous block of its face projection, which is freely trivial by (V1) and can be removed by free reduction. What remains is the product of the steps of the column $x$ made so far, which by (S3) and (V3) reduces to $w_{r,(p^u)_c}(x)$, and for the whole walk to the empty word. In a free group, if a prefix equals $w$ and the whole word is trivial, the suffix equals $w^{-1}$. If $I$ contains no column of the strip, only blocks of the first kind occur.
\end{proof}

Of the blank symbol only this is used: $w_\blank$ is empty and the walk starts and ends at the blank pattern. Option $0$ plays no special role.

\subsection{The carry-over lemma}

We describe the action on a pair of clusters in \emph{pair coordinates}. For $x\in\cG_i$ and $y\in\cG_j$ with $i<j$, the pair consists of $P=P(x,y)$ and its mirror $P'=P(y,x)$, and a permutation $\pi'$ of $P'$ is recorded as the permutation $\iota^{-1}\circ\pi'\circ\iota$ of $P$, with $\iota$ the mirror map of Lemma~\ref{lem:iota}. Recall $\rho=(1,+Y,+1)$ and $\bar\rho=(1,-Y,+1)$; their supports on $P$ are disjoint.

\begin{lemma}[Carry-over lemma]\label{lem:CO}
Let $n\ge4$ and let a carry-over scheme at $n$ be given. The word $\Wco$ of Definition~\ref{def:Wco} is legal at $n$ and acts as follows.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Cross-group pairs.} Let $x\in\cG_i$, $y\in\cG_j$ with $i<j$. For each round $r$ let $h_r$ be the permutation of $P$ of the option word $w_{r,\varphi_r(x,y)}$, and put
\[
A_r:=h_r^{-1}\circ\wt\rho\circ h_r\,,\qquad B_r:=h_r^{-1}\circ\wt{\bar\rho}\circ h_r\,,\qquad \pre_r:=j_r(x)-1\,,\qquad\post_r:=J_{j,r}-j_r(x)\,.
\]
Then $\Wco$ acts on the cluster $P(x,y)=P$ as
\[
\pi:=\wt\rho^{\,\pad_j}\circ\bigl[\wt\rho^{\,\post_R}\circ A_R\circ\wt\rho^{\,\pre_R}\bigr]\circ\dots\circ\bigl[\wt\rho^{\,\post_1}\circ A_1\circ\wt\rho^{\,\pre_1}\bigr]
\]
and on the cluster $P(y,x)=P'$ as $\iota\circ\bar\pi\circ\iota^{-1}$, where
\[
\bar\pi:=\wt{\bar\rho}^{\,\pad_j}\circ\bigl[\wt{\bar\rho}^{\,\post_R}\circ B_R\circ\wt{\bar\rho}^{\,\pre_R}\bigr]\circ\dots\circ\bigl[\wt{\bar\rho}^{\,\post_1}\circ B_1\circ\wt{\bar\rho}^{\,\pre_1}\bigr]\,.
\]
Each $(A_r,B_r)$ is a pair of four-cycles with the disjoint supports $h_r^{-1}(\supp\wt\rho)$ and $h_r^{-1}(\supp\wt{\bar\rho})$.
\item \emph{Everything that is not a centre cluster with two distinct indices.} $\Wco$ fixes every sticker of every wing orbit, of the corners, of the middle edges and fixed centres (odd $n$), of every diagonal cluster and of every plus-centre cluster (odd $n$).
\end{enumerate}
No claim is made about the same-group clusters $P(x,x')$, $x\ne x'$ in one group: their state may change (Remark~\ref{rem:same}).
\end{lemma}

In pair coordinates, (1) says that the pair receives, from left to right and for $r=1,\dots,R$, the pair $(\wt\rho,\wt{\bar\rho})$ repeated $\pre_r$ times, then $(A_r,B_r)$, then $(\wt\rho,\wt{\bar\rho})$ repeated $\post_r$ times, and at the end $(\wt\rho,\wt{\bar\rho})$ repeated $\pad_j$ times; the number of these letters is $n_y=\sum_rJ_{j,r}+\pad_j\equiv0\pmod4$. The proof uses only (D1)--(D3): strips lie inside groups, there is one option list per round, every option word has a freely trivial face projection, all rows use the same letter, and $\pad_j$ is defined as above. It uses no condition on the sizes of $N$, $\ell^{(r)}$ or $q_r$, no property of $w_{r,0}$, and of the sense of $\rho$ only that it is the same for all rows. For $n=4,5$ there is one group and the word is empty; the label model of a pair needs $x\ne y$ in $[1,N]$, which holds for every cross pair.

\begin{proof}
Lemma~\ref{lem:CO} is the case of Lemma~\ref{lem:COpp}, in Section~\ref{sec:ID}, for the following scheme with pattern lists (Definition~\ref{def:Wpp}); the proof of Lemma~\ref{lem:COpp} does not use Lemma~\ref{lem:CO}, only the notation of its statements (1) and (2). Take the same groups and the same option lists; the width $t_r:=\ell^{(r)}\ge1$; for every $t\in\{1,\dots,t_r\}$ the pattern list of all $Q=q_r^t\ge1$ patterns of $\{0,\dots,q_r-1\}^t$ in lexicographic order, so that its $(u+1)$-st entry is the pattern $p^u$ of Definition~\ref{def:Wco}; and, for a strip $X=\{x_1<\dots<x_t\}$ of round $r$ and a row $y$ of a later group, $\Phi_r(X,y):=1+u$ for the one $u$ with $p^u=(\varphi_r(x_c,y))_{c=1,\dots,t}$, which exists and is unique because the list enumerates $\{0,\dots,q_r-1\}^t$ without repetition. The strips, the positions $j_r(x)$, the numbers $J_{j,r}$, the pads and the Steps depend only on the groups, the widths and the option lists, so they are those of Definition~\ref{def:Wco}. The option of the column $x_c$ for the row $y$ in Definition~\ref{def:Wpp} is $(p^u)_c=\varphi_r(x_c,y)$, the firing map of the scheme; and the set of rows that fire at the $(u+1)$-st entry is $\{y:(\varphi_r(x_c,y))_c=p^u\}=Y^u$ of Definition~\ref{def:Wco}. So the walk of Definition~\ref{def:Wpp} is, letter by letter, $\Walk(j,r,X)$, and the word of the scheme with pattern lists is $\Wco$. Lemma~\ref{lem:COpp} then gives that $\Wco$ is legal at $n$ and statements (1) and (2), with the same $h_r$, $\pre_r$, $\post_r$ and $\pad_j$; the closing sentence of Lemma~\ref{lem:CO} makes no claim.
\end{proof}

\begin{remark}[Same-group clusters may move]\label{rem:same}
A cluster $P(x,x')$ whose two indices lie in one \emph{strip} may be changed by $\Wco$. In the example above, keeping only the letters of the two columns, the walk reduces freely to $w_0(x_1)\,w_1(x_2)\,w_0(x_1)^{-1}\,w_1(x_2)^{-1}$, a commutator of a word of the column $x_1$ with a word of the column $x_2$. In general, for columns $x<x'$ of one strip, each walk acts on $P(x,x')$ and $P(x',x)$ as the commutator $w_{r,0}(x)\,w_{r,q-1}(x')\,w_{r,0}(x)^{-1}\,w_{r,q-1}(x')^{-1}$. This is trivial when $w_{r,0}$ is the empty word, and not in general. Such a cluster is a same-group cluster, since a strip lies inside one group; the algorithm of Section~\ref{sec:main} solves all same-group clusters afterwards, from whatever state they are in, at a cost that does not depend on the state. Nothing below needs more.
\end{remark}

\begin{lemma}[Evenness after the carry-over word]\label{lem:COeven}
Let $n\ge4$ and let a carry-over scheme at $n$ be given. The word $\Wco$ has an even number of face letters and, for every $i\in[1,N]$, an even number of moves of the layers of $i$. Consequently it acts as an even permutation on every cluster $P(x,y)$, and if every centre cluster carried an even permutation relative to the start before $\Wco$, it does so after it.
\end{lemma}

\begin{proof}
Every single-column step has a freely trivial face projection, hence an even number of face letters, and the Fire blocks contain none. The moves of the layers of $i$ are, first, the $n_i\equiv0\pmod4$ letters $\rho(i)$, and second, the column letters of the steps of column $i$. In a closed walk $a_0\to a_1\to\dots\to a_T$ with $a_0=a_T=\blank$ (Lemma~\ref{lem:STEP}) the number of these is $\sum_{t=1}^T(|w_{a_{t-1}}|_B+|w_{a_t}|_B)=2\sum_{t=1}^{T-1}|w_{a_t}|_B$, where $|\cdot|_B$ counts column letters and $w_\blank$ is empty; this is even. Lemma~\ref{lem:signs} gives the sign $+1$ on every cluster, and the sign is a homomorphism.
\end{proof}

One more consequence will be used; it is the last clause of Lemma~\ref{lem:COpp}, which holds for $\Wco$ by the proof of Lemma~\ref{lem:CO}. A cross pair $x\in\cG_i$, $y\in\cG_j$ is acted on by $\Wco$, in net effect, only by $\RowGroup(j)$: every other row group induces the identity on the pair, and $\RowGroup(j)$ acts on it by fixed permutations determined by the scheme. So its state at the start of $\RowGroup(j)$ is its state before $\Wco$, and the firing map can be computed once, before the word is played, by following the formula of Lemma~\ref{lem:CO}(1) on that state. This is what the next section does.

\section{The exact sift for labelled centres}
\label{sec:sift}

By Lemma~\ref{lem:CO}, each round of the carry-over word offers a pair of clusters a choice among pairs $(A,B)$ of four-cycles with disjoint supports, with known powers of the pair $(\wt\rho,\wt{\bar\rho})$ in between. This section chooses the options for labelled centres, in $43$ rounds, so that the sequences of options are in bijection with the even states of a pair. The first $38$ rounds follow the simplest plan: each round brings one sticker home, in one of the two clusters, by the four-cycle of that cluster, and never again moves a sticker that is home. The difficulty is room. The four-cycle of the other cluster must avoid what is fixed there, the two four-cycles must be disjoint, and the known factors $\wt\rho$ and $\wt{\bar\rho}$ keep turning their own supports. We resolve it by never fixing a point of $\supp\wt\rho$ in $P$ nor a point of $\supp\wt{\bar\rho}$ in $P'$, and by fixing the remaining eight points of the two clusters in an alternating, complementary order. After $38$ rounds room has run out, with $4320$ states of the pair left. Rounds $39$ and $40$ go on in the mirror cluster with a different idle four-cycle, which the other cluster first receives and then gives back. Rounds $41$ to $43$ solve the last $144$ states, a pair of permutations of four points, by a factorization that is not a sift at all. The section ends with the bijection (Lemma~\ref{lem:sift43}).

\subsection{The labelling of a cluster}

Let $n\ge6$ and $x\ne y$ in $[1,N]$. We number the $24$ points of $P=P(x,y)$ as in Tables~\ref{tab:NUa} and~\ref{tab:NUb}, and from now on name the points by their numbers. The numbering is adapted to the row letter: with
\[
S:=\supp\wt\rho\,,\qquad\bar S:=\supp\wt{\bar\rho}\,,\qquad\Omega:=S\sqcup\bar S\,,\qquad Z:=P\setminus\Omega\,,
\]
the points of $S$ are numbered $1,2,3,4$ in the cycle order of $\wt\rho$, starting from $(Y,-X,H)$; those of $\bar S$ are numbered $5,6,7,8$ in the cycle order of $\wt{\bar\rho}$, starting from $(-Y,X,H)$; and those of $Z$ are numbered from $24$ down to $9$, face by face, in the order $+x,-x,+y,-y,+z,-z$ of the faces. The \emph{face} of a point is the coordinate that holds $\pm H$; in ID the colour $\col(p)$ of a point is its face. The printed tables are the definition of the numbering.

\begin{lemma}[Labelling]\label{lem:NU}
Let $n\ge6$ and $x\ne y$ in $[1,N]$. (a) $S=\{p\in P:p_1=+Y\}=\{1,2,3,4\}$ and $\wt\rho=(1\,2\,3\,4)$. (b) $\bar S=\{p\in P:p_1=-Y\}=\{5,6,7,8\}$ and $\wt{\bar\rho}=(5\,6\,7\,8)$. (c) $\col(1)=\col(5)=+z$, $\col(2)=\col(6)=-y$, $\col(3)=\col(7)=-z$, $\col(4)=\col(8)=+y$; the set $Z$ has four points on each of the faces $\pm x$ and two on each of $\pm y$, $\pm z$. (d) The mirror map $\iota$ preserves the face of a point, so the colour classes of $P'$, pulled back by $\iota$, are the same six classes.
\end{lemma}

\begin{proof}
(a) A point with $p_1=Y$ is $(Y,\pm X,\pm H)$ or $(Y,\pm H,\pm X)$. In the first case the arrangement $(Y,X,H)$ is one transposition of $(X,Y,H)$, of sign $-1$, so the product of the three signs must be $-1$: the points are $(Y,-X,H)$ and $(Y,X,-H)$. In the second case the arrangement is a three-cycle, of sign $+1$, so the product of signs is $+1$: $(Y,H,X)$ and $(Y,-H,-X)$. And $R_1(x,y,z)=(x,-z,y)$ gives $(Y,-X,H)\mapsto(Y,-H,-X)\mapsto(Y,X,-H)\mapsto(Y,H,X)\mapsto(Y,-X,H)$. (b) The same with first sign $-$: the points are $(-Y,X,H)$, $(-Y,-X,-H)$, $(-Y,H,-X)$, $(-Y,-H,X)$, and $R_1$ gives $(-Y,X,H)\mapsto(-Y,-H,X)\mapsto(-Y,-X,-H)\mapsto(-Y,H,-X)\mapsto(-Y,X,H)$. (c) Read the coordinate that holds $H$. The eight points with $p_1=\pm H$ are not in $\Omega$. Each of the faces $\pm y$, $\pm z$ has four points of $P$ (Lemma~\ref{lem:labelmodel}(ii)), one in $S$ and one in $\bar S$ by (a) and (b). (d) $\iota$ changes only the sign of $Y$.
\end{proof}

We call the pair
\[
\zeta_0:=(\wt\rho,\wt{\bar\rho})=\bigl((1\,2\,3\,4),(5\,6\,7\,8)\bigr)
\]
the \emph{inert letter}: it is what a pair of clusters receives from a strip that is not its own.

\subsection{Pair states, admissible letters and their words}

A \emph{pair state} is a pair $(c,c')$ of content maps on $P$. In MK, $c(p)$ is the label of the piece of the cluster $P(x,y)$ at the position $p$, where a piece is labelled by its home position, so the cluster is solved exactly when $c$ is the identity. In ID, $c(p)$ is the colour of that piece, and the cluster is solved exactly when $c=\col$. The map $c'$ is the same for the cluster $P(y,x)$, pulled back to $P$ by $\iota$; in MK both the positions and the labels are pulled back, and in ID the colours need no change by Lemma~\ref{lem:NU}(d). A \emph{letter} is a pair $(A,B)$ of permutations of $P$; it maps $(c,c')$ to $(c\circ A^{-1},c'\circ B^{-1})$, that is, the content of the position $i$ moves to $A(i)$, respectively $B(i)$.

During the sift each cluster has a set of points already fixed, $\cF_P$ and $\cF_{P'}$, with complements $\cU_P$ and $\cU_{P'}$ in $P$, the unfixed sets. A letter $(A,B)$ is \emph{admissible} at $(\cF_P,\cF_{P'})$ if $A$ and $B$ are four-cycles with disjoint supports, $\supp A\cap\cF_P=\emptyset$ and $\supp B\cap\cF_{P'}=\emptyset$. Throughout we keep the \emph{standing invariant}
\[
\cF_P\cap S=\emptyset\,,\qquad\cF_{P'}\cap\bar S=\emptyset\,.
\]
Under it the inert letter $\zeta_0$ is admissible, and so is any number of copies of it.

\begin{lemma}[Words for letters]\label{lem:real}
Let $n\ge6$, and let $A=(a_1\,a_2\,a_3\,a_4)$ and $B=(b_1\,b_2\,b_3\,b_4)$ be four-cycles of $P$ with disjoint supports. Let $g$ be the permutation of $P$ with $g(i)=a_i$ and $g(4+i)=b_i$ for $i=1,\dots,4$, which maps $\{9,\dots,24\}$ increasingly onto $P\setminus(\supp A\cup\supp B)$, and put $h:=g^{-1}$. Then $h^{-1}\wt\rho\,h=A$ and $h^{-1}\wt{\bar\rho}\,h=B$. There is an option word of at most $2145$ letters, legal at $n$, whose permutation of $P$ is $h$; for $(A,B)=\zeta_0$ we have $g=e$ and take the empty word.
\end{lemma}

\begin{proof}
$h^{-1}\wt\rho\,h$ maps $g(i)$ to $g(\wt\rho(i))$, so it is the cycle $(g(1)\,g(2)\,g(3)\,g(4))=A$; likewise for $B$. By Lemma~\ref{lem:C} every permutation of $P$ is the permutation of a word of at most $2144$ letters (even case) or $2145$ letters (odd case, with the letter $\beta_1$ appended) in face and column letters, whose face letters reduce freely. That is an option word.
\end{proof}

Lemma~\ref{lem:C} does not single out one word, and neither do we: any word it provides will do, since the bounds below pay only for the length $2145$. (For a formal verification of the proofs printed here one would fix the word produced by the sorting procedure of Lemma~\ref{lem:sorting}.)

\subsection{The letter rule and the schedule}

\begin{definition}[Letter rule]\label{def:rule}
A \emph{$P$-round} with target $k\notin\cF_P\cup S$ has the options $i\in\cU_P$; a \emph{$P'$-round} with target $k\notin\cF_{P'}\cup\bar S$ has the options $i\in\cU_{P'}$. The letter of option $i$ is:
\begin{itemize}[leftmargin=2em]
\item if $i=k$: the inert letter $\zeta_0$;
\item in a $P$-round with $i\ne k$: let $u,v$ be the first two elements of $S\setminus\{i\}$ in the order ``elements of $\cF_{P'}$ first, in increasing order, then the others, in increasing order''. Then $A:=(i\,k\,u\,v)$, and $B:=(b_1\,b_2\,b_3\,b_4)$ with $b_1<b_2<b_3<b_4$ the four smallest elements of $\Omega\setminus\supp A$;
\item in a $P'$-round with $i\ne k$: let $u,v$ be the first two elements of $\bar S\setminus\{i\}$ in the order ``elements of $\cF_P$ first, then the others''. Then $B:=(i\,k\,u\,v)$, and $A:=(a_1\,a_2\,a_3\,a_4)$ with $a_1<\dots<a_4$ the four smallest elements of $\Omega\setminus\supp B$.
\end{itemize}
For $i\ne k$ the four-cycle of the active cluster sends $i$ to $k$; for $i=k$ the letter fixes $k$.
\end{definition}

\begin{definition}[Schedule of the sift]\label{def:siftschedule}
The sift has three phases (Tables~\ref{tab:schedZ}, \ref{tab:schedZp} and~\ref{tab:schedE}).
\begin{itemize}[leftmargin=2em]
\item \emph{$Z$-phase of $P$}, rounds $1,\dots,16$: $P$-rounds with targets $k=24,23,\dots,9$. Before the round with target $k$, $\cF_P=\{k+1,\dots,24\}$ and $\cF_{P'}=\emptyset$, so $\cU_P=[k]:=\{1,\dots,k\}$.
\item \emph{$Z$-phase of $P'$}, rounds $17,\dots,32$: $P'$-rounds with targets $k=24,23,\dots,9$. Before the round with target $k$, $\cF_P=Z$ and $\cF_{P'}=\{k+1,\dots,24\}$.
\item \emph{Endgame}, rounds $33,\dots,38$: a $P$-round with target $8$, a $P'$-round with target $4$, a $P$-round with target $7$, a $P'$-round with target $3$, a $P$-round with target $6$, a $P$-round with target $5$.
\end{itemize}
After each round its target is added to the fixed set of its cluster. After the $38$ rounds the fixed sets are $\cF_P=Z\cup\bar S$ and $\cF_{P'}=Z\cup\{3,4\}$. We write
\[
\cU':=\{1,2,5,6,7,8\}
\]
for the unfixed set of $P'$ after round $38$; the unfixed set of $P$ is then $S$.
\end{definition}

The standing invariant holds throughout: $\cF_P\subseteq Z\cup\bar S$ and $\cF_{P'}\subseteq Z\cup S$. The endgame letters, obtained by applying the letter rule, are printed in Tables~\ref{tab:EG1}--\ref{tab:EG6}; for example, in round $35$, with target $7$, $\cF_P\cap\Omega=\{8\}$ and $\cF_{P'}\cap\Omega=\{4\}$, the option $i=1$ has $u,v=4,2$, so $A=(1\,7\,4\,2)$, and $B=(3\,5\,6\,8)$.

\subsection{Room}

\begin{lemma}[Room lemma]\label{lem:room}
Let $n\ge6$.
\begin{enumerate}[label=(\alph*)]
\item \emph{$Z$-phases.} In rounds $1,\dots,32$ every option $i$ of the active cluster has an admissible letter, namely that of the letter rule, and for $i\ne k$ its active four-cycle sends $i$ to $k$.
\item \emph{Endgame criterion.} Suppose $\cF_P\supseteq Z$ and $\cF_{P'}\supseteq Z$, and the standing invariant. Then every admissible letter has $\supp A\sqcup\supp B=\Omega$, hence $\cF_P\cap\Omega\subseteq\supp B$ and $\cF_{P'}\cap\Omega\subseteq\supp A$. A $P$-round with target $k\in\bar S\setminus\cF_P$ and option $i\in\cU_P$, $i\ne k$, has an admissible letter with $A(i)=k$ if and only if $|(\cF_{P'}\cap\Omega)\setminus\{i\}|\le2$, and then the letter of the rule is one. Symmetrically, a $P'$-round with target $k\in S\setminus\cF_{P'}$ and option $i\ne k$ has an admissible letter with $B(i)=k$ if and only if $|(\cF_P\cap\Omega)\setminus\{i\}|\le2$. For $i=k$ the inert letter is admissible.
\item \emph{On the schedule.} In the six rounds of the endgame the cluster that is not active has $0,1,1,2,2,2$ fixed points in $\Omega$, so every option has an admissible letter, that of the rule. The numbers of options are $8,8,7,7,6,5$, with product $94080$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{A $P$-round, $i\ne k$} (rounds $1$ to $16$): $\cF_P=\{k+1,\dots,24\}\subseteq Z$ and $\cF_{P'}=\emptyset$. The support of $A$ is $\{i,k,u,v\}$ with $i,k\in\cU_P$ and $u,v\in S\subseteq\cU_P$; $u,v$ differ from $k\in Z$ and from $i$ by choice, and $S\setminus\{i\}$ has at least three elements. So $A$ is a four-cycle that avoids $\cF_P$. Since $k\notin\Omega$, $|\Omega\cap\supp A|\le3$ and $\Omega\setminus\supp A$ has at least five elements; so $B$ exists, is disjoint from $A$, and $\supp B\subseteq\Omega\subseteq\cU_{P'}$. \emph{A $P'$-round, $i\ne k$} (rounds $17$ to $32$): $\cF_P=Z$ and $\cF_{P'}=\{k+1,\dots,24\}$. The support of $B$ is $\{i,k,u,v\}$ with $u,v\in\bar S\setminus\{i\}\subseteq\cU_{P'}$, a four-cycle that avoids $\cF_{P'}$; and $\supp A\subseteq\Omega\setminus\supp B$, which has at least five elements, with $\Omega=\cU_P$. \emph{The option $i=k$}: the inert letter moves $k\in Z$ in neither cluster and is admissible by the standing invariant. In both phases there is room because $\Omega$ is unfixed in both clusters.

(b) Both unfixed sets lie in $\Omega$, which has eight points, and the supports are disjoint sets of four points; so they partition $\Omega$, and a fixed point of one cluster lies in the support of the other cluster's cycle. Let the round be a $P$-round. If an admissible letter has $A(i)=k$, then $\supp A$ contains $i$, $k$ and $\cF_{P'}\cap\Omega$; here $k\notin\cF_{P'}$, because $k\in\bar S$ and $\cF_{P'}\cap\bar S=\emptyset$; and $|\supp A|=4$. So $|(\cF_{P'}\cap\Omega)\setminus\{i\}|\le2$. Conversely, under this condition take the letter of the rule. By the standing invariant $\cF_{P'}\cap\Omega\subseteq S$, so the fillers $u,v\in S\setminus\{i\}$ cover $(\cF_{P'}\cap\Omega)\setminus\{i\}$. The support of $A$ lies in $\cU_P$, because $i,k\in\cU_P$ and $\cF_P\cap S=\emptyset$; and $\supp B=\Omega\setminus\supp A$ avoids $\cF_{P'}$. The $P'$-round is symmetric.

(c) By Definition~\ref{def:siftschedule}, the sets $\cF_P\cap\Omega$ and $\cF_{P'}\cap\Omega$ before each of the rounds $33,\dots,38$, and the active clusters $P,P',P,P',P,P$, are those of Table~\ref{tab:schedE}. Apply (b). The options are the unfixed points of the active cluster.
\end{proof}

The criterion of (b) also shows where this kind of round ends. After round $38$, four points of $\Omega$ are fixed in $P$, namely $\bar S$. A further $P'$-round with target $1$ or $2$ would need, for an option $i\ne k$, a cycle $B$ that contains $5,6,7,8$, $i$ and $k$: at least five points. So no admissible letter exists, and the last two points of $P'$ outside $\bar S$ must be brought home in another way. This is done in Section~\ref{sec:ext}.

\subsection{The sift with labelled centres}

\begin{lemma}[Complementary-order sift, labelled centres]\label{lem:siftMK}
Let $n\ge6$. Let $(c,c')$ be a pair state with $c,c'$ bijections, and let $\pre_r$, $\post_r$ ($r=1,\dots,38$) and $\pad$ be any non-negative integers. Define letters $L_1,\dots,L_{38}$ recursively: before round $r$ apply the inert letter $\pre_r$ times; let $(c_r,c'_r)$ be the state then; in a $P$-round with target $k$ put $i:=c_r^{-1}(k)$, and in a $P'$-round $i:=c_r'^{-1}(k)$; let $L_r$ be the letter of the rule for the option $i$; apply $L_r$, and then the inert letter $\post_r$ times. After round $38$ apply the inert letter $\pad$ times. Then:
\begin{enumerate}[label=(\alph*)]
\item in every round $i$ lies in the unfixed set of the active cluster, so $L_r$ is one of the options of round $r$;
\item the final state satisfies $c(p)=p$ for every $p\notin S$ and $c'(p)=p$ for every $p\notin\cU'$.
\end{enumerate}
\end{lemma}

\begin{proof}
We show by induction that after the letter $L_r$, $c(p)=p$ for $p\in\cF_P$ and $c'(p)=p$ for $p\in\cF_{P'}$, with the fixed sets as they are after round $r$. This property is preserved by every later letter and by every copy of the inert letter: they are admissible for the fixed sets of their own time (Lemma~\ref{lem:room} and the standing invariant), hence for all earlier, smaller fixed sets, and an admissible letter does not move the content of a fixed point. In a $P$-round the labels of $\cF_P$ sit at home, so the label $k\notin\cF_P$ sits at some $i\in\cU_P$; this is (a). After $L_r=(A,B)$ the content of $k$ is $(c_r\circ A^{-1})(k)=c_r(i)=k$, for $i\ne k$ because $A(i)=k$ and for $i=k$ because the inert letter does not move $k$; and $A$ does not touch $\cF_P$. The $P'$-rounds are the same. (b) is the property at the end.
\end{proof}

What is left after round $38$ is the \emph{residual}: a permutation of $S$ in the first coordinate and a permutation of $\cU'$ in the second. The alphabets of the $38$ rounds have sizes $24,23,\dots,9$ twice and then $8,8,7,7,6,5$, with product $(24!/8!)^2\cdot94080$, and
\[
\Bigl(\frac{24!}{8!}\Bigr)^2\cdot94080\cdot4320=\Bigl(\frac{24!}2\Bigr)^2\,,
\]
since $8!^2=1\,625\,702\,400=4\cdot406\,425\,600$ and $94080\cdot4320=406\,425\,600$. So exactness asks for five more rounds whose alphabets multiply to $4320$ and which solve every residual. They are $6\cdot5\cdot4\cdot4\cdot9$.

We fix the conventions for the rest of the section. A cycle $(a\,b\,c\,d)$ sends $a\mapsto b\mapsto c\mapsto d\mapsto a$, and $f\circ g$ means $g$ first. If the letters $(A_1,B_1),\dots,(A_t,B_t)$ are applied in this order of time, the state $(c,c')$ becomes $(c\circ\Pi^{-1},c'\circ\bar\Pi^{-1})$ with
\[
\Pi:=A_t\circ\dots\circ A_1\,,\qquad\bar\Pi:=B_t\circ\dots\circ B_1\,,
\]
the earliest letter being the rightmost factor; the pair is solved exactly when $\Pi=c$ and $\bar\Pi=c'$. A factor $F$ in one coordinate moves the content of the position $p$ to $F(p)$, and a position outside $\supp F$ keeps its content. ``The label $k$ sits at the position $i$'' means $c(i)=k$. Finally $\sgn(c\circ\Pi^{-1})=\sgn(c)\,\sgn(\Pi)$, a four-cycle is odd, and pulling back by $\iota$ does not change a sign.

\subsection{Rounds 39 and 40: the mirror cluster down to four points}
\label{sec:ext}

After round $38$ the labels $1$ and $2$ of the mirror cluster may sit anywhere in $\cU'=\{1,2\}\cup\bar S$, and all of $\bar S$ is fixed in $P$. A four-cycle of $P'$ that brings the label $1$ home has its support in $\cU'$, so the four-cycle of $P$ that goes with it cannot lie in $\Omega$ without moving a fixed point. We give $P$ a four-cycle on four points of $Z$ instead: the \emph{filler cycle} $\vartheta:=(9\,10\,11\,12)$ in round $39$, and its inverse in round $40$. Between the two, the cluster $P$ receives only powers of $\wt\rho$, which commute with $\vartheta$; so the four labels $9,\dots,12$ of $P$ leave home in round $39$ and return in round $40$, for every option alike.

The letters are those of Tables~\ref{tab:R39} and~\ref{tab:R40}. In round $39$ the options are the positions $i\in\{1,2,5,6,7,8\}$ of the label $1$ in $P'$: the letter has $A:=\vartheta$ in every row, $B:=\wt{\bar\rho}=(5\,6\,7\,8)$ for $i=1$, and $B:=(i\,1\,u\,v)$ for $i\ne1$, with $u<v$ the two smallest elements of $\bar S\setminus\{i\}$. In round $40$ the options are the positions $i\in\{2,5,6,7,8\}$ of the label $2$: $A:=\vartheta^{-1}=(9\,12\,11\,10)$ in every row, $B:=(5\,6\,7\,8)$ for $i=2$, and $B:=(i\,2\,u\,v)$ for $i\ne2$, with $u,v$ as before. So $q_{39}=6$ and $q_{40}=5$.

\begin{lemma}[The letters of rounds 39 and 40]\label{lem:REAL}
Each of the $6$ rows of Table~\ref{tab:R39} and each of the $5$ rows of Table~\ref{tab:R40} is a pair of four-cycles with disjoint supports, with $\supp A=\{9,10,11,12\}\subseteq Z$ and $\supp B\subseteq\cU'$; in round $39$, $B(i)=1$ for $i\ne1$ and $B$ fixes $1$ for $i=1$; in round $40$, $\supp B\subseteq\{2\}\cup\bar S$, $B(i)=2$ for $i\ne2$ and $B$ fixes $2$ for $i=2$. Each row is therefore realized by an option word of at most $2145$ letters (Lemma~\ref{lem:real}), and none of these words is empty.
\end{lemma}

\begin{proof}
Round $39$, $i\ne1$: the points $i,1,u,v$ are distinct, since $i\ne1$, $u,v\in\bar S\setminus\{i\}$ and $1\notin\bar S$; so $B$ is a four-cycle with $\supp B\subseteq\{1,2\}\cup\bar S$, and it sends $i$ to $1$. For $i=1$, $\supp B=\bar S$. The support of $A$ is disjoint from $\Omega$. Round $40$: the same with $2$ in place of $1$ and $\vartheta^{-1}$ in place of $\vartheta$; here every $i\ne2$ lies in $\bar S$. Lemma~\ref{lem:real} uses only that $A$ and $B$ are four-cycles with disjoint supports, and no row is $\zeta_0$.
\end{proof}

\begin{lemma}[Rounds 39 and 40]\label{lem:EXT}
Let $(c,c')$ be a pair state with $c(p)=p$ for every $p\notin S$ and $c'(p)=p$ for every $p\notin\cU'$, and let $m,m'\ge0$ be integers. Apply, in this order: $\zeta_0^{m}$; the letter of Table~\ref{tab:R39} for the option $i_1:=$ the position of the label $1$ in the second coordinate at that time; $\zeta_0^{m'}$; the letter of Table~\ref{tab:R40} for $i_2:=$ the position of the label $2$ in the second coordinate at that time. Then:
\begin{enumerate}[label=(\alph*)]
\item $i_1\in\{1,2,5,6,7,8\}$ and $i_2\in\{2,5,6,7,8\}$, so both are options of their rounds;
\item afterwards $c(p)=p$ for every $p\notin S$ and $c'(p)=p$ for every $p\notin\bar S$. So $c$ is a permutation of $S$ and $c'$ a permutation of $\bar S$, each extended by the identity.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Second coordinate.} (1) $\wt{\bar\rho}^{\,m}$ moves only points of $\bar S\subseteq\cU'$, so the hypothesis on $c'$ is kept. The label $1$ does not sit at a position outside $\cU'$, since those hold their own labels; so $i_1\in\cU'$. (2) In the row $i_1$ of Table~\ref{tab:R39}, $\supp B\subseteq\cU'$, so the positions outside $\cU'$ keep their contents, and $B(i_1)=1$, or $B$ fixes $1$ if $i_1=1$ (Lemma~\ref{lem:REAL}). Now $c'(1)=1$, and $c'$ is the identity outside $\{2\}\cup\bar S$. (3) $\wt{\bar\rho}^{\,m'}$ moves only $\bar S$. The label $2$ sits at some $i_2\in\{2\}\cup\bar S$. (4) In the row $i_2$ of Table~\ref{tab:R40}, $\supp B\subseteq\{2\}\cup\bar S$ and $B(i_2)=2$, or $B$ fixes $2$. So $c'(1)=1$, $c'(2)=2$, and $c'$ is the identity outside $\bar S$.

\emph{First coordinate.} It undergoes $\wt\rho^{\,m}$, $\vartheta$, $\wt\rho^{\,m'}$, $\vartheta^{-1}$ in this order of time, so the product is $\vartheta^{-1}\circ\wt\rho^{\,m'}\circ\vartheta\circ\wt\rho^{\,m}$. The supports $\{9,10,11,12\}$ of $\vartheta$ and $S$ of $\wt\rho$ are disjoint, so $\vartheta$ commutes with $\wt\rho^{\,m'}$, and the product is $\wt\rho^{\,m+m'}$, which moves only $S$.
\end{proof}

In the word, the pair sees between the active letters of rounds $39$ and $40$ only the inert letters $\zeta_0^{\post_{39}}\zeta_0^{\pre_{40}}$ (Lemma~\ref{lem:CO}(1)), so $m'=\post_{39}+\pre_{40}$. The two rounds have different alphabets, hence different strips, so $m'$ depends on the column; the lemma allows every $m'$. As a check of the conventions, let $c'$ exchange the contents of the positions $1$ and $6$, and take $m=1$, $m'=0$. After $\zeta_0$ the label $1$ has moved from $6$ to $\wt{\bar\rho}(6)=7$, so $i_1=7$ and the letter is $(\vartheta,(7\,1\,5\,6))$. After it the position $1$ holds the label $1$, and the positions $5,6,7,8$ hold $6,8,5,7$. The label $2$ is at $2$, so $i_2=2$ and the letter is $(\vartheta^{-1},(5\,6\,7\,8))$. The final $c'$ is a permutation of $\bar S$, as claimed.

One cannot replace the row $i=1$ of round $39$ by the inert letter, which would make the empty word an option of that round. The first coordinate would then undergo $\vartheta^{-1}\circ\wt\rho^{\,m'}\circ\wt\rho$ in rounds $39$ and $40$, which sends $9$ to $12$: the labels $9,\dots,12$ of $P$ would be left away from home, and no later round moves them.

\subsection{Rounds 41 to 43: a sign class of the symmetric group on four points}

After round $40$ the pair state is a pair of permutations, of $S$ and of $\bar S$. Each has $24$ values, but only $12$ can occur: the sign is forced, as we shall see. So $144$ states remain, for three rounds, and $144=4\cdot4\cdot9$. In each cluster separately we need three four-cycles, chosen among $2$, $2$ and $3$, whose product runs over the $12$ permutations of one sign. The choice must survive the known powers of $\wt\rho$ that are inserted between the three letters, and these do not commute with the letters. Put
\[
x_1:=(1\,2\,3\,4)=\wt\rho\,,\quad x_2:=(1\,3\,2\,4)\,,\quad x_3:=(1\,2\,4\,3)\,,\qquad v_i:=x_i^2\,,
\]
so that $v_1=(1\,3)(2\,4)$, $v_2=(1\,2)(3\,4)$, $v_3=(1\,4)(2\,3)$, and let $\cK_4:=\{e,v_1,v_2,v_3\}$. A bar denotes the same permutation with every point shifted by $4$: $\bar x_1=(5\,6\,7\,8)=\wt{\bar\rho}$, $\bar x_2=(5\,7\,6\,8)$, $\bar x_3=(5\,6\,8\,7)$. The three rounds are (Tables~\ref{tab:R41}, \ref{tab:R42}, \ref{tab:R43}):
\begin{itemize}[leftmargin=2em]
\item round $41$, with $4$ options $(\varepsilon,\bar\varepsilon)\in\{\pm1\}^2$: the letter $(x_2^{\varepsilon},\bar x_2^{\bar\varepsilon})$;
\item round $42$, with $4$ options $(\varepsilon,\bar\varepsilon)\in\{\pm1\}^2$: the letter $(x_1^{\varepsilon},\bar x_1^{\bar\varepsilon})$;
\item round $43$, with $9$ options $(s,\bar s)\in\{1,2,3\}^2$: the letter $(x_s,\bar x_{\bar s})$.
\end{itemize}
In every row $\supp A=S$ and $\supp B=\bar S$, so each row is a pair of four-cycles with disjoint supports and has an option word of at most $2145$ letters (Lemma~\ref{lem:real}). The rows $(+,+)$ of round $42$ and $(1,1)$ of round $43$ are the inert letter, with the empty word; no row of round $41$ is.

\begin{lemma}[Four facts about $\Sym(S)$]\label{lem:V4}
\begin{enumerate}[label=(\roman*)]
\item $\cK_4$ consists of the identity and the three products of two disjoint transpositions of $S$. It is a normal abelian subgroup of $\Sym(S)$ of order $4$, with $v_iv_j=v_k$ for $\{i,j,k\}=\{1,2,3\}$ and $v_i^2=e$.
\item $x_i^{-1}=x_i\circ v_i$ for $i=1,2,3$.
\item The cosets $x_1\cK_4$, $x_2\cK_4$, $x_3\cK_4$ are those of Table~\ref{tab:V4}. They are pairwise disjoint and consist of odd permutations, so together they are the $12$ odd elements of $\Sym(S)$, and $(s,w)\mapsto x_s\circ w$ is a bijection from $\{1,2,3\}\times\cK_4$ onto the odd elements of $\Sym(S)$.
\item $x_2^{-1}\circ v_1\circ x_2=v_3$. Hence $(e_1,e_2)\mapsto v_3^{e_2}\circ v_2^{e_1}$ is a bijection from $\{0,1\}^2$ onto $\cK_4$: it sends $(0,0),(1,0),(0,1),(1,1)$ to $e,v_2,v_3,v_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Conjugation preserves the cycle type, so $\cK_4$ is closed under conjugation; $v_1\circ v_2$ sends $1\mapsto2\mapsto4$, $4\mapsto3\mapsto1$, $2\mapsto1\mapsto3$, $3\mapsto4\mapsto2$, which is $v_3$, and likewise for the other products, in either order. (ii) $v_i=x_i^2$ and $x_i^4=e$. (iii) Each entry of Table~\ref{tab:V4} is computed pointwise, with $v_j$ first; for example $x_1\circ v_2$ sends $1\mapsto2\mapsto3$, $3\mapsto4\mapsto1$, $2\mapsto1\mapsto2$, $4\mapsto3\mapsto4$, which is $(1\,3)$. This proves the first sentence of (iii); the rest of (iii) is proved without the table. A four-cycle $z=(a_1\,a_2\,a_3\,a_4)$ commutes with $z^2=(a_1\,a_3)(a_2\,a_4)$ and with no other product $u$ of two disjoint transpositions of $S$: if $z\circ u=u\circ z$, then $z$ maps each pair of $u$ onto a pair of $u$, but $z$ maps $\{a_1,a_2\}$ onto $\{a_2,a_3\}$ and $\{a_1,a_4\}$ onto $\{a_2,a_1\}$, which rules out $u=(a_1\,a_2)(a_3\,a_4)$ and $u=(a_1\,a_4)(a_2\,a_3)$. Now let $s\ne t$ and suppose $x_s\cK_4=x_t\cK_4$. Then $x_t=x_s\circ k$ with $k\in\cK_4$, and $x_t\circ v_s=x_s\circ k\circ v_s=x_s\circ v_s\circ k=v_s\circ x_s\circ k=v_s\circ x_t$, by (i) for $k\circ v_s=v_s\circ k$ and by $v_s=x_s^2$ for $x_s\circ v_s=v_s\circ x_s$. So the four-cycle $x_t$ commutes with $v_s$, and $v_s=x_t^2=v_t$, which is false. As $\cK_4$ is a subgroup, by (i), two of its left cosets are equal or disjoint; so the three cosets are pairwise disjoint, and each has $4$ elements, by cancellation. Their elements are odd, since each $x_s$ is a four-cycle and the elements of $\cK_4$ are even. As $3\cdot4=12=4!/2$ is the number of odd elements of $\Sym(S)$, the three cosets are all of them, and $(s,w)\mapsto x_s\circ w$, injective by the disjointness and by cancellation, is the stated bijection. (iv) Pointwise, with $x_2$ first: $1\mapsto3\mapsto1\mapsto4$, $4\mapsto1\mapsto3\mapsto1$, $2\mapsto4\mapsto2\mapsto3$, $3\mapsto2\mapsto4\mapsto2$, which is $(1\,4)(2\,3)=v_3$. By relabelling: $x_2^{-1}\circ(1\,3)(2\,4)\circ x_2=(x_2^{-1}(1)\ x_2^{-1}(3))(x_2^{-1}(2)\ x_2^{-1}(4))=(4\,1)(3\,2)$. The last claim follows from $v_3v_2=v_1$.
\end{proof}

\begin{lemma}[A factorization that survives insertions]\label{lem:A4}
Let $m_0,m_1,m_2,m_3$ be any integers, positive, zero or negative. The map
\[
(\varepsilon_1,\varepsilon_2,s)\in\{\pm1\}\times\{\pm1\}\times\{1,2,3\}\ \longmapsto\ \Pi:=x_1^{m_3}\circ x_s\circ x_1^{m_2}\circ x_1^{\varepsilon_2}\circ x_1^{m_1}\circ x_2^{\varepsilon_1}\circ x_1^{m_0}
\]
is a bijection onto the set of the $12$ elements of $\Sym(S)$ of sign $(-1)^{3+m_0+m_1+m_2+m_3}$. The same holds in $\Sym(\bar S)$ with $\bar x_i$ in place of $x_i$.
\end{lemma}

\begin{proof}
Put $e_i:=0$ if $\varepsilon_i=+1$ and $e_i:=1$ if $\varepsilon_i=-1$. By Lemma~\ref{lem:V4}(ii), $x_2^{\varepsilon_1}=x_2\circ v_2^{e_1}$ and $x_1^{\varepsilon_2}=x_1\circ v_1^{e_2}$. So
\[
\Pi=x_1^{m_3}\circ x_s\circ x_1^{m_2+1}\circ v_1^{e_2}\circ x_1^{m_1}\circ x_2\circ v_2^{e_1}\circ x_1^{m_0}\,.
\]
We move $v_1^{e_2}$ to the right past $x_1^{m_1}x_2$:
\[
v_1^{e_2}\circ(x_1^{m_1}x_2)=(x_1^{m_1}x_2)\circ\bigl[(x_1^{m_1}x_2)^{-1}\circ v_1\circ(x_1^{m_1}x_2)\bigr]^{e_2}\,,
\]
and $(x_1^{m_1}x_2)^{-1}\circ v_1\circ(x_1^{m_1}x_2)=x_2^{-1}\circ(x_1^{-m_1}v_1x_1^{m_1})\circ x_2=x_2^{-1}v_1x_2=v_3$, because $v_1=x_1^2$ commutes with every power of $x_1$, and by Lemma~\ref{lem:V4}(iv). With $g:=x_1^{m_1+m_2+1}\circ x_2$, which does not depend on the options,
\[
\Pi=x_1^{m_3}\circ x_s\circ g\circ w\circ x_1^{m_0}\,,\qquad w:=v_3^{e_2}\circ v_2^{e_1}\in\cK_4\,.
\]
By Lemma~\ref{lem:V4}(i), $g\circ w=w'\circ g$ with $w':=g\circ w\circ g^{-1}\in\cK_4$, and $w\mapsto w'$ is a bijection of $\cK_4$. So
\[
\Pi=x_1^{m_3}\circ(x_s\circ w')\circ g\circ x_1^{m_0}\,.
\]
Now $(e_1,e_2)\mapsto w$ is a bijection onto $\cK_4$ by Lemma~\ref{lem:V4}(iv); $w\mapsto w'$ is a bijection of $\cK_4$; $(s,w')\mapsto x_s\circ w'$ is a bijection onto the odd elements by Lemma~\ref{lem:V4}(iii); and multiplication on the left by $x_1^{m_3}$ and on the right by $g\circ x_1^{m_0}$ are bijections of $\Sym(S)$. So the map is injective, and its $12$ values are the $12$ elements of one sign class. The sign of $\Pi$ is $(-1)^{m_3+1+m_2+1+m_1+1+m_0}$. For the bars, shift every point by $4$.
\end{proof}

The proof uses only that $\cK_4$ is normal and abelian, that $x_i^{-1}=x_iv_i$, the three cosets, that $x_1$ commutes with $v_1$, and that $x_2^{-1}v_1x_2=v_3$ is neither $e$ nor $v_2$. This last point is where the order ``$x_2$, then $x_1$, then $x_s$'' matters. If rounds $41$ and $42$ both used $\{x_1,x_1^{-1}\}$, the two binary choices would both multiply by powers of $v_1$, and the $12$ sequences would give only $6$ products. If the round with three options were placed between the two rounds with two, the sequences $(+1,s=3,+1)$ and $(-1,s=3,-1)$ would have the same product $x_3$ already without insertions, and only $10$ of the $12$ permutations would be reached.

The proof also gives the option as a procedure. Given a target $c$ of the right sign: put $g:=x_1^{m_1+m_2+1}\circ x_2$ and $d:=x_1^{-m_3}\circ c\circ x_1^{-m_0}\circ g^{-1}$; let $s$ be the row of Table~\ref{tab:V4} whose coset contains $d$; put $w':=x_s^{-1}\circ d$ and $w:=g^{-1}\circ w'\circ g$; then $(e_1,e_2)=(0,0),(1,0),(0,1),(1,1)$ for $w=e,v_2,v_3,v_1$. For example, with all $m_i=0$ and $c=(1\,2)$: $g=x_1\circ x_2=(1\,4\,2)$, $d=(1\,2)\circ(1\,2\,4)=(2\,4)$, which lies in the first coset, so $s=1$; $w'=x_1^{-1}\circ(2\,4)=v_3$; $w=g^{-1}\circ v_3\circ g=v_2$; so $\varepsilon_1=-1$, $\varepsilon_2=+1$, $s=1$, and indeed $x_1\circ x_1\circ x_2^{-1}=v_1\circ(1\,4\,2\,3)=(1\,2)$.

\begin{lemma}[Rounds 41 to 43]\label{lem:BOT}
Let $c$ be a permutation of $S$ and $c'$ a permutation of $\bar S$, both extended by the identity to $P$, and let $n_0,n_1,n_2,n_3\ge0$ be integers. Consider the sequence $\zeta_0^{n_0}$, $L_{41}$, $\zeta_0^{n_1}$, $L_{42}$, $\zeta_0^{n_2}$, $L_{43}$, $\zeta_0^{n_3}$, where $L_{41},L_{42},L_{43}$ are rows of Tables~\ref{tab:R41}, \ref{tab:R42}, \ref{tab:R43}. Suppose
\[
\sgn c=\sgn c'=(-1)^{3+n_0+n_1+n_2+n_3}\,.
\]
Then exactly one of the $4\cdot4\cdot9=144$ choices of rows ends at the state $(\mathrm{id},\mathrm{id})$. No point outside $\Omega$ is moved by any of these letters.
\end{lemma}

\begin{proof}
The first coordinate ends at $c\circ\Pi^{-1}$ with $\Pi=x_1^{n_3}\circ x_s\circ x_1^{n_2}\circ x_1^{\varepsilon_2}\circ x_1^{n_1}\circ x_2^{\varepsilon_1}\circ x_1^{n_0}$, where $\varepsilon_1,\varepsilon_2,s$ are the first components of the three options; recall that $\zeta_0$ acts as $x_1=\wt\rho$ on the first coordinate. By Lemma~\ref{lem:A4} with $m_i=n_i$, exactly one $(\varepsilon_1,\varepsilon_2,s)$ gives $\Pi=c$. The second coordinate ends at $c'\circ\bar\Pi^{-1}$, with $\bar\Pi$ the same expression in $\bar x_i$, $\bar\varepsilon_1,\bar\varepsilon_2,\bar s$ and the same $n_i$, and exactly one $(\bar\varepsilon_1,\bar\varepsilon_2,\bar s)$ gives $\bar\Pi=c'$. The option sets of the three rounds are the full products $\{\pm\}^2$, $\{\pm\}^2$, $\{1,2,3\}^2$, so the two triples are chosen independently, and the pair of triples is unique. All supports lie in $S$ and $\bar S$.
\end{proof}

\begin{lemma}[The sign hypothesis holds in the word]\label{lem:SIGN}
Let a cross pair as in Lemma~\ref{lem:CO} start from a state $(c^0,c'^0)$ with $\sgn c^0=\sgn c'^0=+1$, and let the letters of rounds $1,\dots,43$ be any rows of their tables. Consider the moment just after the active letter of round $40$, and put $n_0:=\post_{40}+\pre_{41}$, $n_1:=\post_{41}+\pre_{42}$, $n_2:=\post_{42}+\pre_{43}$, $n_3:=\post_{43}+\pad_j$. Then the state $(c,c')$ at that moment has $\sgn c=\sgn c'=(-1)^{3+n_0+n_1+n_2+n_3}$.
\end{lemma}

\begin{proof}
Every letter that the pair sees, inert or active, pad letters included, is a four-cycle in each coordinate (Lemma~\ref{lem:CO}(1)), hence odd in each coordinate. The pair sees $n_y$ letters in all, and $n_y\equiv0\pmod4$ (Lemma~\ref{lem:four}); in particular $n_y$ is even. If $t$ letters have been applied at that moment, then $\sgn c=\sgn c'=(-1)^t=(-1)^{n_y-t}$. The letters still to come are the $n_0$ inert ones, $L_{41}$, the $n_1$ inert ones, $L_{42}$, the $n_2$ inert ones, $L_{43}$, and the $n_3$ inert ones, the pads following round $43$ directly: $n_y-t=3+n_0+n_1+n_2+n_3$.
\end{proof}

\subsection{The bijection}

The whole schedule is now as follows.
\begin{center}\small
\begin{tabular}{llll}
\toprule
rounds & cluster and targets & numbers of options $q_r$ & letters\\\midrule
$1$--$16$ & $P$: $k=24,\dots,9$ & $k$ & letter rule (Definition~\ref{def:rule})\\
$17$--$32$ & $P'$: $k=24,\dots,9$ & $k$ & letter rule\\
$33$--$38$ & $P\,8$; $P'\,4$; $P\,7$; $P'\,3$; $P\,6$; $P\,5$ & $8,8,7,7,6,5$ & Tables~\ref{tab:EG1}--\ref{tab:EG6}\\
$39$, $40$ & $P'\,1$; $P'\,2$ & $6,5$ & Tables~\ref{tab:R39}, \ref{tab:R40}\\
$41$, $42$, $43$ & both & $4,4,9$ & Tables~\ref{tab:R41}, \ref{tab:R42}, \ref{tab:R43}\\\bottomrule
\end{tabular}
\end{center}
In every round the letter of an option is a fixed pair of permutations that depends only on the round and the option. The \emph{sift rule} chooses the options, given a pair state and integers $\pre_r,\post_r\ge0$ for $r=1,\dots,43$ and $\pad\ge0$. In rounds $1$ to $38$ it is the rule of Lemma~\ref{lem:siftMK}. In round $39$: apply $\zeta_0^{\pre_{39}}$, take the option $i_1$, the position of the label $1$ in the second coordinate at that time, apply its row of Table~\ref{tab:R39} and then $\zeta_0^{\post_{39}}$. In round $40$: apply $\zeta_0^{\pre_{40}}$, take $i_2$, the position of the label $2$, and apply its row of Table~\ref{tab:R40}. In rounds $41$ to $43$: with $(c,c')$ the state just after the letter of round $40$ and $n_0,\dots,n_3$ as in Lemma~\ref{lem:SIGN}, with $\pad$ in place of $\pad_j$, take the options given by the procedure after Lemma~\ref{lem:A4} for $c$ with the $x_i$, and for $c'$ with the $\bar x_i$; the letters are applied with $\zeta_0^{n_0}$, $\zeta_0^{n_1}$, $\zeta_0^{n_2}$ before them and $\zeta_0^{n_3}$ at the end.

\begin{lemma}[The sift of $43$ rounds is a bijection]\label{lem:sift43}
Let $n\ge6$. Let $(c,c')$ be any pair state with $c,c'$ bijections of $P$, let $\pre_r,\post_r\ge0$ for $r=1,\dots,43$ and $\pad\ge0$ be integers, and let $t_{\rm tot}:=\sum_{r=1}^{43}(\pre_r+1+\post_r)+\pad$ be the total number of letters. Suppose $\sgn c=\sgn c'=(-1)^{t_{\rm tot}}$. Then:
\begin{enumerate}[label=(\alph*)]
\item in every round the option of the sift rule is one of the $q_r$ options of that round;
\item after the last pad letter the state is $(\mathrm{id},\mathrm{id})$: every piece of the cluster $P(x,y)$ and every piece of the cluster $P(y,x)$ is at its home position;
\item the number of option sequences is $\prod_{r=1}^{43}q_r=(24!/2)^2$, and for fixed $\pre_r$, $\post_r$, $\pad$ the map from an option sequence to the unique state that it solves is a bijection onto the set of the states with $\sgn c=\sgn c'=(-1)^{t_{\rm tot}}$. So exactly one option sequence solves the pair.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b). Rounds $1$ to $38$: Lemma~\ref{lem:siftMK}, applied with the same $\pre_r$, $\post_r$ for $r\le38$ and with its pad equal to $0$. It gives that the options are options of their rounds, and that after $\zeta_0^{\post_{38}}$ we have $c(p)=p$ for every $p\notin S$ and $c'(p)=p$ for every $p\notin\cU'$. This is the hypothesis of Lemma~\ref{lem:EXT}, which with $m:=\pre_{39}$ and $m':=\post_{39}+\pre_{40}$ gives options of rounds $39$ and $40$ and, just after the letter of round $40$, a permutation $c$ of $S$ and a permutation $c'$ of $\bar S$. At that moment $t:=t_{\rm tot}-(3+n_0+n_1+n_2+n_3)$ letters have been applied, each odd in both coordinates, so $\sgn c=\sgn c'=(-1)^{t_{\rm tot}}(-1)^t=(-1)^{3+n_0+n_1+n_2+n_3}$. This is the hypothesis of Lemma~\ref{lem:BOT}, which gives options of rounds $41$ to $43$ that end at $(\mathrm{id},\mathrm{id})$ after $\zeta_0^{n_3}$, pads included.

(c) \emph{The count.} $\prod_{r=1}^{38}q_r=(24!/8!)^2\cdot94080$ and $6\cdot5\cdot4\cdot4\cdot9=4320$, and the product is $(24!/2)^2$ by the identity above. As a second route: the multiset of the $q_r$ consists of $10,\dots,24$ twice each, $9$ three times, and $4,\dots,8$ twice each, so $\prod q_r=(24!/3!)^2\cdot9=(24!)^2/4$. \emph{The bijection.} Fix the inert counts. An option sequence $o$ determines its letters, hence one pair $(\Pi_o,\bar\Pi_o)$, and it solves the state $(c,c')$ exactly when $(c,c')=(\Pi_o,\bar\Pi_o)$. Each letter is odd in both coordinates, so $\sgn\Pi_o=\sgn\bar\Pi_o=(-1)^{t_{\rm tot}}$: the sequence $o$ solves exactly one state, and that state has the signs of the statement. By (a) and (b) every state with these signs is solved by some $o$. So $o\mapsto(\Pi_o,\bar\Pi_o)$ is a surjection from a set of $(24!/2)^2$ elements onto a set of $(24!/2)^2$ elements, hence a bijection.
\end{proof}

This is the precise meaning of \emph{exact} and of \emph{no redundancy} for labelled centres: for every cross pair and every pattern of inert counts, the option sequences and the even pair states are in bijection, so the sizes of the alphabets multiply to $(24!/2)^2$. The upper bound of the next section uses only (a) and (b). The uniqueness in (c) is by counting; Lemma~\ref{lem:BOT} gives it directly for the last three rounds only.

\section{The main theorem for labelled centres}
\label{sec:main}

Having the carry-over lemma and the sift, we assemble the algorithm and count its moves. Its phases are: the edge-type cubies (wings, corners, middle edges); then the carry-over word on the cross-group pairs; then the remaining centre clusters one at a time. Only the carry-over word contributes to the leading term. This section is for labelled centres; Section~\ref{sec:ID} reuses its algorithm and its cost lemma.

\subsection{The algorithm}

\begin{definition}[The algorithm]\label{def:algorithm}
Let $n\ge6$, with the groups of Definition~\ref{def:groups}, and let $p$ be a position.
\begin{itemize}[leftmargin=2.4em]
\item[0a.] For every $x\in[1,N]$ whose wing orbit carries an odd permutation, one quarter turn of a layer of $x$.
\item[0b.] A word of at most $D_Q$ face and middle-slice moves bringing the corners, middle edges and fixed centres to their start state (Lemma~\ref{lem:Q}).
\item[0c.] For each $x\in[1,N]$, the word of Lemma~\ref{lem:singleton} solving the wing orbit of $x$.
\item[A.] For every cross pair $x\in\cG_i$, $y\in\cG_j$, $i<j$, read its pair state. Form the carry-over scheme with these groups and with $R=43$ rounds: the options of round $r$ are those of round $r$ of the schedule of Section~\ref{sec:sift}, taken in increasing $i$ for rounds $1$ to $32$ and in the order of their tables for the other rounds (nothing depends on this order); the option word of an option is a word of Lemma~\ref{lem:real} for its letter, one word per round and option, fixed for the whole scheme; the width is $\ell^{(r)}:=\ell_{q_r}$; and $\varphi_r(x,y)$ is the index of the option chosen by the sift rule, run on the pair state just read with $\pre_r=j_r(x)-1$, $\post_r=J_{j,r}-j_r(x)$ and $\pad=\pad_j$. Play $\Wco$.
\item[B.] Each same-group cluster $P(x,y)$, $x\ne y$ in one group, by the word of Lemma~\ref{lem:singleton}.
\item[C.] Each diagonal cluster, by the word of Lemma~\ref{lem:singleton}.
\item[D.] For odd $n$, each plus-centre cluster, by the word of Lemma~\ref{lem:singleton}.
\end{itemize}
\end{definition}

\begin{lemma}[Correctness]\label{lem:correct}
Let $n\ge6$ and suppose $N\ge q\lambda^4$ for every $q\le24$. In the labelled convention the algorithm is a word legal at $n$, it ends in the start position, which is in the solved set, and each phase leaves the parts solved by earlier phases unchanged.
\end{lemma}

\begin{proof}
\emph{Phase 0.} After 0a every wing orbit is even relative to the start (Lemma~\ref{lem:signs}: a layer of $x$ is odd on the wing orbit of $x$ only). Phase 0b uses face moves, which are even on every wing orbit, and middle-slice moves, which do not touch the wing orbits of $x\in[1,N]$. In 0c each orbit is even, so Lemma~\ref{lem:singleton} applies; its words fix every other sticker, in particular $Q$ and the other wing orbits. After Phase~0 the corners and wings are in their start state.

\emph{Evenness.} Whenever the corners and wings are in their start state, every centre cluster carries an even permutation relative to the start (Lemma~\ref{lem:MK}). So after Phase~0 both coordinates of every pair state are even; pulling back by $\iota$ does not change a sign.

\emph{Phase A.} By Lemma~\ref{lem:CO}(2) the word $\Wco$ fixes the wings, the corners, middle edges and fixed centres, and the diagonal and plus-centre clusters. By Lemma~\ref{lem:CO}(1) and the remark after Lemma~\ref{lem:COeven}, a cross pair is acted on only inside the row group of $y$, and there it receives, in pair coordinates, exactly the sequence of the sift: for $r=1,\dots,43$ the inert letter $\pre_r$ times, the letter $(A_r,B_r)$ of the option $\varphi_r(x,y)$ (Lemma~\ref{lem:real}), the inert letter $\post_r$ times, and at the end the inert letter $\pad_j$ times. Its state at that moment is the state read in A. The total number of letters is $t_{\rm tot}=n_y\equiv0\pmod4$ (Lemma~\ref{lem:four}), and the state is even in both coordinates, so the hypothesis of Lemma~\ref{lem:sift43} holds. By Lemma~\ref{lem:sift43}(a),(b), after $\Wco$ every cross pair is solved.

\emph{Phases B, C, D.} The same-group, diagonal and plus-centre clusters are solved from their current state by words that act only on their target cluster. Their permutations are even by Lemma~\ref{lem:MK}, because the corners and wings are still in their start state. The diagonal and plus-centre clusters were not changed by Phase~A; the same-group clusters may be in any even state (Remark~\ref{rem:same}), and Lemma~\ref{lem:singleton} covers every even permutation. Every centre cluster $P(x,y)$, $x\ne y$, is a cluster of a cross pair or a same-group cluster. At the end every part of the cube is in its start state. In the labelled convention the orientation of the six fixed centres of an odd cube is ignored, and the orientation of every other centre cubie is determined by its position, so the position is the start position.
\end{proof}

\subsection{The cost of a round}

\begin{lemma}[Cost of a carry-over round]\label{lem:COcost}
Let $n\ge6$ with the groups of Definition~\ref{def:groups}, let $q\ge2$ and $N\ge q\lambda^4$, and consider one round of a carry-over scheme with $q$ options, width $\ell:=\ell_q$ and option words of at most $2145$ letters. Over all row groups, its walks cost at most
\[
\frac{N^2}{2\ell}+8580\,\frac{N^2}{\lambda^2}+(\lambda^2+8580)\,N
\]
moves. The pads of the whole word $\Wco$ cost at most $3N$ moves.
\end{lemma}

\begin{proof}
\emph{Rows.} Row group $j$ has $\mu_j$ rows, each turned once in each of the $J_j:=\sum_{i<j}\lceil\mu_i/\ell\rceil$ walks. So the row letters number $\sum_{j\ge2}\mu_jJ_j\le\sum_{i<j}\mu_j(\mu_i/\ell+1)\le N^2/(2\ell)+(k-1)N<N^2/(2\ell)+\lambda^2N$, using $\sum_{i<j}\mu_i\mu_j\le N^2/2$ and $k\le\lambda^2$ (Lemma~\ref{lem:widths}). \emph{Walks.} By Lemma~\ref{lem:STEP} a walk on a strip of $t\le\ell$ columns has at most $4\cdot2145\cdot q^t\le8580\,q^\ell\le8580\,N/\lambda^4$ letters outside its Fire blocks. The walks number $\sum_jJ_j\le(k-1)(N/\ell+k)\le\lambda^2(N/\ell+\lambda^2)$. The product is at most $8580\,(N^2/(\ell\lambda^2)+N)\le8580\,N^2/\lambda^2+8580\,N$. \emph{Pads.} Each row is turned at most $3$ times in pads.
\end{proof}

The walk through the blank pattern costs nothing more than a walk that starts at an empty option: it has $t$ more single-column steps, but the two boundary steps of each column carry one option word instead of two. Compare the leading term with a parallel sweep: a carry-over round with $q$ options costs $N^2/(2\ell_q)$, and since $\ell_q\approx\ln N/\ln q$ and $N\approx n/2$ this is $\frac{\ln q}8\,n^2/\ln n$. The $8$ is $4\cdot2$: one row turn per row and strip, serving the two clusters of a pair.

\subsection{The theorem and the limit}

\begin{theorem}[Labelled centres]\label{thm:MK}
For every $n\ge11\,244\,290$, with $N=\lfloor n/2\rfloor-1$, $\lambda=\lfloor\log_2N\rfloor$ and $\ell_q=\max\{l:q^l\lambda^4\le N\}$, which is at least $1$ for $q\le24$, the algorithm of Definition~\ref{def:algorithm} is a word legal at $n$ that brings every position of the labelled convention to the start position, and
\begin{equation}
D_\MK(n)\ \le\ \sum_{r=1}^{43}\frac{N^2}{2\ell_{q_r}}+371084\,\frac{N^2}{\lambda^2}+\bigl(43\lambda^2+375376\bigr)N+D_Q\,,
\label{eq:MK}
\end{equation}
where $(q_r)=24,23,\dots,9$; $24,23,\dots,9$; $8,8,7,7,6,5$; $6,5,4,4,9$, so that the sum, written out, is
\[
\sum_{q=10}^{24}\frac{N^2}{\ell_q}+\frac{3N^2}{2\ell_9}+\frac{N^2}{\ell_8}+\frac{N^2}{\ell_7}+\frac{N^2}{\ell_6}+\frac{N^2}{\ell_5}+\frac{N^2}{\ell_4}\,,
\]
and $D_Q=8!\cdot3^8\cdot12!\cdot2^{12}\cdot24-1$ for odd $n$ and $D_Q=8!\cdot3^8-1$ for even $n$ (Lemma~\ref{lem:Q}). Hence $D_\MK(n)\le c_\MK\,n^2/\ln n+E_\MK(n)$, where
\[
c_\MK=\frac18\sum_{r=1}^{43}\ln q_r=\frac14\ln\frac{24!}2\approx13.522896
\]
and $E_\MK(n)$ is defined as the right-hand side of~\eqref{eq:MK} minus $c_\MK n^2/\ln n$. For $n\ge26\,661\,629$,
\[
E_\MK(n)\le\sum_{r=1}^{43}\frac{\ln q_r}8\,\frac{n^2(\ln3+\ln q_r+4\ln\log_2n)}{D_{n,q_r}\ln n}+371084\frac{N^2}{\lambda^2}+(43\lambda^2+375376)N+D_Q\,,
\]
with $D_{n,q}:=\ln n-\ln3-4\ln\log_2n-\ln q>0$; in particular $E_\MK(n)=O(n^2\ln\ln n/\ln^2n)$. For $11\,244\,290\le n<26\,661\,629$ only the finite form~\eqref{eq:MK} is asserted.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:threshold} and the arithmetic after it, $N\ge24\lambda^4\ge q_r\lambda^4$ for every round. So Lemmas~\ref{lem:widths}, \ref{lem:correct} and~\ref{lem:COcost} apply, and by Lemma~\ref{lem:correct} the diameter is at most the length of the algorithm.

\emph{Phases 0, B, C, D.} Phase~0 costs at most $N+2144N+D_Q=2145N+D_Q$. Phase~B costs at most $2144$ per cluster, whatever its state, and there are $\sum_i\mu_i(\mu_i-1)\le(\mu-1)N<N^2/\lambda^2$ same-group clusters. Phases C and D cost at most $2144N$ each. Together: $2144\,N^2/\lambda^2+6433\,N+D_Q$.

\emph{Phase A.} By Lemma~\ref{lem:COcost} the $43$ carry-over rounds cost at most $\sum_rN^2/(2\ell_{q_r})+43\cdot8580\,N^2/\lambda^2+43(\lambda^2+8580)N$, and the pads $3N$. Adding up: $43\cdot8580+2144=371084$, and $43\cdot8580+3+6433=375376$.

\emph{The constant.} $\sum_r\ln q_r=\ln\prod_rq_r=2\ln(24!/2)$ by Lemma~\ref{lem:sift43}(c), so $\frac18\sum_r\ln q_r=\frac14\ln(24!/2)$.

\emph{The error term.} Let $n\ge9$, so $n/3\le N\le n/2$ and $\lambda\le\log_2n$. Lemma~\ref{lem:widths} gives $\ell_q>(\ln N-4\ln\lambda-\ln q)/\ln q\ge D_{n,q}/\ln q$. When $D_{n,q}>0$,
\[
\frac{N^2}{2\ell_q}<\frac{\ln q}8\,\frac{n^2}{D_{n,q}}\,,\qquad \frac{n^2}{D_{n,q}}-\frac{n^2}{\ln n}=\frac{n^2(\ln n-D_{n,q})}{D_{n,q}\ln n}\,,
\]
and $\ln n-D_{n,q}=\ln3+\ln q+4\ln\log_2n$. $D_{n,q}$ increases in $n$ once $\ln n>4$, and smaller $q$ give larger $D$; $D_{n,24}>0$ from $n=26\,661\,629$ on, while at the threshold of the finite form it is negative, $-0.656$. The number of rounds is fixed, and the remaining terms are $O(n^2/\ln^2n)$ and $O(n\ln^2n)$.
\end{proof}

\begin{corollary}[The limit for labelled centres]\label{cor:MKlim}
\[
\lim_{n\to\infty}\frac{D_\MK(n)\,\ln n}{n^2}=\frac14\ln\frac{24!}2\approx13.522896\,.
\]
\end{corollary}

\begin{proof}
The lower side is~\eqref{eq:LBMK}, for all $n\ge4$. For the upper side let $n\ge26\,661\,629$. By Theorem~\ref{thm:MK}, $D_\MK(n)\ln n/n^2\le\sum_r\frac{\ln q_r}8\,\ln n/D_{n,q_r}+[371084\,N^2/\lambda^2+(43\lambda^2+375376)N+D_Q]\ln n/n^2$. Here $D_{n,q}/\ln n\to1$; $\lambda\ge\log_2N-1$ and $N\le n/2$ give $N^2\ln n/(\lambda^2n^2)\to0$; $\lambda^2N\ln n/n^2\to0$; and $D_Q$ takes two values. So the limsup is at most $\frac18\sum_r\ln q_r=\frac14\ln(24!/2)$.
\end{proof}

The two sides of the corollary are about the same quantity. Both use the slice quarter-turn metric with its $6n$ moves, every letter of every phase being one quarter turn of one slice, counted once. Both use the labelled convention, with the orientation of the fixed centres of an odd cube ignored. The lower bound allows a solved set of up to $24$ positions; the algorithm ends at the start position, which is one of them. Both are for the maximum over all reachable positions, with the same $N=\lfloor n/2\rfloor-1$, and for both parities of $n$. The upper side is what this paper adds.

\begin{remark}[What the blank pattern buys]\label{rem:fallback}
If the empty word is put back as a first option of rounds $39$, $40$ and $41$, as a walk that starts and ends at ``option $0$'' requires, these rounds have $7$, $6$ and $5$ options, of which the sift never selects the first. The cost of a round depends on the size of its list, not on which options are selected, since the strip width is $\ell_{q_r}$ and the walk visits all patterns. The same proof then gives~\eqref{eq:MK} with $N^2/(2\ell_7)+N^2/(2\ell_6)+N^2/(2\ell_5)$ in place of $N^2/(2\ell_6)+N^2/(2\ell_5)+N^2/(2\ell_4)$ for these three rounds, and the constant
\[
\frac18\Bigl[2\ln\frac{24!}2+\ln\frac74\Bigr]\le13.592848\,,
\]
which misses the counting constant by $\frac18\ln\frac74\approx0.069952$. The redundancy is real: there are then $\frac74(24!/2)^2$ option sequences for $(24!/2)^2$ states.
\end{remark}

Theorem~\ref{thm:MK} and Corollary~\ref{cor:MKlim} are statements about the leading constant. The two finite bounds~\eqref{eq:LBMK} and~\eqref{eq:MK} are consistent at every $n$ of the range, as they must be: $q^{\ell_q}\lambda^4\le N$ gives $\ell_q<\ln N/\ln q$, so the leading sum of~\eqref{eq:MK} exceeds $N^2\ln(24!/2)/\ln N$, which exceeds the right-hand side of~\eqref{eq:LBMK}. But they are far apart at any $n$ one could write down. The leading sum alone, multiplied by $\ln n/n^2$, is $32.41$ at $N=2^{40}$, $14.92$ at $N=2^{400}$ and $13.70$ at $N=2^{4000}$ (a numerical evaluation, on which nothing depends), because the strip widths $\ell_q$ are integers below $\log_qN-4\log_q\lambda$; and the coefficient $371084$ of $N^2/\lambda^2$, which comes from the $2145$-letter conjugating words, makes the lower-order terms dominate at every such $n$. For odd $n$ the constant $D_Q\approx2^{73.4}$ is added. Between $n=11\,244\,290$ and $n=26\,661\,629$ the quantity $D_{n,24}$ that controls the error form is not even positive. We have not tried to optimize any of this, since it does not affect the constant. No statement about $D_\MK(n)$ at any particular $n$ follows from the limit.

In sum: for labelled centres the $43$ rounds have alphabets whose sizes multiply to $(24!/2)^2$, each round costs $\frac18\ln q_r\cdot n^2/\ln n$ at leading order, and the sum is $\frac14\ln\frac{24!}2$, which is the counting constant. No option is wasted, and no row is turned twice.

\section{Identical centres}
\label{sec:ID}

We now turn to the cube with identical centres, the convention of~\cite{DDELW}. Put
\[
K_\ID:=\limsup_{n\to\infty}\frac{D_\ID(n)\,\ln n}{n^2}\,.
\]
By Theorem~\ref{thm:LB}, $K_\ID\ge c_\ID=\frac14\ln(24!/24^6)\approx8.929102$. This section proves two things. The first is a series of explicit algorithms, which give $K_\ID\le10.126701$ (Theorem~\ref{thm:ID}), $10.112323$ (Theorem~\ref{thm:ID4}) and $10.061553$ (Theorem~\ref{thm:ID5}), each through an explicit finite inequality. The second is the limit: $K_\ID=c_\ID$, and the limit of $D_\ID(n)\ln n/n^2$ exists (Theorem~\ref{thm:IDLIM}, in Section~\ref{sec:IDlim}). Its option lists are first shown to exist by a counting argument, and then named as the outputs of a greedy procedure (Theorem~\ref{thm:IDnamed}), so they are computable, though not printed and not given by a rule. The frame is that of Sections~\ref{sec:CO}--\ref{sec:main}: the same algorithm, the carry-over word, and a sift for each cross pair. What changes is the sift. A state of a cluster is now a colouring, and a round that wants the colour of the position $k$ at $k$ may take it from any position that holds this colour. An option list fixed in advance must contain a good option for every state, so it is a \emph{cover}, and a cover is longer than the number of states it tells apart. For the explicit lists, the whole gap between $10.126701$ and $8.929102$ consists of such covering losses, in ten rounds per cluster; every other round of the design is exact. Section~\ref{sec:IDlim} shows that lists for large blocks of columns exist for which this loss tends to zero. This section is more compact than the previous ones, but the lemmas on the colourings are proved in full, and so is the variant of the carry-over lemma that the schemes with pattern lists need (Lemma~\ref{lem:COpp}); the proof of Lemma~\ref{lem:CO} is derived from it.

\subsection{Colourings and harmless permutations}

We keep the numbering of Tables~\ref{tab:NUa} and~\ref{tab:NUb}. The colour $\col(p)$ of a point is its face, and the six colour classes are those of Table~\ref{tab:classes}: the classes $+x=\{21,22,23,24\}$ and $-x=\{17,18,19,20\}$ lie in $Z$, and each of the classes $\pm y$, $\pm z$ has two points in $Z$, one in $S$ and one in $\bar S$ (Lemma~\ref{lem:NU}(c)). In particular $\col$ is injective on $S$ and on $\bar S$. A \emph{colouring} is a map $c=\col\circ g$ with $g$ a bijection of $P$. Every state of a cluster that is reachable by moves is a colouring, and if $c$ is a colouring and $\tau$ a permutation of $P$ then $c\circ\tau^{-1}$ is one. A pair state is a pair $(c,c')$ of colourings, the second for the mirror cluster pulled back by $\iota$ (Lemma~\ref{lem:NU}(d)); a letter $(A,B)$ maps it to $(c\circ A^{-1},c'\circ B^{-1})$; and the pair is solved exactly when the state is $(\col,\col)$. The conventions on products are those of Section~\ref{sec:sift}.

\begin{lemma}[Counting a colour]\label{lem:CNT}
Let $c$ be a colouring and $F\subseteq P$ with $c=\col$ on $F$, and let $U:=P\setminus F$. For every colour $\gamma$, the number of $p\in U$ with $c(p)=\gamma$ equals the number of $p\in U$ with $\col(p)=\gamma$.
\end{lemma}

\begin{proof}
Both $c$ and $\col$ take the value $\gamma$ at exactly four points of $P$, and they agree on $F$.
\end{proof}

\begin{definition}[Harmless]\label{def:harmless}
Let $F\subseteq P$. A permutation $\tau$ of $P$ is \emph{harmless at $F$} if (h1) $\supp\tau\cap F=\emptyset$, or (h2) $\supp\tau$ is one colour class and $\supp\tau\subseteq F$.
\end{definition}

\begin{lemma}[Harmless permutations keep what is fixed]\label{lem:HARM}
If $c=\col$ on $F$ and $\tau$ is harmless at $F$, then $c\circ\tau^{-1}=\col$ on $F$. In case {\rm(h2)}, $c\circ\tau^{-1}=c$.
\end{lemma}

\begin{proof}
(h1): for $p\in F$, $\tau^{-1}(p)=p$. (h2): for $p\notin\supp\tau$ nothing changes; for $p\in\supp\tau$, $\tau^{-1}(p)\in\supp\tau\subseteq F$ and $\col(\tau^{-1}(p))=\col(p)$, since the support is one class; so $c(\tau^{-1}(p))=\col(\tau^{-1}(p))=\col(p)=c(p)$.
\end{proof}

Case (h2) is what identical centres offer beyond labelled ones: a four-cycle may turn the four stickers of a completed face among themselves, and nothing is seen. It cannot be weakened. If a four-cycle $\tau$ has its support in $F$ and two consecutive points $p$, $\tau(p)$ of different colours, then $(c\circ\tau^{-1})(\tau(p))=\col(p)\ne\col(\tau(p))$. So a four-cycle on fixed points is harmless for all colourings exactly when its support is a colour class. The only classes inside $Z$ are $+x$ and $-x$. We fix the two \emph{parking cycles}
\[
\psi_+:=(21\,22\,23\,24)\,,\qquad\psi_-:=(17\,18\,19\,20)\,.
\]

\subsection{Pair rounds: two stickers of a face at once}

The design has $28$ rounds. Rounds $1$ to $8$ fix the sixteen points of $Z$ in $P$, two at a time, and rounds $9$ to $16$ do the same in $P'$, with the same eight rows (Table~\ref{tab:SCH1}). In a row, the two targets are $k_1>k_2=k_1-1$, they have the same colour $\gamma:=\col(k_1)=\col(k_2)$, the fixed set of the active cluster before the round is $F:=\{k_1+1,\dots,24\}$, its unfixed set is $U:=[k_1]=\{1,\dots,k_1\}$, and $m$ is the number of points of $U$ of colour $\gamma$, which is $4$ or $2$. The other cluster is idle: nothing is fixed in $P'$ during rounds $1$ to $8$, and $\cF_P=Z$ during rounds $9$ to $16$.

An option of a pair round is a $2$-subset $X$ of $U$: two positions whose contents, both of colour $\gamma$, are to be brought to $k_1$ and $k_2$. If $m=2$ there are exactly two such positions and the list consists of all $2$-subsets of $U$. If $m=4$ there are six good pairs, and one of them suffices. Cut $U$ into three \emph{parts}, consecutive intervals: with $k_1=3a'+r'$, $r'\in\{0,1,2\}$, their sizes are $a'+[r'\ge1]$, $a'+[r'=2]$ and $a'$, from the bottom. Four points in three parts have two in one part. So the list $\Xi$ of all $2$-subsets of $U$ that lie inside one part contains a good pair for every state. The lists are ordered with $\{k_1,k_2\}$ first and then lexicographically; their sizes $q$ are $84$, $231$, $57$, $153$, $35$, $26$, $18$, $12$ (Table~\ref{tab:SCH1}). The top part has $a'\ge3$ points, so it contains $k_1$ and $k_2$.

\begin{definition}[Letter of a pair]\label{def:pairletter}
Let $X$ be a $2$-subset of $U=[k_1]$, in a list or not. Its \emph{active cycle} $A_X$ is:
\begin{itemize}[leftmargin=2em]
\item case 1, $X=\{k_1,k_2\}$ (the \emph{pass}): none; the letter is the inert letter $\zeta_0$, with the empty option word;
\item case 2, $X=\{k_1,i\}$ with $i\ne k_2$: $A_X:=(i\,k_1\,k_2\,v)$, with $v$ the least element of $U\setminus\{i,k_1,k_2\}$;
\item case 3, $X=\{k_2,i\}$ with $i\ne k_1$: $A_X:=(i\,k_2\,k_1\,v)$, with $v$ as in case 2;
\item case 4, $X=\{i_1<i_2\}$ disjoint from $\{k_1,k_2\}$: $A_X:=(i_1\,k_1\,i_2\,k_2)$.
\end{itemize}
In cases 2 to 4 the \emph{idle cycle} is $B_X:=(b_1\,b_2\,b_3\,b_4)$ with $b_1<b_2<b_3<b_4$ the four smallest elements of $\Omega\setminus\supp A_X$, and the letter is $(A_X,B_X)$ in a round of $P$ and $(B_X,A_X)$ in a round of $P'$.
\end{definition}

\begin{lemma}[Pair round]\label{lem:PAIR}
Let $(k_1,k_2,\gamma,U,F,m)$ be a row of Table~\ref{tab:SCH1}, let $c$ be a colouring with $c=\col$ on $F$, and let $\mathcal M:=\{p\in U:c(p)=\gamma\}$. Then:
\begin{enumerate}[label=(\alph*)]
\item $|\mathcal M|=m$;
\item the list $\Xi$ of the row contains some $X\subseteq\mathcal M$;
\item for \emph{every} $2$-subset $X\subseteq\mathcal M$, listed or not: in cases $2$ to $4$, $A_X$ is a four-cycle with $\supp A_X\subseteq U$ and $|\supp A_X\cap\Omega|\le2$, and $B_X$ is a four-cycle with $\supp B_X\subseteq\Omega\setminus\supp A_X$; and in all cases the active component $\tau$ of the letter gives $(c\circ\tau^{-1})(k_1)=(c\circ\tau^{-1})(k_2)=\gamma$ and $c\circ\tau^{-1}=\col$ on $F\cup\{k_1,k_2\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Lemma~\ref{lem:CNT}. (b) If $m=4$, the four points of $\mathcal M$ lie in three parts, so two of them lie in one part, and that pair is in $\Xi$; if $m=2$, $\mathcal M$ itself is a pair of the one part. (c) Case 1: the active component is $\wt\rho$ in a round of $P$ and $\wt{\bar\rho}$ in a round of $P'$, with support in $\Omega$; the targets $k_1,k_2\in Z$ keep their contents, which have the colour $\gamma$ because $\{k_1,k_2\}\subseteq\mathcal M$; and $F\subseteq Z$ is not touched. Case 2: $i,k_1,k_2,v$ are four different points of $U$, so $A_X$ is a four-cycle in $U$, disjoint from $F$. The content of $i$ goes to $k_1$ and the content of $k_1$ goes to $k_2$, and both have the colour $\gamma$ since $i,k_1\in\mathcal M$. Also $\supp A_X\cap\Omega\subseteq\{i,v\}$, because $k_1,k_2\in Z$. Case 3: the same with $k_1$ and $k_2$ exchanged. Case 4: $i_1,k_1,i_2,k_2$ are four different points of $U$; the contents of $i_1$ and $i_2$, of colour $\gamma$, go to $k_1$ and $k_2$; and $\supp A_X\cap\Omega\subseteq\{i_1,i_2\}$. In cases 2 to 4, $|\Omega\setminus\supp A_X|\ge6$, so $B_X$ exists and is disjoint from $A_X$. Finally $A_X$ is harmless at $F$ by (h1), so $c\circ A_X^{-1}=\col$ on $F$ (Lemma~\ref{lem:HARM}), and it equals $\gamma=\col(k_1)=\col(k_2)$ on the two targets.
\end{proof}

For example, in round $1$ the targets are $24,23$, the colour is $+x$ and the parts are $[1,8]$, $[9,16]$, $[17,24]$. If the four stickers of colour $+x$ sit at $\mathcal M=\{1,2,9,17\}$, the first listed pair inside $\mathcal M$ is $\{1,2\}$, case 4: $A=(1\,24\,2\,23)$ and $B=(3\,4\,5\,6)$. If $\mathcal M=\{5,9,17,24\}$, the only listed pair inside $\mathcal M$ is $\{17,24\}$, case 2: $A=(17\,24\,23\,1)$, which brings the content of $17$ to $24$ and the content of $24$ to $23$, and $B=(2\,3\,4\,5)$. With four parts of six points the list would be shorter, $60$ instead of $84$, and would fail: $\mathcal M=\{1,7,13,19\}$ has one point in each part.

Part (c) holds for every good pair, not only for the first listed one, and it does not need the targets to be empty of the colour $\gamma$: a content of colour $\gamma$ that sat on a target and is not used moves to another point of $U$, which is allowed. The state after the round depends on the pair chosen; every later round reads the state it finds. Every letter is a pair of four-cycles with disjoint supports and has an option word of at most $2145$ letters by Lemma~\ref{lem:real}.

\begin{lemma}[After the pair rounds]\label{lem:I-II}
Let $(c,c')$ be a pair of colourings. Apply rounds $1$ to $16$ in order, the round $r$ being: $\zeta_0^{\pre_r}$; then the letter of any $2$-subset $X\subseteq\mathcal M_r$, where $\mathcal M_r$ is the set $\mathcal M$ of the round in the active cluster at that moment, for instance the first such $X$ in the list $\Xi_r$, which exists; then $\zeta_0^{\post_r}$; with arbitrary integers $\pre_r,\post_r\ge0$. Then after round $16$, $c=\col$ on $Z$ and $c'=\col$ on $Z$.
\end{lemma}

\begin{proof}
By induction on the round, with Lemma~\ref{lem:PAIR} for the active cluster; its part~(c) holds for every good pair, as said above. The idle component of a letter and both components of the inert letter have their supports in $\Omega$, which is unfixed in both clusters throughout rounds $1$ to $16$; so they are harmless by (h1).
\end{proof}

\subsection{One-position rounds, with parking}

After round $16$ both clusters are solved on $Z$, and the eight points of $\Omega$ remain in each. Rounds $17$ to $20$ fix the points $8,7,6,5$ of $\bar S$ in $P$, and rounds $21$ to $24$ fix the points $4,3,2,1$ of $S$ in $P'$ (Tables~\ref{tab:SCH3} and~\ref{tab:SCH4}). In a round of $P$ with target $k$, of colour $\gamma=\col(k)$, the fixed set of $P$ before the round is $F:=Z\cup\{k+1,\dots,8\}$ and its unfixed set is $U:=S\cup\{5,\dots,k\}$; the colour $\gamma$ has two points in $Z$, one in $S$ and the point $k$ itself, so exactly $m=2$ points of $U$ hold it. An option is a position $i\in U$. The letter of the option $i$ in a round of $P$ is the inert letter if $i=k$, and otherwise $A:=(i\,k\,u\,v)$, with $u<v$ the two smallest elements of $S\setminus\{i\}$, and $B:=\psi_+$. The rounds of $P'$ are the same under the shift $p\mapsto\hat p$ that exchanges $S$ and $\bar S$ ($\hat p=p+4$ for $p\in S$, $\hat p=p-4$ for $p\in\bar S$), with the two clusters exchanged: the target $k\in\{4,3,2,1\}$, the unfixed set $U':=\bar S\cup\{1,\dots,k\}$, $B:=(i\,k\,u\,v)$ with $u<v$ the two smallest elements of $\bar S\setminus\{i\}$, and $A:=\psi_+$. The letters are written out in Table~\ref{tab:onerule}. For lists with one column at a time, the list of a round is $U$ with one point left out, the point $1$ in the rounds of $P$ and the point $5$ in the rounds of $P'$, ordered with $k$ first; since two points of $U$ hold the colour, one of them is in the list. The sizes are $7,6,5,4$ in each cluster.

The new element is the idle cycle. In rounds $1$ to $16$ the idle cluster had all of $\Omega$ free, and the idle cycle was put there. Now $P'$ must stay solved on $Z$ and is about to be solved on $S$, while $P$ is being solved on $\bar S$: a four-cycle in $\Omega$ for the idle cluster would be admissible for a while, but in rounds $21$ to $24$, when all of $\bar S$ is fixed in $P$, there is no room at all. Instead the idle cluster turns the four stickers of its completed face $+x$ among themselves. We call this \emph{parking}.

\begin{lemma}[One-position round]\label{lem:ONE}
Let $k\in\{8,7,6,5\}$, $F:=Z\cup\{k+1,\dots,8\}$, $U:=S\cup\{5,\dots,k\}$ and $\gamma:=\col(k)$. Let $c$ be a colouring with $c=\col$ on $F$, and $\mathcal M:=\{p\in U:c(p)=\gamma\}$. Then: (a) $|\mathcal M|=2$; (b) the list $U\setminus\{1\}$ meets $\mathcal M$; (c) for every $i\in\mathcal M$, in the list or not, the active component $\tau$ of the letter of the option $i$ has $\supp\tau\subseteq U$, $(c\circ\tau^{-1})(k)=\gamma$ and $c\circ\tau^{-1}=\col$ on $F\cup\{k\}$, and for $i\ne k$ it is a four-cycle. The same holds for the rounds of $P'$ after the shift.
\end{lemma}

\begin{proof}
(a) Lemma~\ref{lem:CNT} and the count above. (b) The list omits one point of $U$. (c) If $i=k$, $\tau=\wt\rho$ has support $S\subseteq U$, disjoint from $F\cup\{k\}$, and $c(k)=\gamma$ because $k\in\mathcal M$. If $i=1$, the points $1,k,2,3$ are four different points of $U$, since $k\in\bar S$, and the content of $1$ goes to $k$. If $i=2$, the same with $(2\,k\,1\,3)$. If $i\notin\{1,2,k\}$, the points $i,k,1,2$ are different points of $U$ and the content of $i$ goes to $k$. In each case $\supp\tau\cap F=\emptyset$, so $c\circ\tau^{-1}=\col$ on $F$ by (h1), and it is $\gamma=\col(k)$ at $k$.
\end{proof}

\begin{lemma}[Parking]\label{lem:PARK}
\begin{enumerate}[label=(\alph*)]
\item In rounds $17$ to $20$ the idle component, which acts on $P'$, is $\psi_+$ or $\wt{\bar\rho}$. Since $\cF_{P'}=Z$ contains the class $+x$, $\psi_+$ is harmless by {\rm(h2)} and leaves $c'$ unchanged; and $\wt{\bar\rho}$ is harmless by {\rm(h1)}.
\item In rounds $21$ to $24$ the idle component, which acts on $P$, is $\psi_+$ or $\wt\rho$. Since $\cF_P=Z\cup\bar S$ contains the class $+x$, $\psi_+$ is harmless by {\rm(h2)} and leaves $c$ unchanged; and $\wt\rho$ is harmless by {\rm(h1)}, as $S\cap\cF_P=\emptyset$.
\item Every letter of rounds $17$ to $24$ is a pair of four-cycles with disjoint supports: for $i\ne k$ the active cycle has its support in $\Omega$ and $\psi_+$ in $Z$; for $i=k$ it is $\zeta_0$. So each has an option word of at most $2145$ letters, empty for $i=k$.
\item Throughout rounds $17$ to $24$, $\cF_P\subseteq Z\cup\bar S$ and $\cF_{P'}\subseteq Z\cup S$. So the standing invariant $\cF_P\cap S=\emptyset$, $\cF_{P'}\cap\bar S=\emptyset$ holds, and every power of the inert letter is harmless by {\rm(h1)} in both clusters.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b) and (d) are read off the fixed sets of Tables~\ref{tab:SCH3} and~\ref{tab:SCH4} and Lemma~\ref{lem:HARM}; (c) from Table~\ref{tab:onerule} and Lemma~\ref{lem:real}.
\end{proof}

Parking works only on a complete face. If in rounds $17$ to $20$ one used the filler cycle $\vartheta=(9\,10\,11\,12)$ of Section~\ref{sec:sift} instead of $\psi_+$, its support would be fixed in $P'$ but would not be a class: $9,10$ have the colour $-z$ and $11,12$ the colour $+z$. Take $c'=\col$ and let $c$ be $\col$ with the contents of the positions $8$ and $1$ exchanged. In round $17$ the list gives the option $i=4$ and the letter $((4\,8\,1\,2),\vartheta)$; the target $8$ is then right, but in $P'$ the content of $10$ has gone to $11$ and that of $12$ to $9$, and no later round moves these points. The pair ends unsolved.

\begin{lemma}[After the one-position rounds]\label{lem:III-IV}
Let $c=\col$ on $Z$ and $c'=\col$ on $Z$. Apply rounds $17$ to $24$, the round $r$ being $\zeta_0^{\pre_r}$, the letter of any option $i\in\mathcal M_r$, for instance the first one in the list, and $\zeta_0^{\post_r}$, for arbitrary $\pre_r,\post_r\ge0$. Then after round $24$, $c=\col$ on $Z\cup\bar S$ and $c'=\col$ on $Z\cup S$.
\end{lemma}

\begin{proof}
By induction on the round, with Lemmas~\ref{lem:ONE} and~\ref{lem:PARK}.
\end{proof}

\subsection{The parity round and the endgame}

After round $24$ the cluster $P$ is solved outside $S$ and $P'$ outside $\bar S$. On $S$ the colouring $c$ shows the four colours $+z,-y,-z,+y$ once each, in some order; so the residual is a permutation $\sigma$ of $S$, and likewise a permutation $\sigma'$ of $\bar S$. With labelled centres the sign of the residual was forced by the number of letters. Here it is not: two stickers of one colour may have been exchanged along the way, unseen. So both signs occur, there are $24\cdot24=576$ residuals, and the three rounds of Lemma~\ref{lem:BOT}, which reach one sign class, need one more bit per cluster. Round $25$, the \emph{parity round}, provides it (Table~\ref{tab:V}): its four options are $(e,\bar e)\in\{1,0\}^2$, with $A:=\wt\rho$ if $e=1$ and $A:=\psi_+$ if $e=0$, and $B:=\wt{\bar\rho}$ if $\bar e=1$ and $B:=\psi_-$ if $\bar e=0$. So each cluster either receives one more turn of its four points, or parks; $\psi_-$ is needed in the second component because the two supports of a letter must be disjoint. Rounds $26$, $27$ and $28$ are rounds $41$, $42$ and $43$ of Section~\ref{sec:sift}, with the letters of Tables~\ref{tab:R41}, \ref{tab:R42}, \ref{tab:R43}. The alphabets are $4,4,4,9$, with product $576$.

\begin{lemma}[Endgame for identical centres]\label{lem:END}
Let $(c,c')$ be colourings with $c=\col$ on $Z\cup\bar S$ and $c'=\col$ on $Z\cup S$, and let $n_0,n_1,n_2,n_3,n_4\ge0$ be integers. Consider the sequence
\[
\zeta_0^{n_0},\ L_{25},\ \zeta_0^{n_1},\ L_{26},\ \zeta_0^{n_2},\ L_{27},\ \zeta_0^{n_3},\ L_{28},\ \zeta_0^{n_4}\,,
\]
with $L_{25}$ a row of Table~\ref{tab:V} and $L_{26},L_{27},L_{28}$ rows of Tables~\ref{tab:R41}, \ref{tab:R42}, \ref{tab:R43}. Then:
\begin{enumerate}[label=(\alph*)]
\item there are unique permutations $\sigma$ of $S$ and $\sigma'$ of $\bar S$ with $c|_S=\col\circ\sigma$ and $c'|_{\bar S}=\col\circ\sigma'$;
\item the first components $(e,\varepsilon_1,\varepsilon_2,s)$ of the four options act on $S$, in the first coordinate, as
\[
\Pi(e,\varepsilon_1,\varepsilon_2,s):=x_1^{n_4}\circ x_s\circ x_1^{n_3}\circ x_1^{\varepsilon_2}\circ x_1^{n_2}\circ x_2^{\varepsilon_1}\circ x_1^{n_0+n_1+e}\,,
\]
and $(e,\varepsilon_1,\varepsilon_2,s)\mapsto\Pi$ is a bijection from $\{0,1\}\times\{\pm1\}^2\times\{1,2,3\}$ onto $\Sym(S)$;
\item exactly one of the $4\cdot4\cdot4\cdot9=576$ choices of rows ends at $(\col,\col)$: the one with $\Pi(e,\varepsilon_1,\varepsilon_2,s)=\sigma$ and, for the second components and with bars, $\bar\Pi(\bar e,\bar\varepsilon_1,\bar\varepsilon_2,\bar s)=\sigma'$.
\end{enumerate}
No hypothesis on signs or on the number of letters is needed.
\end{lemma}

\begin{proof}
(a) $c$ is a colouring equal to $\col$ outside $S$, so by Lemma~\ref{lem:CNT} each of the four colours of $S$ occurs exactly once in $c|_S$. Since $\col|_S$ is injective, we may let $\sigma(p)$ be the point of $S$ whose colour is $c(p)$. The same for $c'$ on $\bar S$.

(b) In the first coordinate the factors are, in order of time: $\wt\rho^{\,n_0}$; then $\wt\rho$ if $e=1$ or $\psi_+$ if $e=0$; $\wt\rho^{\,n_1}$; $x_2^{\varepsilon_1}$; $\wt\rho^{\,n_2}$; $x_1^{\varepsilon_2}$; $\wt\rho^{\,n_3}$; $x_s$; $\wt\rho^{\,n_4}$. The cycle $\psi_+$ has its support in $Z$, commutes with all the other factors, whose supports are $S$, and is harmless by (h2), since the class $+x$ lies in $\cF_P=Z\cup\bar S$. So on $S$ the product is $\Pi$ as displayed, with $\wt\rho=x_1$, and outside $S$ the colouring $c$ is unchanged. By Lemma~\ref{lem:A4} with $m_0:=n_0+n_1+e$, $m_1:=n_2$, $m_2:=n_3$, $m_3:=n_4$: for fixed $e$, $(\varepsilon_1,\varepsilon_2,s)\mapsto\Pi$ is a bijection onto the $12$ elements of sign $(-1)^{3+n_0+n_1+n_2+n_3+n_4+e}$. The two values of $e$ give the two sign classes of $\Sym(S)$, which are disjoint and have $12$ elements each.

(c) The first coordinate ends at a colouring that is $\col$ outside $S$ and $\col\circ\sigma\circ\Pi^{-1}$ on $S$. Since $\col|_S$ is injective, this is $\col$ exactly when $\sigma\circ\Pi^{-1}$ is the identity, that is $\Pi=\sigma$; by (b) exactly one $(e,\varepsilon_1,\varepsilon_2,s)$ does it. The second coordinate is the same with bars, with $\psi_-$ for $\psi_+$, harmless because the class $-x$ lies in $\cF_{P'}=Z\cup S$, and with the same $n_i$. The four option sets are the full products $\{1,0\}^2$, $\{\pm\}^2$, $\{\pm\}^2$, $\{1,2,3\}^2$, so the two quadruples are chosen independently.
\end{proof}

The option is found as follows: let $e$ be the bit with $\sgn\sigma=(-1)^{3+n_0+\dots+n_4+e}$, and apply the procedure after Lemma~\ref{lem:A4} with the $m_i$ of the proof. As a check, take the solved pair and all $n_i=0$. Then $\sigma$ is the identity, which is even, so $e=1$: four odd letters are needed for an even product. With $m_0=1$ and $m_1=m_2=m_3=0$ the procedure gives $g=x_1\circ x_2=(1\,4\,2)$, $d=x_1^{-1}\circ g^{-1}=(2\,3)$, which lies in the third coset, so $s=3$; $w'=x_3^{-1}\circ(2\,3)=v_1$; $w=g^{-1}\circ v_1\circ g=v_3$; so $(\varepsilon_1,\varepsilon_2)=(+,-)$. Indeed $x_3\circ x_1^{-1}\circ x_2\circ x_1$ sends $1\mapsto2\mapsto4\mapsto3\mapsto1$, $2\mapsto3\mapsto2\mapsto1\mapsto2$, $3\mapsto4\mapsto1\mapsto4\mapsto3$ and $4\mapsto1\mapsto3\mapsto2\mapsto4$: it is the identity. Without the parity round the solved pair could not be solved at all: a product of three four-cycles is odd.

\begin{lemma}[The sift for identical centres]\label{lem:siftID}
Let $n\ge6$, let $(c,c')$ be any pair of colourings, and let $\pre_r,\post_r\ge0$ for $r=1,\dots,28$ and $\pad\ge0$ be integers. Run rounds $1$ to $24$ as in Lemmas~\ref{lem:I-II} and~\ref{lem:III-IV}, and rounds $25$ to $28$ as in Lemma~\ref{lem:END} with $n_0:=\pre_{25}$, $n_1:=\post_{25}+\pre_{26}$, $n_2:=\post_{26}+\pre_{27}$, $n_3:=\post_{27}+\pre_{28}$ and $n_4:=\post_{28}+\pad$. Then: (a) in every round $r\le24$ the list of the round contains a valid option; (b) for any choice of valid options in rounds $1$ to $24$, from the lists or not, the state after round $24$ has $c=\col$ on $Z\cup\bar S$ and $c'=\col$ on $Z\cup S$; (c) then exactly one of the $576$ option sequences of rounds $25$ to $28$ ends, after the last pad letter, at $(\col,\col)$; it is the one given by the procedure after Lemma~\ref{lem:END}.
\end{lemma}

\begin{proof}
(a) and (b): Lemma~\ref{lem:I-II}, whose conclusion is the hypothesis of Lemma~\ref{lem:III-IV}. (c): Lemma~\ref{lem:END}.
\end{proof}

\subsection{Where the loss sits}

A cluster has $24!/24^6=10626\cdot4845\cdot1820\cdot495\cdot70$ colourings, and a pair has the square, with logarithm $2L=71.432813$. The lists of the $28$ rounds have the sizes
\[
84,\,231,\,57,\,153,\,35,\,26,\,18,\,12\ \ \text{(twice)};\qquad7,\,6,\,5,\,4\ \ \text{(twice)};\qquad4,\,4,\,4,\,9\,,
\]
and the sum of their logarithms is $2\cdot31.135447+2\cdot6.733402+6.356108=82.093805$. The difference, $10.660992$ nats, is the loss, and it can be located round by round. For a round let $\tau$ be the number of states of the active cluster before the round divided by the number after it; a round with a list of $q$ options loses $\ln(q/\tau)$.
\begin{center}\small
\begin{tabular}{llccc}
\toprule
rounds & what the round decides & $\tau$ & $q$ & $\ln(q/\tau)$\\\midrule
$1$, $9$ & two of the four $+x$ among $24$ points & $46$ & $84$ & $0.602175$\\
$2$, $10$ & the other two & $231$ & $231$ & $0$\\
$3$, $11$ & two of the four $-x$ among $20$ & $95/3$ & $57$ & $0.587787$\\
$4$, $12$ & the other two & $153$ & $153$ & $0$\\
$5$, $13$ & two of the four $+y$ among $16$ & $20$ & $35$ & $0.559616$\\
$6$, $14$ & two of the four $-y$ among $14$ & $91/6$ & $26$ & $0.538997$\\
$7$, $15$ & two of the four $+z$ among $12$ & $11$ & $18$ & $0.492476$\\
$8$, $16$ & two of the four $-z$ among $10$ & $15/2$ & $12$ & $0.470004$\\
$17$, $21$ & one of two $+y$ among $8$ & $4$ & $7$ & $0.559616$\\
$18$, $22$ & one of two $-z$ among $7$ & $7/2$ & $6$ & $0.538997$\\
$19$, $23$ & one of two $-y$ among $6$ & $3$ & $5$ & $0.510826$\\
$20$, $24$ & one of two $+z$ among $5$ & $5/2$ & $4$ & $0.470004$\\
$25$--$28$ & the residual in $\Sym(S)$, in $\Sym(\bar S)$ & $24$ each & $576$ in all & $0$\\\bottomrule
\end{tabular}
\end{center}
The product of the $\tau$ of one cluster is $24!/24^6$, so the design is exact wherever a round is exact. The six pair rounds with $m=4$ lose $3.251054$ nats per cluster and the four one-position rounds $\ln8=2.079442$; all other rounds lose nothing. In each lossy round a state has several valid options (six pairs, or two positions), and a list that does not depend on the state must contain one of them for the worst state. The next subsection recovers $0.540101$ of the $2.079442$ by lists for blocks of columns. Section~\ref{sec:rules} gives lists for blocks of two columns, given by a rule, that reduce the loss of the pair rounds $3$, $11$ and $8$, $16$, lists for blocks of ten columns that reduce further the loss of the one-position rounds $18$, $22$ and $19$, $23$, and a list for blocks of eleven columns for the rounds $20$, $24$. For the other pair rounds we know no explicit list that reduces the loss. ``Explicit'' means here printed or given by a rule; the lists of Theorem~\ref{thm:IDnamed} are neither.

\subsection{Lists for blocks of columns}

In a one-position round every pair of a strip has exactly two valid options. For a block of $\sfb$ columns and one row, the valid tuples form a \emph{box} $M_1\times\dots\times M_\sfb$, with every $M_j$ a $2$-subset of the option set $U$ of the round. A list $\cC\subseteq U^\sfb$ is a \emph{cover} if it meets every box. A list of single columns, $(U\setminus\{1\})^\sfb$, is a cover with $(u-1)^\sfb$ tuples, where $u=|U|$. The following covers are smaller. They need the word to walk through a list of patterns that is not a product, which is the first thing to set up.

\begin{definition}[Carry-over word through pattern lists]\label{def:Wpp}
A \emph{scheme with pattern lists} at $n\ge4$ consists of groups as in {\rm(D1)} of Definition~\ref{def:scheme}; for each round $r$ an option list $(w_{r,0},\dots,w_{r,q_r-1})$ of option words, of which nothing is required, a strip width $t_r\ge1$ and, for every strip length $t\in\{1,\dots,t_r\}$, a \emph{pattern list} $\cP_{r,t}=(p^1,\dots,p^Q)$ of $Q=Q_{r,t}\ge1$ patterns $p^u\in\{0,\dots,q_r-1\}^t$, in any order, repetitions allowed; and a firing map $\Phi_r(X,y)\in\{1,\dots,Q_{r,|X|}\}$ for every round $r$, every strip $X$ of round $r$ inside a group $\cG_i$ and every $y\in\cG_j$ with $i<j$. For $x=x_c\in X$ put $\varphi_r(x,y):=(p^{\Phi_r(X,y)})_c$, the option of the column $x$ for the row $y$. The strips, the Fire blocks, the extended patterns, the Steps, the rounds, the pads and the word are those of Definition~\ref{def:Wco}, with the width $t_r$ and with the walk
\[
\Step_r(\blank\to p^1)\,\Fire(Y^1)\,\Step_r(p^1\to p^2)\,\Fire(Y^2)\cdots\Step_r(p^{Q-1}\to p^Q)\,\Fire(Y^Q)\,\Step_r(p^Q\to\blank)\,,
\]
where $Y^u:=\{y\in\cG_j:\Phi_r(X,y)=u\}$. The sets $Y^1,\dots,Y^Q$ partition $\cG_j$.
\end{definition}

\begin{lemma}[Carry-over lemma for pattern lists]\label{lem:COpp}
Let $n\ge4$ and let a scheme with pattern lists at $n$ be given. Its word is legal at $n$, and statements {\rm(1)} and {\rm(2)} of Lemma~\ref{lem:CO} hold for it, with $\varphi_r(x,y)$ as in Definition~\ref{def:Wpp}; every row letter $\rho(y)$ occurs a multiple of four times; and a cross pair is acted on only inside the row group of its row.
\end{lemma}

\begin{proof}
Throughout, $X=\{x_1<\dots<x_t\}$ is a strip of round $r$ inside a group $\cG_i$, $(p^1,\dots,p^Q)=\cP_{r,t}$ is its pattern list, and a walk of $X$ for a row group $j>i$ is written
\[
\Walk=S_0\,F_1\,S_1\,F_2\cdots F_Q\,S_Q\,,\qquad S_u:=\Step_r(p^u\to p^{u+1})\,,\quad F_u:=\Fire(Y^u)\,,
\]
with $p^0=p^{Q+1}:=\blank$, the blank pattern. Four facts are used. First, by the touch lemma (Lemma~\ref{lem:touch}), which holds for every word in face letters, column letters and row letters, so for the whole word and for each of its subwords $\RowGroup(g)$: a part of the cube whose index set is $I$ undergoes the permutation of the visible word $V_I$ of that word. The index set of $P(x,y)$ and of $P(y,x)$ is $\{x,y\}$; that of the corners, the middle edges and the fixed centres is empty; that of the wing orbit, the diagonal cluster and the plus-centre cluster of an index $a$ is $\{a\}$, since the middle layer does not occur. Second, $V_I$ sends each letter to itself or to the empty word, and a formal inverse to the formal inverse of its image, so it is a homomorphism of free groups; freely equal words give the same permutation. Third, a quarter turn has order four, so $\rho(a)^{4m}$ fixes every sticker. Fourth, (V1) and (V2) of Lemma~\ref{lem:V} hold for the single-column steps of the present word, since their proof uses only that $w_a$ and $w_b$ are option words or the empty word.

\emph{Claim (one walk).} Let $I\subseteq[1,N]$ with $|I\cap X|\le1$. If $I\cap X=\{x_c\}$ put $g_u:=w_{r,(p^u)_c}(x_c)$ for $0\le u\le Q+1$, and if $I\cap X=\emptyset$ let every $g_u$ be the empty word; so $g_0$ and $g_{Q+1}$ are empty. Then $V_I(F_u)=\prod_{y\in Y^u\cap I}\rho(y)$, in increasing $y$, and
\[
V_I(\Walk)\ \text{ is freely equal to }\ \prod_{u=1}^{Q}g_u\,V_I(F_u)\,g_u^{-1}\,.
\]
In particular $V_I(\Walk)$ is freely trivial if $I\cap\cG_j=\emptyset$, and it is freely equal to $V_I(F_1)\cdots V_I(F_Q)$ if $I\cap X=\emptyset$.

\emph{Proof of the claim.} By the definition of a Step, $S_u$ is the product, over the columns $x_{c'}$ whose entry changes from $p^u$ to $p^{u+1}$, of the single-column steps $[w_{r,(p^u)_{c'}}(x_{c'})]^{-1}w_{r,(p^{u+1})_{c'}}(x_{c'})$. For $x_{c'}\notin I$ such a step has a freely trivial visible word, by (V1). For $x_{c'}=x_c\in I$ it is its own visible word, by (V2), and it is $g_u^{-1}g_{u+1}$; if the column $x_c$ does not change at $u$, then $g_u=g_{u+1}$, and $g_u^{-1}g_{u+1}$ is freely trivial. So in every case $V_I(S_u)$ is freely equal to $g_u^{-1}g_{u+1}$, for $0\le u\le Q$. The letters of $F_u$ are the $\rho(y)$ with $y\in Y^u\subseteq\cG_j$, and $\rho(y)$ is a move of a layer of $y$, visible exactly when $y\in I$; this gives $V_I(F_u)$. Since $V_I$ is a homomorphism, $V_I(\Walk)=V_I(S_0)\,V_I(F_1)\,V_I(S_1)\cdots V_I(F_Q)\,V_I(S_Q)$ is freely equal to
\[
(g_0^{-1}g_1)\,V_I(F_1)\,(g_1^{-1}g_2)\,V_I(F_2)\cdots(g_{Q-1}^{-1}g_Q)\,V_I(F_Q)\,(g_Q^{-1}g_{Q+1})\,,
\]
which is the product of the claim, because $g_0$ and $g_{Q+1}$ are empty. If $I\cap\cG_j=\emptyset$, every $V_I(F_u)$ is empty and every $g_u\,g_u^{-1}$ cancels; if $I\cap X=\emptyset$, every $g_u$ is empty. This proves the claim. It uses neither the order of the patterns, nor their distinctness, nor the number of steps of a column.

\emph{Legal at $n$; row letters.} Every letter of the word is a face letter, a column letter of an option word instantiated at a column $x\in[1,N]$, or the formal inverse of one of these, that is a quarter turn of a face or of the layer $x$ or $n-1-x$; or it is a row letter $\rho(y)$ with $y\in[1,N]$, a quarter turn of the layer $n-1-y$ of axis $1$. As for $\Wco$, all of these are slices of the cube of size $n$, and the middle layer of an odd cube does not occur. The row letters are the letters of the Fire blocks and of the pad blocks. For $y\in\cG_1$ there is none, since the first group is never a row group. For $y\in\cG_j$ with $j\ge2$: in round $r$ the row group $j$ has one walk for each of the $J_{j,r}$ strips of $\cG_1,\dots,\cG_{j-1}$; in each walk the sets $Y^1,\dots,Y^Q$ partition $\cG_j$, because $\Phi_r(X,\cdot)$ is a function, so $y$ lies in exactly one Fire block of the walk, which contains $\rho(y)$ once; $y$ lies in each of the $\pad_j$ pad blocks; and it lies in no block of another row group. So the row letter $\rho(y)$ occurs $n_y=\sum_rJ_{j,r}+\pad_j\equiv0\pmod4$ times, by the definition of $\pad_j$, and only in $\RowGroup(j)$. This holds also for a strip shorter than $t_r$ and for a group with one element.

\emph{Two kinds of row group.} Let $I\subseteq[1,N]$ meet each group in at most one index, so that $|I\cap X|\le1$ for every strip $X$, and let $2\le g\le k$.
(i) If $I\cap\cG_g=\emptyset$, every walk of $\RowGroup(g)$ has a freely trivial visible word, by the claim, and the pad blocks have none; so $V_I(\RowGroup(g))$ is freely trivial.
(ii) If $I\cap\cG_g=\{a\}$ and $I$ meets none of $\cG_1,\dots,\cG_{g-1}$, then no strip of $\RowGroup(g)$ meets $I$, so by the claim the visible word of each walk is freely equal to $\rho(a)$, since $a$ lies in exactly one of its Fire blocks; with the pad blocks, $V_I(\RowGroup(g))$ is freely equal to $\rho(a)^{n_a}$, where $n_a\equiv0\pmod4$.
In both cases $\RowGroup(g)$ induces the identity on every part of the cube whose index set is $I$, by the first and third facts.

\emph{A cross pair outside its own row group.} Let $x\in\cG_i$ and $y\in\cG_j$ with $i<j$, and $I=\{x,y\}$; it meets each group in at most one index. For $g\notin\{i,j\}$ case~(i) applies. For $g=i$, which occurs only if $i\ge2$, case~(ii) applies with $a=x$, since $y$ lies in a later group. So every $\RowGroup(g)$ with $g\ne j$ induces the identity on $P=P(x,y)$ and on $P'=P(y,x)$. This is the last clause of the lemma: in net effect, a cross pair is acted on only by the row group of its row.

\emph{Its own row group.} Fix a round $r$. The walks of $\mathrm{Rnd}_r(j)$ are those of the $J_{j,r}$ strips of $\cG_1,\dots,\cG_{j-1}$, in their order; none of them contains $y$, and the strip $X$ of $x$ is the $j_r(x)$-th. For a strip other than $X$, $I$ meets the strip in no index and meets $\cG_j$ in $y$, so its walk has a visible word freely equal to $\rho(y)$, by the claim. For $X$, with $x=x_c$ and $u^*:=\Phi_r(X,y)$, the one $u$ with $y\in Y^u$, the claim gives $g_{u^*}\,\rho(y)\,g_{u^*}^{-1}$, where $g_{u^*}=w_{r,(p^{u^*})_c}(x)=w_{r,\varphi_r(x,y)}(x)$ by Definition~\ref{def:Wpp}. With the pad blocks, $V_I(\RowGroup(j))$ is freely equal to
\[
U:=\prod_{r=1}^{R}\Bigl[\rho(y)^{\pre_r}\,w_r\,\rho(y)\,w_r^{-1}\,\rho(y)^{\post_r}\Bigr]\cdot\rho(y)^{\pad_j}\,,\qquad w_r:=w_{r,\varphi_r(x,y)}(x)\,,
\]
the product taken in increasing $r$, with $\pre_r=j_r(x)-1$ and $\post_r=J_{j,r}-j_r(x)$. By the convention on words, $w_r\,\rho\,w_r^{-1}$ acts on $P$ as $h_r^{-1}\circ\wt\rho\circ h_r=A_r$, and $\rho$ as $\wt\rho$; so $U$ acts on $P$ as $\pi$, and so does the whole word, since the other row groups act on $P$ as the identity. On $P'$ the other row groups act as the identity too, and $U$ is a word in face letters, column letters and $\rho$; a cross pair needs $N\ge2$, hence $n\ge6$, so by Corollary~\ref{cor:iota} the word acts on $P'$ as $\iota\circ\bar\pi\circ\iota^{-1}$, where $\bar\pi$ is the action on $P$ of $U$ with $\bar\rho$ in place of $\rho$, with the same $h_r$. Finally $A_r$ and $B_r$ are the conjugates by the bijection $h_r$ of the four-cycles $\wt\rho$ and $\wt{\bar\rho}$, whose supports are disjoint (Lemma~\ref{lem:iota}); so they are four-cycles with the disjoint supports $h_r^{-1}(\supp\wt\rho)$ and $h_r^{-1}(\supp\wt{\bar\rho})$. This is statement~(1) of Lemma~\ref{lem:CO} for the present word.

\emph{Statement~(2).} Let $I$ be the index set of one of the parts named in~(2); it is empty or $\{a\}$, so it meets each group in at most one index. If $I$ is empty, every row group is of kind~(i). If $I=\{a\}$ with $a\in\cG_m$, every row group $g\ne m$ is of kind~(i), and $\RowGroup(m)$, if $m\ge2$, is of kind~(ii), since $a$ lies in no earlier group. So every row group, and hence the word, induces the identity on the part: every sticker is fixed. This covers an index that is a column of many walks and the row of one row group.
\end{proof}

\begin{lemma}[Cost of a round with blocks]\label{lem:COcostpp}
Let $n\ge6$ with the groups of Definition~\ref{def:groups}, let $\sfb\ge1$ and $Q\ge2$ be integers with $N\ge Q\lambda^4$, and put $w:=\ell_Q$. Let a round have option words of at most $2145$ letters, the strip width $\sfb\,w$, and, for a strip of $t=\sfb w'+\sfb'$ columns with $0\le\sfb'<\sfb$, the pattern list $D_1\times\dots\times D_{w''}$ in lexicographic order, the last digit changing fastest, where $w'':=w'+[\sfb'>0]$, the digit $d\le w'$ occupies the columns $(d-1)\sfb+1,\dots,d\sfb$, the last digit, if $\sfb'>0$, the remaining $\sfb'$ columns, each $D_d$ is a list of tuples of option indices of its columns, and $|D_d|\le Q$ for every $d$. Then the round costs, over all row groups, at most
\[
\frac{N^2}{2\sfb w}+8580\,\frac{N^2}{\lambda^2}+(\lambda^2+8580\,\sfb)\,N
\]
moves. For $\sfb=1$ and $D_d=\{0,\dots,q-1\}$, $Q=q$, this is Lemma~\ref{lem:COcost}.
\end{lemma}

\begin{proof}
\emph{Rows.} As in Lemma~\ref{lem:COcost}, with strips of $\sfb w$ columns: at most $N^2/(2\sfb w)+\lambda^2N$. \emph{Walks.} Note $w''\le w$. The digit $d$ changes between consecutive patterns at most $\prod_{e\le d}|D_e|-1\le Q^d-1$ times, and at such a transition each column of the digit $d$ makes at most one step. So a column of the digit $d$ makes at most $Q^d-1$ steps between option words and two boundary steps: at most $2\cdot2145\cdot Q^d$ letters. With at most $\sfb$ columns per digit, a walk has at most $2\cdot2145\cdot\sfb\sum_{d\le w''}Q^d\le8580\,\sfb\,Q^w\le8580\,\sfb\,N/\lambda^4$ letters outside its Fire blocks. The walks number at most $\lambda^2(N/(\sfb w)+\lambda^2)$. The product is at most $8580\,N^2/\lambda^2+8580\,\sfb\,N$.
\end{proof}

So a round with blocks of $\sfb$ columns and lists of at most $Q$ tuples per block costs $N^2/(2\sfb\,\ell_Q)$ at leading order, which is $\frac{\ln Q}{8\sfb}\,n^2/\ln n$ when $D_{n,Q}>0$: it contributes $\ln Q/(8\sfb)$ to the constant, against $\ln(u-1)/8$ for single columns. The covers come from an additive fact.

\begin{lemma}[Sums of two-element sets modulo a prime]\label{lem:CD}
Let $\mathfrak p$ be a prime. (i) If $T\subseteq\mathbb Z/\mathfrak p$ is non-empty and $d\not\equiv0$, then $|T\cup(T+d)|\ge\min(\mathfrak p,|T|+1)$. (ii) If $M_1,\dots,M_{\mathfrak p-1}$ are $2$-subsets of $\mathbb Z/\mathfrak p$, every residue, in particular $0$, is a sum $m_1+\dots+m_{\mathfrak p-1}$ with $m_j\in M_j$.
\end{lemma}

\begin{proof}
(i) If $T+d\not\subseteq T$, some element of $T+d$ is new. If $T+d\subseteq T$ then $T+d=T$, so $T+jd=T$ for all $j$; the multiples $jd$ run over all of $\mathbb Z/\mathfrak p$, so $T=\mathbb Z/\mathfrak p$. (ii) Write $M_j=\{a_j,a_j+d_j\}$ with $d_j\not\equiv0$, and put $T_0:=\{0\}$, $T_j:=T_{j-1}+M_j=(T_{j-1}+a_j)\cup((T_{j-1}+a_j)+d_j)$. By (i), $|T_j|\ge\min(\mathfrak p,|T_{j-1}|+1)$, so $|T_{\mathfrak p-1}|\ge\mathfrak p$.
\end{proof}

This is the case of two-element sets of the Cauchy--Davenport inequality $|A+B|\ge\min(\mathfrak p,|A|+|B|-1)$, which we name but do not use. For each of the four kinds of one-position round, Table~\ref{tab:CD} gives a prime $\mathfrak p\ge u$ and the block size $\sfb:=\mathfrak p-1$. Label the option $i\in U$ by the residue $\mathrm{res}(i):=i\bmod\mathfrak p$ in the rounds of $P$, and $\mathrm{res}(i):=\hat\imath\bmod\mathfrak p$ in the rounds of $P'$, and let
\[
\cC:=\bigl\{(i_1,\dots,i_\sfb)\in U^\sfb:\ \mathrm{res}(i_1)+\dots+\mathrm{res}(i_\sfb)\equiv0\pmod{\mathfrak p}\bigr\}\,,
\]
listed in lexicographic order for the order ``$k$ first, then increasing'' of the options.

\begin{lemma}[The sum lists are covers]\label{lem:LIST}
For each row of Table~\ref{tab:CD}: (a) $\mathrm{res}$ is injective on $U$, respectively $U'$, because $u\le\mathfrak p$ and the labels are $u$ consecutive integers; (b) $|\cC|\le u^{\sfb-1}=:Q$; (c) $\cC$ is a cover. For a block of $\sfb'<\sfb$ columns the full product $U^{\sfb'}$ meets every box and has $u^{\sfb'}\le Q$ elements.
\end{lemma}

\begin{proof}
(b) The first $\sfb-1$ entries determine the residue of the last one, and $\mathrm{res}$ is injective. (c) For a box $M_1\times\dots\times M_\sfb$ the sets $\mathrm{res}(M_j)$ are $2$-subsets of $\mathbb Z/\mathfrak p$ by (a), and Lemma~\ref{lem:CD}(ii) gives $m_j\in\mathrm{res}(M_j)$ with sum $0$, that is a tuple of $\cC$ in the box.
\end{proof}

The four lists have $\sfb=10,6,6,4$ and $Q=8^9,7^5,6^5,5^3$, and $\ln Q/\sfb$ is $1.871497$, $1.621592$, $1.493133$, $1.207078$ against $\ln7$, $\ln6$, $\ln5$, $\ln4$ for single columns: a gain of $0.540101$ nats per cluster in all. The block size $\mathfrak p-1$ is needed: for $u=\mathfrak p=5$ and three columns, the box $\{1,2\}\times\{1,2\}\times\{4,5\}$ has the residue sums $1,2,2,2,3,3,3,4$ and misses $0$. In a round with blocks, each full block of a strip and each row take the lexicographically first tuple of $\cC$ that is valid for all its columns, which exists by Lemma~\ref{lem:LIST}(c) and Lemma~\ref{lem:ONE}(a); a short block takes the first valid option of each column. Since Lemma~\ref{lem:ONE}(c) and Lemma~\ref{lem:PARK} hold for every valid option, Lemma~\ref{lem:siftID}(b) covers this choice. The firing map is defined by recursion on the round, since the state of a pair before a round depends only on its own options in the earlier rounds.

\subsection{The theorem for identical centres}

The algorithm is that of Definition~\ref{def:algorithm}, with Phase~A replaced by the carry-over word of one of three schemes; all three use the groups of Definition~\ref{def:groups}, $28$ rounds, one option word of Lemma~\ref{lem:real} per round and option, and the firing map given by the sift of Lemma~\ref{lem:siftID}, run on the pair state after Phase~0 with $\pre_r=j_r(x)-1$, $\post_r=J_{j,r}-j_r(x)$ and $\pad=\pad_j$.
\begin{itemize}[leftmargin=2em]
\item \emph{First scheme.} A carry-over scheme in which every option list begins with the empty word, so that every walk starts and ends at ``option $0$'', as in the simplest construction: the lists of rounds $1$ to $25$, $27$ and $28$ have the pass, the option $i=k$, or the inert row first, and round $26$, none of whose four letters is inert, gets the empty word as a fifth, unused option. The widths are $\ell_{q_r}$.
\item \emph{Second scheme.} The same with the blank pattern of Section~\ref{sec:CO}: round $26$ has its four rows only.
\item \emph{Third scheme.} A scheme with pattern lists (Definition~\ref{def:Wpp}): rounds $1$ to $16$ and $25$ to $28$ as in the second scheme, with all patterns in lexicographic order; rounds $17$ to $24$ with the option words of all $i\in U$, respectively $U'$, the strip width $\sfb\,\ell_Q$ with $(\sfb,Q)$ of Table~\ref{tab:CD}, and the pattern lists $\cC^{w'}\times U^{\sfb'}$ of Lemma~\ref{lem:COcostpp}.
\end{itemize}

\begin{theorem}[Identical centres]\label{thm:ID}
With $N=\lfloor n/2\rfloor-1$, $\lambda=\lfloor\log_2N\rfloor$, $\ell_q=\max\{l:q^l\lambda^4\le N\}$, $D_Q$ as in Lemma~\ref{lem:Q}, and
\[
\Sigma_8:=\frac{N^2}{\ell_{84}}+\frac{N^2}{\ell_{231}}+\frac{N^2}{\ell_{57}}+\frac{N^2}{\ell_{153}}+\frac{N^2}{\ell_{35}}+\frac{N^2}{\ell_{26}}+\frac{N^2}{\ell_{18}}+\frac{N^2}{\ell_{12}}\,,
\]
the algorithm is a word legal at $n$ that brings every position of the convention with identical centres into the solved set, and:
\begin{enumerate}[label=(\roman*)]
\item with the first scheme, for every $n\ge211\,122\,914$,
\begin{equation}
D_\ID(n)\le\Sigma_8+\frac{N^2}{\ell_7}+\frac{N^2}{\ell_6}+\frac{3N^2}{2\ell_5}+\frac{2N^2}{\ell_4}+\frac{N^2}{2\ell_9}+242384\,\frac{N^2}{\lambda^2}+(28\lambda^2+246676)N+D_Q\,,
\label{eq:ID1}
\end{equation}
with leading constant $K_1\le10.289619$;
\item with the second scheme, for every $n\ge211\,122\,914$,
\begin{equation}
D_\ID(n)\le\Sigma_8+\frac{N^2}{\ell_7}+\frac{N^2}{\ell_6}+\frac{N^2}{\ell_5}+\frac{5N^2}{2\ell_4}+\frac{N^2}{2\ell_9}+242384\,\frac{N^2}{\lambda^2}+(28\lambda^2+246676)N+D_Q\,,
\label{eq:ID2}
\end{equation}
with leading constant $K_2\le10.261726$;
\item with the third scheme, for every $n\ge1\,547\,476\,985\,184\,258$,
\begin{equation}
\begin{aligned}
D_\ID(n)\le{}&\Sigma_8+\frac{N^2}{10\,\ell_{8^9}}+\frac{N^2}{6\,\ell_{7^5}}+\frac{N^2}{6\,\ell_{6^5}}+\frac{N^2}{4\,\ell_{5^3}}+\frac{3N^2}{2\ell_4}+\frac{N^2}{2\ell_9}\\
&+242384\,\frac{N^2}{\lambda^2}+(28\lambda^2+624196)N+D_Q\,,
\end{aligned}
\label{eq:ID3}
\end{equation}
with leading constant $K_3\le10.126701$.
\end{enumerate}
As a bound on $D_\ID(n)$, \eqref{eq:ID1} follows from~\eqref{eq:ID2}, because $\ell_5\le\ell_4$; form~(i) records what the first scheme gives.
Here ``leading constant $K_i$'' means: the right-hand side is $K_i\,n^2/\ln n+E_i(n)$, where $K_i$ is the sum over the rounds of $\ln q_r/8$, or $\ln Q/(8\sfb)$ for a round with blocks, and, with $D_{n,q}=\ln n-\ln3-4\ln\log_2n-\ln q$,
\[
E_i(n)\le\sum_r\kappa_r\,\frac{n^2(\ln3+\ln Q_r+4\ln\log_2n)}{D_{n,Q_r}\ln n}+\bigl[\text{the last three terms of the form}\bigr]=O\Bigl(\frac{n^2\ln\ln n}{\ln^2n}\Bigr)
\]
for every $n$ with $D_{n,q^*}>0$, where $\kappa_r$ and $Q_r$ are the contribution and the alphabet of the round $r$ and $q^*$ the largest alphabet: for $n\ge479\,144\,364$ in {\rm(i)} and {\rm(ii)}, where $q^*=231$, and for $n\ge2\,790\,777\,879\,201\,589$ in {\rm(iii)}, where $q^*=2^{27}$. Below these values only the finite forms are asserted. Consequently
\[
K_\ID=\limsup_{n\to\infty}\frac{D_\ID(n)\,\ln n}{n^2}\ \le\ 10.126701\,.
\]
\end{theorem}

\begin{proof}
\emph{Correctness.} After Phase~0 the corners, middle edges, fixed centres and wings are in their start state, as in Lemma~\ref{lem:correct}. By Lemma~\ref{lem:CO}, or Lemma~\ref{lem:COpp} for the third scheme, the word fixes these, the diagonal and the plus-centre clusters, and every cross pair receives, in pair coordinates, for $r=1,\dots,28$ the inert letter $\pre_r$ times, the letter of its option, the inert letter $\post_r$ times, and at the end the inert letter $\pad_j$ times; its state when this begins is its state after Phase~0, a pair of colourings. By Lemma~\ref{lem:siftID}, with the choices of options described above, the pair ends at $(\col,\col)$.
For the first scheme note that a scheme whose lists begin with the empty word is a carry-over scheme in the sense of Definition~\ref{def:scheme}, and that the walk from and to the blank pattern then acts as the walk from and to the pattern of zeros, since the steps between $\blank$ and $0$ are empty. Phases B, C, D solve the same-group, diagonal and plus-centre clusters from their current state by the words of Lemma~\ref{lem:singleton}: with identical centres every colouring of a cluster is obtained from the start colouring by an even permutation (Step~3b of the proof of Theorem~\ref{thm:LB}), so no parity of the state is needed, and the cost does not depend on the state. Every centre cluster with two distinct indices belongs to a cross pair or is a same-group cluster. So the final position has the start colouring.

\emph{Thresholds.} By Lemma~\ref{lem:threshold} and the arithmetic after it, $N\ge231\lambda^4$ for $n\ge211\,122\,914$ and $N\ge2^{27}\lambda^4$ for $n\ge1\,547\,476\,985\,184\,258$; the alphabets are at most $231$ in (i) and (ii), and at most $8^9=2^{27}$ in (iii).

\emph{Cost.} Phases 0, B, C, D cost at most $2144\,N^2/\lambda^2+6433\,N+D_Q$, as in the proof of Theorem~\ref{thm:MK}. In (i) and (ii) each of the $28$ rounds costs at most $N^2/(2\ell_{q_r})+8580\,N^2/\lambda^2+(\lambda^2+8580)N$ (Lemma~\ref{lem:COcost}), and the pads $3N$: $28\cdot8580+2144=242384$ and $28\cdot8580+3+6433=246676$. The lists have the sizes of Section~\ref{sec:ID}, with $5$ in place of the first $4$ of the last four in (i). In (iii) the twenty rounds without blocks cost the same, and each of the eight rounds with blocks at most $N^2/(2\sfb\,\ell_Q)+8580\,N^2/\lambda^2+(\lambda^2+8580\,\sfb)N$ (Lemma~\ref{lem:COcostpp}; $|D_d|\le Q$ by Lemma~\ref{lem:LIST}); there are two of each kind, so the linear coefficient is $8580\,(20+2(10+6+6+4))+3+6433=624196$.

\emph{Constants.} $\sum_r\ln q_r=82.093805$ for the second scheme, so $K_2=10.2617256\ldots$; the first scheme adds $\ln5-\ln4$, so $K_1=82.316948/8=10.2896185\ldots$; the third replaces $2\cdot6.733402$ by $2\cdot6.193301$, so $K_3=81.013602/8=10.1267002\ldots$.

\emph{Error terms.} As in the proof of Theorem~\ref{thm:MK}, with $\ell_Q>D_{n,Q}/\ln Q$ whenever $D_{n,Q}>0$. The least $n$ with $D_{n,231}>0$ is $479\,144\,364$, and the least $n$ with $D_{n,2^{27}}>0$ is $2\,790\,777\,879\,201\,589$.
\end{proof}

The three forms differ in what they use. The first needs only the simplest carry-over word and gives $10.289619$; the unused empty option of round $26$ costs $\frac18\ln\frac54=0.027893$. The second removes it with the blank pattern. The third recovers part of the covering loss of the one-position rounds, at the price of a threshold near $1.5\cdot10^{15}$. Intermediate explicit lists give constants between those of the second and the third form; we do not state them. All three finite forms exceed the counting bound~\eqref{eq:LBID} at every $n$ of their range, as they must: the leading sum is larger than $\frac12\sum_r\ln Q_r/\sfb_r\cdot N^2/\ln N$, and $\frac12\sum$ is $41.158$, $41.047$ and $40.507$ for the three forms, against $L=35.716$. As for labelled centres, the lower-order terms dominate at every $n$ one could write down; these are statements about the constant.

In sum, for identical centres: pair rounds place two stickers of a face at once; the idle cluster parks on a completed face; a parity round absorbs the sign that identical stickers leave free; three rounds finish exactly; and for the one-position rounds, lists for blocks of columns built on sums modulo a prime shorten the alphabets. The constant is $10.126701$, and the remaining gap to $c_\ID=8.929102$, which is $1.1976$, is made of covering losses only: $0.8128$ from the six lossy pair rounds of each cluster and $0.3848$ from what is left of the four one-position rounds. With the same lists counted exactly, and two new lists for short blocks, the constant is $10.112323$; see Theorem~\ref{thm:ID4}.
With the lists of Section~\ref{sec:rules}, the constant is $10.061553$; see Theorem~\ref{thm:ID5}.

\subsection{The counting constant for identical centres}
\label{sec:IDlim}

The explicit lists of the previous subsections leave a gap of $1.1976$ between $10.126701$ and the counting constant, and all of it is covering loss. (About $0.0144$ of this gap is removed by counting two of the lists exactly, with two new lists for short blocks; see Theorem~\ref{thm:ID4}, whose constant is $10.112323$.) How short can a list be? In this subsection we show that the loss can be made as small as one likes, so that $K_\ID=c_\ID$ and the limit exists (Theorem~\ref{thm:IDLIM}). The idea is the one that gives the limit for the Rubik's Square~\cite{Sq}: let the options of a block of $\sfb$ columns be chosen jointly, and let $\sfb$ grow. A round in which a state has $\nu$ valid options among $|\cB|$ tells apart $\tau=|\cB|/\nu$ states at best; this $\tau$ is the ratio of the loss table above. A counting argument shows that for a block of $\sfb$ columns there is a list of about $\tau^{\sfb}\cdot\sfb\ln\delta$ joint options that contains a valid one for every joint state, where $\delta$ is the number of states in which one option is valid. Per column this is $\ln\tau+O(\ln\sfb/\sfb)$ nats, and the excess over $\ln\tau$ tends to zero.

One point must be said before anything else. The counting argument proves that such lists \emph{exist}; it does not exhibit them. So this subsection determines the constant, but it does not give an algorithm that one could write down at that rate; the explicit algorithms of this section are those of Theorems~\ref{thm:ID}, \ref{thm:ID4} and~\ref{thm:ID5}, with the constants $10.126701$, $10.112323$ and $10.061553$. Every statement below that depends on the lists is worded ``there exist lists such that'', and Remark~\ref{rem:nonconstructive} says exactly which objects are explicit and which are not. In Section~\ref{sec:named} the lists are named, as the outputs of a greedy procedure that is defined with integers only, and the same statements hold for them (Theorem~\ref{thm:IDnamed}). The subsection is organized as follows: the rounds as incidence structures; the covering lemma, which is the only new mathematical input; how a cover becomes the pattern list of a block; an integer identity which says that nothing else is lost; one finite inequality for any family of covers; and the theorem. A reader who accepts the covering lemma (Lemma~\ref{lem:COVER}) and the identity (Lemma~\ref{lem:ident}) can go directly to Theorem~\ref{thm:IDLIM}.

\paragraph{Rounds as incidence structures.}
What a list must do in a round depends only on which options are valid in which states. We isolate this.

\begin{definition}[Incidence structures, covers, products]\label{def:incidence}
An \emph{incidence structure} is a triple $\cS=(\cA,\cB,V)$ of a finite set $\cA$ of \emph{states}, a finite set $\cB$ of \emph{options} and a set $V\subseteq\cA\times\cB$; the option $o$ is \emph{valid} in the state $a$ if $(a,o)\in V$. For integers $\nu,\delta\ge1$ the structure is \emph{$(\nu,\delta)$-regular} if every state has exactly $\nu$ valid options and every option is valid in exactly $\delta$ states; we then put $\tau:=|\cB|/\nu$. A \emph{cover} of $\cS$ is a set $\cC\subseteq\cB$ such that every state has a valid option in $\cC$. The \emph{product} of structures $\cS_j=(\cA_j,\cB_j,V_j)$, $j=1,\dots,\sfb$, has the states $\cA_1\times\dots\times\cA_\sfb$, the options $\cB_1\times\dots\times\cB_\sfb$, and $(o_1,\dots,o_\sfb)$ is valid in $(a_1,\dots,a_\sfb)$ if $o_j$ is valid in $a_j$ for every $j$. We write $\cS^\sfb$ for the product of $\sfb$ copies of $\cS$.
\end{definition}

Two families occur. For an integer $u\ge4$ let $\cS_{\rm pair}(u)$ have as states the $4$-subsets of $[u]=\{1,\dots,u\}$ and as options the $2$-subsets of $[u]$, the option $X$ being valid in the state $\mathcal M$ if $X\subseteq\mathcal M$. For $u\ge2$ let $\cS_{\rm one}(u)$ have as states the $2$-subsets of $[u]$ and as options the points of $[u]$, the option $i$ being valid in $\mathcal M$ if $i\in\mathcal M$. These are the rounds of this section with all their options allowed. In a pair round with $m=4$ (Lemma~\ref{lem:PAIR}) the state of a column for a row is the set $\mathcal M$ of the four points of $U=[k_1]$ that hold the colour of the round in the active cluster, and by Lemma~\ref{lem:PAIR}(c) every $2$-subset of $\mathcal M$, listed or not, is a good option; this is $\cS_{\rm pair}(k_1)$. In a one-position round (Lemma~\ref{lem:ONE}) the state is the set $\mathcal M$ of the two points of $U$ that hold the colour, and every $i\in\mathcal M$ is a good option; in the rounds of $P$ this is $\cS_{\rm one}(k)$, since $U=\{1,\dots,k\}$, and in the rounds of $P'$ the shift $p\mapsto\hat p$ carries $U'$ onto $[u]$: $\{1,\dots,8\}\mapsto[8]$, $\{1,2,3,5,6,7,8\}\mapsto[7]$, $\{1,2,5,6,7,8\}\mapsto[6]$ and $\{1,5,6,7,8\}\mapsto[5]$. Both families are defined by all subsets of a given size of a $u$-set, so a bijection of the $u$-set carries states, options and validity along. We call the ten structures
\begin{align*}
\mathsf p_{24},\ \mathsf p_{20},\ \mathsf p_{16},\ \mathsf p_{14},\ \mathsf p_{12},\ \mathsf p_{10}&:=\cS_{\rm pair}(u)\,,\ u=24,20,16,14,12,10\,;\\
\mathsf o_8,\ \mathsf o_7,\ \mathsf o_6,\ \mathsf o_5&:=\cS_{\rm one}(u)\,,\ u=8,7,6,5\,,
\end{align*}
the \emph{covering types}, and write $\sfT$ for the set of these ten types; for $\sft\in\sfT$ we write $\cS_\sft=(\cA_\sft,\cB_\sft,V_\sft)$. Of the $28$ rounds, twenty are \emph{covering rounds}, two of each type: rounds $1,9$ ($\mathsf p_{24}$); $3,11$ ($\mathsf p_{20}$); $5,13$ ($\mathsf p_{16}$); $6,14$ ($\mathsf p_{14}$); $7,15$ ($\mathsf p_{12}$); $8,16$ ($\mathsf p_{10}$); $17,21$ ($\mathsf o_8$); $18,22$ ($\mathsf o_7$); $19,23$ ($\mathsf o_6$); $20,24$ ($\mathsf o_5$). The other eight are \emph{exact}: in rounds $2,10$ and $4,12$ the state is a $2$-subset of $[22]$, respectively $[18]$, and its only valid option is that $2$-subset, so the $q=231$, respectively $153$, options are as many as the states; and rounds $25$ to $28$ have $4\cdot4\cdot4\cdot9=576$ option sequences in bijection with the $576$ residuals (Lemma~\ref{lem:END}). The exact rounds keep the full product lists they have in Theorem~\ref{thm:ID}; only the covering rounds change.

The smallest type shows what is at stake. In $\mathsf o_5$ a state is a pair of points of $\{1,\dots,5\}$, so there are $10$ states; there are $5$ options; each state has $\nu=2$ valid options and each option is valid in $\delta=4$ states; and $\tau=5/2$. A cover must have at least $10/4$, hence at least three, options. In fact three do not suffice, since the two points left out form a state that is not covered, and any four do: the least cover has four options, which is the explicit list of Table~\ref{tab:SCH3}, and the round pays $\ln4$ where counting allows $\ln\frac52$. For two columns the structure $\mathsf o_5^2$ has $100$ joint states and $25$ joint options, each valid in $16$ joint states; a cover needs at least $100/16$, hence at least seven, joint options, against the $16$ of the product of two single lists. The question is how close to $\tau^\sfb$ a cover of $\cS^\sfb$ can be.

The least cover of $\mathsf o_5^2$ has exactly $13$ joint options. A joint option is a pair $(a,b)$ of points of $\{1,\dots,5\}$, and it is valid in the joint state $(S,S')$ when $a\in S$ and $b\in S'$. A set $\cC$ of joint options is therefore a cover exactly when its complement $G$ contains no set $S\times S'$ with $|S|=|S'|=2$. Let $d_a$ be the number of $b$ with $(a,b)\in G$. Two different $a$ cannot share two values of $b$, so the $\binom{d_a}{2}$ pairs of values counted for the five $a$ are all different, and $\sum_a\binom{d_a}{2}\le\binom52=10$. If $|G|\ge13$ we may delete elements until $|G|=13$; the sum is then least for $d=(3,3,3,2,2)$, where it is $11$. Hence $|G|\le12$ and $|\cC|\ge13$. The value $12$ is attained: let $G$ consist of the pairs $(a,b)$ with $b$ in $\{1,2,3\}$, $\{1,4,5\}$, $\{2,4\}$, $\{3,5\}$, $\{2,5\}$ for $a=1,\dots,5$; any two of these five sets share at most one point. So for two columns the least cover has $13$ joint options, between the bound $7$ and the $16$ of the product; this is the classical problem of Zarankiewicz for a $5\times5$ array.

\begin{lemma}[The ten types are regular]\label{lem:REG}
\begin{enumerate}[label=(\alph*)]
\item For $u\ge4$, $\cS_{\rm pair}(u)$ is $\bigl(6,\binom{u-2}2\bigr)$-regular, with $\binom u4$ states, $\binom u2$ options and $\tau=\binom u2/6$.
\item For $u\ge2$, $\cS_{\rm one}(u)$ is $(2,u-1)$-regular, with $\binom u2$ states, $u$ options and $\tau=u/2$.
\end{enumerate}
The values for the ten types are those of Table~\ref{tab:REG}. In particular, for every $\sft\in\sfT$,
\begin{equation}
\tfrac52\le\tau_\sft\le46\,,\qquad4\le\delta_\sft\le231\,,\qquad\ln\delta_\sft\le5.442418\le5.5\,.
\label{eq:REGbounds}
\end{equation}
\end{lemma}

\begin{proof}
(a) A $4$-set has $\binom42=6$ subsets of two points. A $2$-set $X$ lies in as many $4$-subsets of $[u]$ as there are $2$-subsets of $[u]\setminus X$, that is $\binom{u-2}2$. (b) A $2$-set has two points, and a point $i$ lies in exactly $u-1$ subsets of two points of $[u]$. Table~\ref{tab:REG} evaluates these formulas; each row is checked by the double count $|\cA|\,\nu=|\cB|\,\delta$, which gives $\tau$ a second time as $|\cA|/\delta$.
\end{proof}

The numbers $\tau_\sft$ of Table~\ref{tab:REG} are the entries $46$, $\frac{95}3$, $20$, $\frac{91}6$, $11$, $\frac{15}2$ and $4$, $\frac72$, $3$, $\frac52$ of the loss table. That every state a round can meet is a state of the structure, namely that $|\mathcal M|$ is $4$, respectively $2$, for every colouring that satisfies the hypothesis of the round, is Lemma~\ref{lem:PAIR}(a) and Lemma~\ref{lem:ONE}(a). We do not prove that every state of $\cA_\sft$ is met by some position; for an upper bound this is not needed, since a cover of all of $\cA_\sft$ covers the states that are met.

\begin{lemma}[Products]\label{lem:PROD}
If $\cS_j$ is $(\nu_j,\delta_j)$-regular for $j=1,\dots,\sfb$, their product is $\bigl(\prod_j\nu_j,\prod_j\delta_j\bigr)$-regular. In particular, if $\cS$ is $(\nu,\delta)$-regular, then $\cS^\sfb$ is $(\nu^\sfb,\delta^\sfb)$-regular, with $|\cA|^\sfb$ states, $|\cB|^\sfb$ options and the ratio $\tau^\sfb$.
\end{lemma}

\begin{proof}
The options valid in $(a_1,\dots,a_\sfb)$ are the tuples whose $j$-th entry is one of the $\nu_j$ options valid in $a_j$; there are $\prod_j\nu_j$ of them. The states in which $(o_1,\dots,o_\sfb)$ is valid are the tuples whose $j$-th entry is one of the $\delta_j$ states in which $o_j$ is valid; there are $\prod_j\delta_j$ of them. The ratio is $|\cB|^\sfb/\nu^\sfb$.
\end{proof}

For the cube: take a block of $\sfb$ columns $x_1<\dots<x_\sfb$ of one group and a row $y$ of a later group, in a covering round of type $\sft$. The joint state is $(\mathcal M^{(1)},\dots,\mathcal M^{(\sfb)})$, with $\mathcal M^{(c)}$ the state of the pair $(x_c,y)$; a joint option is a tuple $(o_1,\dots,o_\sfb)$, one option per column; and it is valid if $o_c$ is valid for $\mathcal M^{(c)}$ for every $c$. This is $\cS_\sft^\sfb$, which is $(6^\sfb,\delta_\sft^\sfb)$-regular or $(2^\sfb,\delta_\sft^\sfb)$-regular, with the ratio $\tau_\sft^\sfb$.

\paragraph{The covering lemma.}
The lemma is a greedy double count: take the option that is valid in the largest number of states not yet covered, and repeat. As long as many states are left, some option covers a fixed fraction $1/\tau$ of them, so their number decays geometrically; after about $\tau\ln\delta$ steps at most $\tau$ states are left, and each of them gets an option of its own. The only analytic input is the inequality
\begin{equation}
\begin{gathered}
1-x\le e^{-x}\quad\text{for every real }x\,,\qquad\text{hence}\\
(1-x)^T\le e^{-xT}\quad\text{for }0\le x\le1\text{ and every integer }T\ge0\,.
\end{gathered}
\label{eq:EXP}
\end{equation}
Indeed $g(t):=e^t-1-t$ has $g(0)=0$ and $g'(t)=e^t-1$, which is $\le0$ for $t\le0$ and $\ge0$ for $t\ge0$; so $g\ge0$ everywhere, and $t=-x$ gives the first inequality. For $0\le x\le1$ both sides of $0\le1-x\le e^{-x}$ are non-negative, so their $T$-th powers are in the same order.

\begin{lemma}[Covering lemma]\label{lem:COVER}
Let $\cS=(\cA,\cB,V)$ be a finite incidence structure with $\cA\ne\emptyset$, and let $\nu\ge1$ and $\delta\ge1$ be integers such that
\begin{itemize}[leftmargin=3em]
\item[{\rm(R1)}] every state has exactly $\nu$ valid options, and
\item[{\rm(R2)}] every option is valid in exactly $\delta$ states.
\end{itemize}
Put $\tau:=|\cB|/\nu$. Then $|\cA|\,\nu=|\cB|\,\delta$, $\tau=|\cA|/\delta\ge1$, and there exists a cover $\cC\subseteq\cB$ with
\[
|\cC|\ \le\ \lceil\tau\ln\delta\rceil+\lfloor\tau\rfloor\ \le\ \tau\,(1+\ln\delta)+1\,.
\]
\end{lemma}

\begin{proof}
\emph{Step 1: the double count.} By (R1), $|V|=|\cA|\,\nu$; by (R2), $|V|=|\cB|\,\delta$. So $|\cA|/\delta=|\cB|/\nu=\tau$. A state has $\nu\ge1$ valid options among the $|\cB|$ options, so $\nu\le|\cB|$ and $\tau\ge1$. Put $x:=\nu/|\cB|=1/\tau\in(0,1]$.

\emph{Step 2: the greedy steps.} Fix a total order of $\cB$, and put $\cA_0:=\cA$. For $t=1,2,\dots,T$, with $T$ fixed in Step~4: for $o\in\cB$ let $\deg_t(o)$ be the number of states $a\in\cA_{t-1}$ in which $o$ is valid; let $o_t$ be the first option in the fixed order at which $\deg_t$ takes its maximum; and let $\cA_t$ be $\cA_{t-1}$ without the states in which $o_t$ is valid. So $\cA_t$ is the set of states not covered by $o_1,\dots,o_t$.

\emph{Step 3: one step removes a fraction $x$.} Summing over the options, $\sum_{o\in\cB}\deg_t(o)$ is the number of pairs $(a,o)\in V$ with $a\in\cA_{t-1}$, which is $\nu\,|\cA_{t-1}|$ by (R1): each state of $\cA_{t-1}$ is counted once for each of its $\nu$ valid options. A maximum is at least the average, so $\deg_t(o_t)\ge\nu\,|\cA_{t-1}|/|\cB|=x\,|\cA_{t-1}|$, and $|\cA_t|=|\cA_{t-1}|-\deg_t(o_t)\le(1-x)\,|\cA_{t-1}|$. By induction on $t$, $|\cA_t|\le(1-x)^t\,|\cA|$.

\emph{Step 4: the number of steps.} Let $T:=\lceil\tau\ln\delta\rceil$, an integer $\ge0$ since $\delta\ge1$. Then $xT=T/\tau\ge\ln\delta$, and by~\eqref{eq:EXP}
\[
|\cA_T|\ \le\ (1-x)^T\,|\cA|\ \le\ e^{-xT}\,|\cA|\ \le\ e^{-\ln\delta}\,|\cA|=\frac{|\cA|}\delta=\tau\,.
\]
Since $|\cA_T|$ is an integer, $|\cA_T|\le\lfloor\tau\rfloor$.

\emph{Step 5: the states that are left.} For each $a\in\cA_T$ let $o(a)$ be its first valid option in the fixed order; it exists because $\nu\ge1$. Put $\cC:=\{o_1,\dots,o_T\}\cup\{o(a):a\in\cA_T\}$.

\emph{Step 6: $\cC$ is a cover of the stated size.} A state $a\notin\cA_T$ left the sets at some step $t$, so $o_t$ is valid in it; a state $a\in\cA_T$ has $o(a)$. And $|\cC|\le T+|\cA_T|\le\lceil\tau\ln\delta\rceil+\lfloor\tau\rfloor$.

\emph{Step 7.} $\lceil\tau\ln\delta\rceil\le\tau\ln\delta+1$ and $\lfloor\tau\rfloor\le\tau$.
\end{proof}

\emph{Where each hypothesis is used.} (R1) is used in Step~1, in Step~3 for the count $\nu\,|\cA_{t-1}|$, where only ``at least $\nu$'' is needed, and in Step~5 for $\nu\ge1$. (R2) is used only in Step~1, to write $|\cA|\,\nu/|\cB|$ as the integer $\delta$. So the same seven steps, with $\delta$ replaced by the real number $|\cA|/\tau$, give a cover of at most $\lceil\tau\ln(|\cA|/\tau)\rceil+\lfloor\tau\rfloor$ options in any finite structure in which every state has at least $\nu\ge1$ valid options and $|\cA|\ge\tau:=|\cB|/\nu$. What cannot be dropped is that \emph{every} state, not the average state, has $\nu$ valid options. Take ten options $o_1,\dots,o_{10}$, ten states $a_1,\dots,a_{10}$ with $o_j$ the only valid option of $a_j$, and ninety states in which all ten options are valid. Every option is valid in $91$ states, so (R2) holds with $\delta=91$, and a state has $9.1$ valid options on average; with $\tau=100/91$ the formula of the lemma would give $\lceil\frac{100}{91}\ln91\rceil+1=6$. But every cover contains all ten options. Step~3 is what breaks: after the first greedy option the nine remaining states have one valid option each, and each further step removes one state, not a fixed fraction. For the cube, (R1) is Lemma~\ref{lem:PAIR}(a) and Lemma~\ref{lem:ONE}(a): the set $\mathcal M$ always has exactly $m$ points. The second regularity, (R2), matters for the lower bound of Lemma~\ref{lem:LOW} and for the identity of Lemma~\ref{lem:ident}.

\emph{What the proof provides.} Once the order of $\cB$ is fixed, the set $\cC$ of the proof is one definite object: $T$ greedy steps with ties broken by the order, then one option for each state that is left. So a deterministic witness exists. For the structures we need it is far too large to print: for $\mathsf p_{24}^{\,8}$, the type $\mathsf p_{24}$ with blocks of eight columns, it has about $2^{49.7}$ tuples. Nothing below uses any property of this particular set. We use only that some cover of the stated size exists. A variant of this procedure that needs no real number is taken as the definition of the lists; see Lemma~\ref{lem:GREEDY} and Theorem~\ref{thm:IDnamed}.

\begin{corollary}[Covers for blocks]\label{cor:COVERb}
For a type $\sft\in\sfT$ and an integer $\sfb\ge1$ put, with $\tau_\sft$ and $\delta_\sft$ of Table~\ref{tab:REG},
\begin{equation}
Q_\sft(\sfb):=\bigl\lceil\sfb\,\tau_\sft^{\sfb}\ln\delta_\sft\bigr\rceil+\bigl\lfloor\tau_\sft^{\sfb}\bigr\rfloor\,.
\label{eq:Qtb}
\end{equation}
Then there exists a cover $\cC_{\sft,\sfb}\subseteq\cB_\sft^{\sfb}$ of $\cS_\sft^{\sfb}$ with $|\cC_{\sft,\sfb}|\le Q_\sft(\sfb)$. Moreover, for all integers $1\le\sfb'\le\sfb$:
\begin{itemize}[leftmargin=3em]
\item[{\rm(Q1)}] $\tau_\sft^{\sfb}<Q_\sft(\sfb)\le\tau_\sft^{\sfb}\,(1+\sfb\ln\delta_\sft)+1\le\tau_\sft^{\sfb}\,(2+\sfb\ln\delta_\sft)\le\tau_\sft^{\sfb}\,(2+5.5\,\sfb)$;
\item[{\rm(Q2)}] $Q_\sft(\sfb')\le Q_\sft(\sfb)$;
\item[{\rm(Q3)}] $2\le Q_\sft(\sfb)\le2^{7\sfb+3}$.
\end{itemize}
\end{corollary}

\begin{proof}
\emph{Existence.} By Lemmas~\ref{lem:REG} and~\ref{lem:PROD}, $\cS_\sft^{\sfb}$ is $(\nu_\sft^{\sfb},\delta_\sft^{\sfb})$-regular with the ratio $\tau_\sft^{\sfb}$, and $\ln(\delta_\sft^{\sfb})=\sfb\ln\delta_\sft$; apply Lemma~\ref{lem:COVER}. (Q1): the upper bounds follow from $\lceil z\rceil\le z+1$ and $\lfloor z\rfloor\le z$, then from $\tau_\sft^{\sfb}\ge1$, then from $\ln\delta_\sft\le5.5$. For the lower bound, $\sfb\,\tau_\sft^{\sfb}\ln\delta_\sft\ge\frac52\ln4>3$ by~\eqref{eq:REGbounds}, so $Q_\sft(\sfb)\ge4+\lfloor\tau_\sft^{\sfb}\rfloor>\tau_\sft^{\sfb}$. (Q2): since $\tau_\sft\ge1$ and $\ln\delta_\sft>0$, both $\sfb\,\tau_\sft^{\sfb}\ln\delta_\sft$ and $\tau_\sft^{\sfb}$ are non-decreasing in $\sfb$, and $\lceil\cdot\rceil$, $\lfloor\cdot\rfloor$ are monotone. (Q3): $Q_\sft(\sfb)\ge\lfloor(5/2)^{\sfb}\rfloor\ge2$. By (Q1) and $\tau_\sft\le46$, $Q_\sft(\sfb)\le46^{\sfb}(2+5.5\,\sfb)\le64^{\sfb}\cdot2^{\sfb+3}=2^{7\sfb+3}$; here $2+5.5\,\sfb\le2^{\sfb+3}$ by induction: $7.5\le16$ for $\sfb=1$, and $2+5.5(\sfb+1)\le2^{\sfb+3}+5.5\le2^{\sfb+4}$.
\end{proof}

In words, (Q1) says that the list for a block of $\sfb$ columns is longer than the counting value $\tau_\sft^{\sfb}$ by a factor of at most $2+5.5\,\sfb$, which is a loss of at most $\ln(2+5.5\,\sfb)/\sfb$ nats per column. For single columns this is no gain: $Q_\sft(1)=297,191,111,79,53,32,12,10,8,6$ for the ten types in the order of Table~\ref{tab:REG}, against the explicit lists of $84,57,35,26,18,12,7,6,5,4$ options of Theorem~\ref{thm:ID}. The bound becomes useful for large blocks. The next lemma shows that the factor cannot be removed altogether.

\begin{lemma}[No list is shorter than $\tau^{\sfb}$, and none attains it]\label{lem:LOW}
Let $\cS$ be $(\nu,\delta)$-regular with $\cA\ne\emptyset$, and let $\sfb\ge1$.
\begin{enumerate}[label=(\alph*)]
\item Every cover of $\cS^{\sfb}$ has at least $\tau^{\sfb}$ elements.
\item If moreover any two different options of $\cS$ are both valid in some common state, and no option is valid in all states, then every cover of $\cS^{\sfb}$ has more than $\tau^{\sfb}$ elements.
\end{enumerate}
Both hypotheses of {\rm(b)} hold for $\cS_{\rm pair}(u)$ with $u\ge5$ and for $\cS_{\rm one}(u)$ with $u\ge3$, hence for the ten covering types.
\end{lemma}

\begin{proof}
(a) Each tuple of a cover $\cC$ is valid in exactly $\delta^{\sfb}$ joint states (Lemma~\ref{lem:PROD}), and all $|\cA|^{\sfb}$ joint states must be covered: $|\cC|\,\delta^{\sfb}\ge|\cA|^{\sfb}$. (b) If $|\cC|\,\delta^{\sfb}=|\cA|^{\sfb}$, every joint state is covered exactly once. A cover has at least two tuples, because a single tuple $o$ is not valid in a joint state whose first entry is a state in which $o_1$ is not valid. Take two different tuples $o\ne o'$ of $\cC$ and, for each coordinate $j$, a state $a_j$ in which $o_j$ and $o'_j$ are both valid; if $o_j=o'_j$, any of its $\delta\ge1$ states will do. The joint state $(a_j)_j$ is covered twice, a contradiction. For $\cS_{\rm pair}(u)$: two $2$-sets lie in a common $4$-set, since their union has at most four points, and a $2$-set is not contained in every $4$-set when $u\ge5$. For $\cS_{\rm one}(u)$: two points lie in a common $2$-set, and a point does not lie in every $2$-set when $u\ge3$.
\end{proof}

Part (a) fails without (R2): with eleven options $o_0,\dots,o_{10}$ and ten states $a_1,\dots,a_{10}$, the state $a_j$ having the valid options $o_0$ and $o_j$, (R1) holds with $\nu=2$ and $|\cB|/\nu=5.5$, but $\{o_0\}$ is a cover. For the cube, part (b) says that in this frame, with one round per target and lists fixed in advance, a covering round with blocks of any fixed size $\sfb$ pays strictly more than $\ln\tau_\sft$ per column. The counting constant can then only be reached in the limit $\sfb\to\infty$, and this is how we reach it.

\paragraph{From a cover to the pattern list of a block.}
We now put covers into the word. The frame is the third scheme of Theorem~\ref{thm:ID}: a scheme with pattern lists (Definition~\ref{def:Wpp}), in which the pattern list of a strip is a product of lists for consecutive blocks of columns. There the lists of the four kinds of one-position round were the sum lists of Lemma~\ref{lem:LIST}. Here every covering round, the pair rounds included, gets a cover of the product structure of its type, and its option list consists of \emph{all} options of the round. The covers are a parameter of the scheme: the definition and the next two lemmas hold for any covers, and say nothing about how they are obtained.

\begin{definition}[Scheme with covering lists]\label{def:schemeC}
Let there be given, for every type $\sft\in\sfT$, a block size $\sfb_\sft\ge1$, an integer $\tilde Q_\sft\ge2$ and, for every $\beta\in\{1,\dots,\sfb_\sft\}$, a cover $\cC_{\sft,\beta}\subseteq\cB_\sft^{\beta}$ of $\cS_\sft^{\beta}$ with $|\cC_{\sft,\beta}|\le\tilde Q_\sft$. Let $n\ge6$ be such that $N\ge\tilde Q_\sft\lambda^4$ for every $\sft$ and $N\ge231\lambda^4$. The \emph{scheme with covering lists} is the following scheme with pattern lists, with the groups of Definition~\ref{def:groups} and $28$ rounds.
\begin{itemize}[leftmargin=2em]
\item \emph{A covering round $r$ of type $\sft$.} Its option list consists of one option word of Lemma~\ref{lem:real} for the letter of each option of the round, fixed for the whole scheme, the empty word for the pass and for the option $i=k$. In rounds $1$ to $16$ the options are all $2$-subsets of $[k_1]$, in the order ``$\{k_1,k_2\}$ first, then the others in lexicographic order of (smaller element, larger element)'', with the letters of Definition~\ref{def:pairletter}; so $q_r=\binom u2$. In rounds $17$ to $24$ they are all points of $U$, respectively $U'$, in the order ``$k$ first, then increasing'', with the letters of Table~\ref{tab:onerule}; so $q_r=u$. A tuple of options is written as the tuple of their indices in this list; in rounds $21$ to $24$ a tuple $(o_1,\dots,o_\beta)$ of points of $[u]$ stands for the options $i_c\in U'$ with $\hat\imath_c=o_c$.
The strip width is $t_r:=\sfb_\sft\,\ell_{\tilde Q_\sft}$. For a strip of $t=\sfb_\sft w'+\sfb'$ columns, $0\le\sfb'<\sfb_\sft$, the pattern list is
\[
\cP_{r,t}:=\underbrace{\cC_{\sft,\sfb_\sft}\times\dots\times\cC_{\sft,\sfb_\sft}}_{w'\text{ factors}}\times\,\cC_{\sft,\sfb'}\,,
\]
the last factor being present only if $\sfb'>0$; each factor is listed in lexicographic order of the indices, and the product in lexicographic order, the last factor changing fastest. The factor $d\le w'$ occupies the columns $(d-1)\sfb_\sft+1,\dots,d\,\sfb_\sft$ of the strip, a \emph{full block}; the last factor, if $\sfb'>0$, occupies the remaining $\sfb'$ columns, a \emph{short block}.
\item \emph{The exact rounds $2,10$ and $4,12$.} The options are all $2$-subsets of $[22]$, respectively $[18]$, in the same order ($q_r=231$, respectively $153$); $t_r:=\ell_{q_r}$; the pattern list is all of $\{0,\dots,q_r-1\}^t$ in lexicographic order.
\item \emph{The exact rounds $25$ to $28$.} The options are the rows of Tables~\ref{tab:V}, \ref{tab:R41}, \ref{tab:R42}, \ref{tab:R43} in printed order ($q_r=4,4,4,9$); $t_r:=\ell_{q_r}$; the pattern list is all of $\{0,\dots,q_r-1\}^t$ in lexicographic order.
\item \emph{The firing map} is defined by recursion on $r=1,\dots,28$, for each row $y\in\cG_j$ and all columns of $\cG_1\cup\dots\cup\cG_{j-1}$ together. The state of a pair $(x,y)$ before round $r$ is its state after Phase~0, transformed by the letters of its options in rounds $1,\dots,r-1$ with the inert letter inserted $\pre_s=j_s(x)-1$ times before and $\post_s=J_{j,s}-j_s(x)$ times after the letter of round $s$. In a covering round of type $\sft$ and a strip $X$: for each block $x_1<\dots<x_\beta$ of $X$, let $\mathcal M^{(c)}$ be the state of the pair $(x_c,y)$ after its $\zeta_0^{\pre_r}$; the block takes \emph{the first tuple $(o_1,\dots,o_\beta)$ of $\cC_{\sft,\beta}$ such that $o_c$ is valid for $\mathcal M^{(c)}$ for every $c$}. In rounds $2,4,10,12$ the option of the column $x$ is the $2$-set $\mathcal M$ of the pair $(x,y)$, read after its $\zeta_0^{\pre_r}$. In rounds $25$ to $28$ the options are those found by the procedure after Lemma~\ref{lem:END}, with $n_0:=\pre_{25}$, $n_1:=\post_{25}+\pre_{26}$, $n_2:=\post_{26}+\pre_{27}$, $n_3:=\post_{27}+\pre_{28}$ and $n_4:=\post_{28}+\pad_j$. In each case $\Phi_r(X,y)$ is the index, in $\cP_{r,|X|}$, of the pattern formed by the options of the columns of $X$.
\end{itemize}
The \emph{algorithm with covering lists} is that of Definition~\ref{def:algorithm} with Phase~A replaced by the word of this scheme.
\end{definition}

Apart from the covers, and from the option words, which Lemma~\ref{lem:real} provides without naming one, every choice in this definition is fixed by a rule. A strip shorter than $t_r$, the last strip of a group or a whole group smaller than a strip, has fewer full blocks and possibly one short block; a strip of fewer than $\sfb_\sft$ columns is a single short block. A short block of $\sfb'$ columns uses a cover of $\cS_\sft^{\sfb'}$ of its own, which has at most $\tilde Q_\sft$ elements by the choice of the covers; so every factor of every pattern list has at most $\tilde Q_\sft$ elements, which is what Lemma~\ref{lem:COcostpp} asks. The inert counts $\pre_r$ and $\post_r$ are fixed by the groups and the strip widths; they change from round to round, because the widths do, and from pair to pair. In the next lemma, the \emph{fixed sets before round $r$} are the sets $\cF_P$ and $\cF_{P'}$ on which the earlier rounds have made the two colourings equal to $\col$: those of Section~\ref{sec:ID}, as recorded for the pair rounds before Definition~\ref{def:pairletter} and for the one-position rounds in Tables~\ref{tab:SCH3} and~\ref{tab:SCH4}; both are empty before round~$1$.

\begin{lemma}[Joint choice]\label{lem:JOINTC}
Let $r$ be a covering round of type $\sft$, let $x_1<\dots<x_\beta$ be columns of one group, $1\le\beta\le\sfb_\sft$, and $y$ a row of a later group. Suppose that for every pair $(x_c,y)$ the two colourings equal $\col$ on the fixed sets before round $r$, and let $\mathcal M^{(c)}$ be the state of the pair $(x_c,y)$ after its inert letters $\zeta_0^{\pre_r}$, for arbitrary integers $\pre_r\ge0$. Then:
\begin{enumerate}[label=(\alph*)]
\item $(\mathcal M^{(1)},\dots,\mathcal M^{(\beta)})$, transported by the shift in rounds $21$ to $24$, is a joint state of $\cS_\sft^{\beta}$;
\item $\cC_{\sft,\beta}$ contains a tuple $(o_1,\dots,o_\beta)$ with $o_c$ valid for $\mathcal M^{(c)}$ for every $c$;
\item if every pair $(x_c,y)$ takes the letter of $o_c$, then for each of them the two colourings equal $\col$ on the fixed sets after round $r$, whatever inert letters follow.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The inert letters are harmless at the fixed sets (the paragraph before Lemma~\ref{lem:I-II} for rounds $1$ to $16$, Lemma~\ref{lem:PARK}(d) for rounds $17$ to $24$), so the hypothesis of Lemma~\ref{lem:PAIR}, respectively Lemma~\ref{lem:ONE}, holds when $\mathcal M^{(c)}$ is read. By part (a) of that lemma $|\mathcal M^{(c)}|=m$, so $\mathcal M^{(c)}$ is a $4$-subset, in a pair round of covering type, or a $2$-subset, in a one-position round, of the $u$-set of the round: a state of $\cS_\sft$. (b) $\cC_{\sft,\beta}$ is a cover of $\cS_\sft^{\beta}$. (c) For the active cluster this is Lemma~\ref{lem:PAIR}(c), respectively Lemma~\ref{lem:ONE}(c), which holds for \emph{every} valid option. The idle component of the letter is harmless: in rounds $1$ to $16$ its support lies in $\Omega$, which is unfixed in both clusters, and in rounds $17$ to $24$ it is a parking cycle or a component of the inert letter (Lemma~\ref{lem:PARK}(a),(b)). The inert letters that follow are harmless as in (a).
\end{proof}

The columns of a block lie in one strip, so they have the same $\pre_r$ and $\post_r$; the lemma does not need this. Nor does it matter what the idle cluster receives: the idle component of a letter depends on the round and on the option only, and Lemma~\ref{lem:PARK} holds for every letter of the round, so parking is not affected by which valid tuple a block takes.

\begin{lemma}[The sift with covering lists]\label{lem:SIFTC}
In a scheme with covering lists, for every position and every cross pair $x\in\cG_i$, $y\in\cG_j$, $i<j$:
\begin{enumerate}[label=(\alph*)]
\item the firing map is well defined: in every covering round every block finds a tuple;
\item the sequence ``for $r=1,\dots,28$: $\zeta_0^{\pre_r}$, the letter of the option $\varphi_r(x,y)$, $\zeta_0^{\post_r}$; then $\zeta_0^{\pad_j}$'', applied to the state of the pair after Phase~0, ends at $(\col,\col)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The state after Phase~0 is a pair of colourings. We argue by induction on $r\le24$, for all pairs of the row $y$ at once: before round $r$ the two colourings of every pair equal $\col$ on the fixed sets. In a covering round, Lemma~\ref{lem:JOINTC} gives the tuples and the same statement after the round. In rounds $2,4,10,12$ the option $\mathcal M$ is valid, and Lemma~\ref{lem:PAIR}(b),(c) with $m=2$ gives the statement after the round. So every pair has taken a valid option in each of the rounds $1$ to $24$. By Lemma~\ref{lem:siftID}(b), which holds for any choice of valid options, after round $24$ we have $c=\col$ on $Z\cup\bar S$ and $c'=\col$ on $Z\cup S$; and by Lemma~\ref{lem:siftID}(c) the options of rounds $25$ to $28$ chosen by the procedure after Lemma~\ref{lem:END}, with the inert counts $n_0,\dots,n_4$ of Definition~\ref{def:schemeC}, end at $(\col,\col)$.
\end{proof}

The recursion on the round cannot be avoided. The invariant does not depend on which valid option a pair takes, but the state does, so the options of round $r+1$ can only be chosen once those of round $r$ are known. Here is what goes wrong otherwise. Take a pair whose cluster $P$ has the four contents of colour $+x$ at the positions $1,2,3,4$, and let all inert counts be zero. In round $1$, with the targets $24,23$, we have $\mathcal M=\{1,2,3,4\}$. The explicit list of Section~\ref{sec:ID} takes $X=\{1,2\}$, with the active cycle $(1\,24\,2\,23)$; then round $2$, with the targets $22,21$, finds $\mathcal M=\{3,4\}$ and applies $(3\,22\,4\,21)$. A joint list may instead give this column the valid option $X=\{3,4\}$ in round $1$, with the active cycle $(3\,24\,4\,23)$; then the old contents of $24$ and $23$ sit at $4$ and $3$, and round $2$ finds $\mathcal M=\{1,2\}$. If the option of round $2$ had been computed in advance from the first scenario, it would be $\{3,4\}$, and $(3\,22\,4\,21)$ would bring two contents that are not of colour $+x$ to $22$ and $21$. No later round takes a content out of the positions $21,\dots,24$ of $P$: the later active cycles lie in $[20]$, the idle and inert ones in $\Omega$, and parking turns these four positions among themselves. The pair ends unsolved. So the phrase ``first valid tuple'' may select among valid tuples, but it may never be used to predict a state.

\paragraph{Nothing else is lost.}
If every covering round paid exactly $\ln\tau_\sft$ per column, would the total be the counting constant? Yes: the ratios of the $28$ rounds multiply to the number of states of a pair, exactly. For an exact round with $q_r$ options put $\tau_r:=q_r$ and $\nu_r:=1$; for a covering round let $\tau_r$ and $\nu_r$ be those of its type.

\begin{lemma}[The ratios multiply to the number of states]\label{lem:ident}
\[
\prod_{r=1}^{28}\tau_r=\Bigl(\frac{24!}{24^6}\Bigr)^2\,,\qquad\text{that is}\qquad\prod_{r=1}^{28}q_r=\prod_{r=1}^{28}\nu_r\cdot\Bigl(\frac{24!}{24^6}\Bigr)^2\,,
\]
where $q_r$ is the number of all options of round $r$. Consequently
\begin{equation}
2\sum_{\sft\in\sfT}\ln\tau_\sft+2\ln231+2\ln153+\ln576=2L\,,\qquad\text{and}\qquad\sum_{\sft\in\sfT}\ln\tau_\sft+\ln231+\ln153+\ln24=L\,.
\label{eq:ident}
\end{equation}
\end{lemma}

\begin{proof}
One cluster is active in twelve of the rounds $1$ to $24$: eight pair rounds and four one-position rounds. Over these twelve rounds the numbers of options multiply to
\[
\prod_{u\in\{24,22,20,18,16,14,12,10\}}\binom u2\cdot(8\cdot7\cdot6\cdot5)=\frac{24\cdot23\cdots9}{2^8}\cdot\frac{8!}{4!}=\frac{24!}{8!}\cdot\frac{8!}{24}\cdot\frac1{2^8}=\frac{24!}{2^8\cdot24}\,,
\]
and the numbers $\nu_r$ multiply to $6^6\cdot1\cdot1\cdot2^4=2^{10}\cdot3^6$. So the ratios of the twelve rounds multiply to $24!/(2^{18}\cdot3^6\cdot24)=(24!/24^6)/24$, because $24^6=2^{18}\cdot3^6$. The last four rounds have $4\cdot4\cdot4\cdot9=576=24\cdot24$ options, a factor $24$ for each cluster. Over all $28$ rounds the product is $[(24!/24^6)/24]^2\cdot576=(24!/24^6)^2$. In integers the claim reads $[24!/(2^8\cdot24)]^2\cdot576=(2^{10}\cdot3^6)^2\,(24!/24^6)^2$, and both sides equal $(24!/2^8)^2$. Taking logarithms gives the first equation of~\eqref{eq:ident}; the second is its half, with $\frac12\ln576=\ln24$.
\end{proof}

A second route to the same identity is to multiply the numbers of Table~\ref{tab:REG}: the six pair types give $46\cdot\frac{95}3\cdot20\cdot\frac{91}6\cdot11\cdot\frac{15}2=\frac{109\,359\,250}3$, the four one-position types $4\cdot\frac72\cdot3\cdot\frac52=105$, the exact rounds of one cluster $231\cdot153\cdot24$, and the product is $3\,246\,670\,537\,110\,000=10626\cdot4845\cdot1820\cdot495\cdot70=24!/24^6$, the number quoted at the beginning of the discussion of the loss. A third is the remark made there: each $\tau_r$ is the number of states of the active cluster before the round divided by the number after it. In decimals, $\sum_{\sft}\ln\tau_\sft=22.065496954$ and $\ln231+\ln153+\ln24=13.650909462$, with the sum $L=35.716406416$; so $c_\ID=L/4=8.929101604\ldots\le8.929102$. The identity is the one tight place of the whole argument: a ratio counted too small, or a round forgotten, would produce a constant below $c_\ID$, in contradiction with Theorem~\ref{thm:LB}.

\paragraph{One finite inequality for any covers.}
We need the condition $N\ge Q\lambda^4$ for lists whose size $Q$ grows with the block size. Lemma~\ref{lem:threshold} gives the exact threshold for one value of $Q$; the following cruder form is uniform in $Q$.

\begin{lemma}[A threshold in closed form]\label{lem:THR}
Let $s\ge0$ be an integer and $Q$ an integer with $1\le Q\le2^s$. For every integer $N\ge2^{2s+32}$, with $\lambda=\lfloor\log_2N\rfloor$, we have $N\ge Q\lambda^4$. In terms of $n$: $N\ge2^{2s+32}$ exactly when $n\ge2^{2s+33}+2$.
\end{lemma}

\begin{proof}
First, $h^4\le2^h$ for every integer $h\ge16$: $16^4=2^{16}$, and $(h+1)^4/h^4\le(17/16)^4=83521/65536<2$. Now $\lambda\ge2s+32\ge32$. Put $h:=\lceil\lambda/2\rceil\ge16$; then $\lambda\le2h$ and $\lambda^4\le16h^4\le2^{h+4}$. Also $\lambda-s\ge\lambda-(\lambda-32)/2=\lambda/2+16\ge h+4$, since $h\le(\lambda+1)/2$. So $2^{\lambda-s}\ge2^{h+4}\ge\lambda^4$, that is $2^\lambda\ge2^s\lambda^4\ge Q\lambda^4$, and $N\ge2^\lambda$. Finally $\lfloor n/2\rfloor\ge2^{2s+32}+1$ exactly when $n\ge2^{2s+33}+2$.
\end{proof}

\begin{proposition}[The finite inequality for any covers]\label{prop:FRAME}
Let $\sfb_\sft\ge1$ and $\tilde Q_\sft\ge2$, $\sft\in\sfT$, be integers, and let covers $\cC_{\sft,\beta}$ of $\cS_\sft^{\beta}$ with $|\cC_{\sft,\beta}|\le\tilde Q_\sft$ be given for all $\sft\in\sfT$ and $1\le\beta\le\sfb_\sft$. Let $n\ge2^{22}+2$ with $N\ge\tilde Q_\sft\lambda^4$ for every $\sft$ and $N\ge231\lambda^4$, and put $\mathsf B:=\sum_{\sft\in\sfT}\sfb_\sft$. Then the algorithm with covering lists (Definition~\ref{def:schemeC}) is a word legal at $n$ that brings every position of the convention with identical centres into the solved set, and
\begin{equation}
D_\ID(n)\le\sum_{\sft\in\sfT}\frac{N^2}{\sfb_\sft\,\ell_{\tilde Q_\sft}}+\frac{N^2}{\ell_{231}}+\frac{N^2}{\ell_{153}}+\frac{3N^2}{2\ell_4}+\frac{N^2}{2\ell_9}+242384\,\frac{N^2}{\lambda^2}+\bigl(28\lambda^2+17160\,\mathsf B+75076\bigr)N+D_Q\,.
\label{eq:FRAME}
\end{equation}
\end{proposition}

\begin{proof}
Since $n\ge2^{22}+2$ we have $\lambda\ge1$. Now $N<2^{\lambda+1}<231\lambda^4$ for $1\le\lambda\le25$ (the function $(\lambda+1)\ln2-4\ln\lambda-\ln231$ is convex and negative at $\lambda=1$ and at $\lambda=25$, where $67\,108\,864<90\,234\,375$), so the hypothesis $N\ge231\lambda^4$ gives $\lambda\ge26$, $N\ge231\cdot26^4=105\,561\,456$ and $n\ge211\,122\,914$.

\emph{The scheme is a scheme with pattern lists.} Every letter of rounds $1$ to $24$ is a pair of four-cycles with disjoint supports, or the inert letter (Lemma~\ref{lem:PAIR}(c), Lemma~\ref{lem:PARK}(c)), and so is every row of rounds $25$ to $28$; so each has an option word (Lemma~\ref{lem:real}). The widths are at least $1$ (Lemma~\ref{lem:widths}). For every $t\le t_r$ the pattern list is a non-empty finite list of elements of $\{0,\dots,q_r-1\}^t$, a cover of a structure with $\cA\ne\emptyset$ being non-empty. By Lemma~\ref{lem:SIFTC}(a), $\Phi_r(X,\cdot)$ is a function with values in the index set of the list: the pattern formed by the tuples of the blocks is an element of the product.

\emph{Correctness.} As in the proof of Theorem~\ref{thm:ID}: after Phase~0 the corners, middle edges, fixed centres and wings are in their start state. By Lemma~\ref{lem:COpp} the word is legal at $n$ and fixes these, the diagonal and the plus-centre clusters, and every cross pair receives, in pair coordinates, the sequence of Lemma~\ref{lem:SIFTC}(b), applied to its state after Phase~0; so it ends at $(\col,\col)$. Phases B, C, D solve the same-group, diagonal and plus-centre clusters from their current state, with no condition on that state. Every centre cluster with two distinct indices belongs to a cross pair or is a same-group cluster. So the final position has the start colouring.

\emph{Cost.} Phases 0, B, C, D cost at most $2144\,N^2/\lambda^2+6433\,N+D_Q$, as in the proof of Theorem~\ref{thm:MK}. Each of the two covering rounds of type $\sft$ satisfies the hypotheses of Lemma~\ref{lem:COcostpp} with $\sfb:=\sfb_\sft$, $Q:=\tilde Q_\sft$, $w=\ell_{\tilde Q_\sft}$ and the factors $\cC_{\sft,\sfb_\sft}$, $\cC_{\sft,\sfb'}$, each of at most $\tilde Q_\sft$ elements; so it costs at most $N^2/(2\sfb_\sft\ell_{\tilde Q_\sft})+8580\,N^2/\lambda^2+(\lambda^2+8580\,\sfb_\sft)N$. Each of the eight exact rounds, with $q_r=231,231,153,153,4,4,4,9$, costs at most $N^2/(2\ell_{q_r})+8580\,N^2/\lambda^2+(\lambda^2+8580)N$ (Lemma~\ref{lem:COcost}, as $N\ge231\lambda^4\ge q_r\lambda^4$); their leading terms add up to $N^2/\ell_{231}+N^2/\ell_{153}+3N^2/(2\ell_4)+N^2/(2\ell_9)$. The pads cost at most $3N$. The coefficient of $N^2/\lambda^2$ is $28\cdot8580+2144=242384$; that of $\lambda^2N$ is $28$; that of $N$ is $8580\cdot2\mathsf B+8580\cdot8+3+6433=17160\,\mathsf B+75076$.
\end{proof}

The proposition takes the covers as a hypothesis, and its conclusion does not mention them. As a check, it contains the explicit forms of Theorem~\ref{thm:ID}. With $\sfb_\sft=1$ and the explicit lists, the three-part lists of sizes $84,57,35,26,18,12$ and the lists of sizes $7,6,5,4$, each of which is a cover of its type, we get $\mathsf B=10$, $17160\cdot10+75076=246676$, and~\eqref{eq:FRAME} is~\eqref{eq:ID2} term by term, the term $N^2/\ell_4$ of the type $\mathsf o_5$ joining $3N^2/(2\ell_4)$. With $\sfb_\sft=1$ for the pair types and the sum lists of Lemma~\ref{lem:LIST} for the others, $(\sfb_\sft,\tilde Q_\sft)=(10,8^9),(6,7^5),(6,6^5),(4,5^3)$, we get $\mathsf B=6+26=32$, $17160\cdot32+75076=624196$, and~\eqref{eq:FRAME} is~\eqref{eq:ID3}. (In those schemes the option list of a covering round holds only the options that occur in its cover; option words that are never used cost nothing in Lemma~\ref{lem:COcostpp}.) In the other direction, by Lemma~\ref{lem:LOW}(a) any covers have $\tilde Q_\sft\ge\tau_\sft^{\sfb_\sft}$, and $\ell_Q<\ln N/\ln Q$; so with~\eqref{eq:ident} the right-hand side of~\eqref{eq:FRAME} exceeds $L\,N^2/\ln N$, and hence the counting bound~\eqref{eq:LBID}, at every $n$ of its range, whatever the covers.

\paragraph{The constant of a round, and the theorem.}
It remains to read the constant off~\eqref{eq:FRAME} and to choose the block sizes. A round with block size $\sfb$ and list bound $Q$ has the leading term $N^2/(2\sfb\,\ell_Q)$, and $\ell_Q$ is about $\ln N/\ln Q$. So the round contributes $\ln Q/(8\sfb)$ to the constant. The next lemma says this with an explicit rate.

\begin{lemma}[The constant of a round]\label{lem:RATE}
Let $\sfb\ge1$ and $Q\ge2$ be integers, and let $n\ge9$ be such that $N\ge Q\lambda^4$ and $\ln n>\ln3+4\ln\log_2n+\ln Q$. Then $\lambda\ge2$ and
\[
\frac{N^2\ln Q}{2\sfb\ln N}\ <\ \frac{N^2}{2\sfb\,\ell_Q}\ <\ \frac{\ln Q}{8\sfb}\cdot\frac{n^2}{\ln n-\ln3-4\ln\log_2n-\ln Q}\,.
\]
Consequently, for fixed $\sfb$ and $Q$,
\[
\limsup_{n\to\infty}\frac{N^2}{2\sfb\,\ell_Q}\cdot\frac{\ln n}{n^2}\ \le\ \frac{\ln Q}{8\sfb}\,.
\]
\end{lemma}

\begin{proof}
\emph{$\lambda\ge2$.} The hypothesis $\ln n>\ln3+4\ln\log_2n+\ln Q$ with $Q\ge2$ gives $n>6\,(\log_2n)^4$, hence $n>2^{19}$ and $\lambda\ge17$. Indeed, with $t:=\log_2n$, the function $t\ln2-4\ln t-\ln6$ is convex and negative at $t=1$ and at $t=19$, where $2^{19}=524288<6\cdot19^4=781926$; so $n\le2^{19}$ gives $n<6\,(\log_2n)^4$. Then $n\ge2^{19}+1$, so $N\ge2^{18}-1\ge2^{17}$ and $\lambda\ge17$. (In particular, for $n\ge2$ the hypothesis $n\ge9$ is implied by the inequality $\ln n>\ln3+4\ln\log_2n+\ln Q$; it is kept for convenience.)
\emph{Upper bound.} By Lemma~\ref{lem:widths}, $\ell_Q>(\ln N-4\ln\lambda-\ln Q)/\ln Q$. Since $n\ge9$ we have $N\ge n/3$, and $\lambda\le\log_2n$; so $\ell_Q>(\ln n-\ln3-4\ln\log_2n-\ln Q)/\ln Q>0$. With $N^2\le n^2/4$ this is the right-hand inequality. \emph{Lower bound.} By definition $Q^{\ell_Q}\lambda^4\le N$, and $\lambda\ge2$, so $Q^{\ell_Q}<N$ and $\ell_Q<\ln N/\ln Q$. \emph{The limit.} The quotient $\ln n/(\ln n-\ln3-4\ln\log_2n-\ln Q)$ tends to $1$, and for fixed $Q$ the two conditions on $n$ hold for all large $n$ (Lemma~\ref{lem:THR}).
\end{proof}

For a covering round of type $\sft$ with the list bound $Q=Q_\sft(\sfb)$ of Corollary~\ref{cor:COVERb}, (Q1) gives
\[
\frac{\ln\tau_\sft}8\ <\ \frac{\ln Q_\sft(\sfb)}{8\sfb}\ \le\ \frac{\ln\tau_\sft}8+\frac{\ln(2+\sfb\ln\delta_\sft)}{8\sfb}\,.
\]
The constant of the round is $(\ln\tau_\sft)/8$ up to an excess that tends to zero as $\sfb\to\infty$. For an exact round it is $(\ln q_r)/8=(\ln\tau_r)/8$. Adding the $28$ rounds gives the following number.

\begin{lemma}[The constant for block size $\sfb$]\label{lem:KB}
For an integer $\sfb\ge1$ put, with $Q_\sft(\sfb)$ of~\eqref{eq:Qtb},
\begin{equation}
K(\sfb):=\frac18\Bigl[2\ln231+2\ln153+\ln576+\frac2\sfb\sum_{\sft\in\sfT}\ln Q_\sft(\sfb)\Bigr]\,,\qquad\eta(\sfb):=\frac5{2\sfb}\,\ln(2+5.5\,\sfb)\,.
\label{eq:Kb}
\end{equation}
Then
\[
c_\ID\ <\ K(\sfb)\ \le\ c_\ID+\frac1{4\sfb}\sum_{\sft\in\sfT}\ln(2+\sfb\ln\delta_\sft)\ \le\ c_\ID+\eta(\sfb)\,,
\]
and $\eta(\sfb)\le\frac5{2\sfb}\ln(7.5\,\sfb)$, which tends to $0$ as $\sfb\to\infty$. In particular $\inf_{\sfb\ge1}K(\sfb)=c_\ID$.
\end{lemma}

\begin{proof}
By the first equation of~\eqref{eq:ident} and $c_\ID=L/4$, we have $K(\sfb)-c_\ID=\frac1{4\sfb}\sum_{\sft\in\sfT}\bigl[\ln Q_\sft(\sfb)-\sfb\ln\tau_\sft\bigr]$. By (Q1) each bracket is positive and at most $\ln(2+\sfb\ln\delta_\sft)$. There are ten types, and $\ln\delta_\sft\le5.5$ by~\eqref{eq:REGbounds}; this gives $\eta(\sfb)$. Finally $2+5.5\,\sfb\le7.5\,\sfb$ for $\sfb\ge1$.
\end{proof}

We can now state the result. Each part that depends on the lists says ``there exist covers such that'': the covers are those of Corollary~\ref{cor:COVERb}, and they are not exhibited here. The same theorem holds with the covers named, as the outputs of a greedy procedure (Theorem~\ref{thm:IDnamed}).

\begin{theorem}[The limit for identical centres; non-constructive]\label{thm:IDLIM}
Positions are those of the convention with identical centres and moves are slice quarter turns. As before $N=\lfloor n/2\rfloor-1$, $\lambda=\lfloor\log_2N\rfloor$, $L=\ln(24!/24^6)$ and $c_\ID=L/4$; the numbers $Q_\sft(\sfb)$ are those of~\eqref{eq:Qtb} and $K(\sfb)$ is that of~\eqref{eq:Kb}.
\begin{enumerate}[label=(\roman*)]
\item \emph{A finite inequality for every block size.} For every integer $\sfb\ge1$ there exist covers $\cC_{\sft,\beta}\subseteq\cB_\sft^{\beta}$ of $\cS_\sft^{\beta}$ with $|\cC_{\sft,\beta}|\le Q_\sft(\sfb)$, for all $\sft\in\sfT$ and $1\le\beta\le\sfb$, such that for every $n\ge2^{14\sfb+39}+2$, and more generally for every $n\ge2^{22}+2$ with $N\ge Q_\sft(\sfb)\,\lambda^4$ for every $\sft\in\sfT$ and $N\ge231\lambda^4$, the algorithm with covering lists (Definition~\ref{def:schemeC}) with these covers, $\sfb_\sft:=\sfb$ and $\tilde Q_\sft:=Q_\sft(\sfb)$ is a word legal at $n$ that brings every position into the solved set, and
\begin{equation}
\begin{aligned}
D_\ID(n)\le{}&\frac1\sfb\sum_{\sft\in\sfT}\frac{N^2}{\ell_{Q_\sft(\sfb)}}+\frac{N^2}{\ell_{231}}+\frac{N^2}{\ell_{153}}+\frac{3N^2}{2\ell_4}+\frac{N^2}{2\ell_9}\\
&+242384\,\frac{N^2}{\lambda^2}+\bigl(28\lambda^2+171600\,\sfb+75076\bigr)N+D_Q\,.
\end{aligned}
\label{eq:IDLIMi}
\end{equation}
The covers depend on $\sfb$ only: one family serves every such $n$. The constant of this bound is at most $K(\sfb)$, that is
\begin{equation}
\limsup_{n\to\infty}\frac{D_\ID(n)\,\ln n}{n^2}\ \le\ K(\sfb)\,,\qquad\text{and}\qquad c_\ID<K(\sfb)\le c_\ID+\frac5{2\sfb}\,\ln(2+5.5\,\sfb)\,.
\label{eq:IDLIMK}
\end{equation}
In decimals, rounded upwards,
\[
K(8)\le9.932197\,,\qquad K(64)\le9.134137\,,\qquad K(1024)\le8.948672\,.
\]
\item \emph{The upper limit.}
\begin{equation}
K_\ID=\limsup_{n\to\infty}\frac{D_\ID(n)\,\ln n}{n^2}\ \le\ \inf_{\sfb\ge1}K(\sfb)=c_\ID\,.
\label{eq:IDLIMsup}
\end{equation}
Moreover there is one inequality for all large $n$. Let $n\ge2^{51}+2$, so that $N\ge2^{50}$ and $\lambda\ge50$, and for $\sft\in\sfT$ put
\[
\sfb_\sft(n):=\max\{\sfb\ge1:\ Q_\sft(\sfb)\,\lambda^4\le N\}\,.
\]
Then $1\le\sfb_\sft(n)\le\lambda-1$. There exist covers $\cC_{\sft,\beta}\subseteq\cB_\sft^{\beta}$ of $\cS_\sft^{\beta}$, one for every type $\sft\in\sfT$ and every block size $\beta\ge1$, each of size at most $Q_\sft(\beta)$, such that for every $n\ge2^{51}+2$ the algorithm with covering lists with the covers $\cC_{\sft,\beta}$, $\beta\le\sfb_\sft(n)$, with $\sfb_\sft:=\sfb_\sft(n)$ and $\tilde Q_\sft:=Q_\sft(\sfb_\sft(n))$, is a word legal at $n$ that brings every position into the solved set, and the following hold. One family of covers serves every $n$, because $Q_\sft(\beta)\le Q_\sft(\sfb_\sft(n))$ for $\beta\le\sfb_\sft(n)$, by (Q2). Put $\Delta(N):=4\ln\lambda+\ln(2+5.5\,\lambda)+\ln231$ and $\hat\Delta(n):=\ln3+4\ln\log_2n+\ln(2+5.5\log_2n)+\ln231$; then $\ln N-\Delta(N)>0$, $\ln n-\hat\Delta(n)>0$, and
\begin{align}
D_\ID(n)&\le\sum_{\sft\in\sfT}\frac{N^2}{\sfb_\sft(n)}+\frac{N^2}{\ell_{231}}+\frac{N^2}{\ell_{153}}+\frac{3N^2}{2\ell_4}+\frac{N^2}{2\ell_9}\notag\\
&\qquad+242384\,\frac{N^2}{\lambda^2}+\bigl(28\lambda^2+171600\,\lambda+75076\bigr)N+D_Q\,,\label{eq:U1}\\
D_\ID(n)&\le\frac{L\,N^2}{\ln N-\Delta(N)}+242384\,\frac{N^2}{\lambda^2}+\bigl(28\lambda^2+171600\,\lambda+75076\bigr)N+D_Q\,,\label{eq:U2}\\
\frac{D_\ID(n)\,\ln n}{n^2}&\le c_\ID\Bigl[1+\frac{\hat\Delta(n)}{\ln n-\hat\Delta(n)}\Bigr]+\frac{60596\,\ln n}{(\log_2n-3)^2}\notag\\
&\qquad+\bigl(14\log_2^2n+85800\log_2n+37538\bigr)\frac{\ln n}n+\frac{D_Q\ln n}{n^2}\,.\label{eq:U3}
\end{align}
Hence $D_\ID(n)\le c_\ID\,\dfrac{n^2}{\ln n}\,\Bigl(1+O\Bigl(\dfrac{\ln\ln n}{\ln n}\Bigr)\Bigr)$.
\item \emph{The limit.} With the counting lower bound~\eqref{eq:LBID} of Theorem~\ref{thm:LB},
\begin{equation}
\lim_{n\to\infty}\frac{D_\ID(n)\,\ln n}{n^2}\quad\text{exists and equals}\quad c_\ID=\frac14\ln\frac{24!}{24^6}=8.929101604\ldots
\label{eq:IDLIMlim}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of part {\rm(i)}]
Fix $\sfb$. By Corollary~\ref{cor:COVERb} there exist covers $\cC_{\sft,\beta}$ of $\cS_\sft^{\beta}$ with $|\cC_{\sft,\beta}|\le Q_\sft(\beta)\le Q_\sft(\sfb)$ for all $\sft\in\sfT$ and $1\le\beta\le\sfb$, by (Q2); and $Q_\sft(\sfb)\ge2$ by (Q3). We fix such covers once and for all; the corollary does not involve $n$, so they do not depend on $n$. Now let $n$ be as in the statement. Proposition~\ref{prop:FRAME} with these covers, $\sfb_\sft:=\sfb$, $\tilde Q_\sft:=Q_\sft(\sfb)$ and $\mathsf B=10\,\sfb$ gives the statement about the word and, since $17160\cdot10\,\sfb=171600\,\sfb$, the inequality~\eqref{eq:IDLIMi}, for every $n\ge2^{22}+2$ with $N\ge Q_\sft(\sfb)\lambda^4$ for every $\sft$ and $N\ge231\lambda^4$. \emph{The threshold.} By (Q3), $Q_\sft(\sfb)\le2^{7\sfb+3}$, and $231\le2^8\le2^{7\sfb+3}$. By Lemma~\ref{lem:THR} with $s:=7\sfb+3$, $N\ge2^{14\sfb+38}$ implies these conditions, and $N\ge2^{14\sfb+38}$ exactly when $n\ge2^{14\sfb+39}+2$; such an $n$ is at least $2^{22}+2$.

\emph{The constant.} Fix $\sfb$, multiply~\eqref{eq:IDLIMi} by $\ln n/n^2$ and let $n\to\infty$. For the leading terms we use Lemma~\ref{lem:RATE}, each $Q$ being fixed. The term $\frac1\sfb N^2/\ell_{Q_\sft(\sfb)}=2\cdot N^2/(2\sfb\,\ell_{Q_\sft(\sfb)})$ has upper limit at most $2\ln Q_\sft(\sfb)/(8\sfb)$; the terms $N^2/\ell_{231}$ and $N^2/\ell_{153}$ have upper limits at most $2\ln231/8$ and $2\ln153/8$; and $3N^2/(2\ell_4)+N^2/(2\ell_9)$ has upper limit at most $(3\ln4+\ln9)/8=\ln576/8$. The sum of these bounds is $K(\sfb)$. For the other terms, $N\le n/2$ and $\lambda>\log_2N-1\ge\log_2n-\log_23-1>\log_2n-3$ give
\begin{align*}
242384\,\frac{N^2}{\lambda^2}\cdot\frac{\ln n}{n^2}&\le\frac{60596\,\ln n}{(\log_2n-3)^2}\to0\,,\\
\bigl(28\lambda^2+171600\,\sfb+75076\bigr)N\,\frac{\ln n}{n^2}&\le\bigl(14\log_2^2n+85800\,\sfb+37538\bigr)\frac{\ln n}n\to0\,,
\end{align*}
and $D_Q$ takes two values only, one for each parity of $n$, so $D_Q\ln n/n^2\to0$. The upper limit of a finite sum is at most the sum of the upper limits. This is the first statement of~\eqref{eq:IDLIMK}; the second is Lemma~\ref{lem:KB}.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:IDLIMsup}]
The upper limit $K_\ID$ is one number; it is finite, by~\eqref{eq:IDLIMK} with $\sfb=1$. By~\eqref{eq:IDLIMK} it is at most $K(\sfb)$ for every $\sfb\ge1$, hence at most $\inf_\sfb K(\sfb)$, which is $c_\ID$ by Lemma~\ref{lem:KB}.
\end{proof}

As for the Square~\cite{Sq}, each $K(\sfb)$ enters only through an upper limit, which does not see the threshold $2^{14\sfb+39}+2$; no constant that is valid only beyond its own threshold is passed to the limit in any other way. The uniform inequalities give a second proof of~\eqref{eq:IDLIMsup}, with a rate: now the block size grows with $n$.

\begin{proof}[Proof of the uniform inequalities of part {\rm(ii)}]
\emph{The covers.} By Corollary~\ref{cor:COVERb} there exist covers $\cC_{\sft,\beta}$ of $\cS_\sft^{\beta}$ with $|\cC_{\sft,\beta}|\le Q_\sft(\beta)$, for every $\sft\in\sfT$ and every integer $\beta\ge1$. We fix one such family once and for all; the corollary does not involve $n$, so the family does not depend on $n$. Now let $n\ge2^{51}+2$.

\emph{(a) $\sfb_\sft(n)$ exists and is at most $\lambda-1$.} By (Q1), $Q_\sft(1)\le46\,(1+5.5)+1=300\le2^9$, and $231\le2^9$. By Lemma~\ref{lem:THR} with $s=9$, for which $2s+32=50$, we have $N\ge2^9\lambda^4\ge Q_\sft(1)\lambda^4$ and $N\ge231\lambda^4$. So $\sfb=1$ belongs to the set that defines $\sfb_\sft(n)$. Since $Q_\sft$ is non-decreasing, by (Q2), the set is an initial segment of the positive integers. It is bounded: for $\sfb\ge\lambda$, by (Q1) and $\lambda\ge4$,
\[
Q_\sft(\sfb)>\tau_\sft^{\sfb}\ge\bigl(\tfrac52\bigr)^{\lambda}=2^\lambda\bigl(\tfrac54\bigr)^{\lambda}\ge2^\lambda\cdot\tfrac{625}{256}>2^{\lambda+1}>N\,,
\]
so $Q_\sft(\sfb)\lambda^4>N$. Hence $1\le\sfb_\sft(n)\le\lambda-1$, and $Q_\sft(\sfb_\sft(n)+1)\,\lambda^4>N$.

\emph{(b) The covers and~\eqref{eq:U1}.} Write $\sfb_\sft$ for $\sfb_\sft(n)$ and $\tilde Q_\sft:=Q_\sft(\sfb_\sft)$. For $1\le\beta\le\sfb_\sft$ the cover $\cC_{\sft,\beta}$ of the fixed family has at most $Q_\sft(\beta)\le\tilde Q_\sft$ elements, by (Q2); $\tilde Q_\sft\ge2$ by (Q3); $N\ge\tilde Q_\sft\lambda^4$ by the definition of $\sfb_\sft(n)$; and $n\ge2^{22}+2$. So Proposition~\ref{prop:FRAME} applies. In~\eqref{eq:FRAME}, $\ell_{\tilde Q_\sft}\ge1$ (Lemma~\ref{lem:widths}) gives $N^2/(\sfb_\sft\,\ell_{\tilde Q_\sft})\le N^2/\sfb_\sft$, and $\mathsf B\le10\,(\lambda-1)$ gives $17160\,\mathsf B\le171600\,\lambda$. This is~\eqref{eq:U1}.

\emph{(c) $\ln N-\Delta(N)\ge\ln n-\hat\Delta(n)>0$.} Since $n\ge9$, $N\ge(n-3)/2\ge n/3$; so $N\ge3$, $\lambda\ge1$ and $\ln N\ge\ln n-\ln3$. Also $N<n$, so $\lambda\le\log_2N<\log_2n$. The function $x\mapsto4\ln x+\ln(2+5.5\,x)$ is increasing on $x>0$, so $\Delta(N)\le\hat\Delta(n)-\ln3$, and $\ln N-\Delta(N)\ge\ln n-\hat\Delta(n)$. With $t:=\log_2n>51$ we have $\ln n=t\ln2$, so $\ln n-\hat\Delta(n)=F(t)$, where
\[
F(t):=t\ln2-\ln3-4\ln t-\ln(2+5.5\,t)-\ln231\,.
\]
The one numerical check is $F(51)>0$, that is $2^{51}>3\cdot231\cdot51^4\cdot(2+5.5\cdot51)=693\cdot51^4\cdot282.5$, an inequality between integers once both sides are doubled. It holds because $51^4=6\,765\,201<2^{23}$, $282.5<2^9$ and $693<2^{10}$, so that the right side is less than $2^{42}$. And $F$ is increasing on $[51,\infty)$: since $5.5/(2+5.5\,t)<1/t$, there $F'(t)=\ln2-\frac4t-\frac{5.5}{2+5.5\,t}>\ln2-\frac5t>\frac12-\frac1{10}>0$, because $\ln2>\frac12$ (as $e<4$) and $\frac5t\le\frac5{51}<\frac1{10}$. So $F(t)\ge F(51)>0$, and $\ln N-\Delta(N)\ge\ln n-\hat\Delta(n)>0$.

\emph{(d) The inequality~\eqref{eq:U2}.} For a covering type, by (a), (Q1) and $\sfb_\sft+1\le\lambda$,
\[
N<Q_\sft(\sfb_\sft+1)\,\lambda^4\le\tau_\sft^{\sfb_\sft+1}\bigl(2+5.5\,(\sfb_\sft+1)\bigr)\lambda^4\le\tau_\sft^{\sfb_\sft+1}\,(2+5.5\,\lambda)\,\lambda^4\,.
\]
Taking logarithms, $(\sfb_\sft+1)\ln\tau_\sft>\ln N-4\ln\lambda-\ln(2+5.5\,\lambda)$, so
\[
\sfb_\sft\ln\tau_\sft>\ln N-4\ln\lambda-\ln(2+5.5\,\lambda)-\ln\tau_\sft\ge\ln N-\Delta(N)>0\,,
\]
because $\ln\tau_\sft\le\ln46<\ln231$. Hence $N^2/\sfb_\sft(n)<N^2\ln\tau_\sft/(\ln N-\Delta(N))$. For the exact rounds, $q\in\{231,153,4,9\}$, Lemma~\ref{lem:widths} gives $\ell_q>(\ln N-4\ln\lambda-\ln q)/\ln q\ge(\ln N-\Delta(N))/\ln q$, so $N^2/\ell_q<N^2\ln q/(\ln N-\Delta(N))$, and
\[
\frac{N^2}{\ell_{231}}+\frac{N^2}{\ell_{153}}+\frac{3N^2}{2\ell_4}+\frac{N^2}{2\ell_9}<\frac{N^2\,\bigl[\ln231+\ln153+\frac12(3\ln4+\ln9)\bigr]}{\ln N-\Delta(N)}\,,\qquad\tfrac12(3\ln4+\ln9)=\ln24\,.
\]
By the second equation of~\eqref{eq:ident}, $\sum_{\sft\in\sfT}\ln\tau_\sft+\ln231+\ln153+\ln24=L$. So the leading terms of~\eqref{eq:U1} add up to less than $L\,N^2/(\ln N-\Delta(N))$.

\emph{(e) The inequality~\eqref{eq:U3}.} By (c), $\ln N-\Delta(N)\ge\ln n-\hat\Delta(n)>0$. Hence $L\,N^2/(\ln N-\Delta(N))\le\frac L4\,n^2/(\ln n-\hat\Delta(n))$, and $\frac1{\ln n-\hat\Delta}=\frac1{\ln n}\bigl(1+\frac{\hat\Delta}{\ln n-\hat\Delta}\bigr)$. As in the proof of part (i), $\lambda>\log_2n-3>0$ gives $242384\,N^2/\lambda^2\le60596\,n^2/(\log_2n-3)^2$, and $(28\lambda^2+171600\,\lambda+75076)N\le(14\log_2^2n+85800\log_2n+37538)\,n$. Multiplying~\eqref{eq:U2} by $\ln n/n^2$ gives~\eqref{eq:U3}. Finally $\hat\Delta(n)=O(\ln\ln n)$, so the bracket is $1+O(\ln\ln n/\ln n)$, and the other terms are $O(1/\ln n)$.
\end{proof}

\begin{proof}[Proof of part {\rm(iii)}]
\emph{Lower side.} By~\eqref{eq:LBID}, for every $n\ge4$,
\[
\frac{D_\ID(n)\,\ln n}{n^2}\ \ge\ \frac{N^2}{n^2}\cdot L\cdot\frac{\ln n}{\ln(6n)}-\Bigl(\frac{\ln24}{\ln(6n)}+1\Bigr)\frac{\ln n}{n^2}\,.
\]
Since $N\ge(n-3)/2$, we have $N^2/n^2\to\frac14$; also $\ln n/\ln(6n)\to1$ and $\ln n/n^2\to0$. So the lower limit is at least $L/4=c_\ID$. \emph{Upper side.} By~\eqref{eq:IDLIMsup}, or by~\eqref{eq:U3}, the upper limit is at most $c_\ID$.
\end{proof}

The two proofs of~\eqref{eq:IDLIMsup} start from the same Proposition~\ref{prop:FRAME} and are otherwise independent: the first needs only Lemma~\ref{lem:RATE}, the second needs the monotonicity (Q2) and the one numerical check $F(51)>0$ of step (c). In the uniform inequalities the block size of the two rounds of type $\sft$ is $\sfb_\sft(n)$, which lies between $(\ln N-\Delta(N))/\ln\tau_\sft$ and $\lambda-1$, and the bound uses only $\ell\ge1$, in effect one block per strip. The finite forms stay above the counting bound, as they must: \eqref{eq:IDLIMi} and~\eqref{eq:U1} are instances of~\eqref{eq:FRAME}, for which this was said after Proposition~\ref{prop:FRAME}, and in~\eqref{eq:U2} we have $L\,N^2/(\ln N-\Delta(N))>L\,N^2/\ln N$ because $\Delta(N)>0$.

\begin{remark}[What is and what is not constructive]\label{rem:nonconstructive}
The lists of Theorem~\ref{thm:IDLIM} are shown to exist by the covering lemma (Lemma~\ref{lem:COVER}), which is a counting argument. They are not exhibited. A deterministic witness exists: the greedy list of the proof of Lemma~\ref{lem:COVER}, for a fixed order of the options, say the lexicographic order of the tuples. It is far too large to print: a list for the type $\sft$ and blocks of $\sfb$ columns has about $\sfb\,\tau_\sft^{\sfb}\ln\delta_\sft$ tuples, which for $\mathsf p_{24}$ and $\sfb=8$ is about $2^{49.7}$. The proofs use two facts about a list and no others: it is a cover, and it has at most $Q_\sft(\sfb)$ elements.

Everything else in the algorithm with covering lists is explicit. The schedule of the $28$ rounds and the letters of rounds $25$ to $28$ are printed in tables. The letters of rounds $1$ to $24$, the ten structures with their parameters (Table~\ref{tab:REG}), the numbers $Q_\sft(\sfb)$, $K(\sfb)$, $\eta(\sfb)$, the thresholds, $\Delta(N)$, $\hat\Delta(n)$, the block sizes $\sfb$ and $\sfb_\sft(n)$, the groups, strips and blocks are given by short rules or closed formulas. The pattern lists and the firing map are given by rules once the covers are given: products in lexicographic order, and ``the first valid tuple of the cover of the block''. The option word of a letter is, as everywhere in this paper, provided by Lemma~\ref{lem:real} with a bound for its length. So the algorithm is explicit relative to the covers.

In consequence, Theorem~\ref{thm:IDLIM} determines the leading constant, but it does not give an explicit algorithm at that rate. The explicit algorithms of this section are those of Theorems~\ref{thm:ID}, \ref{thm:ID4} and~\ref{thm:ID5}; the best of them reaches $10.061553$. The theorem also says nothing useful about $D_\ID(n)$ at a physical size: at every physical size the overhead exceeds the leading term. For $N=2^{50}$ the term $242384\,N^2/\lambda^2$ alone is about $97\,N^2$, against $L\,N^2/\ln N\approx1.03\,N^2$.
\end{remark}

The lists of Theorem~\ref{thm:IDLIM} are defined as the outputs of a greedy procedure, a variant of the one named in Remark~\ref{rem:nonconstructive}, so that they are computable, but still neither printed nor given by a rule; see Theorem~\ref{thm:IDnamed} and Remark~\ref{rem:computable}. A fourth explicit scheme, with the same printed lists counted exactly and two new lists for short blocks, reaches $10.112323$; see Theorem~\ref{thm:ID4}.

\subsection{Named lists, a fourth explicit scheme, and other sets of moves}
\label{sec:named}

This subsection has three parts. The first names the lists of Theorem~\ref{thm:IDLIM}: they are the outputs of a greedy procedure that uses integers only (Lemma~\ref{lem:GREEDY}, Theorem~\ref{thm:IDnamed}, Remark~\ref{rem:computable}). The second counts two of the printed lists of Theorem~\ref{thm:ID} exactly and so lowers the explicit constant from $10.126701$ to $10.112323$ (Lemmas~\ref{lem:SIZE6}, \ref{lem:SIZE8}, \ref{lem:SHORT} and Theorem~\ref{thm:ID4}). The third carries the limits for the cube to other sets of moves (Corollary~\ref{cor:metrics}, Remark~\ref{rem:metrics}). No earlier statement is used in a stronger form than it was proved, and no proof of this subsection uses a computation other than the arithmetic that is printed.

\paragraph{The lists of Theorem~\ref{thm:IDLIM}, named.}
The proof of the covering lemma (Lemma~\ref{lem:COVER}) is not a random choice and not a count of bad lists: it follows one deterministic sequence of greedy steps, for any order of the options. It stops after $T=\lceil\tau\ln\delta\rceil$ steps and then gives each remaining state an option of its own. The number $T$ is the ceiling of a real logarithm. The following variant needs integers only: it goes on until no state is left.

Let $\cS=(\cA,\cB,V)$ be a finite incidence structure in which every state has at least one valid option, and let $\prec$ be a total order of $\cB$. Put $\cA_0:=\cA$. For $t=1,2,\dots$, as long as $\cA_{t-1}\ne\emptyset$: for $o\in\cB$ let $\deg_t(o)$ be the number of states $a\in\cA_{t-1}$ in which $o$ is valid; let $o_t$ be the first option in the order $\prec$ at which $\deg_t$ takes its maximum; and let $\cA_t$ be $\cA_{t-1}$ without the states in which $o_t$ is valid. Let $s$ be the first index with $\cA_s=\emptyset$. We call this procedure \emph{pure greedy}, and we write
\[
\mathrm{Gr}(\cS,\prec):=\{o_1,\dots,o_s\}
\]
for the set of the options that it returns.

\begin{lemma}[Pure greedy]\label{lem:GREEDY}
Let $\cS=(\cA,\cB,V)$ be $(\nu,\delta)$-regular with $\cA\ne\emptyset$, and put $\tau:=|\cB|/\nu$. For every total order $\prec$ of $\cB$:
\begin{enumerate}[label=(\alph*)]
\item pure greedy stops, and $s\le|\cA|$;
\item the options $o_1,\dots,o_s$ are distinct, and $\mathrm{Gr}(\cS,\prec)$ is a cover of $\cS$;
\item $|\mathrm{Gr}(\cS,\prec)|=s\le\lceil\tau\ln\delta\rceil+\lfloor\tau\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\cA_{t-1}\ne\emptyset$. A state $a\in\cA_{t-1}$ has a valid option, because $\nu\ge1$; so the maximum of $\deg_t$ is at least $1$, and $|\cA_t|\le|\cA_{t-1}|-1$. Hence $\cA_t=\emptyset$ for some $t\le|\cA|$. (b) Every state left the sets at some step $t\le s$, and then $o_t$ is valid in it; so the set is a cover. After step $t$ no state of $\cA_t$ has $o_t$ valid, and the later sets are subsets of $\cA_t$; so $\deg_{t'}(o_t)=0$ for every $t'>t$, while the maximum of $\deg_{t'}$ is at least $1$ by (a). Hence $o_{t'}\ne o_t$. (c) Put $T:=\lceil\tau\ln\delta\rceil$. If $s\le T$ there is nothing to prove. Let $s>T$. Then $\cA_{t-1}\ne\emptyset$ for every $t\le T$, and the first $T$ steps of pure greedy are the steps of Step~2 of the proof of Lemma~\ref{lem:COVER}, taken with the order $\prec$. Steps~1, 3 and~4 of that proof give $|\cA_T|\le\lfloor\tau\rfloor$. By (a) every step after the $T$-th removes at least one state, so $s-T\le|\cA_T|\le\lfloor\tau\rfloor$.
\end{proof}

The hypotheses are those of Lemma~\ref{lem:COVER}: the regularity (R1), (R2) and $\cA\ne\emptyset$. They enter only through Steps~1, 3 and~4 of its proof and through $\nu\ge1$. The list of that proof and the list of pure greedy agree in their first $\min(s,T)$ entries. The bound in (c) is the bound of Lemma~\ref{lem:COVER}, but for a different set: Lemma~\ref{lem:COVER} is proved for the procedure with $T$ steps and one option for each state that is left, and Lemma~\ref{lem:GREEDY} for pure greedy. We name pure greedy because its definition contains no real number. In particular the lemma applies to $\cS_\sft^{\beta}$ for each of the ten types and every $\beta\ge1$ (Lemmas~\ref{lem:REG} and~\ref{lem:PROD}).

A procedure defines one set only when the order is fixed, since with ties broken differently two runs give different sets. We fix it on the options of a type, not on the indices of a round. For a one-position type $\cS_{\rm one}(u)$ the options are the points of $[u]$, in increasing order $1<2<\dots<u$. For a pair type $\cS_{\rm pair}(u)$ the options are the $2$-subsets $\{x,y\}$ of $[u]$ with $x<y$, in lexicographic order of $(x,y)$. For $\sft\in\sfT$ and $\beta\ge1$ let $\prec_{\sft,\beta}$ be the lexicographic order of $\cB_\sft^{\beta}$ built on this order, the first coordinate being the most significant (Table~\ref{tab:ORDER}), and put
\[
\mathrm{Gr}_{\sft,\beta}:=\mathrm{Gr}\bigl(\cS_\sft^{\beta},\prec_{\sft,\beta}\bigr)\,.
\]
This is one set of tuples of options for each type and each block size. Both rounds of a type use it; they index their options differently (Definition~\ref{def:schemeC}), and Definition~\ref{def:schemeC} lists the set in the index order of the round. The order is a convention: any other fixed order gives another family of sets with the same properties, because Lemma~\ref{lem:GREEDY} holds for every order.

\begin{theorem}[The limit for identical centres, with named lists]\label{thm:IDnamed}
For $\sft\in\sfT$ and an integer $\beta\ge1$ let $\mathrm{Gr}_{\sft,\beta}\subseteq\cB_\sft^{\beta}$ be the set returned by pure greedy on $\cS_\sft^{\beta}$ with the order $\prec_{\sft,\beta}$. The notation is that of Theorem~\ref{thm:IDLIM}.
\begin{enumerate}[label=(\alph*)]
\item For every $\sft\in\sfT$ and every $\beta\ge1$, $\mathrm{Gr}_{\sft,\beta}$ is a cover of $\cS_\sft^{\beta}$ with $|\mathrm{Gr}_{\sft,\beta}|\le Q_\sft(\beta)$, the number of~\eqref{eq:Qtb}. It depends on $\sft$ and $\beta$ only, and not on $n$.
\item \emph{Part {\rm(i)} of Theorem~\ref{thm:IDLIM} with these lists.} Let $\sfb\ge1$ be an integer. For every $n\ge2^{14\sfb+39}+2$, and more generally for every $n\ge2^{22}+2$ with $N\ge Q_\sft(\sfb)\,\lambda^4$ for every $\sft\in\sfT$ and $N\ge231\lambda^4$, the algorithm with covering lists (Definition~\ref{def:schemeC}) with the covers $\cC_{\sft,\beta}:=\mathrm{Gr}_{\sft,\beta}$, $1\le\beta\le\sfb$, with $\sfb_\sft:=\sfb$ and $\tilde Q_\sft:=Q_\sft(\sfb)$, is a word legal at $n$ that brings every position into the solved set, and the inequality~\eqref{eq:IDLIMi} holds.
\item \emph{Part {\rm(ii)} of Theorem~\ref{thm:IDLIM} with these lists.} For every $n\ge2^{51}+2$, the algorithm with covering lists with the covers $\cC_{\sft,\beta}:=\mathrm{Gr}_{\sft,\beta}$, $1\le\beta\le\sfb_\sft(n)$, with $\sfb_\sft:=\sfb_\sft(n)$ and $\tilde Q_\sft:=Q_\sft(\sfb_\sft(n))$, is a word legal at $n$ that brings every position into the solved set, and the inequalities~\eqref{eq:U1}, \eqref{eq:U2} and~\eqref{eq:U3} hold.
\end{enumerate}
The statements~\eqref{eq:IDLIMK}, \eqref{eq:IDLIMsup} and~\eqref{eq:IDLIMlim} of Theorem~\ref{thm:IDLIM} do not mention the lists and are unchanged.
\end{theorem}

\begin{proof}
(a) By Lemmas~\ref{lem:REG} and~\ref{lem:PROD}, $\cS_\sft^{\beta}$ is $(\nu_\sft^{\beta},\delta_\sft^{\beta})$-regular with the ratio $\tau_\sft^{\beta}$, its set of states is not empty, and $\ln(\delta_\sft^{\beta})=\beta\ln\delta_\sft$. Lemma~\ref{lem:GREEDY} gives a cover of at most $\lceil\beta\,\tau_\sft^{\beta}\ln\delta_\sft\rceil+\lfloor\tau_\sft^{\beta}\rfloor=Q_\sft(\beta)$ tuples. Neither the structure nor the order involves $n$.

(b) The proof of part (i) of Theorem~\ref{thm:IDLIM} takes from Corollary~\ref{cor:COVERb} covers $\cC_{\sft,\beta}$ of $\cS_\sft^{\beta}$ with $|\cC_{\sft,\beta}|\le Q_\sft(\beta)\le Q_\sft(\sfb)$ for $1\le\beta\le\sfb$, and from there on it uses Proposition~\ref{prop:FRAME}, whose hypothesis is that covers with these bounds are given, the properties (Q2) and (Q3) of the integers $Q_\sft(\sfb)$, and Lemma~\ref{lem:THR}. By (a) and (Q2) the sets $\mathrm{Gr}_{\sft,\beta}$ are covers with these bounds. The rest of that proof applies word for word.

(c) In the same way, the proof of the uniform inequalities of part (ii) starts from a family of covers $\cC_{\sft,\beta}$ with $|\cC_{\sft,\beta}|\le Q_\sft(\beta)$ for every $\sft$ and every $\beta\ge1$, fixed independently of $n$. Its steps (a), (c), (d), (e) concern the integers $Q_\sft(\sfb)$ and $\sfb_\sft(n)$ only, and its step (b) applies Proposition~\ref{prop:FRAME} to the covers $\cC_{\sft,\beta}$, $\beta\le\sfb_\sft(n)$. By (a) the family $(\mathrm{Gr}_{\sft,\beta})$ is such a family.

In both parts the covers enter the scheme in three places and no others (Definition~\ref{def:schemeC}): the pattern list is a product of the covers, as finite lists; the firing map takes the first tuple of the cover that is valid in every column of the block, which exists because the set is a cover (Lemma~\ref{lem:JOINTC}(b)); and the cost of a round is bounded through the number of elements of each factor (Lemma~\ref{lem:COcostpp}).
\end{proof}

Mathematically nothing has changed. The existence statement of Theorem~\ref{thm:IDLIM} was already proved by naming a witness, and no inequality for $D_\ID(n)$ ever depended on which cover is used. Theorem~\ref{thm:IDnamed} puts a witness into the statement. The next remark says what this gives and what it does not.

\begin{remark}[The lists are computable; they are not printed and not given by a rule]\label{rem:computable}
\emph{What holds.} (1) The sets $\mathrm{Gr}_{\sft,\beta}$ are computable: pure greedy is a finite procedure on the finite structure $\cS_\sft^{\beta}$, with integer counts and a fixed order. They do not depend on $n$. (2) For a fixed block size $\sfb$, as in part (b) of Theorem~\ref{thm:IDnamed}, the lists $\mathrm{Gr}_{\sft,\beta}$ with $\beta\le\sfb$ are computed once, in a number of steps that depends on $\sfb$ only, and they serve every $n$ of the range. (3) In part (c) the lists needed at $n$ are those with $\beta\le\sfb_\sft(n)$, and $\sfb_\sft(n)$ is defined through the integers $Q_\sft(\beta)=\lceil\beta\,\tau_\sft^{\beta}\ln\delta_\sft\rceil+\lfloor\tau_\sft^{\beta}\rfloor$. These integers are computable. Indeed $\beta\,\tau_\sft^{\beta}$ is a positive rational number and $\ln\delta_\sft$ is irrational, since $\delta_\sft\ge4$ is an integer and $e^r$ is irrational for every rational $r\ne0$ (a special case of a classical theorem of Lindemann, which we quote). So $\beta\,\tau_\sft^{\beta}\ln\delta_\sft$ is not an integer, and evaluating the logarithm to more and more digits decides its ceiling after finitely many of them.

\emph{What is not claimed.} We prove no bound for the number of digits that step (3) needs, and we make no statement about the running time of the algorithm. In particular we do not claim that it runs in a number of steps bounded by a power of $n$. All statements are for $n$ in the ranges of Theorem~\ref{thm:IDnamed} only.

\emph{What is still missing.} We have no description of the lists that avoids running the procedure: no formula, no rule that decides whether a tuple belongs to $\mathrm{Gr}_{\sft,\beta}$, and no printed table. The lists are far too large to print: a list for $\mathsf p_{24}$ and blocks of eight columns is a cover, so it has at least $46^8>2^{44}$ tuples, and by the bound quoted in Remark~\ref{rem:nonconstructive} it has at most about $2^{49.7}$. That $\mathrm{Gr}_{\sft,\beta}$ is a cover and has at most $Q_\sft(\beta)$ elements is proved by Lemma~\ref{lem:GREEDY}, for every $\beta$, and not by inspection of the list. The option words of the letters are, as everywhere in this paper, provided by Lemma~\ref{lem:real}; nothing is added about them here. A family of lists at the counting rate that is given by a rule remains open (Section~\ref{sec:remains}).
\end{remark}

\paragraph{A fourth explicit scheme.}
We return to printed lists. Theorem~\ref{thm:ID}(iii) bounds the four sum lists of Table~\ref{tab:CD} by $Q=u^{\sfb-1}$. Two of them are smaller, those of the first and third rows: there the $u$ labels do not fill $\mathbb Z/\mathfrak p$, and the caption of Table~\ref{tab:CD} says that the bound is attained in the second and fourth rows only. Proposition~\ref{prop:FRAME} accepts any covers and any bounds, so the true sizes may be used. Something else must then change. The rule of Lemma~\ref{lem:LIST} for a short block, the full product $U^{\sfb'}$, no longer fits under the smaller bound when $\sfb'=\sfb-1$: it has $8^9=134\,217\,728$ tuples against the true size $97\,615\,876$, and $6^5=7776$ against $6666$. Lemma~\ref{lem:SHORT} gives short-block lists that fit.

We write the sum lists on $[u]$, as Definition~\ref{def:schemeC} writes its tuples. For a prime $\mathfrak p$ and an integer $u$ with $2\le u\le\mathfrak p$ put
\[
\Sigma_{u,\mathfrak p}:=\bigl\{(c_1,\dots,c_{\mathfrak p-1})\in[u]^{\mathfrak p-1}:\ c_1+\dots+c_{\mathfrak p-1}\equiv0\pmod{\mathfrak p}\bigr\}\,.
\]
In the rounds of $P$, where $U=[u]$ and $\mathrm{res}(i)=i\bmod\mathfrak p$, this is the list $\cC$ of Lemma~\ref{lem:LIST}; in the rounds of $P'$ it is that list transported by the shift $p\mapsto\hat p$. It is a cover of $\cS_{\rm one}(u)^{\mathfrak p-1}$: if $\mathcal M_1,\dots,\mathcal M_{\mathfrak p-1}$ are $2$-subsets of $[u]$, their residues are $2$-subsets of $\mathbb Z/\mathfrak p$, because $u\le\mathfrak p$, and Lemma~\ref{lem:CD}(ii) gives $c_j\in\mathcal M_j$ with sum $\equiv0$. The four lists of Table~\ref{tab:CD} are $\Sigma_{8,11}$, $\Sigma_{7,7}$, $\Sigma_{6,7}$ and $\Sigma_{5,5}$.

\begin{lemma}[The size of the sum list for six points]\label{lem:SIZE6}
$|\Sigma_{6,7}|=6666$: there are exactly $6666$ tuples $c\in\{1,\dots,6\}^6$ with $c_1+\dots+c_6\equiv0\pmod7$.
\end{lemma}

\begin{proof}
For $\beta\ge1$ let $a_\beta$ be the number of $c\in\{1,\dots,6\}^{\beta}$ with $c_1+\dots+c_\beta\equiv0\pmod7$. Then $a_1=0$, since no label is $\equiv0$. Let $\beta\ge2$ and let $r$ be the sum of the first $\beta-1$ entries. If $r\equiv0$, no last entry gives the sum $0$, because $0$ is not a label. If $r\not\equiv0$, exactly one does, namely the label in $\{1,\dots,6\}$ that is $\equiv-r$. So $a_\beta=6^{\beta-1}-a_{\beta-1}$, and $a_2=6$, $a_3=30$, $a_4=186$, $a_5=1110$, $a_6=7776-1110=6666$ (Table~\ref{tab:SIZE6}).
\end{proof}

A second route gives the same number: the recursion has the solution $a_\beta=(6^\beta+6\,(-1)^\beta)/7$, and $(6^6+6)/7=46662/7=6666$.

\begin{lemma}[The size of the sum list for eight points]\label{lem:SIZE8}
$|\Sigma_{8,11}|=97\,615\,876$: there are exactly $97\,615\,876$ tuples $c\in\{1,\dots,8\}^{10}$ with $c_1+\dots+c_{10}\equiv0\pmod{11}$.
\end{lemma}

\begin{proof}
The sum $\varsigma:=c_1+\dots+c_{10}$ is an integer between $10$ and $80$, so it is $\equiv0\pmod{11}$ exactly when $\varsigma\in\{11,22,33,44,55,66,77\}$. For an integer $\varsigma$ let $n(\varsigma)$ be the number of $c\in\{1,\dots,8\}^{10}$ with sum $\varsigma$. We claim
\[
n(\varsigma)=\sum_{i\ge0}(-1)^i\binom{10}i\binom{\varsigma-8i-1}9\,,
\]
where a binomial coefficient $\binom m9$ with $m<9$ is zero. Indeed the number of tuples of ten integers $\ge1$ with sum $\varsigma$ is $\binom{\varsigma-1}9$. For a set $I$ of $i$ coordinates, the number of such tuples in which every entry with index in $I$ is at least $9$ is $\binom{\varsigma-8i-1}9$: subtract $8$ from each of these entries. Inclusion and exclusion over the set of the entries that are at least $9$ gives the formula. Table~\ref{tab:SIZE8} evaluates it for the seven values of $\varsigma$:
\[
n(11),\dots,n(77)=10,\ 286\,780,\ 15\,488\,560,\ 57\,680\,710,\ 23\,392\,456,\ 767\,140,\ 220\,,
\]
and the sum of these seven numbers is $97\,615\,876$.
\end{proof}

\begin{lemma}[Short blocks]\label{lem:SHORT}
For $u\ge2$ the sets $[u-1]$ and $[u]$ are covers of $\cS_{\rm one}(u)$, and a product of covers of structures is a cover of the product structure. Consequently:
\begin{enumerate}[label=(\alph*)]
\item $[7]^3\times[8]^6$ is a cover of $\cS_{\rm one}(8)^9$ with $7^3\cdot8^6=89\,915\,392\le97\,615\,876$ elements, and for $\beta\le8$ the set $[8]^{\beta}$ is a cover of $\cS_{\rm one}(8)^{\beta}$ with $8^\beta\le8^8=16\,777\,216$ elements;
\item $[5]\times[6]^4$ is a cover of $\cS_{\rm one}(6)^5$ with $5\cdot6^4=6480\le6666$ elements, and for $\beta\le4$ the set $[6]^{\beta}$ is a cover of $\cS_{\rm one}(6)^{\beta}$ with $6^\beta\le6^4=1296$ elements.
\end{enumerate}
In {\rm(a)} the first three columns of the block omit the point $8$, and in {\rm(b)} the first column omits the point $6$.
\end{lemma}

\begin{proof}
A $2$-subset of $[u]$ has at most one point outside $[u-1]$, so it meets $[u-1]$; and it meets $[u]$. If $\cC_j$ is a cover of $\cS_j$ for $j=1,\dots,\beta$ and $(a_1,\dots,a_\beta)$ is a joint state, choose $o_j\in\cC_j$ valid in $a_j$; the tuple $(o_j)_j$ lies in $\cC_1\times\dots\times\cC_\beta$ and is valid in the joint state (Definition~\ref{def:incidence}). The numbers: $7^3=343$, $8^6=262\,144$ and $343\cdot262\,144=89\,915\,392$; $6^4=1296$ and $5\cdot1296=6480$.
\end{proof}

Three columns must omit a point in (a): with two, $[7]^2\times[8]^7$ has $102\,760\,448>97\,615\,876$ tuples.

\begin{theorem}[A fourth explicit scheme for identical centres]\label{thm:ID4}
In the scheme with covering lists (Definition~\ref{def:schemeC}) take the following block sizes $\sfb_\sft$, bounds $\tilde Q_\sft$ and covers $\cC_{\sft,\beta}$, $1\le\beta\le\sfb_\sft$; those of the one-position types are collected in Table~\ref{tab:ID4}.
\begin{itemize}[leftmargin=2em]
\item \emph{The six pair types} $\mathsf p_{24},\mathsf p_{20},\mathsf p_{16},\mathsf p_{14},\mathsf p_{12},\mathsf p_{10}$: $\sfb_\sft:=1$; $\cC_{\sft,1}$ is the three-part list of the pair rounds, that is, all $2$-subsets of $[u]$ that lie inside one of the three parts of rows $1,3,5,6,7,8$ of Table~\ref{tab:SCH1}; and $\tilde Q_\sft:=84,57,35,26,18,12$.
\item $\mathsf o_7$: $\sfb_\sft:=6$, $\tilde Q_\sft:=7^5=16\,807$, $\cC_{\sft,6}:=\Sigma_{7,7}$, and $\cC_{\sft,\beta}:=[7]^{\beta}$ for $\beta\le5$. $\mathsf o_5$: $\sfb_\sft:=4$, $\tilde Q_\sft:=5^3=125$, $\cC_{\sft,4}:=\Sigma_{5,5}$, and $\cC_{\sft,\beta}:=[5]^{\beta}$ for $\beta\le3$.
\item $\mathsf o_8$: $\sfb_\sft:=10$, $\tilde Q_\sft:=97\,615\,876$, $\cC_{\sft,10}:=\Sigma_{8,11}$, $\cC_{\sft,9}:=[7]^3\times[8]^6$, and $\cC_{\sft,\beta}:=[8]^{\beta}$ for $\beta\le8$.
\item $\mathsf o_6$: $\sfb_\sft:=6$, $\tilde Q_\sft:=6666$, $\cC_{\sft,6}:=\Sigma_{6,7}$, $\cC_{\sft,5}:=[5]\times[6]^4$, and $\cC_{\sft,\beta}:=[6]^{\beta}$ for $\beta\le4$.
\end{itemize}
Then for every $n\ge1\,036\,371\,356\,024\,834$, and these are exactly the $n\ge2^{22}+2$ with $N\ge97\,615\,876\,\lambda^4$, the algorithm with covering lists is a word legal at $n$ that brings every position of the convention with identical centres into the solved set, and, with $\Sigma_8$ as in Theorem~\ref{thm:ID},
\begin{equation}
\begin{aligned}
D_\ID(n)\le{}&\Sigma_8+\frac{N^2}{10\,\ell_{97615876}}+\frac{N^2}{6\,\ell_{16807}}+\frac{N^2}{6\,\ell_{6666}}+\frac{N^2}{4\,\ell_{125}}+\frac{3N^2}{2\ell_4}+\frac{N^2}{2\ell_9}\\
&+242384\,\frac{N^2}{\lambda^2}+(28\lambda^2+624196)N+D_Q\,.
\end{aligned}
\label{eq:ID4}
\end{equation}
With
\[
\begin{aligned}
K_4:=\frac18\Bigl[&2\ln231+2\ln153+\ln576+2\,(\ln84+\ln57+\ln35+\ln26+\ln18+\ln12)\\
&+2\Bigl(\frac{\ln97615876}{10}+\frac{\ln16807}6+\frac{\ln6666}6+\frac{\ln125}4\Bigr)\Bigr]=10.1123220\ldots
\end{aligned}
\]
we have
\[
K_\ID=\limsup_{n\to\infty}\frac{D_\ID(n)\,\ln n}{n^2}\ \le\ K_4\ \le\ 10.112323\,.
\]
The range contains the range $n\ge1\,547\,476\,985\,184\,258$ of Theorem~\ref{thm:ID}{\rm(iii)}, and there~\eqref{eq:ID4} implies~\eqref{eq:ID3}.
\end{theorem}

\begin{proof}
\emph{The covers and their sizes.} We check the hypothesis of Proposition~\ref{prop:FRAME}: for every type and every $1\le\beta\le\sfb_\sft$, $\cC_{\sft,\beta}\subseteq\cB_\sft^{\beta}$ is a cover of $\cS_\sft^{\beta}$ with at most $\tilde Q_\sft$ elements, and $\tilde Q_\sft\ge2$. Pair types: a state is a $4$-subset of $[u]$, and four points in three parts have two in one part, so the three-part list contains a valid option; its sizes are the entries $q$ of Table~\ref{tab:SCH1}, namely $3\binom82=84$, $2\binom72+\binom62=57$, $\binom62+2\binom52=35$, $2\binom52+\binom42=26$, $3\binom42=18$ and $\binom42+2\binom32=12$. One-position types, full blocks: the four sum lists are covers, as said before Lemma~\ref{lem:SIZE6}. Their sizes are at most $7^5$ and $5^3$ for $\Sigma_{7,7}$ and $\Sigma_{5,5}$, because the first $\mathfrak p-2$ entries determine the last one (Lemma~\ref{lem:LIST}(b)); $6666$ for $\Sigma_{6,7}$ (Lemma~\ref{lem:SIZE6}); and $97\,615\,876$ for $\Sigma_{8,11}$ (Lemma~\ref{lem:SIZE8}). Short blocks: $[u]^{\beta}$ is the set of all options of $\cS_{\rm one}(u)^{\beta}$, hence a cover; $7^\beta\le7^5$ for $\beta\le5$ and $5^\beta\le5^3$ for $\beta\le3$; for $\mathsf o_8$ and $\mathsf o_6$ this is Lemma~\ref{lem:SHORT}.

\emph{The range.} We apply Lemma~\ref{lem:threshold} with $q^*=97\,615\,876$. Here $L^*=49$:
\begin{gather*}
2^{48}=281\,474\,976\,710\,656\ <\ q^*\cdot48^4=518\,185\,678\,012\,416\ <\ 2^{49}=562\,949\,953\,421\,312\,,\\
2^{49}\ \ge\ q^*\cdot49^4=562\,736\,099\,580\,676\,;
\end{gather*}
the failures for $7\le L<48$ follow from the fact that $2^L/L^4$ increases for $L\ge6$. So $N_0=q^*\cdot48^4$, and $N\ge q^*\lambda^4$ for every $N\ge N_0$, that is, for every $n\ge2N_0+2$, and
\[
2N_0+2=1\,036\,371\,356\,024\,834\,.
\] Since $q^*$ is the largest of the numbers $\tilde Q_\sft$ and $q^*\ge231$, such an $n$ has $N\ge\tilde Q_\sft\lambda^4$ for every $\sft$ and $N\ge231\lambda^4$; and it is larger than $2^{22}+2$. Conversely let $n\ge2^{22}+2$ and $N<N_0$. Then $2^{21}\le N<2^{49}$ and $21\le\lambda\le48$. If $\lambda=48$, then $q^*\lambda^4=N_0>N$. If $21\le\lambda\le47$, then $N<2^{\lambda+1}\le q^*\lambda^4$, because $2^{\lambda+1}/\lambda^4\le2^{48}/47^4$ and $2^{48}<q^*\cdot47^4=476\,334\,335\,415\,556$. So the condition fails for every smaller $n\ge2^{22}+2$.

\emph{The inequality.} Proposition~\ref{prop:FRAME} applies. Here $\mathsf B=6\cdot1+10+6+6+4=32$ and $17160\cdot32+75076=624196$. The sum $\sum_{\sft}N^2/(\sfb_\sft\,\ell_{\tilde Q_\sft})+N^2/\ell_{231}+N^2/\ell_{153}$ of~\eqref{eq:FRAME} is $\Sigma_8$ plus the four terms with $\ell_{97615876}$, $\ell_{16807}$, $\ell_{6666}$ and $\ell_{125}$. This is~\eqref{eq:ID4}, together with the statement about the word.

\emph{The constant.} As in the proof of part (i) of Theorem~\ref{thm:IDLIM}: multiply~\eqref{eq:ID4} by $\ln n/n^2$ and let $n\to\infty$. Every list bound is a fixed number, so Lemma~\ref{lem:RATE} applies to each leading term. A term $N^2/(\sfb\,\ell_Q)=2\cdot N^2/(2\sfb\,\ell_Q)$ has upper limit at most $2\ln Q/(8\sfb)$; this covers the eight terms of $\Sigma_8$, with $\sfb=1$, and the four terms of the one-position types. The terms $3N^2/(2\ell_4)+N^2/(2\ell_9)$ have upper limit at most $(3\ln4+\ln9)/8=\ln576/8$. The remaining terms tend to zero, as there, with $624196$ in place of $171600\,\sfb+75076$. The sum of the bounds is $K_4$. In decimals, rounded to nine places, $2\ln231+2\ln153+\ln576=27.301818925$; the six logarithms of the pair types add up to $20.662591074$; and the four quotients are $1.839655070$, $1.621591791$, $1.467462543$ and $1.207078434$, with the sum $6.135787839$. So $8K_4$ is $27.301818925+41.325182148+12.271575677$ up to the rounding of the three terms, that is $8K_4=80.8985767\ldots<80.898584=8\cdot10.112323$, and $K_4=10.1123220\ldots\le10.112323$.

\emph{Comparison with Theorem~\ref{thm:ID}{\rm(iii)}.} $1\,036\,371\,356\,024\,834\le1\,547\,476\,985\,184\,258$. By its definition $\ell_Q$ does not increase when $Q$ increases, and $97\,615\,876\le8^9$, $6666\le6^5$; so $\ell_{97615876}\ge\ell_{8^9}$ and $\ell_{6666}\ge\ell_{6^5}$. The other terms of~\eqref{eq:ID4} and~\eqref{eq:ID3} are the same.
\end{proof}

The fourth scheme is the third scheme of Theorem~\ref{thm:ID} with a sharper count, written as a scheme with covering lists: its lists are printed or given by a rule, and it has no list that is only computable. The gain over $K_3=10.1267002\ldots$ is about $0.01438$, and all of it comes from the rounds of types $\mathsf o_8$ and $\mathsf o_6$. The pair rounds are not touched; they carry the larger part of the loss that remains between $10.112323$ and $c_\ID$ (Section~\ref{sec:remains}).

\paragraph{Other sets of moves.}
All theorems of this paper for the cube are stated for the $6n$ slice quarter turns of Section~\ref{sec:model}. We now let the set of moves vary and keep everything else. Let $n\ge2$. A \emph{move set} is a finite set $S$ of permutations of the stickers, each of which is the permutation $\wt w$ of a word $w$ in slice quarter turns. The positions of the two conventions and the solved set are those of Section~\ref{sec:model}; they do not depend on $S$. Every element $g=\wt w$ of $S$ maps positions to positions, and it does so bijectively, since $\wt{w^{-1}}$ undoes it. A word over $S$ acts letter by letter. For a position $p$ let $d^S(p)$ be the least length of a word over $S$ that carries $p$ into the solved set, with $d^S(p)=\infty$ if there is none, and let $D^S_\ID(n)$ and $D^S_\MK(n)$ be the maxima of $d^S$ over the positions of the two conventions; they are infinite if some position cannot be carried into the solved set by words over $S$. For the set of the $6n$ slice quarter turns these are $D_\ID(n)$ and $D_\MK(n)$.

\begin{corollary}[Other move sets]\label{cor:metrics}
Let $n\ge4$, let $S$ be a move set with at least two elements, and let $m\ge|S|$ be an integer.
\begin{enumerate}[label=(\roman*)]
\item \emph{The counting bounds.}
\[
D^S_\ID(n)\ \ge\ \frac{N^2L-\ln24}{\ln m}-1\,,\qquad D^S_\MK(n)\ \ge\ \frac{N^2\ln(24!/2)-\ln24}{\ln m}-1\,.
\]
\item \emph{The upper bounds.} If $S$ contains the $6n$ slice quarter turns, then $D^S_\ID(n)\le D_\ID(n)$ and $D^S_\MK(n)\le D_\MK(n)$. So every upper bound of this paper for $D_\ID(n)$ or $D_\MK(n)$ holds for $D^S_\ID(n)$, respectively $D^S_\MK(n)$, in its own range of $n$.
\item \emph{The limits.} Let $S_n$, $n\ge4$, be move sets such that $S_n$ contains the $6n$ slice quarter turns of the cube of size $n$ and $\ln|S_n|/\ln n\to1$. Then
\[
\lim_{n\to\infty}\frac{D^{S_n}_\ID(n)\,\ln n}{n^2}=c_\ID=\frac14\ln\frac{24!}{24^6}\,,\qquad\lim_{n\to\infty}\frac{D^{S_n}_\MK(n)\,\ln n}{n^2}=c_\MK=\frac14\ln\frac{24!}2\,.
\]
\end{enumerate}
Part {\rm(iii)} holds in particular for the \emph{slice turn metric}, in which one move turns one slice by $90^\circ$, $180^\circ$ or $270^\circ$, so that $|S_n|=9n$; and it holds when the wide turns of Remark~\ref{rem:metrics} are allowed in addition, so that $|S_n|\le27n$.
\end{corollary}

\begin{proof}
(i) If the diameter is infinite there is nothing to prove. Otherwise we repeat the proof of Theorem~\ref{thm:LB}. What is reused of its Step~1 is the count of a ball, and it needs three things only: every move is a bijection of the set of positions, there are at most $m$ moves, and the solved set has at most $24$ elements. Indeed, let $d^S(p)\le k$. Some word $g_1g_2\cdots g_j$ over $S$ of length $j\le k$ carries $p$ to an element $p_0$ of the solved set. Each $g_i$ is injective on positions, so $p$ is determined by $p_0$ and the word. There are at most $24$ choices of $p_0$ and at most $m^j$ words of length $j$, so the number of positions with $d^S(p)\le k$ is at most $24\sum_{j=0}^km^j\le24\,m^{k+1}$, as $m\ge2$. Closure of $S$ under inverses is not needed, nor that a move turns a single slice. Steps~2, 3a and~3b of that proof count the positions of the two conventions: there are at least $(24!/2)^{N^2}$, respectively $(24!/24^6)^{N^2}$, of them for $n\ge4$. These steps do not involve the set of moves by which the distance is measured. Step~4 is the comparison: every position lies in the ball of radius $D$, the diameter, so $A^{N^2}\le24\,m^{D+1}$ with $A=24!/2$ or $A=24!/24^6$.

(ii) A word in slice quarter turns is a word over $S$ of the same length, so $d^S(p)\le d(p)$ for every position $p$: a larger set of moves gives a smaller distance. The positions and the solved set are the same on both sides.

(iii) Lower side: by (i) with $m=|S_n|\ge6n$, multiplied by $\ln n/n^2$; here $N^2/n^2\to\frac14$, $\ln n/\ln|S_n|\to1$ and $\ln n/n^2\to0$. Upper side: by (ii), with Theorem~\ref{thm:IDLIM}(iii) and Corollary~\ref{cor:MKlim}. For the slice turn metric the moves are the $(a,s,d)$ of~\eqref{eq:move} and the half turns $(a,s,+1)(a,s,+1)$: three for each of the $3n$ slices. There are at most $18(n-1)$ wide turns, and $9n+18(n-1)\le27n$. In both cases $\ln|S_n|/\ln n\to1$.
\end{proof}

The only change on the lower side is $\ln m$ in place of $\ln(6n)$. The upper side needs no new algorithm and no new threshold, because the words of this paper are words over $S$. If only $\ln|S_n|/\ln n\to\theta$ with some $\theta>1$, the same proof gives $c_\ID/\theta\le\liminf\le\limsup\le c_\ID$ and no more.

\begin{remark}[Half turns, wide turns, one solved state, and the OEIS entry A257401]\label{rem:metrics}

\emph{One solved state.} Let $S$ be a move set that contains the slice quarter turns, and let $D'$ be the diameter when the solved set is replaced by the start position alone. Then $D^S\le D'\le D^S+3n$, in both conventions. The left inequality holds because the start position is in the solved set. For the right one, let a word carry $p$ to the start position turned by a rotation $\varrho$ of the whole cube, and append a word for $\varrho^{-1}$. A quarter rotation of the whole cube is $n$ slice quarter turns, and every rotation is a product of at most three quarter rotations: the rotation group acts on the four body diagonals of the cube as the full symmetric group, the six quarter rotations are its six $4$-cycles, and every permutation of four points is a product of at most three $4$-cycles (none for the identity, one for a $4$-cycle, two for a $3$-cycle or a product of two disjoint transpositions, three for a transposition). Since $3n\ln n/n^2\to0$, every limit of Corollary~\ref{cor:metrics} is the same with one solved state.

\emph{Wide turns only.} Number the layers of an axis $a$ from the $+$ side: layer $j\in\{0,\dots,n-1\}$ has the coordinate $h-2j$. For a side $e=\pm$, a depth $k\in\{1,\dots,n-1\}$ and $d\in\{+1,-1,2\}$, the \emph{wide turn} $B(a,e,k,d)$ turns the $k$ outermost layers on the side $e$ of the axis $a$ together by $d$ quarter turns; it is a product of slice quarter turns of one axis, which commute. There are at most $3\cdot2\cdot(n-1)\cdot3=18(n-1)$ wide turns. Each slice turn is at most two wide turns: writing $(a,s,d)$ also for the turn of the slice $s$ by $d\in\{+1,-1,2\}$ quarter turns, and $\bar d:=-d$ for $d=\pm1$, $\bar d:=2$ for $d=2$,
\begin{gather*}
(a,h,d)=B(a,+,1,d)\,,\qquad(a,-h,d)=B(a,-,1,d)\,,\\
(a,h-2j,d)=B(a,+,j+1,d)\,B(a,+,j,\bar d)\qquad(1\le j\le n-2)\,,
\end{gather*}
because in the last product the layers $0,\dots,j-1$ are turned by $d$ and back, and the layer $j$ is turned by $d$. Let $W_n$ be the set of all wide turns, or the set of those with $d=\pm1$. It is a move set, its words reach every position, and a word of $k$ slice quarter turns becomes a word of at most $2k$ elements of $W_n$. So $D^{W_n}\le2D$ in both conventions, and Corollary~\ref{cor:metrics}(i) applies with $m=18(n-1)$. With Theorem~\ref{thm:IDLIM} and Corollary~\ref{cor:MKlim} this gives
\[
c_\ID\ \le\ \liminf_{n\to\infty}\frac{D^{W_n}_\ID(n)\,\ln n}{n^2}\ \le\ \limsup_{n\to\infty}\frac{D^{W_n}_\ID(n)\,\ln n}{n^2}\ \le\ 2\,c_\ID\,,
\]
and the same with $c_\MK$ for labelled centres. This is all that the transfer gives. The upper side loses the factor $2$ because the leading term of our algorithms consists of quarter turns of inner slices, each of which costs two wide turns. This paper does not determine whether the limit exists for wide turns only, or its value. %
 With one solved state the diameter for wide turns changes by at most $6$, since a quarter rotation is the product $B(a,+,k,d)\,B(a,-,n-k,d)$ of two wide turns.

\emph{The OEIS entry.} The entry A257401~\cite{OEIS} is named ``God's number for a Rubik's cube of size $n\times n\times n$ (using the half turn metric)'', and it defines a move as ``a $90$- or $180$-degree turn of any side''. The formula that Whitmore conjectures in it reads $a(n)\sim\frac14\log(24!/4!^6)\,n^2/\log n$, and $4!^6=24^6$. For $n\ge4$ the definition of the entry does not fix the moves. Read literally, as turns of the six outer faces, it gives moves that do not solve every position: a face turn maps the set of centre stickers of each face to itself, and so does its inverse, while one quarter turn of the slice next to a face, applied to the start position, leaves a face whose centre stickers have two colours; so no word in face turns carries that position into the solved set. As far as we have read the entry, it does not mention turns of inner slices or wide turns, and it does not define the solved state. We can say the following. \emph{If} a move of the entry is, for $n\ge4$, a turn of any single slice by any angle, and its cube is the cube with identical centres, then Whitmore's formula is the first limit of Corollary~\ref{cor:metrics}(iii) for the slice turn metric, and it is proved, given Theorem~\ref{thm:IDLIM}, for one solved state as well as for the solved set of this paper. \emph{If} its moves are wide turns only, the formula is not proved here: we have only the window from $c_\ID$ to $2c_\ID$ displayed above. We therefore do not claim the conjecture as it is stated in the entry.
\end{remark}

\subsection{The correction term of the counting bound}
\label{sec:correction}

This subsection proves Theorem~\ref{thm:RATEC}, the analogue for the cube of~\cite[Theorem~4.4]{Sq}: the counting bound of Theorem~\ref{thm:LB} counts all words, and here we count instead the sticker permutations of words, grouped by axis. The leading constants $c_\MK$ and $c_\ID$ do not change; what changes is the term of relative order $1/\ln n$.
The count by axis is not ours. In two messages~\cite{Hoey}, Hoey counts canonical words, grouped by axis, for the $4\times4\times4$ cube with turns of one, two or three layers (1982), and for the cube of every side he bounds the number of positions within a given distance of the solved one by the number of elements of at most that length in the free product of three copies of the abelian group generated by the moves of one axis, using a generating function $p$ of that group; the numbers of elements of each length in the free product grow by a factor that approaches $R$, where $p(1/R)=\frac32$ (1987). For odd side $n$ his $p(z)=(z+1)^{2(n-1)}$ gives $R=1/\bigl((3/2)^{1/(2(n-1))}-1\bigr)$, which his table lists for the odd sides from $3$ to $21$ and which is asymptotic to $2n/\ln1.5$; the number $2/\ln1.5$ is the $\mathsf g$ of the proof below, and $\alpha_c=\ln\mathsf g$. He states that $R$ grows proportionally to the side and gives the order $n^2/\log n$ of the bound. What Theorem~\ref{thm:RATEC} adds is a finite inequality for every $n\ge100$, in the model of this paper, for labelled and for identical centres, with the leading constant and the constant $\alpha_c$ of the correction written out.
From the growth of $R$ in proportion to the side, the message also says that its asymptotic lower bound ``will be somewhere around \texttt{Log[N](G[t](n))}'', which we read as $\log_n|G|$, the logarithm to the base $n$ of the order $|G|$ of the group of the cube with the traits $t$, and that this ``is \texttt{O(N\textasciicircum3/log(n))} for the theoretical invisible groups (trait i) and \texttt{O(N\textasciicircum2/log(n))} for the surface groups'', but it gives no formula for $|G|$ and states no constant such as $c_\MK$ or $c_\ID$.
The statement is for the slice quarter-turn metric of Section~\ref{sec:model}: the cost $2$ of a half turn belongs to that metric, and nothing is claimed here for the other sets of moves of Corollary~\ref{cor:metrics}. The statement is about the lower side only. On the upper side this subsection adds nothing: for labelled centres Theorem~\ref{thm:MK} bounds the same correction from above, in the notation introduced next, $e_c(n)\le E_\MK(n)\ln n/(c_\MK n^2)=O(\ln\ln n/\ln n)$, and for identical centres the upper bounds are those of Section~\ref{sec:ID}.

For either convention let $A:=24!/2$ and $D:=D_\MK(n)$ (labelled centres), or $A:=24!/24^6$ and $D:=D_\ID(n)$ (identical centres), and define the \emph{relative correction} $e_c(n)$ by
\[
D\ =\ \frac{\ln A}4\,\frac{n^2}{\ln n}\,\bigl(1+e_c(n)\bigr)\,,
\]
so that $\frac14\ln A$ is $c_\MK$ or $c_\ID$. In this notation Theorem~\ref{thm:LB} says $e_c(n)\ge-(\ln6+o(1))/\ln n$, with $\ln6\approx1.791759$.

\begin{theorem}[The correction term of the counting bound for the cube]\label{thm:RATEC}
For every $n\ge100$ and in both conventions,
\[
e_c(n)\ \ge\ -\frac{\alpha_c}{\ln n}-\frac7n\,,\qquad\alpha_c:=\ln\frac2{\ln1.5}\,,\qquad1.595867\le\alpha_c\le1.595868\,.
\]
In particular $e_c(n)\ge-1.595868/\ln n-7/n$ for $n\ge100$.
\end{theorem}

\begin{proof}
We write $\mathsf g:=2/\ln1.5$, so that $\alpha_c=\ln\mathsf g$, and use $0.405464\le\ln1.5\le0.405466$, which follows from $\ln1.5=\ln3-\ln2$ and the bounds $0.693147\le\ln2\le0.693148$ and $1.098612\le\ln3\le1.098613$.

\emph{Step 1: axis expressions.} Let $n\ge2$. For an axis $a\in\{1,2,3\}$ and a vector $\mathbf k\in(\mathbb Z/4)^n$, $\mathbf k\ne0$, indexed by the $n$ slices $s$ of the axis, the \emph{axis element} $(a,\mathbf k)$ is the sticker permutation $\prod_s\wt{(a,s,+1)}^{\,k_s}$. It is well defined: the moves of one axis commute (Section~\ref{sec:model}), and $\wt{(a,s,+1)}^{\,4}$ is the identity, because $R_a^4$ is the identity by~\eqref{eq:rotations} (for instance $R_1^2(x,y,z)=(x,-y,-z)$). Its \emph{cost} is $\sum_s\mathrm c(k_s)$ with $\mathrm c(0)=0$, $\mathrm c(1)=\mathrm c(3)=1$ and $\mathrm c(2)=2$. An \emph{axis expression} is a finite sequence of axis elements in which consecutive axes are distinct; its cost is the sum of the costs. We claim: for every $m\ge0$, the sticker permutation of every word of length $m$ is the product, in time order, of the elements of an axis expression of cost at most $m$. The proof is by induction on $m$. For $m=0$ take the empty expression. Let $w=w'M$ with $M=(a,s,d)$, and let $(A_1,\dots,A_j)$ be an axis expression for $w'$ of cost at most $m-1$. If $j\ge1$ and the last element $A_j=(a,\mathbf k)$ has the axis of $M$, replace $k_s$ by $k_s+d$ modulo $4$. By Table~\ref{tab:AXIS}, which lists the eight cases, the cost grows by at most $1$. If the new vector is $0$, delete the element $A_j$; the elements before it are unchanged, so consecutive axes stay distinct. In the other case, $j=0$ or $A_j$ has another axis, append the element $(a,\mathbf k)$ in which $k_s=d$ modulo $4$ and all other entries are $0$; its cost is $1$.

\emph{Step 2: the number of axis expressions.} Let $h_i$ be the number of axis expressions of cost $i$ and $H(k):=h_0+\dots+h_k$. Put $G_c(z):=(1+z)^{2n}-1$. Then, as formal power series,
\[
\sum_{i\ge0}h_iz^i\ =\ 1+\sum_{j\ge1}3\cdot2^{j-1}\,G_c(z)^j\ =\ \frac{1+G_c(z)}{1-2G_c(z)}\,.
\]
Indeed there are $3\cdot2^{j-1}$ sequences of $j$ axes with consecutive axes distinct. On one axis the number of non-zero vectors of cost $s$ is the coefficient of $z^s$ in $(1+2z+z^2)^n-1=G_c(z)$, because each slice has one entry of cost $0$, two of cost $1$ and one of cost $2$. And $1+3G_c/(1-2G_c)=(1+G_c)/(1-2G_c)$. As a check, $h_1=3\cdot2n=6n$, the number of moves.

\emph{Step 3: $H(k)\le11\,k\,(\mathsf g\,n)^k$ for $n\ge2$ and $k\ge2$.} As in Step~2 of the proof of~\cite[Theorem~4.4]{Sq}: for $0<r\le1$ with $G_c(r)<\frac12$ all terms are non-negative, and $H(k)\le r^{-k}(1+G_c(r))/(1-2G_c(r))$. Take $r:=\bigl((3-1/k)/2\bigr)^{1/(2n)}-1$. Then $0<r\le1$, $G_c(r)=(1-1/k)/2$ and $(1+G_c(r))/(1-2G_c(r))=(3k-1)/2$. Further $r\ge\ln\bigl((3-1/k)/2\bigr)/(2n)$, and $\ln\bigl((3-1/k)/2\bigr)=\ln1.5+\ln(1-1/(3k))\ge\ln1.5-1/(3k-1)$, because $\ln(1-u)\ge-u/(1-u)$. With $w:=1/((3k-1)\ln1.5)\le1/(5\cdot0.405464)\le0.493263<1$ this reads $1/r\le\mathsf g\,n/(1-w)$. And $(1-w)^{-k}\le\exp(kw/(1-w))=\exp\bigl(1/(3\ln1.5-(1+\ln1.5)/k)\bigr)$, which is non-increasing in $k$. At $k=2$ the denominator is at least $1.216392-0.702733=0.513659$, the exponent at most $1.946817$, and $e^{1.946817}\le7.007$ (one route: $e^2\cdot e^{-0.053183}\le7.389057\cdot0.948207$; another: $e^{1.9}\cdot e^{0.046817}\le6.685895\cdot1.047931$). So $H(k)\le7.007\cdot\frac{3k-1}2\,(\mathsf g\,n)^k\le11\,k\,(\mathsf g\,n)^k$.

\emph{Step 4: positions and axis expressions.} Let $n\ge4$ and $D':=\max(D,2)$. By Step~1 of the proof of Theorem~\ref{thm:LB}, every position $p$, having $d(p)\le D$, is the image of one of the at most $24$ elements $p_0$ of the solved set under a word $w'$ of length at most $D$. The position reached from $p_0$ by $w'$ is determined by $p_0$ and by the sticker permutation $\wt{w'}$. This holds in both conventions, because a position is a function of the arrangement of the stickers: a move acts on stickers by~\eqref{eq:move} and a word by the composition of these permutations; with identical centres a position is the colour at each sticker place; with labelled centres it records in addition which labelled cubie is where, and a cubie is located by its stickers (a centre cubie carries one sticker, Step~3a of the proof of Theorem~\ref{thm:LB}); and the one thing that a sticker permutation does not see, the turning in place of a fixed centre cubie for odd $n$, is what the labelled convention ignores (Section~\ref{sec:model}). So by Step~1 the number of positions is at most $24\,H(D)\le24\,H(D')$. There are at least $A^{N^2}$ positions (Steps~2 and~3 of the proof of Theorem~\ref{thm:LB}). With Step~3 for $k=D'$:
\[
A^{N^2}\ \le\ 24\,H(D')\ \le\ 264\,D'\,(\mathsf g\,n)^{D'}\,,\qquad\text{that is,}\qquad N^2\ln A\ \le\ D'\,a_c+\ln(264D')\,,
\]
where $a_c:=\ln(\mathsf g\,n)=\ln n+\alpha_c$.

\emph{Step 5: solving for $D'$.} Put $D_c^*(n):=\bigl[N^2\ln A-\ln(264N^2\ln A/a_c)\bigr]/a_c$. Then $D'\ge D_c^*(n)$, by the argument of Step~4 of the proof of~\cite[Theorem~4.4]{Sq} with the increasing function $t\mapsto ta_c+\ln(264t)$; the logarithm in the numerator is non-negative because $n\le5N$ gives $a_c\le\ln(5\mathsf gN)\le\ln(25N)\le25N/e<264N^2\ln A$.

\emph{Step 6: $n\ge100$.} We use $35.7164\le\ln A\le54.0916$; the two values, $\ln(24!/24^6)=35.716406\ldots$ and $\ln(24!/2)=54.091582\ldots$, are numerical evaluations (they are $4c_\ID$ and $4c_\MK$, with $c_\ID\approx8.929102$ and $c_\MK\approx13.522896$ as printed in Section~\ref{sec:intro}), and they enter only the bound for $\omega_c$ and the check that $D_c^*(n)>2$, both with a wide margin. Put $\omega_c:=\ln(264N^2\ln A/a_c)/(N^2\ln A)\ge0$. Then $D_c^*(n)\ln n/(\frac14\ln A\cdot n^2)=(4N^2/n^2)\cdot(\ln n/a_c)\cdot(1-\omega_c)$. Since $N\ge(n-3)/2$ we have $4N^2/n^2\ge(1-3/n)^2\ge1-6/n$, and $\ln n/a_c\ge1-\alpha_c/\ln n$, where $\alpha_c/\ln n\le1.595868/4.605170<0.35$. And $\omega_c\le1/n$: since $a_c\ge\ln100+1.59>6.19$ and $N\le n/2$, $264N^2\ln A/a_c\le264\cdot54.0916\,n^2/(4\cdot6.19)<577\,n^2$; $\ln577\le6.357843$; and $4n\,(6.357843+2n/21)\le25.431372\,n+0.380953\,n^2\le35.7164\cdot0.9409\,n^2\le(n-3)^2\ln A$ for $n\ge100$. Hence
\[
\frac{D_c^*(n)\,\ln n}{\frac14\ln A\cdot n^2}\ \ge\ 1-\frac{\alpha_c}{\ln n}-\frac7n\ >\ 0.58\,,
\]
and $\frac14\ln A\cdot n^2/\ln n\ge8.9291\cdot10^4/4.605171>19000$ for $n\ge100$, so $D_c^*(n)>2$. By Step~5, $D'\ge D_c^*>2$, hence $D'=D$, and $1+e_c(n)\ge1-\alpha_c/\ln n-7/n$.

\emph{The number $\alpha_c$.} We use $1.0986122\le\ln3\le1.0986123$ and $0.6931471\le\ln2\le0.6931472$, so that $0.4054650\le\ln1.5\le0.4054652$. Then $\alpha_c=\ln(2/\ln1.5)\le\ln(2/0.4054650)\le1.595868$, because $2e^{-1.595868}\le0.4054650$ (it is $0.40546496\ldots$); and $\alpha_c\ge\ln(2/0.4054652)\ge1.595867$, because $2e^{-1.595867}\ge0.4054653$ (it is $0.40546536\ldots$). Also $\mathsf g=2/\ln1.5=4.932607$ to six places.
\end{proof}

Theorem~\ref{thm:LB} has $\ln6\approx1.791759$ in the place where Theorem~\ref{thm:RATEC} has $\alpha_c\approx1.595868$. The leading constants are not changed.

\paragraph{A comparison of the lower bounds.}
For $n\ge100$ the paper gives three lower bounds for the same diameter $D$, in either convention and with $A$ and $D$ as above:
\begin{align*}
P(n)&\ :=\ \frac{\ln A}4\,\frac{n^2}{\ln n}\Bigl(1-\frac{\alpha_c}{\ln n}-\frac7n\Bigr)\,,\\
T(n)&\ :=\ \frac{N^2\ln A-\ln24}{\ln(6n)}-1\,,\\
D_c^*(n)&\ =\ \frac{N^2\ln A-\ln(264N^2\ln A/a_c)}{a_c}\,,\qquad a_c=\ln n+\alpha_c\,.
\end{align*}
Here $P(n)$ is the bound printed in Theorem~\ref{thm:RATEC}, $T(n)$ is the bound~\eqref{eq:LBID} or~\eqref{eq:LBMK} of Theorem~\ref{thm:LB}, and $D_c^*(n)$ is the bound reached in Step~5 of the proof of Theorem~\ref{thm:RATEC}; that proof shows $D\ge D_c^*(n)\ge P(n)$ for $n\ge100$ (Steps~5 and~6). At $n=1000$, with every value rounded down to one decimal: with identical centres, $P=984\,943.3$, $T=1\,022\,287.9$ and $D_c^*=1\,045\,836.7$; with labelled centres, $P=1\,491\,671.4$, $T=1\,548\,229.5$ and $D_c^*=1\,583\,894.1$. In both conventions:
(i) $P(n)<T(n)$ for $100\le n\le2\,180\,000$;
(ii) $P(n)>T(n)$ for $n\ge2\,200\,000$;
(iii) $D_c^*(n)>T(n)$ for $n\ge100$.
So the bound of Step~5 is at least as strong as $P(n)$ and as $T(n)$ at every $n\ge100$, while the printed bound is the weaker of the two up to $n=2\,180\,000$ and the stronger from $n=2\,200\,000$ on. The values at $n=1000$ are computed with interval arithmetic; (i) to (iii) are proved as follows.

\begin{proof}[Proof of (i) to (iii)]
Write $x:=\ln n$, $\beta:=\ln6$, $\alpha:=\alpha_c$ and $u:=\frac14\ln A$. We use $1.595867\le\alpha\le1.595868$ (Theorem~\ref{thm:RATEC}), $1.7917594\le\beta\le1.7917595$ (the lower bound is a numerical value, used also in~\cite{Sq}; the upper bound is the sum of the upper bounds for $\ln2$ and $\ln3$ used in the proof of Theorem~\ref{thm:RATEC}), and $\ln A\ge35.7164$, so that $u\ge8.929$, in both conventions (Step~6 of the proof of Theorem~\ref{thm:RATEC}). Then $P(n)=un^2/x-u\alpha n^2/x^2-7un/x$.

(i) Since $2N\ge n-3$, we have $4N^2\ge(n-3)^2>n^2-6n$, and $\ln24<\ln(6n)=x+\beta$; so $T(n)>u(n^2-6n)/(x+\beta)-2$. Hence
\[
T(n)-P(n)\ >\ \frac{u\,n^2\,\bigl(\alpha\beta-(\beta-\alpha)x\bigr)}{x^2(x+\beta)}+u\,n\Bigl(\frac7x-\frac6{x+\beta}\Bigr)-2\,.
\]
The middle term is at least $un/x$, and $un/x\ge8.929\cdot100/4.6052>190>2$ for $n\ge100$, because $n/\ln n$ increases for $n\ge e$. The term with $n^2$ is non-negative as long as $x\le\alpha\beta/(\beta-\alpha)$. This quotient increases with $\alpha$ and decreases with $\beta$, so it is at least $1.595867\cdot1.7917595/(1.7917595-1.595867)>14.5968$, while $\ln2\,180\,000<14.5949$. So $T(n)>P(n)$ for $100\le n\le2\,180\,000$.

(ii) Since $2N\le n-2$, we have $T(n)<4uN^2/(x+\beta)<un^2/(x+\beta)$. Hence
\[
P(n)-T(n)\ >\ \frac{u\,n}x\Bigl(\frac{n\bigl((\beta-\alpha)x-\alpha\beta\bigr)}{x(x+\beta)}-7\Bigr)\,,
\]
and it suffices that $n\bigl((\beta-\alpha)x-\alpha\beta\bigr)\ge7x(x+\beta)$. Here $\beta-\alpha\ge0.1958914$ and $\alpha\beta\le2.8594117$. For $n\ge2\,200\,000$ we have $x\ge14.6039$, so $(\beta-\alpha)x-\alpha\beta\ge0.1958914\cdot14.6039-2.8594117>0.00136$. And $7x(x+\beta)/n\le7x(x+2)/n$, which decreases in $n$ for $x\ge2$, since the derivative of $\ln\bigl(x(x+2)/n\bigr)$ in $n$ is $(1/x+1/(x+2)-1)/n<0$; at $n=2\,200\,000$, where $x\le14.6040$, it is below $0.00078$. So $P(n)>T(n)$ for $n\ge2\,200\,000$.

(iii) Put $K:=N^2\ln A$ and $a:=a_c=x+\alpha$. Then
\[
D_c^*(n)-T(n)\ =\ \frac{K(\beta-\alpha)}{a\,(x+\beta)}-\frac{\ln(264K/a)}a+\frac{\ln24}{x+\beta}+1\ >\ \frac1a\Bigl(\frac{(\beta-\alpha)K}{x+\beta}-\ln\frac{264K}a\Bigr)\,.
\]
For $n\ge100$ we have $N\ge49$ and $a>6.19$ (Step~6 of the proof of Theorem~\ref{thm:RATEC}), and $x+\beta=\ln(6n)\le\ln(12N+18)\le\ln(13N)$. Since $264/6.19<42.66$ and $\ln42.66<3.76$, it suffices that
\[
\frac{(\beta-\alpha)K}{\ln(13N)}-\ln K\ \ge\ 3.76\,.
\]
The left side increases in $K$ for $K\ge\ln(13N)/(\beta-\alpha)$, and $K\ge35.7164N^2\ge66.4N\ge13N/(\beta-\alpha)>\ln(13N)/(\beta-\alpha)$. So it suffices to take $K=35.7164N^2$. With $(\beta-\alpha)\cdot35.7164\ge6.9965$, $\ln35.7164<3.5758$ and $\ln13<2.565$, the condition then follows from
\[
6.9965\,N^2\ \ge\ (2\ln N+7.3358)(\ln N+2.565)\,.
\]
Since $\ln N\le N/4$ for $N\ge9$, the right side is at most $(N/2+7.3358)(N/4+2.565)\le N^2/8+3.11645\,N+18.8164$, which is at most $0.2\,N^2$ for $N\ge49$. So $D_c^*(n)>T(n)$ for $n\ge100$.
\end{proof}

\subsection{Option lists given by a rule for five covering types}
\label{sec:rules}

This subsection gives covers that are given by a rule and are shorter, per column, than the lists of Theorem~\ref{thm:ID4}, for five of the ten covering types of Section~\ref{sec:IDlim}: for $\mathsf o_7$ and $\mathsf o_6$ with blocks of ten columns, for $\mathsf o_5$ with blocks of eleven columns, and for $\mathsf p_{10}$ and $\mathsf p_{20}$ with blocks of two columns. It has four parts: a frame (Lemmas~\ref{lem:ruleframe} and~\ref{lem:ruleproj}); the one-position types, where a list is the set of solutions of linear congruences, with a criterion for covers, bounds on the number of columns, a $2\times10$ matrix $\Gamma_7$ over $\mathbb Z/7$ that meets the criterion (Theorem~\ref{thm:ruleM7}), and a $3\times11$ matrix $\Upsilon_{11}$ over $\mathbb Z/5$ that meets it (Theorem~\ref{thm:ruleA11}); the pair types, where a rule on the ten edges of the complete graph on five vertices gives a cover of $\mathsf p_{10}^2$ (Lemma~\ref{lem:ruleC135}) and a blow-up of it gives a cover of $\mathsf p_{20}^2$ (Corollary~\ref{cor:ruleC20}); and a fifth explicit scheme (Theorem~\ref{thm:ID5}). No list of this subsection is printed as a table: each is given by a rule.

We use the notation of Definition~\ref{def:incidence}. For a state $a$ of an incidence structure $\cS=(\cA,\cB,V)$ let $V(a)\subseteq\cB$ be the set of the options valid in $a$. A joint state $(a_1,\dots,a_\sfb)$ of $\cS^\sfb$ has the valid joint options $V(a_1)\times\dots\times V(a_\sfb)$, its \emph{box}, as in Section~\ref{sec:ID}; so a cover of $\cS^\sfb$ is a set of joint options that meets every box.

\paragraph{The frame.}

\begin{lemma}[A map onto every box]\label{lem:ruleframe}
Let $\cS=(\cA,\cB,V)$ be an incidence structure whose set of states $\cA$ is non-empty, let $\sfb\ge1$, let $G$ be a finite non-empty set, and let $\Phi:\cB^\sfb\to G$ be a map with $\Phi\bigl(V(a_1)\times\dots\times V(a_\sfb)\bigr)=G$ for every joint state $(a_1,\dots,a_\sfb)$. Then:
\begin{enumerate}[label=(\alph*)]
\item every fibre $\Phi^{-1}(g)$, $g\in G$, is a cover of $\cS^\sfb$;
\item some fibre has at most $\lfloor|\cB|^\sfb/|G|\rfloor$ elements;
\item $|G|\le|V(a_1)|\cdots|V(a_\sfb)|$ for every joint state; in particular $|G|\le\nu^\sfb$ if every state has exactly $\nu$ valid options.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $g\in G$ and let $(a_1,\dots,a_\sfb)$ be a joint state. $\Phi$ maps its box onto $G$, so some $x$ in the box has $\Phi(x)=g$; this $x$ lies in $\Phi^{-1}(g)$ and is valid in the joint state. (b) The $|G|$ fibres are disjoint and their union is $\cB^\sfb$, so their sizes add up to $|\cB|^\sfb$, and the least of them is at most the mean $|\cB|^\sfb/|G|$; it is an integer, so it is at most $\lfloor|\cB|^\sfb/|G|\rfloor$. By (a) that fibre is a cover. (c) $G$ is the image of the box, so it has at most as many elements as the box. A joint state exists because $\cA$ is non-empty; for the last claim take any one.
\end{proof}

So a fibre of such a map is a cover with at most $\lfloor|\cB|^\sfb/|G|\rfloor$ joint options, that is, with at most $\ln|\cB|-\frac1\sfb\ln|G|$ nats per column. By (c) this bound is never below $\ln(|\cB|/\nu)=\ln\tau$ for a regular structure, and it comes close to $\ln\tau$ when $|G|$ is close to $\nu^\sfb$.

\begin{lemma}[Projections]\label{lem:ruleproj}
Let $\cS$ have a non-empty set of states, let $\cC$ be a cover of $\cS^\sfb$, and let $1\le\beta\le\sfb$. The set of the tuples $(x_1,\dots,x_\beta)$ for which some tuple of $\cC$ has the entries $x_1,\dots,x_\beta$ in the coordinates $1$ to $\beta$ is a cover of $\cS^\beta$ with at most $|\cC|$ elements.
\end{lemma}

\begin{proof}
Let $(a_1,\dots,a_\beta)$ be a joint state of $\cS^\beta$, and choose any states $a_{\beta+1},\dots,a_\sfb$, which exist since $\cA\ne\emptyset$. Some $x\in\cC$ is valid in $(a_1,\dots,a_\sfb)$, so $(x_1,\dots,x_\beta)$ is valid in $(a_1,\dots,a_\beta)$. The set has at most $|\cC|$ elements, since it is the image of $\cC$ under a map.
\end{proof}

\paragraph{One-position types: lists given by congruences.}
Let $\mathfrak p$ be a prime, $\mathbb F:=\mathbb Z/\mathfrak p$ and $\mathbb F^*:=\mathbb F\setminus\{0\}$. For integers $1\le r\le\sfb$ let $H$ be an $r\times\sfb$ matrix over $\mathbb F$ with columns $h_1,\dots,h_\sfb\in\mathbb F^r$, so that $Hx=\sum_jx_jh_j$ for $x\in\mathbb F^\sfb$. For $s\in\mathbb F^r$ and $d\in(\mathbb F^*)^\sfb$ put
\[
\cC_s(H):=\{x\in\mathbb F^\sfb:\ Hx=s\}\,,\qquad\Sigma(H,d):=\Bigl\{\sum_{j\in J}d_jh_j:\ J\subseteq\{1,\dots,\sfb\}\Bigr\}\,.
\]
We call $H$ \emph{good} if $\Sigma(H,d)=\mathbb F^r$ for every $d\in(\mathbb F^*)^\sfb$. More generally, if $W$ is a subspace of $\mathbb F^r$ of dimension at least $1$, a finite sequence $g_1,\dots,g_c$ of vectors of $W$ is \emph{good in $W$} if $\{\sum_{j\in J}d_jg_j:J\subseteq\{1,\dots,c\}\}=W$ for every $d\in(\mathbb F^*)^c$; so $H$ is good when its columns are good in $\mathbb F^r$. A good $H$ has rank $r$, since $\Sigma(H,d)$ lies in the span of the columns.

The options of $\cS_{\rm one}(u)$ are the points of $[u]$. An injective map $\mathrm{lab}:[u]\to\mathbb F$ with image $L$ carries $\cS_{\rm one}(u)$ onto the structure whose options are the elements of $L$, whose states are the $2$-subsets of $L$, and in which an element is valid in a $2$-subset if it lies in it. We use this with $u\le\mathfrak p$ and $\mathrm{lab}=\mathrm{res}$, $\mathrm{res}(i):=i\bmod\mathfrak p$, the residue map of Lemma~\ref{lem:LIST}, which is injective on $[u]$; and we call a set of tuples of labels a cover when the tuples of points of $[u]$ with these labels form one. In labels a box of $\cS_{\rm one}(u)^\sfb$ is a set $\prod_j\{x_j,x_j+d_j\}$ with $x_j,x_j+d_j\in L$ and $d_j\in\mathbb F^*$, that is the set of the points $x+\sum_{j\in J}d_je_j$, $J\subseteq\{1,\dots,\sfb\}$, with $e_j$ the unit vectors; and its image under $H$ is
\[
H\Bigl(\prod_j\{x_j,x_j+d_j\}\Bigr)=Hx+\Sigma(H,d)\,.
\]

\begin{lemma}[The criterion]\label{lem:rulecrit}
Let $u=\mathfrak p$, so that $\mathrm{res}$ is a bijection of $[\mathfrak p]$ onto $\mathbb F$, let $1\le r\le\sfb$, let $H$ have rank $r$, and let $s\in\mathbb F^r$. Then $\cC_s(H)$ is a cover of $\cS_{\rm one}(\mathfrak p)^\sfb$ if and only if $H$ is good. In that case $|\cC_s(H)|=\mathfrak p^{\sfb-r}$ and $\mathfrak p^r\le2^\sfb$, so that the cost per column, $(1-r/\sfb)\ln\mathfrak p$, is at least $\ln(\mathfrak p/2)=\ln\tau$.
\end{lemma}

\begin{proof}
If $H$ is good, the image of every box is $Hx+\Sigma(H,d)=\mathbb F^r$, which contains $s$, so $\cC_s(H)$ meets every box. Conversely, let $\cC_s(H)$ be a cover, and let $d\in(\mathbb F^*)^\sfb$ and $t\in\mathbb F^r$. Since $H$ has rank $r$, there is $x\in\mathbb F^\sfb$ with $Hx=s-t$. Every $2$-subset of $\mathbb F$ is a state, because $u=\mathfrak p$; so each $\{x_j,x_j+d_j\}$ is a state, and $\prod_j\{x_j,x_j+d_j\}$ is a box. Some point of $\cC_s(H)$ lies in it: $Hx+\sum_{j\in J}d_jh_j=s$ for some $J$, that is $t\in\Sigma(H,d)$. So $H$ is good. Finally $\cC_s(H)$ is a coset of the kernel of $H$, which has $\mathfrak p^{\sfb-r}$ elements; $\Sigma(H,d)$ has at most $2^\sfb$ elements, one for each $J$; and $\tau=\mathfrak p/2$ by Lemma~\ref{lem:REG}(b).
\end{proof}

\begin{remark}[Invariances]\label{rem:ruleinv}
Whether $H$ is good does not change if $H$ is replaced by $AH$ with $A$ an invertible $r\times r$ matrix, if the columns are permuted, or if a column is multiplied by an element of $\mathbb F^*$, which is absorbed in $d_j$. Replacing $d_j$ by $-d_j$ replaces $\Sigma(H,d)$ by its translate $\Sigma(H,d)-d_jh_j$, because $\{0,-d_jh_j\}=\{0,d_jh_j\}-d_jh_j$; so the size of $\Sigma(H,d)$ does not change. Hence, for $\mathfrak p$ odd, $H$ is good as soon as $\Sigma(H,d)=\mathbb F^r$ for every $d\in\{1,\dots,(\mathfrak p-1)/2\}^\sfb$. A zero column adds nothing to $\Sigma(H,d)$.
\end{remark}

\begin{lemma}[Labels in a subset]\label{lem:rulecritL}
Let $2\le u\le\mathfrak p$, let $L:=\mathrm{res}([u])$, and let $H$ be good, of rank $r$. Then for every $s\in\mathbb F^r$ the set $\cC_s(H)\cap L^\sfb$ is a cover of $\cS_{\rm one}(u)^\sfb$, and for some $s$ it has at most $\lfloor u^\sfb/\mathfrak p^r\rfloor$ elements, that is at most $\ln u-(r/\sfb)\ln\mathfrak p$ nats per column.
\end{lemma}

\begin{proof}
A box is a set $\prod_j\{x_j,x_j+d_j\}\subseteq L^\sfb$ with $d_j\in\mathbb F^*$, and its image under $H$ is $Hx+\Sigma(H,d)=\mathbb F^r$. So the map $x\mapsto Hx$ on $L^\sfb$ maps every box onto $G:=\mathbb F^r$, and Lemma~\ref{lem:ruleframe}(a), (b) applies, with $|L|^\sfb=u^\sfb$ options and $|G|=\mathfrak p^r$; the fibres are the sets $\cC_s(H)\cap L^\sfb$.
\end{proof}

For $u=\mathfrak p$ this is the ``if'' half of Lemma~\ref{lem:rulecrit}. For $u<\mathfrak p$ only this half is claimed: the converse in Lemma~\ref{lem:rulecrit} uses every $2$-subset of $\mathbb F$ as a state. The excess over $\ln\tau=\ln(u/2)$ of the bound of Lemma~\ref{lem:rulecritL} is $(\log_\mathfrak p2-r/\sfb)\ln\mathfrak p$, the same as for $u=\mathfrak p$. The next lemma bounds $r/\sfb$ for good matrices.

\begin{lemma}[Hyperplanes]\label{lem:ruleslice}
Let $H$ be good, with $r\ge2$ rows. Let $W$ be a subspace of $\mathbb F^r$ of dimension $r-1$, let $f:\mathbb F^r\to\mathbb F$ be a linear form with kernel $W$, let $N:=\{j:h_j\notin W\}$ and $n:=|N|$, and let $c:=\sfb-n$ be the number of columns in $W$, zero columns included. Then:
\begin{enumerate}[label=(\roman*)]
\item $n\ge\mathfrak p-1$;
\item if $n=\mathfrak p-1$, the $c$ columns in $W$ are good in $W$;
\item if $n=\mathfrak p$, the $c$ columns in $W$ together with $w:=\sum_{j\in N}h_j/f(h_j)$, which lies in $W$, are good in $W$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\lambda\in\mathbb F^*$, put $d_j:=\lambda/f(h_j)$ for $j\in N$, and let the $d_j$ with $j\notin N$ be any elements of $\mathbb F^*$. Then $f\bigl(\sum_{j\in J}d_jh_j\bigr)=\lambda\,|J\cap N|$ in $\mathbb F$. (i) The values of $f$ on $\Sigma(H,d)$ are the elements $\lambda m$ with $0\le m\le n$. Since $H$ is good and $f$ is onto, they are all of $\mathbb F$, so $n+1\ge\mathfrak p$. (ii), (iii) A vector $t\in W$ lies in $\Sigma(H,d)$, so $t=\sum_{j\in J}d_jh_j$ with $\lambda|J\cap N|=0$ in $\mathbb F$, that is, $\mathfrak p$ divides $|J\cap N|$. If $n=\mathfrak p-1$, then $J\cap N=\emptyset$, and $t$ is a sum of scaled columns in $W$; since $t$ and the $d_j$ with $j\notin N$ are arbitrary, the columns in $W$ are good in $W$. If $n=\mathfrak p$, then $J\cap N$ is $\emptyset$ or $N$, and $\sum_{j\in N}d_jh_j=\lambda w$; here $f(w)=\sum_{j\in N}1=\mathfrak p=0$, so $w\in W$. So $t$ is a sum of scaled columns in $W$, plus $0$ or $\lambda w$; since $t$, the $d_j$ with $j\notin N$ and $\lambda\in\mathbb F^*$ are arbitrary, the columns in $W$ together with $w$ are good in $W$.
\end{proof}

\emph{Dimension one.} A sequence that is good in a subspace $W=\mathbb F g$ of dimension $1$ has at least $\mathfrak p-1$ non-zero vectors. Indeed, scale each non-zero vector $g_j=c_jg$ by $d_j:=1/c_j$, so that it becomes $g$; zero vectors add nothing; so the subset sums are $0,g,2g,\dots,c'g$, where $c'$ is the number of non-zero vectors, and they fill $W$ only if $c'+1\ge\mathfrak p$. For $r=1$ this says that a good $1\times\sfb$ matrix has at least $\mathfrak p-1$ non-zero entries, so that $r/\sfb\le1/(\mathfrak p-1)$; and Lemma~\ref{lem:CD}(ii) shows that the $1\times(\mathfrak p-1)$ matrix with all entries $1$ is good, which gives the sum lists of Lemma~\ref{lem:LIST}.

\begin{corollary}[Two rows]\label{cor:ruletwo}
Let $H$ be good, with $r=2$ rows and $\sfb\le2\mathfrak p-3$ columns. Then every line $\ell$ of $\mathbb F^2$ through $0$ contains at most $\sfb-\mathfrak p-1$ columns of $H$, zero columns included.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:ruleslice} with $W=\ell$. By (i), $n\ge\mathfrak p-1$. If $n=\mathfrak p-1$, then by (ii) the $c$ columns in $\ell$ are good in $\ell$, so $c\ge\mathfrak p-1$ by the case of dimension one, and $\sfb=n+c\ge2\mathfrak p-2$. If $n=\mathfrak p$, then by (iii) the $c+1$ vectors are good in $\ell$, so $c+1\ge\mathfrak p-1$, and $\sfb=\mathfrak p+c\ge2\mathfrak p-2$. Both contradict $\sfb\le2\mathfrak p-3$. So $n\ge\mathfrak p+1$, and $\ell$ contains $c=\sfb-n\le\sfb-\mathfrak p-1$ columns.
\end{proof}

\begin{corollary}[Two rows modulo $5$]\label{cor:rulefive}
Every good matrix with two rows over $\mathbb Z/5$ has at least $8$ columns. Consequently, for $u=\mathfrak p=5$, a cover $\cC_s(H)$ whose matrix $H$ has one or two rows and full rank costs at least $\frac34\ln5=\frac14\ln125$ nats per column, which is the cost of the sum list $\Sigma_{5,5}$ of Theorem~\ref{thm:ID4}.
\end{corollary}

\begin{proof}
Let $H$ be good, with two rows and $\sfb\le7=2\mathfrak p-3$ columns. By Corollary~\ref{cor:ruletwo} each of the six lines through $0$ contains at most $\sfb-6\le1$ columns. A zero column lies on every line; with it every line would already be full, so that no non-zero column could lie on any line; since every non-zero column lies on some line, every column would be zero, against rank $2$. So $H$ has no zero column and at most one column on each line; hence $\sfb\le6$, and then each line contains at most $\sfb-6\le0$ columns, so that $H$ has no column at all, again against rank $2$. For the cost: let $H$ have $r\in\{1,2\}$ rows and rank $r$. Then $\cC_s(H)$ is a cover only if $H$ is good (Lemma~\ref{lem:rulecrit}), and it costs $(1-r/\sfb)\ln5$ per column. For $r=2$ we have just shown $r/\sfb\le\frac14$; for $r=1$ the case of dimension one gives $\sfb\ge4$.
\end{proof}

So no list $\cC_s(H)$ whose matrix has one or two rows and full rank does better than $\Sigma_{5,5}$ for the type $\mathsf o_5$. Three rows do better: Theorem~\ref{thm:ruleA11} below gives a good $3\times11$ matrix over $\mathbb Z/5$, and the fifth scheme uses its lists. For three or more rows we have no lower bound of this kind.

\begin{corollary}[Two rows, $\mathfrak p\ge7$]\label{cor:ruleseven}
Let $\mathfrak p\ge7$, and let $H$ be good, with two rows and $\sfb$ columns.
\begin{enumerate}[label=(\alph*)]
\item If $\sfb\le2\mathfrak p-3$, then $\sfb\ge\mathfrak p+3$.
\item In every case $2/\sfb\le2/(\mathfrak p+3)$.
\item For $\mathfrak p=7$, $\sfb\ge10$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $z$ be the number of zero columns and $m_\ell$ the number of non-zero columns on the line $\ell$. There are $\mathfrak p+1$ lines through $0$, and $\sum_\ell m_\ell=\sfb-z$. By Corollary~\ref{cor:ruletwo}, $m_\ell+z\le\sfb-\mathfrak p-1$ for every $\ell$. Summing over the lines gives $\sfb-z+(\mathfrak p+1)z\le(\mathfrak p+1)(\sfb-\mathfrak p-1)$, hence $\sfb\le(\mathfrak p+1)(\sfb-\mathfrak p-1)$, that is $\mathfrak p\,\sfb\ge(\mathfrak p+1)^2$, and $\sfb\ge\mathfrak p+2+1/\mathfrak p>\mathfrak p+2$. (b) If $\sfb\le2\mathfrak p-3$, this is (a). If $\sfb\ge2\mathfrak p-2$, then $2/\sfb\le1/(\mathfrak p-1)\le2/(\mathfrak p+3)$, because $2(\mathfrak p-1)\ge\mathfrak p+3$ for $\mathfrak p\ge5$. (c) If $\sfb\le11=2\cdot7-3$, (a) gives $\sfb\ge10$; otherwise $\sfb\ge12$.
\end{proof}

So for $\mathfrak p=7$ a good matrix with two rows has $r/\sfb\le\frac15$, and the matrix $\Gamma_7$ below attains $\frac15$ with ten columns.

\paragraph{The matrix $\Gamma_7$.}
For an odd prime $\mathfrak p$ let $\Gamma_\mathfrak p$ be the $2\times(\mathfrak p+3)$ matrix over $\mathbb F$ whose columns are $(1,0)$ twice, $(0,1)$ twice, and $(1,s)$ for $s=1,\dots,\mathfrak p-1$. For $\mathfrak p=7$,
\[
\Gamma_7=\begin{pmatrix}1&1&0&0&1&1&1&1&1&1\\0&0&1&1&1&2&3&4&5&6\end{pmatrix}\qquad\text{over }\mathbb F_7:=\mathbb Z/7\,.
\]
The columns of $\Gamma_\mathfrak p$ meet each of the $\mathfrak p+1$ lines of $\mathbb F^2$ through $0$, the two axes twice and every other line once. We write them as one column on each line, the vectors $(1,s)$ with $s\in\mathbb F$ and $(0,1)$, together with a second $(1,0)$ and a second $(0,1)$. A scaling $d$ of $\Gamma_\mathfrak p$ is then given by weights $w(s)\in\mathbb F^*$, $s\in\mathbb F$, and by $\mu,\alpha_1,\alpha_2\in\mathbb F^*$, and the scaled columns are
\[
u_s:=w(s)\,(1,s)\ \ (s\in\mathbb F)\,,\qquad u_\infty:=(0,\mu)\,,\qquad(\alpha_1,0)\,,\qquad(0,\alpha_2)\,.
\]
Let $P\subseteq\mathbb F^2$ be the set of the subset sums of the $\mathfrak p+1$ vectors $u_s$ and $u_\infty$, and $M:=\mathbb F^2\setminus P$. For $z\in\mathbb F$ let
\[
S_z:=\Bigl\{\sum_{s\in J}w(s)\,s:\ J\subseteq\mathbb F,\ \sum_{s\in J}w(s)=z\Bigr\}\,,
\]
the second coordinates of the subset sums of the vectors $u_s$ that lie on the line $\{z\}\times\mathbb F$. Then $P$ meets this line in the points $(z,y)$ with $y\in S_z\cup(S_z+\mu)$.

\begin{lemma}[Reduction to rectangles]\label{lem:rulerect}
$\Sigma(\Gamma_\mathfrak p,d)=P+\{0,(\alpha_1,0)\}+\{0,(0,\alpha_2)\}$, and this is all of $\mathbb F^2$ if and only if $M$ contains no rectangle $\{v,\ v+(\alpha_1,0),\ v+(0,\alpha_2),\ v+(\alpha_1,\alpha_2)\}$. In particular $\Gamma_\mathfrak p$ is good if, for all weights and all $\mu$, the set $M$ contains no rectangle $\{v,v+(a,0),v+(0,e),v+(a,e)\}$ with $a,e\in\mathbb F^*$.
\end{lemma}

\begin{proof}
The equation holds because a set of columns is a set of the $\mathfrak p+1$ vectors together with a set of the two others. A point $t$ is not in $\Sigma(\Gamma_\mathfrak p,d)$ exactly when none of $t$, $t-(\alpha_1,0)$, $t-(0,\alpha_2)$, $t-(\alpha_1,\alpha_2)$ lies in $P$, that is, when the rectangle with the corner $v:=t-(\alpha_1,\alpha_2)$ lies in $M$.
\end{proof}

\begin{lemma}[Equal weights]\label{lem:ruleN}
Let $\mathfrak p$ be odd, let $\lambda,\mu\in\mathbb F^*$, and let $w(s)=\lambda$ for every $s\in\mathbb F$. Then $M=\{0\}\times(\mathbb F\setminus\{0,\mu\})$; so $M$ has $\mathfrak p-2$ points, all on the line $\{0\}\times\mathbb F$.
\end{lemma}

\begin{proof}
A set $J\subseteq\mathbb F$ gives the sum $\lambda\bigl(|J|,\sum_{s\in J}s\bigr)$ of the vectors $u_s$, $s\in J$, with $|J|$ read in $\mathbb F$. On the line $\{0\}\times\mathbb F$ we have $|J|\equiv0\pmod{\mathfrak p}$, so $J=\emptyset$ or $J=\mathbb F$; and $\sum_{s\in\mathbb F}s=\mathfrak p(\mathfrak p-1)/2\equiv0$ because $\mathfrak p$ is odd. So $S_0=\{0\}$, and $P$ meets this line in $(0,0)$ and $(0,\mu)$. On the line $\{\lambda m\}\times\mathbb F$ with $1\le m\le\mathfrak p-1$ we have $|J|=m$, and replacing $J$ by $J+1=\{s+1:s\in J\}$, again a set of $m$ elements, adds $\lambda m\ne0$ to $\lambda\sum_{s\in J}s$. So $S_{\lambda m}$ is invariant under the translation by $\lambda m$, which generates $\mathbb F$; it is not empty, so it is all of $\mathbb F$. As $m$ runs over $1,\dots,\mathfrak p-1$, $\lambda m$ runs over $\mathbb F^*$.
\end{proof}

The following inequality gave Lemma~\ref{lem:CD} its name but was not used there. Here it is used, so we prove it.

\begin{lemma}[The Cauchy--Davenport inequality]\label{lem:ruleCD}
For non-empty sets $X,Y\subseteq\mathbb F$, $|X+Y|\ge\min(\mathfrak p,|X|+|Y|-1)$.
\end{lemma}

\begin{proof}
By induction on $|Y|$; for $|Y|=1$ it is clear. Let $|Y|\ge2$. A translation of $Y$ translates $X+Y$, so we may assume $0\in Y$. Suppose that some $x_0\in X$ has $Y\not\subseteq X-x_0$, and put $X':=X\cup(Y+x_0)$ and $Y':=Y\cap(X-x_0)$. Then $0\in Y'$, since $x_0\in X$, and $Y'\ne Y$, so $1\le|Y'|<|Y|$. Next, $X'+Y'\subseteq X+Y$: for $y'\in Y'$ we have $X+y'\subseteq X+Y$, and $(Y+x_0)+y'=Y+(y'+x_0)\subseteq Y+X$ because $y'+x_0\in X$. And $|X'|+|Y'|=|X|+|Y|$, because $|X\cup(Y+x_0)|=|X|+|Y|-|X\cap(Y+x_0)|$ and $X\cap(Y+x_0)=Y'+x_0$. By induction, $|X+Y|\ge|X'+Y'|\ge\min(\mathfrak p,|X'|+|Y'|-1)=\min(\mathfrak p,|X|+|Y|-1)$. Otherwise $Y\subseteq X-x_0$ for every $x_0\in X$, that is $X+y\subseteq X$, hence $X+y=X$, for every $y\in Y$. Take $y\in Y$ with $y\ne0$: $X$ is invariant under the translation by $y$, which generates $\mathbb F$, so $X=\mathbb F$ and $|X+Y|=\mathfrak p$.
\end{proof}

The weights are \emph{equal up to sign} if there is $\lambda\in\mathbb F^*$ with $w(s)\in\{\lambda,-\lambda\}$ for every $s\in\mathbb F$. We write $K'(\mathfrak p)$ for the statement: \emph{for all weights $w:\mathbb F\to\mathbb F^*$ that are not equal up to sign, $|S_z|\ge\mathfrak p-2$ for every $z\in\mathbb F$.} We prove $K'(7)$ below (Theorem~\ref{thm:ruleK7}); for other primes we make no claim.

\begin{lemma}[From the slices to $\Gamma_\mathfrak p$]\label{lem:ruleGamma}
Let $\mathfrak p$ be an odd prime for which $K'(\mathfrak p)$ holds. Then $\Gamma_\mathfrak p$ is good.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:rulerect} it suffices that, for all weights and all $\mu$, the set $M$ contains no rectangle $\{v,v+(a,0),v+(0,e),v+(a,e)\}$ with $a,e\ne0$. Such a rectangle has points on the two lines $\{v_1\}\times\mathbb F$ and $\{v_1+a\}\times\mathbb F$, and two of its points, $v$ and $v+(0,e)$, lie on one line. \emph{Case 1: the weights are equal up to sign}, $w(s)=\pm\lambda$. Replacing $u_s$ by $-u_s$ translates $P$ by $-u_s$, because $\{0,-u_s\}=\{0,u_s\}-u_s$ (Remark~\ref{rem:ruleinv}); after these replacements all weights equal $\lambda$. So $M$ is a translate of the set of Lemma~\ref{lem:ruleN}, and lies on one line $\{z\}\times\mathbb F$; it contains no rectangle. \emph{Case 2: otherwise.} By $K'(\mathfrak p)$, $|S_z|\ge\mathfrak p-2\ge1$ for every $z$, and by Lemma~\ref{lem:CD}(i), $|S_z\cup(S_z+\mu)|\ge\min(\mathfrak p,|S_z|+1)\ge\mathfrak p-1$. So every line $\{z\}\times\mathbb F$ contains at most one point of $M$, and $M$ contains no rectangle.
\end{proof}

\paragraph{The slices for $\mathfrak p=7$.}
From here on $\mathfrak p=7$ and $\mathbb F=\mathbb F_7$. For $A\subseteq\mathbb F_7$ and an integer $0\le m\le|A|$ let $m^A:=\{\sum_{x\in B}x:\ B\subseteq A,\ |B|=m\}$ be the set of the sums of the subsets of $A$ with $m$ elements.

\begin{lemma}[Sums of $m$ elements]\label{lem:ruleK1}
Let $A\subseteq\mathbb F_7$ have $a$ elements, $1\le a\le6$, and let $0\le m\le a$. Then $|m^A|\ge g(a,m)$, where, listing $g(a,0),\dots,g(a,a)$,
\begin{gather*}
g(1,\cdot)=(1,1),\quad g(2,\cdot)=(1,2,1),\quad g(3,\cdot)=(1,3,3,1),\quad g(4,\cdot)=(1,4,5,4,1),\\
g(5,\cdot)=(1,5,7,7,5,1),\quad g(6,\cdot)=(1,6,7,7,7,6,1).
\end{gather*}
We also put $g(0,0):=1$.
\end{lemma}

\begin{proof}
For $m=0$ and $m=a$ there is one sum; for $m=1$ the sums are the elements of $A$; for $m=a-1$ they are the elements of $\Sigma A-A$, with $\Sigma A$ the sum of the elements of $A$. The map $B\mapsto A\setminus B$ gives $|m^A|=|(a-m)^A|$. An affine map $x\mapsto\alpha x+\gamma$ with $\alpha\ne0$ sends $m^A$ to $\alpha\,m^A+m\gamma$, so $|m^A|$ does not change when $A$ is replaced by its image; these maps act $2$-transitively on $\mathbb F_7$. This leaves $(a,m)=(4,2)$, $(5,2)$, $(6,2)$ and $(6,3)$. A set of six elements is the complement of a point, and a set of five elements the complement of a $2$-set, so each of these is the image of $\{1,\dots,6\}$, respectively $\{2,\dots,6\}$. For $A=\{1,\dots,6\}$ the sums $1+2,1+3,1+4,1+5,1+6,2+6,3+6$ are $\equiv3,4,5,6,0,1,2$, and $1+2+3,1+2+4,1+2+5,1+2+6,1+3+6,1+4+6,2+4+6$ are $\equiv6,0,1,2,3,4,5$: all seven residues. For $A=\{2,\dots,6\}$ the sums $2+3,2+4,2+5,2+6,3+6,4+6,5+6$ are $\equiv5,6,0,1,2,3,4$. A set of three elements is the image of some $\{0,1,c\}$ with $2\le c\le6$; $\{0,1,4\}$ is the image of $\{0,1,2\}$ under $x\mapsto3x+1$, $\{0,1,6\}$ its image under $x\mapsto x+6$, and $x\mapsto1-x$ maps $\{0,1,5\}$ onto $\{0,1,3\}$. So every set of three elements is the image of $\{0,1,2\}$ or of $\{0,1,3\}$, and every set of four elements the image of a complement, $\{3,4,5,6\}$ or $\{2,4,5,6\}$. The sums of two elements of these are $\equiv0,1,2,2,3,4$ and $\equiv6,0,1,2,3,4$, so $|2^A|\ge5$ when $a=4$.
\end{proof}

\begin{lemma}[Reductions]\label{lem:rulered}
Let $w:\mathbb F_7\to\mathbb F_7^*$ be weights.
\begin{enumerate}[label=(R\arabic*),leftmargin=3em]
\item Replacing $w(s)$ by $-w(s)$ for one $s$ does not change the multiset of the sizes $|S_z|$, $z\in\mathbb F_7$. So we may take $w(s)\in\{1,2,3\}$ for every $s$. We put $A_i:=\{s:w(s)=i\}$, $a_i:=|A_i|$ and $\Sigma_i:=\sum_{s\in A_i}s$ for $i=1,2,3$; then $a_1+a_2+a_3=7$ and $\Sigma_1+\Sigma_2+\Sigma_3=\sum_{s\in\mathbb F_7}s=0$.
\item For $t\in\mathbb F_7$ and $\gamma\in\mathbb F_7^*$, moving every slope $s$ to $s+t$, or to $\gamma s$, together with its weight, does not change any $|S_z|$.
\item Multiplying every weight by $2$ and then applying (R1) replaces $(a_1,a_2,a_3)$ by $(a_3,a_1,a_2)$ and permutes the sizes $|S_z|$.
\item With $W:=a_1+2a_2+3a_3$, $|S_z|=|S_{W-z}|$ for every $z$.
\item If $0\le m_i\le a_i$ for $i=1,2,3$ and $m_1+2m_2+3m_3\equiv z\pmod7$, then $S_z$ contains $m_1^{A_1}+2\cdot m_2^{A_2}+3\cdot m_3^{A_3}$, a set with at least $B(m):=\min\bigl(7,\ g(a_1,m_1)+g(a_2,m_2)+g(a_3,m_3)-2\bigr)$ elements.
\end{enumerate}
\end{lemma}

\begin{proof}
(R1) Replacing $u_s$ by $-u_s$ translates the set of the subset sums of the vectors $u_s$ by $-u_s$, because $\{0,-u_s\}=\{0,u_s\}-u_s$. A translation maps each line $\{z\}\times\mathbb F_7$ onto a line of the same kind, so the slices are permuted, each up to a translation. And $\{\pm1,\pm2,\pm3\}=\mathbb F_7^*$. (R2) The linear maps $(x,y)\mapsto(x,y+tx)$ and $(x,y)\mapsto(x,\gamma y)$ map each line $\{z\}\times\mathbb F_7$ onto itself, map $w(s)(1,s)$ to $w(s)(1,s+t)$, respectively $w(s)(1,\gamma s)$, and map $S_z$ to $S_z+tz$, respectively $\gamma S_z$. (R3) The map $(x,y)\mapsto(2x,y)$ maps $w(s)(1,s)$ to $2w(s)\,(1,4s)$, since $2\cdot4\equiv1$, and the line $\{z\}\times\mathbb F_7$ onto $\{2z\}\times\mathbb F_7$, keeping the second coordinates; so it permutes the slices. The weights $1,2,3$ become $2,4,6$, that is $2,-3,-1$, and (R1) makes them $2,3,1$: the slopes of weight $3$ get the weight $1$, those of weight $1$ the weight $2$, and those of weight $2$ the weight $3$. (R4) The map $J\mapsto\mathbb F_7\setminus J$ sends the sets $J$ with $\sum_{s\in J}w(s)=z$ onto those with $\sum_{s\in J}w(s)=W-z$, and changes $\sum_{s\in J}w(s)s$ into $\Psi-\sum_{s\in J}w(s)s$, with $\Psi:=\sum_sw(s)s$; so $S_{W-z}=\Psi-S_z$. (R5) Choose $B_i\subseteq A_i$ with $|B_i|=m_i$ and put $J:=B_1\cup B_2\cup B_3$; then $\sum_{s\in J}w(s)=m_1+2m_2+3m_3\equiv z$ and $\sum_{s\in J}w(s)s=\sum B_1+2\sum B_2+3\sum B_3$. The three sets $m_i^{A_i}$ are not empty, multiplication by $2$ or $3$ is a bijection of $\mathbb F_7$, and Lemma~\ref{lem:ruleCD}, used twice, gives $|X+Y+Z|\ge\min(7,|X|+|Y|+|Z|-2)$; Lemma~\ref{lem:ruleK1} bounds $|m_i^{A_i}|$.
\end{proof}

By (R1), weights that are not equal up to sign become weights in $\{1,2,3\}$ that are not all equal, so that at least two of $a_1,a_2,a_3$ are positive. There are $33$ such triples with $a_1+a_2+a_3=7$, and the cyclic shift of (R3) fixes none of them, since $7$ is not divisible by $3$; so they fall into $11$ orbits of three, with the representatives
\[
(6,1,0),\ (6,0,1),\ (5,2,0),\ (5,0,2),\ (5,1,1),\ (4,3,0),\ (4,0,3),\ (4,2,1),\ (4,1,2),\ (3,3,1),\ (3,2,2)\,.
\]

\begin{lemma}[Nine patterns]\label{lem:ruleK2}
For each of the nine representatives other than $(4,0,3)$ and $(3,2,2)$, and every $z\in\mathbb F_7$, there is an $m$ as in {\rm(R5)} with $B(m)\ge5$; so $|S_z|\ge5$. The list gives, for each $z$, such an $m$ and the value of $B(m)$, written $z\colon m\mapsto B(m)$.
\begin{itemize}[leftmargin=2em]
\item $(6,1,0)$: $0\colon(5,1,0)\mapsto6$; $z\colon(z,0,0)\mapsto g(6,z)\ge6$ for $z=1,\dots,5$; $6\colon(4,1,0)\mapsto7$.
\item $(6,0,1)$: $0\colon(4,0,1)\mapsto7$; $z\colon(z,0,0)\mapsto g(6,z)\ge6$ for $z=1,\dots,5$; $6\colon(3,0,1)\mapsto7$.
\item $(5,2,0)$: $0\colon(3,2,0)\mapsto7$; $1\colon(1,0,0)\mapsto5$; $2\colon(2,0,0)\mapsto7$; $3\colon(3,0,0)\mapsto7$; $4\colon(4,0,0)\mapsto5$; $5\colon(3,1,0)\mapsto7$; $6\colon(4,1,0)\mapsto6$.
\item $(5,0,2)$: $0\colon(4,0,1)\mapsto6$; $z\colon(z,0,0)\mapsto5,7,7,5$ for $z=1,2,3,4$; $5\colon(2,0,1)\mapsto7$; $6\colon(3,0,1)\mapsto7$.
\item $(5,1,1)$: here $B(m)=g(5,m_1)$, and $2m_2+3m_3$ takes the values $0,2,3,5$. For every $z$ one of $z$, $z-2$, $z-3$, $z-5$ lies in $\{1,2,3,4\}$, where $g(5,\cdot)\ge5$; for $z=0,1,\dots,6$ one may take $m_1=4,1,2,3,4,3,4$.
\item $(4,3,0)$: $0\colon(3,2,0)\mapsto6$; $1\colon(2,3,0)\mapsto5$; $2\colon(2,0,0)\mapsto5$; $3\colon(1,1,0)\mapsto6$; $4\colon(2,1,0)\mapsto7$; $5\colon(3,1,0)\mapsto6$; $6\colon(2,2,0)\mapsto7$.
\item $(4,2,1)$: $0\colon(2,1,1)\mapsto6$; $1\colon(3,1,1)\mapsto5$; $2\colon(2,0,0)\mapsto5$; $3\colon(1,1,0)\mapsto5$; $4\colon(2,1,0)\mapsto6$; $5\colon(2,0,1)\mapsto5$; $6\colon(1,1,1)\mapsto5$.
\item $(4,1,2)$: $0\colon(2,1,1)\mapsto6$; $1\colon(2,0,2)\mapsto5$; $2\colon(2,0,0)\mapsto5$; $3\colon(2,1,2)\mapsto5$; $4\colon(1,0,1)\mapsto5$; $5\colon(2,0,1)\mapsto6$; $6\colon(3,0,1)\mapsto5$.
\item $(3,3,1)$: with $m_1,m_2\in\{1,2\}$ we have $B(m)=3+3+1-2=5$, and $m_1+2m_2+3m_3$ runs over $\{3,4,5,6\}$ for $m_3=0$ and over $\{6,0,1,2\}$ for $m_3=1$: every $z$ occurs.
\end{itemize}
In each entry the congruence $m_1+2m_2+3m_3\equiv z$ and the bounds $m_i\le a_i$ hold, and $B(m)$ is read off Lemma~\ref{lem:ruleK1}.
\end{lemma}

\begin{lemma}[The pattern $(4,0,3)$]\label{lem:ruleK3}
For $(a_1,a_2,a_3)=(4,0,3)$, $|S_z|\ge5$ for every $z$.
\end{lemma}

\begin{proof}
For $z\ne3$ the following hand entries, written as in Lemma~\ref{lem:ruleK2}, give $B(m)\ge5$: $0\colon(1,0,2)\mapsto6$; $1\colon(2,0,2)\mapsto7$; $2\colon(2,0,0)\mapsto5$; $4\colon(1,0,1)\mapsto6$; $5\colon(2,0,1)\mapsto7$; $6\colon(3,0,1)\mapsto6$. Let $z=3$. Here $A_1\cup A_3=\mathbb F_7$, $|A_1|=4$, $|A_3|=3$ and $\Sigma_1=-\Sigma_3$. Three sets of (R5) lie in $S_3$: $m=(3,0,0)$ gives $3^{A_1}=\Sigma_1-A_1$; $m=(1,0,3)$ gives $A_1+3\Sigma_3$, since $1+9\equiv3$; and $m=(0,0,1)$ gives $3A_3$. The sets $\Sigma_1-A_1$ and $A_1+3\Sigma_3$ have four elements each, so if they differ, $|S_3|\ge5$. If they are equal, then $A_1=\gamma-A_1$ with $\gamma:=\Sigma_1-3\Sigma_3$, and so also $A_3=\gamma-A_3$. The involution $x\mapsto\gamma-x$ has the single fixed point $\gamma/2=4\gamma$, and $A_3$, which has an odd number of elements, is a union of its orbits; so $4\gamma\in A_3$, and $A_3=\{4\gamma,y,\gamma-y\}$ for some $y$. Then $\Sigma_3=4\gamma+\gamma=5\gamma$ and $\Sigma_1=-5\gamma=2\gamma$, so that $\Sigma_1-A_1=\Sigma_1-(\gamma-A_1)=A_1+\gamma$. The element $3\cdot4\gamma=5\gamma$ of $3A_3$ lies in $A_1+\gamma$ only if $4\gamma\in A_1$, which is false. So $|S_3|\ge5$.
\end{proof}

\begin{lemma}[The pattern $(3,2,2)$]\label{lem:ruleK4}
For $(a_1,a_2,a_3)=(3,2,2)$, $|S_z|\ge5$ for every $z$.
\end{lemma}

\begin{proof}
For $z=0$, $m=(2,1,1)$ gives $B(m)=3+2+2-2=5$, and for $z=6$, $m=(1,1,1)$ gives $B(m)=5$. Here $W=3+4+6\equiv6$, so by (R4) $|S_4|=|S_2|$ and $|S_5|=|S_1|$, and it remains to treat $z=1,2,3$. By (R2) and the $2$-transitivity of the affine maps we may take $A_2=\{0,1\}$. The affine maps that fix $\{0,1\}$ as a set are the identity and $x\mapsto1-x$, which exchanges $2$ and $6$, and $3$ and $5$, and fixes $4$; on the ten $2$-subsets of $\{2,\dots,6\}$ they have the six orbits $\{2,6\}$; $\{3,5\}$; $\{2,3\},\{5,6\}$; $\{2,4\},\{4,6\}$; $\{2,5\},\{3,6\}$; and $\{3,4\},\{4,5\}$. So we may take $A_3$ to be one of $\{2,6\}$, $\{3,5\}$, $\{2,3\}$, $\{2,4\}$, $\{2,5\}$, $\{3,4\}$, and then $A_1$ is the rest of $\{2,\dots,6\}$. Now $2A_2=\{0,2\}$ and $2\Sigma_2=2$, and (R5) gives the following subsets of $S_z$: for $z=1$, $A_1+2+3A_3$ (from $m=(1,2,1)$), $A_1$ (from $m=(1,0,0)$) and $\Sigma_1-A_1+3\Sigma_3$ (from $m=(2,0,2)$); for $z=2$, $A_1+\{0,2\}+3\Sigma_3$ (from $m=(1,1,2)$) and $\Sigma_1-A_1$ (from $m=(2,0,0)$); for $z=3$, $A_1+\{0,2\}$ (from $m=(1,1,0)$) and $\{\Sigma_1\}$ (from $m=(3,0,0)$). The table lists, in each case, a set contained in the union of these subsets:
\begin{center}\small
\begin{tabular}{cccccc}
\toprule
$A_3$ & $A_1$ & $\Sigma_1,\ \Sigma_3$ & $S_1\supseteq$ & $S_2\supseteq$ & $S_3\supseteq$\\\midrule
$\{2,6\}$ & $\{3,4,5\}$ & $5,\ 1$ & $\{2,3,4,5,6\}$ & $\{0,1,2,3,6\}$ & $\{0,3,4,5,6\}$\\
$\{3,5\}$ & $\{2,4,6\}$ & $5,\ 1$ & $\{0,1,2,3,5,6\}$ & $\mathbb F_7$ & $\{1,2,4,5,6\}$\\
$\{2,3\}$ & $\{4,5,6\}$ & $1,\ 5$ & $\{0,1,2,3,5,6\}$ & $\{0,1,2,5,6\}$ & $\{0,1,4,5,6\}$\\
$\{2,4\}$ & $\{3,5,6\}$ & $0,\ 6$ & $\{0,3,4,5,6\}$ & $\{0,2,3,4,5\}$ & $\{0,1,3,5,6\}$\\
$\{2,5\}$ & $\{3,4,6\}$ & $6,\ 0$ & $\{0,2,4,5,6\}$ & $\{1,3,4,5,6\}$ & $\{1,3,4,5,6\}$\\
$\{3,4\}$ & $\{2,5,6\}$ & $6,\ 0$ & $\mathbb F_7$ & $\{0,1,2,4,5,6\}$ & $\{0,1,2,4,5,6\}$\\\bottomrule
\end{tabular}
\end{center}
Every entry has at least five elements. For instance, in the row $A_3=\{2,6\}$ and for $z=1$: $3A_3=\{6,4\}$, and $A_1+2+\{6,4\}=A_1+\{1,6\}=\{4,5,6\}\cup\{2,3,4\}$.
\end{proof}

\begin{theorem}[The slices for $\mathfrak p=7$]\label{thm:ruleK7}
$K'(7)$ holds: for weights $w:\mathbb F_7\to\mathbb F_7^*$ that are not equal up to sign, $|S_z|\ge5$ for every $z\in\mathbb F_7$.
\end{theorem}

\begin{proof}
By (R1) and (R3) of Lemma~\ref{lem:rulered}, which change the sizes $|S_z|$ only by a permutation, the weights may be taken in $\{1,2,3\}$ with $(a_1,a_2,a_3)$ one of the eleven representatives. Lemma~\ref{lem:ruleK2} treats nine of them, and Lemmas~\ref{lem:ruleK3} and~\ref{lem:ruleK4} the other two.
\end{proof}

\begin{theorem}[Lists for $\mathsf o_7$ and $\mathsf o_6$]\label{thm:ruleM7}
The matrix $\Gamma_7$ is good. For $u=7$ and $u=6$ let
\[
\Theta_u:=\Bigl\{x\in[u]^{10}:\ x_1+x_2+\sum_{j=5}^{10}x_j\equiv0\ \text{ and }\ x_3+x_4+\sum_{s=1}^6s\,x_{4+s}\equiv0\pmod7\Bigr\}\,,
\]
the tuples of points of $[u]$ whose residues modulo $7$ form a point of $\cC_0(\Gamma_7)$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\Theta_7$ is a cover of $\cS_{\rm one}(7)^{10}$ with $7^8=5\,764\,801$ elements;
\item $\Theta_6$ is a cover of $\cS_{\rm one}(6)^{10}$ with exactly $1\,234\,008$ elements;
\item ten is the least number of columns of a good matrix with two rows over $\mathbb F_7$.
\end{enumerate}
\end{theorem}

\begin{proof}
$\Gamma_7$ is $\Gamma_\mathfrak p$ for $\mathfrak p=7$, so it is good by Lemma~\ref{lem:ruleGamma} and Theorem~\ref{thm:ruleK7}; it has rank $2$. (a) The residue map is a bijection of $[7]$ onto $\mathbb F_7$, with the residues $1,\dots,6,0$ of Table~\ref{tab:CD}; apply Lemma~\ref{lem:rulecrit} with $s=0$. (b) The residue map sends $[6]$ onto $L=\{1,\dots,6\}=\mathbb F_7^*$, and Lemma~\ref{lem:rulecritL} with $u=6$ and $s=0$ gives the cover. For the size put $\mathrm e(z):=\exp(2\pi\mathrm iz/7)$ for $z\in\mathbb F_7$, so that $\sum_{\xi\in\mathbb F_7^2}\mathrm e(\xi\cdot y)$ is $49$ for $y=0$ and $0$ for $y\ne0$. Since $\xi\cdot\Gamma_7x=\sum_jx_j\,(\xi\cdot h_j)$,
\[
|\Theta_6|=\frac1{49}\sum_{x\in L^{10}}\ \sum_{\xi\in\mathbb F_7^2}\mathrm e(\xi\cdot\Gamma_7x)=\frac1{49}\sum_{\xi\in\mathbb F_7^2}\ \prod_{j=1}^{10}\hat L(\xi\cdot h_j)\,,\qquad\hat L(\eta):=\sum_{x=1}^6\mathrm e(\eta x)\,.
\]
Here $\hat L(0)=6$ and $\hat L(\eta)=-1$ for $\eta\ne0$, because for $\eta\ne0$ the seven numbers $\mathrm e(\eta x)$, $x\in\mathbb F_7$, are the seventh roots of unity, whose sum is $0$. For $\xi=0$ the product is $6^{10}$. For $\xi\ne0$ we have $\xi\cdot h_j=0$ exactly when $h_j$ lies on the line $\xi^\perp$, and if $c$ columns lie on it the product is $6^c(-1)^{10-c}$. The columns lie two on each axis and one on each of the six other lines, and each line is $\xi^\perp$ for six values of $\xi\ne0$. So
\[
|\Theta_6|=\frac{6^{10}+12\cdot6^2-36\cdot6}{49}=\frac{60\,466\,176+216}{49}=1\,234\,008\,.
\]
(c) Corollary~\ref{cor:ruleseven}(c), and $\Gamma_7$ has ten columns.
\end{proof}

The lists $\Theta_7$ and $\Theta_6$ are given by a rule, the two congruences, and are not printed. Per column, $\Theta_7$ costs $\frac1{10}\ln7^8=\frac45\ln7\approx1.556728$ nats, against $\frac16\ln16\,807\approx1.621592$ for $\Sigma_{7,7}$, and $\Theta_6$ costs $\frac1{10}\ln1\,234\,008\approx1.402578$, against $\frac16\ln6666\approx1.467463$ for $\Sigma_{6,7}$; the counting values are $\ln\frac72\approx1.252763$ and $\ln3\approx1.098612$. The excess over $\ln\tau$ is $\frac45\ln7-\ln\frac72=\ln2-\frac15\ln7\approx0.303965$ for $\Theta_7$, and about $0.303966$ for $\Theta_6$. To reach the counting value a family of matrices would need a rate $r/\sfb$ that tends to $\log_72$; we have no such family given by a rule.

\paragraph{Three rows modulo $5$: a list for $\mathsf o_5$.}
By Corollary~\ref{cor:rulefive}, no list $\cC_s(H)$ whose matrix has one or two rows and full rank costs less per column than the sum list $\Sigma_{5,5}$. We now give a $3\times11$ matrix $\Upsilon_{11}$ over $\mathbb Z/5$ that is good (Theorem~\ref{thm:ruleA11}); its lists cost $\frac8{11}\ln5$ nats per column, against $\frac34\ln5$. The proof rests on one identity for polynomials on a grid of points (Lemma~\ref{lem:ruleCN}). It gives a criterion for good matrices with $\sfb=r(\mathfrak p-1)$ columns (Lemma~\ref{lem:ruleNS}), which settles the two-row matrix $\Upsilon_8$ that $\Upsilon_{11}$ projects onto, and, through two kinds of coefficients of one polynomial (Lemma~\ref{lem:ruleQ}), the cases of the proof for $\Upsilon_{11}$. The next two lemmas hold for every prime $\mathfrak p$; from Corollary~\ref{cor:ruleU8} to the end of this paragraph, $\mathfrak p=5$ and $\mathbb F=\mathbb F_5:=\mathbb Z/5$. For a polynomial $f$ and a monomial $\mu$ we write $[\mu]f$ for the coefficient of $\mu$ in $f$.

\begin{lemma}[Coefficients on a grid]\label{lem:ruleCN}
Let $\mathfrak p$ be a prime and $\mathbb F=\mathbb Z/\mathfrak p$. Let $t_1,\dots,t_m\ge0$ be integers, let $D_1,\dots,D_m\subseteq\mathbb F$ be sets with $|D_i|=t_i+1$, and for $u\in D_i$ put $w_i(u):=\prod_{u'\in D_i\setminus\{u\}}(u-u')^{-1}$. If $f\in\mathbb F[x_1,\dots,x_m]$ has degree at most $t_1+\dots+t_m$, then
\[
\sum_{x\in D_1\times\dots\times D_m}w_1(x_1)\cdots w_m(x_m)\,f(x)\ =\ [x_1^{t_1}\cdots x_m^{t_m}]\,f\,.
\]
In particular, if $[x_1^{t_1}\cdots x_m^{t_m}]f\ne0$, then $f(x)\ne0$ for some $x\in D_1\times\dots\times D_m$; and this holds as well when each $D_i$ has at least $t_i+1$ elements, since it holds for subsets of $t_i+1$ elements.
\end{lemma}

\begin{proof}
Both sides are linear in $f$, so let $f=x_1^{e_1}\cdots x_m^{e_m}$ with $e_1+\dots+e_m\le t_1+\dots+t_m$. The left side is then $\prod_iS_i(e_i)$, with $S_i(e):=\sum_{u\in D_i}w_i(u)\,u^e$. Let $D$ be one of the sets, with $t+1$ elements and the weights $w$, and let $0\le e\le t$. The polynomial $\sum_{u\in D}u^e\prod_{u'\in D\setminus\{u\}}(x-u')/(u-u')$ has degree at most $t$ and takes the value $u^e$ at every $u\in D$, so it equals $x^e$, because a non-zero polynomial of degree at most $t$ has at most $t$ roots. The coefficient of $x^t$ in the product for $u$ is $w(u)$, so comparing the coefficients of $x^t$ gives $\sum_{u\in D}w(u)\,u^e=1$ if $e=t$ and $=0$ if $e<t$. Now if $e_i<t_i$ for some $i$, then $S_i(e_i)=0$, and the monomial is not $x_1^{t_1}\cdots x_m^{t_m}$, so both sides are $0$. Otherwise $e_i\ge t_i$ for every $i$, and $\sum_ie_i\le\sum_it_i$ forces $e_i=t_i$ for every $i$; then both sides are $1$. The last assertion: the sum of the identity is not $0$, so one of its terms is not $0$.
\end{proof}

\begin{lemma}[One coefficient decides]\label{lem:ruleNS}
Let $\mathfrak p$ be a prime, $\mathbb F=\mathbb Z/\mathfrak p$, $r\ge1$ and $\sfb=r(\mathfrak p-1)$. Let $G$ be an $r\times\sfb$ matrix over $\mathbb F$, let $l_i(x):=\sum_{j=1}^\sfb G_{ij}x_j$ be the linear forms of its rows, and let
\[
\kappa(G):=[x_1x_2\cdots x_\sfb]\ l_1^{\mathfrak p-1}\cdots l_r^{\mathfrak p-1}=\bigl((\mathfrak p-1)!\bigr)^r\sum_{(A_1,\dots,A_r)}\ \prod_{i=1}^r\prod_{j\in A_i}G_{ij}\,,
\]
the sum over the ordered partitions of $\{1,\dots,\sfb\}$ into sets $A_1,\dots,A_r$ of $\mathfrak p-1$ elements each. If $\kappa(G)\ne0$, then $G$ is good.
\end{lemma}

\begin{proof}
The formula: write $l_1^{\mathfrak p-1}\cdots l_r^{\mathfrak p-1}$ as a product of $\sfb$ linear factors, $\mathfrak p-1$ of them equal to $l_i$ for each $i$. The coefficient of $x_1\cdots x_\sfb$ is the sum, over the bijections between the $\sfb$ variables and the $\sfb$ factors, of the product of the coefficients of the variables in their factors. Grouping the bijections by the sets $A_i$ of the variables that go to the factors $l_i$ gives $((\mathfrak p-1)!)^r$ bijections for each $(A_1,\dots,A_r)$, each with the product $\prod_i\prod_{j\in A_i}G_{ij}$. Now let $d\in(\mathbb F^*)^\sfb$ and $t\in\mathbb F^r$, and put
\[
f(x):=\prod_{i=1}^r\bigl(1-(l_i(x)-t_i)^{\mathfrak p-1}\bigr)\,.
\]
Since $y^{\mathfrak p-1}=1$ for $y\in\mathbb F^*$, $f(x)$ is $1$ if $Gx=t$ and $0$ otherwise. The degree of $f$ is at most $r(\mathfrak p-1)=\sfb$, its part of degree $\sfb$ is $(-1)^r\,l_1^{\mathfrak p-1}\cdots l_r^{\mathfrak p-1}$, and so $[x_1\cdots x_\sfb]f=(-1)^r\kappa(G)\ne0$. Lemma~\ref{lem:ruleCN}, with the sets $D_j:=\{0,d_j\}$ and all exponents $1$, gives $x\in\prod_j\{0,d_j\}$ with $f(x)\ne0$, that is a set $J\subseteq\{1,\dots,\sfb\}$ with $x=\sum_{j\in J}d_je_j$ and $Gx=\sum_{j\in J}d_jg_j=t$, where $g_j$ is the $j$-th column of $G$. So $t\in\Sigma(G,d)$.
\end{proof}

\begin{corollary}[The matrix $\Upsilon_8$]\label{cor:ruleU8}
Let $\Upsilon_8$ be the $2\times8$ matrix over $\mathbb F_5$ whose columns are the vectors $(1,s)$, $s\in\mathbb F_5^*=\{1,2,3,4\}$, each twice:
\[
\Upsilon_8=\begin{pmatrix}1&1&1&1&1&1&1&1\\1&1&2&2&3&3&4&4\end{pmatrix}.
\]
Then $\kappa(\Upsilon_8)=3$, and $\Upsilon_8$ is good.
\end{corollary}

\begin{proof}
Here $\mathfrak p=5$, $r=2$ and $\sfb=8$. Every entry of the row of $l_1$ is $1$, so in the formula of Lemma~\ref{lem:ruleNS} the term of $(A_1,A_2)$ is the product of the entries of the other row in the four columns of $A_2$. Hence $\kappa(\Upsilon_8)=(4!)^2e_4$, where $e_4$ is the sum of the products of the numbers $1,1,2,2,3,3,4,4$ at four different places, that is the coefficient of $x^4$ in $\prod_{s=1}^4(1+sx)^2$. In $\mathbb F_5[x]$ we have $(1+x)(1+4x)=1+4x^2$ and $(1+2x)(1+3x)=1+x^2$, so $\prod_{s=1}^4(1+sx)=(1+4x^2)(1+x^2)=1-x^4$ and $\prod_{s=1}^4(1+sx)^2=(1-x^4)^2=1-2x^4+x^8$. So $e_4=-2=3$, and $(4!)^2=576=1$ in $\mathbb F_5$. Hence $\kappa(\Upsilon_8)=3\ne0$, and Lemma~\ref{lem:ruleNS} applies.
\end{proof}

For $\delta=(\delta_s)_{s\in\mathbb F^*}\in\mathbb F^4$ put $l_1(\delta):=\sum_s\delta_s$ and $l_2(\delta):=\sum_ss\,\delta_s$, so that $\sum_s\delta_s(1,s)=(l_1(\delta),l_2(\delta))$, and let $\mathcal Q:=l_1^4\,l_2^4\in\mathbb F[\delta_1,\dots,\delta_4]$. For $g=(g_1,g_2)\in\mathbb F^2$ let
\[
A_g(\delta):=\bigl(1-(l_1(\delta)-g_1)^4\bigr)\bigl(1-(l_2(\delta)-g_2)^4\bigr)\,.
\]
As in the proof of Lemma~\ref{lem:ruleNS}, $A_g(\delta)$ is $1$ if $\sum_s\delta_s(1,s)=g$ and $0$ otherwise; its degree is $8$, and its part of degree $8$ is $\mathcal Q$. A vector $\delta$ with $\sum_s\delta_s(1,s)=g$ is a \emph{representative} of $g$.

\begin{lemma}[Two kinds of coefficients]\label{lem:ruleQ}
\begin{enumerate}[label=(\alph*)]
\item $[\delta_1^2\delta_2^2\delta_3^2\delta_4^2]\,\mathcal Q=3$.
\item Let $s_0\ne s$ in $\mathbb F^*$, and let $\{t,t'\}:=\mathbb F^*\setminus\{s_0,s\}$. Then $[\delta_{s_0}^2\delta_t^3\delta_{t'}^3]\,\mathcal Q$ is $4$ if $s=2s_0$, and $3$ if $s=3s_0$ or $s=4s_0$. In particular it is not $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $m=(m_s)_{s\in\mathbb F^*}$ be non-negative integers with $\sum_sm_s=8$. Replace each $\delta_s$ by a sum $x_{s,1}+\dots+x_{s,m_s}$ of $m_s$ variables, eight variables in all; then $l_1$ becomes the sum of the eight variables, and $l_2$ their sum with the coefficient $s$ for each $x_{s,k}$. We compute the coefficient of the product of the eight variables in two ways. A monomial $\delta^e=\prod_s\delta_s^{e_s}$ of $\mathcal Q$ becomes a polynomial of degree $e_s$ in the variables $x_{s,1},\dots,x_{s,m_s}$, for each $s$; so it contributes only if $e=m$, and then it contributes $\prod_sm_s!$, the coefficient of $x_{s,1}\cdots x_{s,m_s}$ in $(x_{s,1}+\dots+x_{s,m_s})^{m_s}$ being $m_s!$. So the coefficient is $\prod_sm_s!\cdot[\delta^m]\mathcal Q$. On the other hand, as in the proof of Corollary~\ref{cor:ruleU8}, it is $(4!)^2$ times the coefficient of $x^4$ in $\prod_s(1+sx)^{m_s}$. Since $(4!)^2=1$ in $\mathbb F_5$,
\[
\Bigl(\prod_sm_s!\Bigr)\,[\delta^m]\mathcal Q=[x^4]\prod_{s\in\mathbb F^*}(1+sx)^{m_s}\,.
\]
(a) For $m=(2,2,2,2)$ we have $\prod_sm_s!=16=1$, and the right side is $[x^4](1-x^4)^2=-2=3$, as in the proof of Corollary~\ref{cor:ruleU8}. (b) For $m_{s_0}=2$, $m_t=m_{t'}=3$ and $m_s=0$ we have $\prod_sm_s!=2\cdot6\cdot6=72=2$, so the coefficient is $3\,[x^4](1+s_0x)^2(1+tx)^3(1+t'x)^3$, since $2\cdot3=1$. For $c\in\mathbb F^*$ the substitution $\delta_s\mapsto\delta_{cs}$ maps $l_1$ to $l_1$ and $l_2$ to $\sum_ss\,\delta_{cs}=c^{-1}l_2$, hence $\mathcal Q$ to $c^{-4}\mathcal Q=\mathcal Q$; it maps the monomial of $(s_0,s)$ to that of $(cs_0,cs)$, so these two monomials have the same coefficient, and the coefficient depends only on $s/s_0\in\{2,3,4\}$. Take $s_0=2$. Modulo $5$ and modulo $x^5$,
\[
(1+2x)^2=1+4x+4x^2,\qquad
\begin{aligned}
\bigl((1+x)(1+3x)\bigr)^3&=(1+4x+3x^2)^3=1+2x+2x^2+x^3+x^4,\\
\bigl((1+3x)(1+4x)\bigr)^3&=(1+2x+2x^2)^3=1+x+3x^2+2x^3+x^4,\\
\bigl((1+x)(1+4x)\bigr)^3&=(1+4x^2)^3=1+2x^2+3x^4.
\end{aligned}
\]
For $s=4=2s_0$ we have $\{t,t'\}=\{1,3\}$, and $[x^4](1+4x+4x^2)(1+2x+2x^2+x^3+x^4)=1+4+8=13=3$, so the coefficient is $3\cdot3=4$. For $s=1=3s_0$ we have $\{t,t'\}=\{3,4\}$, and $[x^4](1+4x+4x^2)(1+x+3x^2+2x^3+x^4)=1+8+12=21=1$, so the coefficient is $3$. For $s=3=4s_0$ we have $\{t,t'\}=\{1,4\}$, and $[x^4](1+4x+4x^2)(1+2x^2+3x^4)=3+8=11=1$, so the coefficient is $3$.
\end{proof}

\begin{lemma}[Middles]\label{lem:ruleM}
For $\lambda=(\lambda_s)_{s\in\mathbb F^*}\in\{1,2\}^4$ put $B_\lambda:=\prod_s\{0,\lambda_s,2\lambda_s\}\subseteq\mathbb F^4$, and call $\lambda_s$ the \emph{middle} of $\{0,\lambda_s,2\lambda_s\}$. Then every $g\in\mathbb F^2$ has a representative $\delta\in B_\lambda$ with $\delta_s=\lambda_s$ for at least one $s$.
\end{lemma}

\begin{proof}
\emph{Step 1: an identity.} On the set $\{0,\lambda_s,2\lambda_s\}$ the weights of Lemma~\ref{lem:ruleCN} are $w(0)=w(2\lambda_s)=1/(2\lambda_s^2)$ and $w(\lambda_s)=-1/\lambda_s^2=-2\cdot1/(2\lambda_s^2)$. For $\delta\in B_\lambda$ let $\mathrm{mid}(\delta)$ be the number of the $s$ with $\delta_s=\lambda_s$, and let $n_2$ be the number of the $s$ with $\lambda_s=2$. Lemma~\ref{lem:ruleCN}, applied to $A_g$ with the exponent $2$ and the set $\{0,\lambda_s,2\lambda_s\}$ for every $s$, and Lemma~\ref{lem:ruleQ}(a) give
\[
\sum_\delta(-2)^{\mathrm{mid}(\delta)}=3\prod_s(2\lambda_s^2)=3\cdot(-1)^{n_2}\,,
\]
the sum over the representatives $\delta\in B_\lambda$ of $g$; indeed $2\lambda_s^2$ is $2$ for $\lambda_s=1$ and $8=-2$ for $\lambda_s=2$, and $2^4=1$. If $g$ has no representative in $B_\lambda$ with a middle, then its representatives in $B_\lambda$ lie in $E_\lambda:=\prod_s\{0,2\lambda_s\}$, each of them contributes $1$ to the sum, and their number $N_E(g)$ satisfies $N_E(g)\equiv3\pmod5$ if $n_2$ is even and $N_E(g)\equiv-3\equiv2\pmod5$ if $n_2$ is odd.

\emph{Step 2: relations.} The points of $E_\lambda$ are the vectors $2\lambda\circ\mathbf 1_J$, $J\subseteq\mathbb F^*$, where $\circ$ is the product entry by entry and $\mathbf 1_J$ is the indicator vector of $J$. Two of them, for $J\ne J'$, represent the same $g$ exactly when the vector $\nu:=\mathbf 1_J-\mathbf 1_{J'}$, which is not $0$ and has entries in $\{-1,0,1\}$, has $\lambda\circ\nu$ in the kernel $K:=\{v\in\mathbb F^4:\sum_sv_s(1,s)=0\}$; we call such a $\nu$ a \emph{relation} of $\lambda$. The vectors $(a+b,\,2a+4b,\,3a+4b,\,4a+b)$, $a,b\in\mathbb F$, have $\sum_sv_s=10a+10b=0$ and $\sum_ss\,v_s=30a+25b=0$; they are $25$ different vectors, since the entries $a+b$ and $4a+b$ determine $a$ and $b$; and $K$ has $5^2=25$ elements, since the two linear forms are independent. So they are the elements of $K$, and the six lines of $K$ through $0$ are spanned by
\[
V_1=(1,2,3,4),\ V_2=(1,4,4,1),\ V_3=(2,1,2,0),\ V_4=(3,0,1,1),\ V_5=(4,4,0,2),\ V_6=(0,3,4,3)\,,
\]
obtained for $(a,b)=(1,0),(0,1),(1,1),(1,2),(1,3),(1,4)$. Let the \emph{class} of $y\in\mathbb F^*$ be $1$ if $y=\pm1$ and $2$ if $y=\pm2$. If $\nu$ is a relation, then $\lambda\circ\nu=\mu V_k$ for one $k$ and some $\mu\in\mathbb F^*$; so $\nu$ and $V_k$ have the same support, and on it $\mu V_{k,s}=\pm\lambda_s$, that is, the class of $\mu V_{k,s}$ is $\lambda_s$. Conversely, if the class of $\mu V_{k,s}$ is $\lambda_s$ for every $s$ in the support of $V_k$, then $\nu_s:=\mu V_{k,s}/\lambda_s$ (and $\nu_s:=0$ off the support) defines a relation. Multiplication by $\pm1$ keeps every class, and multiplication by $\pm2$ exchanges the classes $1$ and $2$. So $\lambda$ has a relation along $V_k$ exactly when, on the support of $V_k$, $\lambda$ equals the pattern of the classes of the entries of $V_k$ or this pattern with $1$ and $2$ exchanged; and then this relation is unique up to sign, since $\mu$ is fixed up to sign. The patterns, with $-$ for an entry $0$, are
\[
V_1:\ 1221,\quad V_2:\ 1111,\quad V_3:\ 212{-},\quad V_4:\ 2{-}11,\quad V_5:\ 11{-}2,\quad V_6:\ {-}212\,.
\]
Comparing them with the sixteen $\lambda$, written $\lambda_1\lambda_2\lambda_3\lambda_4$, gives the directions of the relations of each $\lambda$:
\[
\begin{array}{llll}
1111,\ 2222:\ V_2; & 1221,\ 2112:\ V_1; & 1122,\ 2211:\ V_4,\,V_5; & 1212,\ 2121:\ V_3,\,V_6;\\[2pt]
2111,\ 1222:\ V_4; & 1211,\ 2122:\ V_3; & 1121,\ 2212:\ V_6; & 1112,\ 2221:\ V_5.
\end{array}
\]

\emph{Step 3: at most two representatives in $E_\lambda$.} Suppose that three different sets $J_1,J_2,J_3$ give representatives of one $g$ in $E_\lambda$. Then $\nu_{12}:=\mathbf 1_{J_1}-\mathbf 1_{J_2}$, $\nu_{23}:=\mathbf 1_{J_2}-\mathbf 1_{J_3}$ and $\nu_{13}=\nu_{12}+\nu_{23}$ are relations, so each of them is $\pm$ the relation along one of the (one or two) directions of $\lambda$. If $\nu_{12}$ and $\nu_{23}$ are $\pm$ the same relation $\nu$, then $\nu_{13}$ is $0$ or $\pm2\nu$, which is not a non-zero vector with entries in $\{-1,0,1\}$. Otherwise $\lambda$ has two directions, with relations $\nu$ and $\nu'$ whose supports are two different sets of three elements, and $\nu_{13}=\pm\nu\pm\nu'$; this is neither $\pm\nu$ nor $\pm\nu'$, because $\nu$ and $\nu'$ are not proportional. So $N_E(g)\le2$.

\emph{Step 4: conclusion.} If $n_2$ is even, then by Step~1 a $g$ without a representative with a middle would have $N_E(g)\equiv3\pmod5$, against $N_E(g)\le2$. So the lemma holds for these $\lambda$. Let $n_2$ be odd. We reduce to one $\lambda$. For $c\in\mathbb F^*$ the linear map $(y_1,y_2)\mapsto(y_1,cy_2)$ of $\mathbb F^2$ sends $(1,s)$ to $(1,cs)$; so $\delta$ is a representative of $g$ in $B_\lambda$ exactly when $\delta'$, defined by $\delta'_{cs}:=\delta_s$, is a representative of the image of $g$ in $B_{\lambda'}$, where $\lambda'_{cs}:=\lambda_s$; and middles go to middles. For $c=2$ this maps $\lambda$ to $(\lambda_3,\lambda_1,\lambda_4,\lambda_2)$, and $2111\mapsto1211\mapsto1112\mapsto1121$. Next, the map $\delta\mapsto2\delta-\tau$, with $\tau_s:=0$ if $\lambda_s=1$ and $\tau_s:=3$ if $\lambda_s=2$, maps $B_\lambda$ onto $B_{\bar\lambda}$, where $\bar\lambda$ is $\lambda$ with $1$ and $2$ exchanged, and middles to middles, because $2\{0,1,2\}=\{0,2,4\}$ with the middle $2$, and $2\{0,2,4\}-3=\{0,1,2\}$ with the middle $2\cdot2-3=1$; it maps the representatives of $g$ to those of $2g-\sum_s\tau_s(1,s)$. Both maps are bijections, so the lemma holds for $\lambda$ exactly when it holds for $\lambda'$, and exactly when it holds for $\bar\lambda$. The eight $\lambda$ with $n_2$ odd are $2111,1211,1112,1121$ and the four obtained from them by exchanging $1$ and $2$; so it suffices to take $\lambda=2111$. Its only direction is $V_4$, and its relation is $\nu=(-1,0,1,1)$, with $\lambda\circ\nu=(-2,0,1,1)=(3,0,1,1)=V_4$. Suppose that $g$ has no representative with a middle. Then $N_E(g)=2$ by Steps~1 and~3, and the two representatives come from sets $J,J'$ with $\mathbf 1_J-\mathbf 1_{J'}=\nu$, after naming them suitably: $3,4\in J$, $1\notin J$, $J'=(J\setminus\{3,4\})\cup\{1\}$, and $J$ may or may not contain $2$. So $(J,J')$ is $(\{3,4\},\{1\})$, with $g=2(1,3)+2(1,4)=(4,4)=4(1,1)$, or $(\{2,3,4\},\{1,2\})$, with $g=(1,3)$. But these two $g$ have representatives with a middle in $B_{2111}=\{0,2,4\}\times\{0,1,2\}^3$: $(2,0,1,1)$ for $(4,4)$, since $2+1+1=4$ and $2+3+4=9=4$; and $(2,2,1,1)$ for $(1,3)$, since $2+2+1+1=6=1$ and $2+4+3+4=13=3$. This contradiction proves the lemma.
\end{proof}

\begin{lemma}[Three columns on one point]\label{lem:rulelift}
Let $H$ be a $3\times(\sfb'+3)$ matrix over $\mathbb F_5$, three of whose columns are $e_3=(0,0,1)$ and whose other columns are $(g_j,z_j)$, with $g_j\in\mathbb F^2$ and $z_j\in\mathbb F$, $j=1,\dots,\sfb'$. For $d\in(\mathbb F^*)^{\sfb'}$ and $g\in\mathbb F^2$ let
\[
R_g(d):=\Bigl\{\sum_{j\in J}d_jz_j:\ J\subseteq\{1,\dots,\sfb'\},\ \sum_{j\in J}d_jg_j=g\Bigr\}\,.
\]
Then $H$ is good if and only if $R_g(d)$ has at least two elements for every $d\in(\mathbb F^*)^{\sfb'}$ and every $g\in\mathbb F^2$.
\end{lemma}

\begin{proof}
Let $y_1,y_2,y_3\in\mathbb F^*$ be the scalings of the three columns $e_3$, and let $T$ be the set of the sums $\sum_{k\in K}y_k$, $K\subseteq\{1,2,3\}$. A set of columns is a set of the columns $(g_j,z_j)$ together with a set of the three columns $e_3$, so
\[
\Sigma(H,(d,y))=\bigl\{(g,\,r+\theta):\ g\in\mathbb F^2,\ r\in R_g(d),\ \theta\in T\bigr\}\,,
\]
and $H$ is good exactly when $R_g(d)+T=\mathbb F$ for all $d$, $y$ and $g$. With $T_0:=\{0\}$ and $T_k:=T_{k-1}\cup(T_{k-1}+y_k)$ we have $T=T_3$, and Lemma~\ref{lem:CD}(i), used three times, gives $|T|\ge4$. If $R_g(d)$ contains two elements $r\ne r'$, then either $T=\mathbb F$, or $T=\mathbb F\setminus\{x\}$ for some $x$, and then $r+T$ misses only $r+x$, and $r'+T$ misses only $r'+x\ne r+x$; in both cases $R_g(d)+T=\mathbb F$. Conversely, for $y=(1,1,1)$ we have $T=\{0,1,2,3\}$, and if $R_g(d)$ has at most one element, then $R_g(d)+T$ has at most four.
\end{proof}

\begin{theorem}[A list for $\mathsf o_5$]\label{thm:ruleA11}
For $s\in\mathbb F_5^*$ put $a_s:=s^2+s+1$, so that $(a_1,a_2,a_3,a_4)=(3,2,3,1)$, and let $\Upsilon_{11}$ be the $3\times11$ matrix over $\mathbb F_5$ whose columns are $e_3=(0,0,1)$, three times, and then $h_s:=(1,s,a_s)$ and $h'_s:=(1,s,-a_s)$ for $s=1,2,3,4$:
\[
\Upsilon_{11}=\left(\begin{array}{*{11}{c}}0&0&0&1&1&1&1&1&1&1&1\\0&0&0&1&1&2&2&3&3&4&4\\1&1&1&3&2&2&3&3&2&1&4\end{array}\right).
\]
Then $\Upsilon_{11}$ is good and has rank $3$. Let $\Theta_5$ be the set of the tuples $(x_1,x_2,x_3,\allowbreak y_1,y'_1,\dots,y_4,y'_4)\in[5]^{11}$, with the entries in the order of the columns of $\Upsilon_{11}$, such that
\[
\sum_{s=1}^4(y_s+y'_s)\equiv0\,,\qquad\sum_{s=1}^4s\,(y_s+y'_s)\equiv0\,,\qquad x_1+x_2+x_3+\sum_{s=1}^4a_s\,(y_s-y'_s)\equiv0\pmod5\,,
\]
that is, the tuples of points of $[5]$ whose residues modulo $5$ form a point of the fibre $\cC_0(\Upsilon_{11})$. Then $\Theta_5$ is a cover of $\cS_{\rm one}(5)^{11}$ with exactly $5^8=390\,625$ elements.
\end{theorem}

\begin{proof}
\emph{Rank, list and size.} The determinant of the matrix with the columns $e_3$, $h_1=(1,1,3)$ and $h_2=(1,2,2)$ is, expanded along the column $e_3$, $1\cdot2-1\cdot1=1$; so $\Upsilon_{11}$ has rank $3$. The residue map is a bijection of $[5]$ onto $\mathbb F_5$, with the residues $1,2,3,4,0$, and the three congruences say that the rows of $\Upsilon_{11}$ take the value $0$ on the residues; so $\Theta_5$ is $\cC_0(\Upsilon_{11})$ written in points of $[5]$. Once $\Upsilon_{11}$ is shown to be good, Lemma~\ref{lem:rulecrit} with $u=\mathfrak p=5$, $r=3$, $\sfb=11$ and $s=0$ shows that $\Theta_5$ is a cover with $5^{11-3}=5^8$ elements.

\emph{Reduction.} By Lemma~\ref{lem:rulelift}, with the eight columns $h_s,h'_s$ as the columns $(g_j,z_j)$, it suffices to show that for every scaling of these eight columns and every $g\in\mathbb F^2$ the set $R_g$ of the $z\in\mathbb F$ for which $(g,z)$ is a sum of a subset of the scaled columns has at least two elements. Replacing the scaling $d_j$ of one of these columns, $(g_j,z_j)$, by $-d_j$ translates the set of the subset sums by $-d_j(g_j,z_j)$, because $\{0,-v\}=\{0,v\}-v$ (Remark~\ref{rem:ruleinv}); so the fibre over $g$ after the change is the fibre over $g+d_jg_j$ before it, translated by $-d_jz_j$. The fibres are permuted, each up to a translation, and the multiset of their sizes does not change. Since $\mathbb F^*=\{\pm1,\pm2\}$, we may therefore take all eight scalings in $\{1,2\}$.

\emph{The pairs.} Let $d_s,d'_s\in\{1,2\}$ be the scalings of $h_s$ and $h'_s$. The sum of a subset of $\{h_s,h'_s\}$, with these scalings, is $(\delta_s,\,s\delta_s,\,\zeta_s)$, where $(\delta_s,\zeta_s)$ is $(0,0)$ for the empty set, $(d_s,d_sa_s)$ for $\{h_s\}$, $(d'_s,-d'_sa_s)$ for $\{h'_s\}$, and $(d_s+d'_s,(d_s-d'_s)a_s)$ for both. We call the pair $s$ \emph{equal} if $d_s=d'_s=:\lambda_s$, and \emph{unequal} otherwise. For an equal pair the four values are $(0,0)$, $(\lambda_s,\lambda_sa_s)$, $(\lambda_s,-\lambda_sa_s)$ and $(2\lambda_s,0)$: so $\delta_s\in\{0,\lambda_s,2\lambda_s\}$; at the middle $\delta_s=\lambda_s$ there are two subsets, whose values of $\zeta_s$ differ by $2\lambda_sa_s\ne0$; and $\zeta_s=0$ when $\delta_s\in\{0,2\lambda_s\}$. For an unequal pair, $(d_s,d'_s)=(1,2)$ gives the values $(0,0),(1,a_s),(2,-2a_s),(3,-a_s)$, and $(d_s,d'_s)=(2,1)$ gives $(0,0),(2,2a_s),(1,-a_s),(3,a_s)$. So $\delta_s$ runs over $D:=\{0,1,2,3\}$, each value once, and $\zeta_s=f_s(\delta_s)$, where $f_s$ maps $0,1,2,3$ to $0,a_s,3a_s,4a_s$, respectively to $0,4a_s,2a_s,a_s$; $f_s$ is injective, as $a_s\ne0$. Let $F_s$ be the polynomial of degree at most $3$ that equals $f_s$ on $D$, and $c_s:=[x^3]F_s$. By the interpolation formula in the proof of Lemma~\ref{lem:ruleCN}, $c_s=\sum_{u\in D}w(u)f_s(u)$, with the weights $w(0)=-1/6$, $w(1)=1/2$, $w(2)=-1/2$ and $w(3)=1/6$ of $D$; as $6=1$ in $\mathbb F_5$, $c_s=f_s(3)-3f_s(2)+3f_s(1)-f_s(0)$. This gives $c_s=a_s(4-9+3)=-2a_s$ for $(1,2)$, and $c_s=a_s(1-6+12)=7a_s=2a_s$ for $(2,1)$.

\emph{A fact.} If a subset of the eight columns has $\delta_s=\lambda_s$ at an equal pair $s$, exchanging $h_s$ and $h'_s$ in it gives a subset whose sum $(g,z')$ has the same $g$ as the sum $(g,z)$ of the given subset, and $z'\ne z$; so $R_g$ has two elements for this $g$.

Let $S$ be the set of the equal pairs, and $k:=|S|$. A subset of the eight columns gives a vector $\delta=(\delta_s)_s$, a representative of its $g$, with $\delta_s\in\{0,\lambda_s,2\lambda_s\}$ for $s\in S$ and $\delta_s\in D$ otherwise; conversely, each such representative comes from a subset. Fix $g$.

\emph{The case $k=0$.} The representatives of $g$ are the $\delta\in D^4$ with $A_g(\delta)=1$, and the third coordinate of the subset of $\delta$ is $\sum_sF_s(\delta_s)$. Let $z_0\in\mathbb F$, and let $\Phi(\delta):=A_g(\delta)\bigl(\sum_sF_s(\delta_s)-z_0\bigr)$, a polynomial of degree at most $11$ whose part of degree $11$ is $\mathcal Q\cdot\sum_sc_s\delta_s^3$. By Lemma~\ref{lem:ruleQ}(b) with $s_0=2$, for which $4=2s_0$, $1=3s_0$ and $3=4s_0$,
\[
C:=[\delta_1^3\delta_2^2\delta_3^3\delta_4^3]\,\Phi=c_1\,[\delta_2^2\delta_3^3\delta_4^3]\,\mathcal Q+c_3\,[\delta_1^3\delta_2^2\delta_4^3]\,\mathcal Q+c_4\,[\delta_1^3\delta_2^2\delta_3^3]\,\mathcal Q=3c_1+3c_3+4c_4\,;
\]
there is no term with $c_2$, since every monomial of $\mathcal Q\,\delta_2^3$ has degree at least $3$ in $\delta_2$. Here $c_1,c_3\in\{\pm6\}=\{\pm1\}$, since $a_1=a_3=3$, and $c_4\in\{\pm2\}$, since $a_4=1$, so that $4c_4\in\{\pm8\}=\{\pm3\}$. Hence $C=3(\pm1\pm1\pm1)\in\{\pm3,\pm9\}$, and $C\ne0$ in $\mathbb F_5$. Lemma~\ref{lem:ruleCN}, with the exponents $3,2,3,3$, the set $D$ for $s=1,3,4$ and three of the four points of $D$ for $s=2$, gives $\delta\in D^4$ with $\Phi(\delta)\ne0$: a representative of $g$ whose third coordinate is not $z_0$. For any $z_0$ this gives a representative; for $z_0$ its third coordinate, it gives a second one with another third coordinate. So $R_g$ has two elements.

\emph{The cases $k=1$ and $k=2$.} Take $s_1\in S$. Let $t_0$ be the other equal pair if $k=2$, and any unequal pair if $k=1$; the two remaining pairs $t,t'$ are unequal. Replacing $\delta_{s_1}$ by $\lambda_{s_1}$ in $A_g$ gives a polynomial of degree at most $8$ in $\delta_{t_0},\delta_t,\delta_{t'}$, whose part of degree $8$ is $\mathcal Q$ with $\delta_{s_1}$ replaced by $0$; so its coefficient of $\delta_{t_0}^2\delta_t^3\delta_{t'}^3$ is $[\delta_{t_0}^2\delta_t^3\delta_{t'}^3]\,\mathcal Q$, which is $3$ or $4$ by Lemma~\ref{lem:ruleQ}(b) with $(s_0,s)=(t_0,s_1)$. Lemma~\ref{lem:ruleCN}, with the exponent $2$ and the set $\{0,\lambda_{t_0},2\lambda_{t_0}\}$ or three points of $D$ for $t_0$, and with the exponent $3$ and the set $D$ for $t$ and for $t'$, gives a representative of $g$ with $\delta_{s_1}=\lambda_{s_1}$, a middle; and the fact gives two elements of $R_g$.

\emph{The case $k=3$.} Let $t$ be the unequal pair, and let $c\in D$. Lemma~\ref{lem:ruleCN}, applied to $A_g$ with the sets $\{0,\lambda_s,2\lambda_s\}$ for $s\in S$ and $D\setminus\{c\}$ for $t$, all with the exponent $2$, and Lemma~\ref{lem:ruleQ}(a) give a representative of $g$ with $\delta_t\ne c$. So $g$ has a representative $\delta$, and, taking $c:=\delta_t$, a second one $\delta'$ with $\delta'_t\ne\delta_t$. If one of them has a middle at an equal pair, the fact applies. Otherwise $\zeta_s=0$ at every equal pair, in both, and their third coordinates are $f_t(\delta_t)\ne f_t(\delta'_t)$, as $f_t$ is injective. So $R_g$ has two elements.

\emph{The case $k=4$.} The representatives of $g$ are the $\delta\in B_\lambda$ with $\lambda:=(\lambda_s)_s$. Lemma~\ref{lem:ruleM} gives one with a middle, and the fact gives two elements of $R_g$.
\end{proof}

The list $\Theta_5$ is given by a rule, the three congruences, and is not printed; it is named after the lists $\Theta_7$ and $\Theta_6$ of Theorem~\ref{thm:ruleM7}, but it is defined by its own congruences, modulo~$5$. Per column it costs $\frac1{11}\ln5^8=\frac8{11}\ln5\approx1.170500$ nats, against $\frac14\ln125=\frac34\ln5\approx1.207078$ for $\Sigma_{5,5}$, a gain of $\frac1{44}\ln5\approx0.036578$; the counting value is $\ln\frac52\approx0.916291$, and the excess over it is about $0.254210$. In the terms of Lemma~\ref{lem:rulecrit}, the rate $r/\sfb$ is $\frac3{11}\approx0.272727$, against $\frac14$ for the sum list; to reach the counting value a family of matrices would need a rate that tends to $\log_52\approx0.430677$, and we have no such family given by a rule.

\emph{Order and short blocks.} In a scheme with covering lists (Definition~\ref{def:schemeC}) the list $\Theta_5$ is the fibre $s=0$, and, like every cover there, it is listed in lexicographic order of the indices of the options, in the order of the options that this definition fixes for the rounds $20$ and $24$ of type $\mathsf o_5$. A short block of $\beta\le10$ columns needs a cover of $\cS_{\rm one}(5)^\beta$ with at most $5^8$ tuples. For $\beta\le8$ the full product $[5]^\beta$ has $5^\beta\le5^8$ elements; for $\beta=9,10$ it has $5^9$ and $5^{10}$, too many, and we use $\Sigma_{5,5}\times\Sigma_{5,5}\times[5]^{\beta-8}$, with $5^{\beta-2}\le5^8$ elements, which is a cover by Lemma~\ref{lem:SHORT}, since the sum list $\Sigma_{5,5}$ of Theorem~\ref{thm:ID4} is a cover of $\cS_{\rm one}(5)^4$ and $[5]$ is a cover of $\cS_{\rm one}(5)$. This paragraph was checked with Theorem~\ref{thm:ID5}, and not with the statements before it.

\emph{The choice of the $a_s$.} The proof uses the values $a_s$ only through $a_s\ne0$ and, in the case $k=0$, through $C\ne0$.

\paragraph{Pair types: a joint list for two columns.}
Let $E_5$ be the set of the ten edges of the complete graph on the five vertices $a<b<c<d<e$, an edge being written $xy$, and let $\mathrm{ed}:[10]\to E_5$ be the bijection that lists the edges in lexicographic order: $\mathrm{ed}(1),\dots,\mathrm{ed}(10)$ are $ab,ac,ad,ae,bc,bd,be,cd,ce,de$. Since a bijection of the $u$-set carries states, options and validity along (Section~\ref{sec:IDlim}), $\mathrm{ed}$ carries $\mathsf p_{10}=\cS_{\rm pair}(10)$ onto the structure whose states are the sets of four edges, that is the graphs with four edges on the five vertices, whose options are the pairs of edges, and in which a pair is valid in a graph if both its edges are edges of the graph. We work there; a list on $E_5$ becomes a list on $[10]$ through $\mathrm{ed}$. Two edges are \emph{adjacent} if they share a vertex. There are $30$ pairs of adjacent edges, five vertices times six pairs of edges at a vertex, and $15$ pairs of disjoint edges.

For a pair $X=\{xy,xz\}$ of adjacent edges, with the common vertex $x$, let $d',e'$ be the two vertices outside $\{x,y,z\}$, and put
\[
F(X):=\bigl\{\{xy,xz\},\ \{xd',xe'\},\ \{yd',zd'\},\ \{ye',ze'\}\bigr\}\,;
\]
for a pair $X$ of disjoint edges put $F(X):=\{X\}$. For adjacent edges we call $\{xd',xe'\}$ the pair of $F(X)$ \emph{at} $x$, and $\{yd',zd'\}$, $\{ye',ze'\}$ the pairs of $F(X)$ \emph{away from} $x$. The rule is symmetric in $y,z$ and in $d',e'$, so $F(X)$ depends on $X$ only. For adjacent edges the four pairs in $F(X)$ use eight different edges, so they are different. Let
\[
\cC_{135}:=\{(X,X'):\ X\text{ a pair of edges},\ X'\in F(X)\}\,,
\]
so that $|\cC_{135}|=30\cdot4+15\cdot1=135$.

\begin{lemma}[A cover of $\mathsf p_{10}^2$]\label{lem:ruleC135}
$\cC_{135}$ is a cover of $\mathsf p_{10}^2$ with $135$ elements, and so is the list on $[10]$ of the pairs $(\mathrm{ed}^{-1}(X),\mathrm{ed}^{-1}(X'))$ with $(X,X')\in\cC_{135}$. It is given by a rule; two three-part lists of $\mathsf p_{10}$ give $12^2=144$ joint options.
\end{lemma}

\begin{proof}
\emph{The criterion.} For a state $\mathcal M$, a graph with four edges, let $G_{\mathcal M}$ be the graph on the vertex set $E_5$ whose edges are the pairs in the union of the sets $F(X)$ over the six pairs $X$ of edges of $\mathcal M$. A joint state $(\mathcal M,\mathcal M')$ has a valid tuple in $\cC_{135}$ if and only if $\mathcal M'$ contains a pair of edges that is an edge of $G_{\mathcal M}$. So $\cC_{135}$ is a cover if and only if, for every $\mathcal M$, every set of four points of $E_5$ contains an edge of $G_{\mathcal M}$, that is, $G_{\mathcal M}$ has no independent set of four points. It suffices that $E_5$ can be split into three sets, each of which spans a complete subgraph of $G_{\mathcal M}$: four points in three sets have two in one set.

\emph{Symmetry.} A permutation $\sigma$ of the five vertices acts on $E_5$, and $F(\sigma X)=\sigma F(X)$, since the rule uses only which edges share which vertices. So $G_{\sigma\mathcal M}=\sigma G_{\mathcal M}$, and it suffices to treat one $\mathcal M$ of each isomorphism type.

\emph{Types.} A graph with four edges on five vertices either has a vertex of degree at least $3$, and then contains a \emph{claw}, three edges at one vertex; or all its degrees are at most $2$, and then it is a disjoint union of paths and cycles. Without a cycle it is a forest with four edges on five vertices, hence a tree, hence the path $P_5$. With a cycle, the cycle has $3$ or $4$ edges, since a $5$-cycle has five, and the graph is a $4$-cycle with an isolated vertex or a triangle with a disjoint edge. As a check, there are $5$ stars, $60$ triangles with a pendant edge, $60$ claws with an edge at a leaf, $60$ paths, $15$ four-cycles and $10$ triangles with a disjoint edge, and $5+60+60+60+15+10=210=\binom{10}4$.

\emph{(i) A claw.} Let $\mathcal M$ contain $xy,xz,xw$, and let $v$ be the fifth vertex. The three pairs of the claw give
\[
\begin{aligned}
F(\{xy,xz\})&=\{\{xy,xz\},\{xw,xv\},\{yw,zw\},\{yv,zv\}\}\,,\\
F(\{xy,xw\})&=\{\{xy,xw\},\{xz,xv\},\{yz,wz\},\{yv,wv\}\}\,,\\
F(\{xz,xw\})&=\{\{xz,xw\},\{xy,xv\},\{zy,wy\},\{zv,wv\}\}\,.
\end{aligned}
\]
The three pairs of the claw and the three pairs at $x$ are the six pairs of $\{xy,xz,xw,xv\}$; the pairs away from $x$ are the three pairs of $\{yz,yw,zw\}$ and the three pairs of $\{yv,zv,wv\}$. These three sets of $4$, $3$ and $3$ points split $E_5$, and each spans a complete subgraph of $G_{\mathcal M}$. The three pairs of the claw are pairs of edges of every $\mathcal M$ that contains the claw, so this covers every graph with a claw.

\emph{(ii) A triangle with a disjoint edge}, $\mathcal M=\{ab,ac,bc,de\}$. The pairs $\{ab,ac\}$, $\{ab,bc\}$, $\{ac,bc\}$ and $\{ab,de\}$, $\{ac,de\}$, $\{bc,de\}$ lie in $G_{\mathcal M}$, the former as $\{xy,xz\}$ and the latter as $F(X)=\{X\}$: they are all pairs of $\{ab,ac,bc,de\}$. The pairs away from the common vertex are $\{bd,cd\},\{be,ce\}$ from $\{ab,ac\}$; $\{ad,cd\},\{ae,ce\}$ from $\{ab,bc\}$; and $\{ad,bd\},\{ae,be\}$ from $\{ac,bc\}$: all pairs of $\{ad,bd,cd\}$ and of $\{ae,be,ce\}$. The three sets split $E_5$.

\emph{(iii) A $4$-cycle with an isolated vertex}, $\mathcal M=\{ab,bc,cd,ad\}$. The four pairs of adjacent edges of $\mathcal M$ and the two pairs $\{ab,cd\}$, $\{bc,ad\}$ give all pairs of $\{ab,bc,cd,ad\}$. The pairs at the common vertex are $\{bd,be\}$, $\{ac,ce\}$, $\{bd,de\}$, $\{ac,ae\}$, from the pairs of edges of $\mathcal M$ that meet at $b$, $c$, $d$, $a$; among the pairs away from the common vertex are $\{ae,ce\}$, from $\{ab,bc\}$, and $\{be,de\}$, from $\{bc,cd\}$. So all pairs of $\{ac,ae,ce\}$ and of $\{bd,be,de\}$ lie in $G_{\mathcal M}$, and the three sets split $E_5$.

\emph{(iv) A path}, $\mathcal M=\{ab,bc,cd,de\}$. Here $G_{\mathcal M}$ has fifteen edges: from $\{ab,bc\}$ the pairs $\{ab,bc\}$, $\{bd,be\}$, $\{ad,cd\}$, $\{ae,ce\}$; from $\{bc,cd\}$ the pairs $\{bc,cd\}$, $\{ac,ce\}$, $\{ab,ad\}$, $\{be,de\}$; from $\{cd,de\}$ the pairs $\{cd,de\}$, $\{ad,bd\}$, $\{ac,ae\}$, $\{bc,be\}$; and the three pairs of disjoint edges $\{ab,cd\}$, $\{ab,de\}$, $\{bc,de\}$. The three points $ac,ae,ce$ span a triangle and are joined to no other point. On the other seven points, $R=\{ab,ad,bc,bd,be,cd,de\}$, the non-neighbours of each point within $R$ are: $ab\colon bd,be$; $ad\colon bc,be,de$; $bc\colon ad,bd$; $bd\colon ab,bc,cd,de$; $be\colon ab,ad,cd$; $cd\colon bd,be$; $de\colon ad,bd$. This gives nine pairs of non-adjacent points, and for each of them the two lists, without the two points themselves, have no point in common: for $ab,bd$ they are $\{be\}$ and $\{bc,cd,de\}$; for $ab,be$, $\{bd\}$ and $\{ad,cd\}$; for $ad,bc$, $\{be,de\}$ and $\{bd\}$; for $ad,be$, $\{bc,de\}$ and $\{ab,cd\}$; for $ad,de$, $\{bc,be\}$ and $\{bd\}$; for $bc,bd$, $\{ad\}$ and $\{ab,cd,de\}$; for $bd,cd$, $\{ab,bc,de\}$ and $\{be\}$; for $bd,de$, $\{ab,bc,cd\}$ and $\{ad\}$; for $be,cd$, $\{ab,ad\}$ and $\{bd\}$. So no three points of $R$ are pairwise non-adjacent, and an independent set of $G_{\mathcal M}$ has at most one point in the triangle and at most two in $R$, at most three in all.

These four cases cover the six types. The list on $[10]$ is the image of $\cC_{135}$ under $\mathrm{ed}^{-1}$, a cover of $\cS_{\rm pair}(10)^2$ of the same size, since $\mathrm{ed}$ carries states, options and validity along.
\end{proof}

\paragraph{A blow-up.}
Let $u\ge10$ and let $\pi:[u]\to E_5$ be onto, with the blocks $W_p:=\pi^{-1}(p)$, $p\in E_5$. A pair $\{s,t\}$ of points of $[u]$ is \emph{internal} if $\pi(s)=\pi(t)$, and \emph{cross} otherwise; for a cross pair $X=\{s,t\}$ put $\pi X:=\{\pi(s),\pi(t)\}$, a pair of points of $E_5$. For a pair $Y=\{p,q\}$ of points of $E_5$ let $w(Y):=|W_p|\,|W_q|$, the number of cross pairs $X$ with $\pi X=Y$. Let $\Xi$ be a cover of $\mathsf p_{10}$ written on $E_5$, that is, a set of pairs of points of $E_5$ such that every set of four points contains one of them, and put
\begin{gather*}
I:=\{\text{internal pairs}\}\,,\qquad\Lambda:=\{X\text{ cross}:\ \pi X\in\Xi\}\,,\\
\cL:=\{(X,X'):\ X,X'\text{ cross},\ (\pi X,\pi X')\in\cC_{135}\}\,.
\end{gather*}

\begin{lemma}[Blow-up]\label{lem:ruleblow}
\begin{enumerate}[label=(\alph*)]
\item $I\cup\Lambda$ is a cover of $\mathsf p_u:=\cS_{\rm pair}(u)$.
\item $\cC^\pi:=(I\times I)\cup(I\times\Lambda)\cup(\Lambda\times I)\cup\cL$ is a cover of $\mathsf p_u^2$.
\item The four sets in {\rm(b)} are pairwise disjoint, $|\Lambda|=\sum_{Y\in\Xi}w(Y)$, and
\[
|\cC^\pi|=|I|^2+2\,|I|\,|\Lambda|+\sum_{(Y,Y')\in\cC_{135}}w(Y)\,w(Y')\,.
\]
\item If $\Xi$ consists of the pairs inside one of three sets $P_1,P_2,P_3$ that split $E_5$, then $I\cup\Lambda$ consists of the pairs of $[u]$ inside one of the three sets $\pi^{-1}(P_k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathcal M$ be a set of four points of $[u]$. If $\pi$ is not injective on $\mathcal M$, two points of $\mathcal M$ lie in one block and form an internal pair. If it is injective, $\pi\mathcal M$ is a set of four points of $E_5$, so it contains some $Y\in\Xi$, and the two points of $\mathcal M$ over $Y$ form a pair of $\Lambda$ inside $\mathcal M$. (b) Let $(\mathcal M,\mathcal M')$ be a joint state. If $\pi$ is injective on neither, $I\times I$ has a valid tuple. If it is injective on $\mathcal M'$ only, an internal pair inside $\mathcal M$ and, by (a), a pair of $\Lambda$ inside $\mathcal M'$ give a valid tuple of $I\times\Lambda$; the case of $\mathcal M$ only is symmetric. If it is injective on both, $\pi\mathcal M$ and $\pi\mathcal M'$ form a joint state of $\mathsf p_{10}^2$ on $E_5$, so Lemma~\ref{lem:ruleC135} gives $(Y,Y')\in\cC_{135}$ with $Y\subseteq\pi\mathcal M$ and $Y'\subseteq\pi\mathcal M'$; the points of $\mathcal M$ over $Y$ form a cross pair $X\subseteq\mathcal M$ with $\pi X=Y$, likewise $X'\subseteq\mathcal M'$, and $(X,X')\in\cL$. (c) The four sets differ in which entries are internal pairs: both, entry $1$ only, entry $2$ only, none. A cross pair $X$ determines $\pi X$, and over $Y$ there are $w(Y)$ cross pairs; this gives $|\Lambda|$ and $|\cL|=\sum_{\cC_{135}}w(Y)w(Y')$. (d) A pair of $[u]$ lies inside one set $\pi^{-1}(P_k)$ exactly when it is internal, or cross with $\pi X$ inside one $P_k$, that is with $\pi X\in\Xi$.
\end{proof}

\begin{corollary}[A cover of $\mathsf p_{20}^2$]\label{cor:ruleC20}
Let $u=20$ and $\pi(2i-1)=\pi(2i):=\mathrm{ed}(i)$ for $i=1,\dots,10$, so that the blocks are $\{1,2\},\{3,4\},\dots,\{19,20\}$; and let $\Xi$ be the three-part list of $\mathsf p_{10}$ carried by $\mathrm{ed}$, that is, the pairs inside one of the sets $\{ab,ac,ad,ae\}$, $\{bc,bd,be\}$, $\{cd,ce,de\}$, which are the images of the parts $\{1,2,3,4\}$, $\{5,6,7\}$, $\{8,9,10\}$ of Table~\ref{tab:SCH1}. Then $\cC_{3220}:=\cC^\pi$ is a cover of $\mathsf p_{20}^2$ with
\[
|\cC_{3220}|=10^2+2\cdot10\cdot48+16\cdot135=100+960+2160=3220<3249=57^2\,.
\]
Its part $I\cup\Lambda$ consists of the pairs inside one of the sets $\{1,\dots,8\}$, $\{9,\dots,14\}$, $\{15,\dots,20\}$, and has $28+15+15=58$ elements.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:ruleblow} with $|W_p|=2$ for every $p$: $|I|=10$, one internal pair per block; $w(Y)=4$ for every $Y$, so $|\Lambda|=4\cdot12=48$, since $\Xi$ has $\binom42+2\binom32=12$ pairs, and $\sum_{\cC_{135}}w(Y)w(Y')=16\cdot135=2160$. By Lemma~\ref{lem:ruleblow}(d) the three sets of $I\cup\Lambda$ are the preimages of the three sets of $\Xi$, that is $\{1,\dots,8\}$, $\{9,\dots,14\}$ and $\{15,\dots,20\}$.
\end{proof}

So $\cC_{3220}$ has $58^2-3220=144=9\cdot2^4$ tuples fewer than the product of two copies of its part $I\cup\Lambda$; its one-column part has one pair more than the three-part list of Table~\ref{tab:SCH1}, since blocks of two points make every part even, and the gain lies in the joint part. Per column, $\cC_{135}$ costs $\frac12\ln135\approx2.452637$ nats, against $\ln12\approx2.484907$ for the three-part list and $\ln\frac{15}2\approx2.014903$ for counting; $\cC_{3220}$ costs $\frac12\ln3220\approx4.038568$, against $\ln57\approx4.043051$ and $\ln\frac{95}3\approx3.455265$. Both lists are given by rules, and the bijection $\mathrm{ed}$, the map $\pi$ and the list $\Xi$ are fixed by rules too.

\paragraph{A fifth explicit scheme.}
The lists above enter the scheme with covering lists of Definition~\ref{def:schemeC}, which accepts any block sizes and any covers within the bounds that it states (Proposition~\ref{prop:FRAME}). In rounds $3$, $11$ (type $\mathsf p_{20}$) and $8$, $16$ (type $\mathsf p_{10}$) the options are the $2$-subsets of $[20]$, respectively $[10]$; in rounds $18$, $22$ (type $\mathsf o_7$), $19$, $23$ (type $\mathsf o_6$) and $20$, $24$ (type $\mathsf o_5$) the tuples are tuples of points of $[7]$, $[6]$ and $[5]$, as in Definition~\ref{def:schemeC}.

\begin{theorem}[A fifth explicit scheme for identical centres]\label{thm:ID5}
In the scheme with covering lists (Definition~\ref{def:schemeC}) take the following block sizes $\sfb_\sft$, bounds $\tilde Q_\sft$ and covers $\cC_{\sft,\beta}$, $1\le\beta\le\sfb_\sft$.
\begin{itemize}[leftmargin=2em]
\item $\mathsf p_{24},\mathsf p_{16},\mathsf p_{14},\mathsf p_{12}$: $\sfb_\sft:=1$; $\cC_{\sft,1}$ is the three-part list of rows $1,5,6,7$ of Table~\ref{tab:SCH1}; and $\tilde Q_\sft:=84,35,26,18$.
\item $\mathsf p_{20}$: $\sfb_\sft:=2$, $\tilde Q_\sft:=3220$, $\cC_{\sft,2}:=\cC_{3220}$ of Corollary~\ref{cor:ruleC20}, and $\cC_{\sft,1}$ is the three-part list of row $3$ of Table~\ref{tab:SCH1}, with $57$ pairs.
\item $\mathsf p_{10}$: $\sfb_\sft:=2$, $\tilde Q_\sft:=135$, $\cC_{\sft,2}$ is the list on $[10]$ of Lemma~\ref{lem:ruleC135}, and $\cC_{\sft,1}$ is the three-part list of row $8$ of Table~\ref{tab:SCH1}, with $12$ pairs.
\item $\mathsf o_8$: as in Theorem~\ref{thm:ID4} (Table~\ref{tab:ID4}).
\item $\mathsf o_7$: $\sfb_\sft:=10$, $\tilde Q_\sft:=7^8=5\,764\,801$, $\cC_{\sft,10}:=\Theta_7$; $\cC_{\sft,9}$ is the set of the tuples $(x_1,\dots,x_9)$ that some tuple of $\Theta_7$ has in its coordinates $1$ to $9$; and $\cC_{\sft,\beta}:=[7]^\beta$ for $\beta\le8$.
\item $\mathsf o_6$: $\sfb_\sft:=10$, $\tilde Q_\sft:=1\,234\,008$, $\cC_{\sft,10}:=\Theta_6$; for $\beta=8,9$, $\cC_{\sft,\beta}$ is the set of the tuples $(x_1,\dots,x_\beta)$ that some tuple of $\Theta_6$ has in its coordinates $1$ to $\beta$; and $\cC_{\sft,\beta}:=[6]^\beta$ for $\beta\le7$.
\item $\mathsf o_5$: $\sfb_\sft:=11$, $\tilde Q_\sft:=5^8=390\,625$, $\cC_{\sft,11}:=\Theta_5$ of Theorem~\ref{thm:ruleA11}; for $\beta=9,10$, $\cC_{\sft,\beta}:=\Sigma_{5,5}\times\Sigma_{5,5}\times[5]^{\beta-8}$, the tuples whose entries $1$ to $4$ and $5$ to $8$ form tuples of the sum list $\Sigma_{5,5}$ of Theorem~\ref{thm:ID4}; and $\cC_{\sft,\beta}:=[5]^\beta$ for $\beta\le8$.
\end{itemize}
Then for every $n\ge1\,036\,371\,356\,024\,834$, and these are exactly the $n\ge2^{22}+2$ with $N\ge97\,615\,876\,\lambda^4$, the algorithm with covering lists is a word legal at $n$ that brings every position of the convention with identical centres into the solved set, and
\begin{equation}
\begin{aligned}
D_\ID(n)\le{}&\frac{N^2}{\ell_{84}}+\frac{N^2}{\ell_{231}}+\frac{N^2}{2\,\ell_{3220}}+\frac{N^2}{\ell_{153}}+\frac{N^2}{\ell_{35}}+\frac{N^2}{\ell_{26}}+\frac{N^2}{\ell_{18}}+\frac{N^2}{2\,\ell_{135}}\\
&+\frac{N^2}{10\,\ell_{97615876}}+\frac{N^2}{10\,\ell_{5764801}}+\frac{N^2}{10\,\ell_{1234008}}+\frac{N^2}{11\,\ell_{390625}}+\frac{3N^2}{2\ell_4}+\frac{N^2}{2\ell_9}\\
&+242384\,\frac{N^2}{\lambda^2}+(28\lambda^2+915916)N+D_Q\,.
\end{aligned}
\tag{ID5}\label{eq:ID5}
\end{equation}
With
\[
\begin{aligned}
K_5:=\frac18\Bigl[&2\ln231+2\ln153+\ln576+2\,\Bigl(\ln84+\frac{\ln3220}2+\ln35+\ln26+\ln18+\frac{\ln135}2\Bigr)\\
&+2\Bigl(\frac{\ln97615876}{10}+\frac{\ln5764801}{10}+\frac{\ln1234008}{10}+\frac{\ln390625}{11}\Bigr)\Bigr]=10.0615524\ldots
\end{aligned}
\]
we have
\[
K_\ID=\limsup_{n\to\infty}\frac{D_\ID(n)\,\ln n}{n^2}\ \le\ K_5\ \le\ 10.061553\,.
\]
\end{theorem}

\begin{proof}
\emph{The covers and their sizes.} We check the hypothesis of Proposition~\ref{prop:FRAME}: for every type and every $1\le\beta\le\sfb_\sft$, $\cC_{\sft,\beta}\subseteq\cB_\sft^\beta$ is a cover of $\cS_\sft^\beta$ with at most $\tilde Q_\sft$ elements, and $\tilde Q_\sft\ge2$. For $\mathsf p_{24},\mathsf p_{16},\mathsf p_{14},\mathsf p_{12}$ and $\mathsf o_8$ this is in the proof of Theorem~\ref{thm:ID4}. $\mathsf p_{20}$: the three-part list is a cover with $57\le3220$ elements, as there, and $\cC_{3220}$ is a cover of $\mathsf p_{20}^2$ with $3220$ elements (Corollary~\ref{cor:ruleC20}). $\mathsf p_{10}$: the three-part list is a cover with $12\le135$ elements, and the list of Lemma~\ref{lem:ruleC135} is a cover of $\mathsf p_{10}^2$ with $135$ elements. $\mathsf o_7$: $\Theta_7$ is a cover with $7^8$ elements (Theorem~\ref{thm:ruleM7}(a)); $\cC_{\sft,9}$ is a cover with at most $|\Theta_7|=7^8$ elements, by Lemma~\ref{lem:ruleproj}; and $[7]^\beta$ is the set of all options of $\cS_{\rm one}(7)^\beta$, hence a cover, with $7^\beta\le7^8$ elements for $\beta\le8$. $\mathsf o_6$: $\Theta_6$ is a cover with $1\,234\,008$ elements (Theorem~\ref{thm:ruleM7}(b)); $\cC_{\sft,8}$ and $\cC_{\sft,9}$ are covers with at most $1\,234\,008$ elements, by Lemma~\ref{lem:ruleproj}; and $[6]^\beta$ is a cover with $6^\beta\le6^7=279\,936$ elements for $\beta\le7$. $\mathsf o_5$: $\Theta_5$ is a cover with $5^8$ elements (Theorem~\ref{thm:ruleA11}); $\Sigma_{5,5}$ is a cover of $\cS_{\rm one}(5)^4$ with at most $5^3=125$ elements, as in the proof of Theorem~\ref{thm:ID4}, and $[5]$ is a cover of $\cS_{\rm one}(5)$, so by Lemma~\ref{lem:SHORT} the product $\Sigma_{5,5}\times\Sigma_{5,5}\times[5]^{\beta-8}$ is a cover of $\cS_{\rm one}(5)^\beta$, with at most $5^{\beta-2}\le5^8$ elements for $\beta=9,10$; and $[5]^\beta$ is a cover with $5^\beta\le5^8$ elements for $\beta\le8$. The projections and the products with $\Sigma_{5,5}$ are used exactly where the full products do not fit: $7^9=40\,353\,607>7^8$, $6^8=1\,679\,616>1\,234\,008$ and $5^9=1\,953\,125>5^8$.

\emph{The range.} The largest of the bounds $\tilde Q_\sft$ is still $q^*=97\,615\,876$, the bound of $\mathsf o_8$, since $7^8$, $1\,234\,008$, $5^8$, $3220$ and $135$ are smaller; and $q^*\ge231$. The proof of the range in Theorem~\ref{thm:ID4} uses only $q^*$: Lemma~\ref{lem:threshold} with $L^*=49$ and $N_0=q^*\cdot48^4=518\,185\,678\,012\,416$ gives $N\ge q^*\lambda^4$ for every $n\ge2N_0+2=1\,036\,371\,356\,024\,834$, and for $2^{22}+2\le n<2N_0+2$ this condition fails. So that proof applies word for word, and every $n$ of the range has $N\ge\tilde Q_\sft\lambda^4$ for every $\sft$ and $N\ge231\lambda^4$.

\emph{The inequality.} Proposition~\ref{prop:FRAME} applies. Here $\mathsf B=4\cdot1+2+2+10+10+10+11=49$, counting $\mathsf p_{24},\mathsf p_{16},\mathsf p_{14},\mathsf p_{12}$, then $\mathsf p_{20},\mathsf p_{10}$, then $\mathsf o_8,\mathsf o_7,\mathsf o_6,\mathsf o_5$; and $17160\cdot49+75076=915\,916$. The sum $\sum_\sft N^2/(\sfb_\sft\,\ell_{\tilde Q_\sft})+N^2/\ell_{231}+N^2/\ell_{153}$ of~\eqref{eq:FRAME} consists of the twelve terms of~\eqref{eq:ID5} before $3N^2/(2\ell_4)$. This is~\eqref{eq:ID5}, together with the statement about the word.

\emph{The constant.} As in the proof of Theorem~\ref{thm:ID4}: multiply~\eqref{eq:ID5} by $\ln n/n^2$ and let $n\to\infty$. Every list bound is a fixed number, so Lemma~\ref{lem:RATE} applies to each leading term: a term $N^2/(\sfb\,\ell_Q)=2\cdot N^2/(2\sfb\,\ell_Q)$ has upper limit at most $2\ln Q/(8\sfb)$, and $3N^2/(2\ell_4)+N^2/(2\ell_9)$ has upper limit at most $\ln576/8$. The remaining terms tend to zero, as in the proof of part (i) of Theorem~\ref{thm:IDLIM}, with $915\,916$ in place of $171600\,\sfb+75076$. The sum of the bounds is $K_5$. In decimals, rounded to nine places, $2\ln231+2\ln153+\ln576=27.301818925$; the six terms of the pair types, $\ln84+\frac12\ln3220+\ln35+\ln26+\ln18+\frac12\ln135$, add up to $20.625838865$; and the four quotients of the one-position types are $1.839655070$, $1.556728119$, $1.402577797$ and $1.170500300$, with the sum $5.969461286$. So $8K_5$ is $27.301818925+41.251677729+11.938922572$ up to the rounding of the three terms, that is $8K_5=80.4924192\ldots<80.492424=8\cdot10.061553$, and $K_5=10.0615524\ldots\le10.061553$.
\end{proof}

The gain over $K_4=10.1123220\ldots$ of Theorem~\ref{thm:ID4} is $K_4-K_5=0.0507696\ldots$. Each type enters the constant through its own term $\frac14\ln\tilde Q_\sft/\sfb_\sft$, so the gain is the sum of the gains of the five types: about $0.0162159$ for $\mathsf o_7$, $0.0162212$ for $\mathsf o_6$, $0.0091445$ for $\mathsf o_5$, $0.0080673$ for $\mathsf p_{10}$ and $0.0011207$ for $\mathsf p_{20}$, that is, adding the rounded values, $0.0415816$ from the one-position lists and $0.0091880$ from the pair lists; so $K_5$ is lower than the constant obtained with any part of these lists alone. In units of $n^2/\log_2n$ the constant $K_5$ is about $14.516$, and it is about $1.127$ times the counting constant; the gap $K_5-c_\ID\approx1.1325$ is a covering loss, as before. The comparison is one of constants only: we do not compare~\eqref{eq:ID5} with~\eqref{eq:ID4} term by term at finite $n$. At $n=1\,036\,371\,356\,024\,834$, for instance, $\ell_{12}=7$ and $\ell_{135}=3$, so that the term $N^2/(2\ell_{135})=N^2/6$ of the type $\mathsf p_{10}$ in~\eqref{eq:ID5} is larger than its counterpart $N^2/\ell_{12}=N^2/7$ in~\eqref{eq:ID4}; likewise $\ell_{390625}=1$ and $\ell_{125}=3$, so that the term $N^2/11$ of the type $\mathsf o_5$ is larger than its counterpart $N^2/12$; and the coefficient of $N$ is larger by $291\,720$.

\section{What remains}
\label{sec:remains}

We have determined the leading constant of the diameter in two cases,
\[
\lim_{n\to\infty}\frac{D_\MK(n)\ln n}{n^2}=\frac14\ln\frac{24!}2\,,\qquad
\lim_{n\to\infty}\frac{D_\ID(n)\ln n}{n^2}=\frac14\ln\frac{24!}{24^6}\approx8.929102\,,
\]
for the $n\times n\times n$ cube with labelled centres and for the cube with identical centres, in the slice quarter-turn metric (Corollary~\ref{cor:MKlim} and Theorem~\ref{thm:IDLIM}). The two limits hold as well in the slice turn metric, where a move turns one slice by any multiple of $90^\circ$, and more generally for every set of moves that contains the slice quarter turns and has $\ln|S|/\ln n\to1$ (Corollary~\ref{cor:metrics}). The second limit is not explicit in one point: the option lists of its scheme are defined by a finite greedy procedure (Theorem~\ref{thm:IDnamed}), so they are computable, but they are not printed and not given by a rule. With explicit lists we have proved
\[
\limsup_{n\to\infty}\frac{D_\ID(n)\ln n}{n^2}\ \le\ 10.061553
\]
(Theorem~\ref{thm:ID5}, with lists given by rules; Theorems~\ref{thm:ID4} and~\ref{thm:ID}, with printed lists, give $10.112323$ and $10.126701$). The lower bounds are counting bounds (that of~\cite{DDELW} for identical centres); the upper bounds are finite inequalities with explicit constants.

\emph{Lists given by a rule for identical centres at the counting constant.} Theorem~\ref{thm:IDLIM} proves $K_\ID=c_\ID$, and Theorem~\ref{thm:IDnamed} names its option lists as the outputs of a greedy procedure. This makes them computable, but it does not describe them: to know whether an option is in a list one has to run the procedure. Is there a family of option lists at the optimal rate that is given by a rule, as the lists of our explicit algorithms are? This is an explicit version of a covering problem: to write down, for every block size, a small set of options that contains a valid option for every state, where the counting argument and the greedy procedure show only that small sets exist. The gap that our explicit lists leave, between $10.061553$ and $c_\ID$, is a covering loss: a list fixed in advance must contain a valid option for every state. The largest part sits in the six pair rounds per cluster that choose two stickers out of four. Two of the six pair types, $\mathsf p_{10}$ and $\mathsf p_{20}$, have joint lists for blocks of two columns, given by a rule, that are shorter than the product of two three-part lists; the one-position types $\mathsf o_7$ and $\mathsf o_6$ have lists for blocks of ten columns, given by two congruences modulo~$7$, and the type $\mathsf o_5$ has a list for blocks of eleven columns, given by three congruences modulo~$5$, that cost less per column than the sum lists of Lemma~\ref{lem:LIST} (Section~\ref{sec:rules}). But each of these lists has a fixed block size, so that its cost per column stays above $\ln\tau_\sft$ by Lemma~\ref{lem:LOW}(b), and the counting constant is still not reached by lists given by a rule.

\emph{Wide turns.} Our theorems are stated in the slice quarter-turn metric, and Corollary~\ref{cor:metrics} carries the two limits to every set of moves that contains the slice quarter turns and has $\ln|S|/\ln n\to1$; this includes the slice turn metric of the preprint~\cite{MRPD}, with its $9n$ moves, and it includes the case in which wide turns are allowed in addition to the turns of single slices. What we cannot treat is the metric in which the moves are wide turns \emph{only}, that is, turns of a block of adjacent layers that starts at a face. There the counting bound still holds, and a turn of one slice is a product of at most two wide turns, so the diameter multiplied by $\ln n/n^2$ lies, in the limit, between $c_\ID$ and $2c_\ID$ (Remark~\ref{rem:metrics}).
This paper does not determine whether the limit exists, or its value.
This matters for the conjecture recorded by Whitmore in the OEIS entry A257401~\cite{OEIS}. The entry defines a move as ``a $90$- or $180$-degree turn of any side'', and for $n\ge4$ it does not say whether turns of inner slices or wide turns count. If its moves are turns of single slices by any angle, and its cube is the cube with identical centres, its formula is proved by Corollary~\ref{cor:metrics}, given Theorem~\ref{thm:IDLIM}. If its moves are wide turns only, the formula is not proved here: we have only the window between $c_\ID$ and $2c_\ID$. We therefore do not claim the conjecture as it is stated.

\emph{Explicit conjugating words.} The conjugating words of Lemma~\ref{lem:C} are bounded in length but not written down as a function of the permutation; fixing them, for instance by the sorting procedure of Lemma~\ref{lem:sorting}, is needed for a formal verification of the proofs printed here, and shortening them would lower the coefficient of $N^2/\lambda^2$.

\emph{The order of the correction.} Write the diameter as its leading term times $1+e_c(n)$, in either convention. Theorem~\ref{thm:RATEC} gives $e_c(n)\ge-1.595868/\ln n-7/n$ for $n\ge100$; on the upper side, for labelled centres Theorem~\ref{thm:MK} gives a bound of order $\ln\ln n/\ln n$. The true order of $e_c(n)$ is open, as it is for the Rubik's Square~\cite{Sq}.

\emph{Finite $n$ and lower-order terms.} Our bounds hold only from $n\approx10^7$ on for labelled centres and from $n\approx10^{15}$ on for identical centres, and their lower-order terms dominate at every size one could write down. For finite $n$ the reader should turn to the preprint~\cite{MRPD}, whose second version reports that its stages with one turn per slice give its smallest worst-case bounds for every even $n\ge606$. Whether rounds without wasted options can be used as well at sizes that can be written down is open.

For identical centres the counting constant is reached in the limit by lists that are defined by a greedy procedure and are not printed; an algorithm at that rate whose lists are given by a rule is still to be found.

\acknowledgments
The results of this paper were developed with extensive assistance from AI tools (Claude, by Anthropic). They were used for exploration, for writing and checking proofs, and for computer experiments. Every result was read by separate AI-based referees and auditors, as described in Appendix~\ref{app:checked}. The author takes responsibility for the content. I am grateful to my colleague Fedor Levkovich-Maslyuk, who introduced me to this family of problems and got me hooked on them.
A.G. is supported by a Royal Society University Research Fellowship, URF/R1/241371.

\appendix
\section{The tabulated inputs}
\label{app:inputs}

This appendix prints the finite tables and the fixed words that the proofs use. We call them the tabulated inputs. Each is a finite statement that can be checked by a Lean \texttt{decide} or by direct evaluation, and none lives only in a program. The exceptions are the three matrices and the case table of Section~\ref{sec:rules}, which are printed there. The larger tables are split so that no table has more than $16$ rows. Composition is functional, $(f\circ g)(p)=f(g(p))$, words are read from left to right, and the generators are the moves $(a,s,d)$ of~\eqref{eq:move} with $R_1,R_2,R_3$ of~\eqref{eq:rotations}.

\subsection{The cube: numberings and fixed words}

Two numberings of the $24$ points of a cluster $P(x,y)$ are used. The \emph{flag numbering} (Tables~\ref{tab:flagA}, \ref{tab:flagB}) names a point by a flag (face, nearest corner of that face): the sticker $g\alpha$, $g\in\cO$, lies on the face $g(\mathrm U)$ near the corner $g(\mathrm{ULF})$, and $g$ is identified with the number of the flag of $g\alpha$. It is used for the commutator-label table. For the words of Lemma~\ref{lem:singleton} each orbit is numbered by $g\cdot p_0\mapsto\#g$, with $p_0$ the base point of the instantiation of Lemma~\ref{lem:kappa} used on it. On $P(x,y)$ the instantiation is $\kappa(y,x)$ and $p_0=(X,Y,H)=s^2\alpha$, so this numbering is $g\cdot(X,Y,H)\mapsto\#g$ and differs from the flag numbering; on the diagonal, plus-centre and wing orbits $p_0$ is the sticker $p$ (or the wing $w$) named in Lemma~\ref{lem:kappa}. The second numbering, adapted to the row letter (Tables~\ref{tab:NUa}, \ref{tab:NUb}), is the one of Sections~\ref{sec:sift}, \ref{sec:main} and~\ref{sec:ID}.

\begin{table}[H]
\centering\small
\begin{tabular}{lllll}
\toprule
face & \multicolumn{4}{l}{numbers and flags}\\\midrule
U & 1=U.LF & 2=U.RF & 3=U.RB & 4=U.LB\\
D & 5=D.LF & 6=D.LB & 7=D.RB & 8=D.RF\\
F & 9=F.UL & 10=F.DL & 11=F.DR & 12=F.UR\\\bottomrule
\end{tabular}
\caption{The flag numbering, faces U, D, F. Twelve entries.}
\label{tab:flagA}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{lllll}
\toprule
face & \multicolumn{4}{l}{numbers and flags}\\\midrule
B & 13=B.UL & 14=B.UR & 15=B.DR & 16=B.DL\\
R & 17=R.UF & 18=R.DF & 19=R.DB & 20=R.UB\\
L & 21=L.UF & 22=L.UB & 23=L.DB & 24=L.DF\\\bottomrule
\end{tabular}
\caption{The flag numbering, faces B, R, L. Twelve entries.}
\label{tab:flagB}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ll}
\toprule
$\tilde s$ (right mult.\ by $s=R_3$) & $(1\,2\,3\,4)(5\,6\,7\,8)(9\,10\,11\,12)(13\,14\,15\,16)(17\,18\,19\,20)(21\,22\,23\,24)$\\
$\tilde u$ (right mult.\ by $u=R_1$) & $(1\,10\,6\,13)(2\,18\,5\,21)(3\,15\,8\,12)(4\,23\,7\,20)(9\,22\,14\,17)(11\,19\,16\,24)$\\\bottomrule
\end{tabular}
\caption{The two cycle lists from which the commutator-label table is computed. Each is six four-cycles, as right multiplication by an element of order $4$ in a regular action must be. Two rows.}
\label{tab:su}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccccc}
\toprule
$k$ & row & $k$ & row & $k$ & row\\\midrule
1 & $(1\,11\,13)$ & 5 & $(5\,22\,18)$ & 9 & $(9\,23\,17)$\\
2 & $(2\,19\,21)$ & 6 & $(6\,14\,10)$ & 10 & $(10\,7\,1)$\\
3 & $(3\,16\,12)$ & 7 & $(7\,17\,23)$ & 11 & $(11\,20\,24)$\\
4 & $(4\,24\,20)$ & 8 & $(8\,9\,15)$ & 12 & $(12\,4\,8)$\\\bottomrule
\end{tabular}
\caption{The commutator-label table, rows $1$ to $12$: row $k$ is the oriented three-cycle $(k,\ \tilde s(\tilde u(k)),\ \tilde u^{-1}(k))$, the action~\eqref{eq:tg} of $\kappa^g$ (or $\omega^g$) for the rotation $g$ numbered $k$.}
\label{tab:T4}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccccc}
\toprule
$k$ & row & $k$ & row & $k$ & row\\\midrule
13 & $(13\,2\,6)$ & 17 & $(17\,10\,14)$ & 21 & $(21\,3\,5)$\\
14 & $(14\,18\,22)$ & 18 & $(18\,6\,2)$ & 22 & $(22\,15\,9)$\\
15 & $(15\,5\,3)$ & 19 & $(19\,13\,11)$ & 23 & $(23\,8\,4)$\\
16 & $(16\,21\,19)$ & 20 & $(20\,1\,7)$ & 24 & $(24\,12\,16)$\\\bottomrule
\end{tabular}
\caption{The commutator-label table, rows $13$ to $24$. All $24$ supports are distinct, so with the inverses there are $48$ distinct three-cycles. Some pairs of rows share two points (for example rows $10$ and $20$ share $\{1,7\}$), which does not matter.}
\label{tab:T4b}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccc}
\toprule
point $q$ & depth & $\rho_q$ & row used & parent\\\midrule
$1$ & $0$ & $1$ & $1$ & ---\\
$7$ & $1$ & $3$ & $10$ & $1$\\
$10$ & $1$ & $3$ & $10$ & $1$\\
$20$ & $1$ & $3$ & $20$ & $1$\\
$6$ & $2$ & $5$ & $6$ & $10$\\
$14$ & $2$ & $5$ & $6$ & $10$\\
$17$ & $2$ & $5$ & $17$ & $10$\\
$23$ & $2$ & $5$ & $7$ & $7$\\
$4$ & $2$ & $5$ & $4$ & $20$\\
$24$ & $2$ & $5$ & $4$ & $20$\\\bottomrule
\end{tabular}
\caption{The sorting-distance table for the base pair $(11,13)$, depths $0$ to $2$. Each used row avoids $11$ and $13$ and contains the point and its parent, which lies one level lower; conjugating $(11\,13\,\text{parent})^{\pm1}$ by that row gives $(11\,13\,\text{point})^{\pm1}$ at cost $+2$. Ten rows.}
\label{tab:T5}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccc}
\toprule
point $q$ & depth & $\rho_q$ & row used & parent\\\midrule
$18$ & $3$ & $7$ & $18$ & $6$\\
$2$ & $3$ & $7$ & $18$ & $6$\\
$22$ & $3$ & $7$ & $14$ & $14$\\
$9$ & $3$ & $7$ & $9$ & $23$\\
$8$ & $3$ & $7$ & $23$ & $23$\\
$12$ & $3$ & $7$ & $12$ & $4$\\
$16$ & $3$ & $7$ & $24$ & $24$\\
$3$ & $4$ & $9$ & $3$ & $16$\\
$5$ & $4$ & $9$ & $5$ & $22$\\
$15$ & $4$ & $9$ & $8$ & $8$\\
$19$ & $4$ & $9$ & $2$ & $2$\\
$21$ & $4$ & $9$ & $2$ & $2$\\\bottomrule
\end{tabular}
\caption{The sorting-distance table, depths $3$ and $4$. Twelve rows. The rows of the commutator-label table that meet $\{11,13\}$ are $1,11,13,19$. Over both tables $\sum_q\rho_q=1+3\cdot3+6\cdot5+7\cdot7+5\cdot9=134$, so the bound of Lemma~\ref{lem:sorting} is $268$. The depth is that of the chosen tree of parents; only the resulting upper bound is used, and it is not claimed to be minimal.}
\label{tab:T5b}
\end{table}
\begin{table}[H]
\centering\small
\begin{tabular}{lll}
\toprule
name & word or move & letters\\\midrule
centre three-cycle $\kappa$ & $r\,U\,l^{-1}U^{-1}r^{-1}U\,l\,U^{-1}$ & $r=(1,+X_y,+1)$, or $(1,0,+1)$ for the plus-centres;\\
 & & $l=(1,-X_x,+1)$, $U=(3,+h,+1)$\\
wing three-cycle $\omega$ & $r_x\,U\,R^{-1}U^{-1}r_x^{-1}U\,R\,U^{-1}$ & $r_x=(1,+X_x,+1)$, $R=(1,+h,+1)$\\
column three-cycle $t'$ & $\beta_1\,U\,\beta_2^{-1}U^{-1}\beta_1^{-1}U\,\beta_2\,U^{-1}$ & $\beta_1=(1,-X,+1)$, $\beta_2=(2,-X,+1)$\\
row letter $\rho$ & $(1,+Y,+1)$ & the same letter for every row; $\bar\rho=(1,-Y,+1)$\\\bottomrule
\end{tabular}
\caption{The fixed words and letters, with their senses. In terms of rotations, $r$, $l$, $r_x$, $R$, $\beta_1$ and $\rho$ turn by $u=R_1$, $\beta_2$ by $R_2$ and $U$ by $s=R_3$. Four rows.}
\label{tab:words}
\end{table}

The remaining inputs of this kind are rules, stated in the text: the rules of the carry-over word (Definition~\ref{def:Wco}), namely the strip order, the blank pattern, the odometer walk with its order of steps, the order inside a Fire block, and the pads; and, for Section~\ref{sec:ID} only, the walk through a pattern list (Definition~\ref{def:Wpp}) with the block rule of Lemma~\ref{lem:COcostpp}.

\subsection{The cube: the sift}

The labelling of Tables~\ref{tab:NUa} and~\ref{tab:NUb} is a definition. The schedule of rounds $1$ to $38$ (Tables~\ref{tab:schedZ}--\ref{tab:schedE}) is Definition~\ref{def:siftschedule}. The endgame letters (Tables~\ref{tab:EG1}--\ref{tab:EG6}) are the letter rule of Definition~\ref{def:rule} applied on the schedule; to check a row, verify that for $i\ne k$ the active cycle sends $i$ to $k$, that $\supp A\cap\supp B=\emptyset$, that $\supp A\cap\cF_P=\emptyset$ and that $\supp B\cap\cF_{P'}=\emptyset$. The letters of rounds $39$ to $43$ are Tables~\ref{tab:R39}--\ref{tab:R43}, and Table~\ref{tab:V4} is the coset table of Lemma~\ref{lem:V4}; in a cycle $(a\,b\,c\,d)$ the point $a$ goes to $b$. The extension rule for the conjugating permutation is in Lemma~\ref{lem:real}. The order of the options of a round is the order of the rows of its table.

\begin{table}[H]
\centering\small
\begin{tabular}{cccc}
\toprule
number & point & face & set\\\midrule
1 & $(Y,-X,H)$ & $+z$ & $S$\\
2 & $(Y,-H,-X)$ & $-y$ & $S$\\
3 & $(Y,X,-H)$ & $-z$ & $S$\\
4 & $(Y,H,X)$ & $+y$ & $S$\\
5 & $(-Y,X,H)$ & $+z$ & $\bar S$\\
6 & $(-Y,-H,X)$ & $-y$ & $\bar S$\\
7 & $(-Y,-X,-H)$ & $-z$ & $\bar S$\\
8 & $(-Y,H,-X)$ & $+y$ & $\bar S$\\\bottomrule
\end{tabular}
\caption{The labelling of a cluster, part 1: the eight points moved by the row letters, $S$ in the cycle order of $\wt\rho$ and $\bar S$ in that of $\wt{\bar\rho}$. Eight rows.}
\label{tab:NUa}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccc@{\qquad\qquad}ccc}
\toprule
number & point & face & number & point & face\\\midrule
9 & $(X,-Y,-H)$ & $-z$ & 17 & $(-H,Y,X)$ & $-x$\\
10 & $(-X,Y,-H)$ & $-z$ & 18 & $(-H,X,-Y)$ & $-x$\\
11 & $(X,Y,H)$ & $+z$ & 19 & $(-H,-Y,-X)$ & $-x$\\
12 & $(-X,-Y,H)$ & $+z$ & 20 & $(-H,-X,Y)$ & $-x$\\
13 & $(X,-H,Y)$ & $-y$ & 21 & $(H,Y,-X)$ & $+x$\\
14 & $(-X,-H,-Y)$ & $-y$ & 22 & $(H,X,Y)$ & $+x$\\
15 & $(X,H,-Y)$ & $+y$ & 23 & $(H,-Y,X)$ & $+x$\\
16 & $(-X,H,Y)$ & $+y$ & 24 & $(H,-X,-Y)$ & $+x$\\\bottomrule
\end{tabular}
\caption{The labelling of a cluster, part 2: the sixteen points of $Z$. Sixteen entries.}
\label{tab:NUb}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccc@{\qquad\qquad}cccc}
\toprule
round & target $k$ & unfixed set of $P$ & options & round & target $k$ & unfixed set of $P$ & options\\\midrule
1 & 24 & $[24]$ & 24 & 9 & 16 & $[16]$ & 16\\
2 & 23 & $[23]$ & 23 & 10 & 15 & $[15]$ & 15\\
3 & 22 & $[22]$ & 22 & 11 & 14 & $[14]$ & 14\\
4 & 21 & $[21]$ & 21 & 12 & 13 & $[13]$ & 13\\
5 & 20 & $[20]$ & 20 & 13 & 12 & $[12]$ & 12\\
6 & 19 & $[19]$ & 19 & 14 & 11 & $[11]$ & 11\\
7 & 18 & $[18]$ & 18 & 15 & 10 & $[10]$ & 10\\
8 & 17 & $[17]$ & 17 & 16 & 9 & $[9]$ & 9\\\bottomrule
\end{tabular}
\caption{The schedule, $Z$-phase of $P$: rounds $1$ to $16$ are $P$-rounds; nothing is fixed in $P'$. The last column is the number of options with labelled centres. Sixteen rows.}
\label{tab:schedZ}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccc@{\qquad\qquad}cccc}
\toprule
round & target $k$ & unfixed set of $P'$ & options & round & target $k$ & unfixed set of $P'$ & options\\\midrule
17 & 24 & $[24]$ & 24 & 25 & 16 & $[16]$ & 16\\
18 & 23 & $[23]$ & 23 & 26 & 15 & $[15]$ & 15\\
19 & 22 & $[22]$ & 22 & 27 & 14 & $[14]$ & 14\\
20 & 21 & $[21]$ & 21 & 28 & 13 & $[13]$ & 13\\
21 & 20 & $[20]$ & 20 & 29 & 12 & $[12]$ & 12\\
22 & 19 & $[19]$ & 19 & 30 & 11 & $[11]$ & 11\\
23 & 18 & $[18]$ & 18 & 31 & 10 & $[10]$ & 10\\
24 & 17 & $[17]$ & 17 & 32 & 9 & $[9]$ & 9\\\bottomrule
\end{tabular}
\caption{The schedule, $Z$-phase of $P'$: rounds $17$ to $32$ are $P'$-rounds; $\cF_P=Z$ throughout. Sixteen rows.}
\label{tab:schedZp}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccccc}
\toprule
round & active & target $k$ & $\cF_P\cap\Omega$ & $\cF_{P'}\cap\Omega$ & unfixed set of the active cluster & options\\\midrule
33 & $P$ & 8 & $\emptyset$ & $\emptyset$ & $\{1,\dots,8\}$ & 8\\
34 & $P'$ & 4 & $\{8\}$ & $\emptyset$ & $\{1,\dots,8\}$ & 8\\
35 & $P$ & 7 & $\{8\}$ & $\{4\}$ & $\{1,\dots,7\}$ & 7\\
36 & $P'$ & 3 & $\{7,8\}$ & $\{4\}$ & $\{1,2,3,5,6,7,8\}$ & 7\\
37 & $P$ & 6 & $\{7,8\}$ & $\{3,4\}$ & $\{1,\dots,6\}$ & 6\\
38 & $P$ & 5 & $\{6,7,8\}$ & $\{3,4\}$ & $\{1,\dots,5\}$ & 5\\\bottomrule
\end{tabular}
\caption{The schedule, rounds $33$ to $38$. Six rows.}
\label{tab:schedE}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccc@{\qquad\qquad}ccc}
\toprule
$i$ & $A$ & $B$ & $i$ & $A$ & $B$\\\midrule
1 & $(1\,8\,2\,3)$ & $(4\,5\,6\,7)$ & 5 & $(5\,8\,1\,2)$ & $(3\,4\,6\,7)$\\
2 & $(2\,8\,1\,3)$ & $(4\,5\,6\,7)$ & 6 & $(6\,8\,1\,2)$ & $(3\,4\,5\,7)$\\
3 & $(3\,8\,1\,2)$ & $(4\,5\,6\,7)$ & 7 & $(7\,8\,1\,2)$ & $(3\,4\,5\,6)$\\
4 & $(4\,8\,1\,2)$ & $(3\,5\,6\,7)$ & 8 & $(1\,2\,3\,4)$ & $(5\,6\,7\,8)$\\\bottomrule
\end{tabular}
\caption{Endgame letters, round $33$: $P$ fixes $k=8$; $\cF_P\cap\Omega=\emptyset$, $\cF_{P'}\cap\Omega=\emptyset$. Eight rows.}
\label{tab:EG1}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccc@{\qquad\qquad}ccc}
\toprule
$i$ & $A$ & $B$ & $i$ & $A$ & $B$\\\midrule
1 & $(2\,3\,6\,7)$ & $(1\,4\,8\,5)$ & 5 & $(1\,2\,3\,7)$ & $(5\,4\,8\,6)$\\
2 & $(1\,3\,6\,7)$ & $(2\,4\,8\,5)$ & 6 & $(1\,2\,3\,7)$ & $(6\,4\,8\,5)$\\
3 & $(1\,2\,6\,7)$ & $(3\,4\,8\,5)$ & 7 & $(1\,2\,3\,6)$ & $(7\,4\,8\,5)$\\
4 & $(1\,2\,3\,4)$ & $(5\,6\,7\,8)$ & 8 & $(1\,2\,3\,7)$ & $(8\,4\,5\,6)$\\\bottomrule
\end{tabular}
\caption{Endgame letters, round $34$: $P'$ fixes $k=4$; $\cF_P\cap\Omega=\{8\}$, $\cF_{P'}\cap\Omega=\emptyset$. Eight rows.}
\label{tab:EG2}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccc@{\qquad\qquad}ccc}
\toprule
$i$ & $A$ & $B$ & $i$ & $A$ & $B$\\\midrule
1 & $(1\,7\,4\,2)$ & $(3\,5\,6\,8)$ & 5 & $(5\,7\,4\,1)$ & $(2\,3\,6\,8)$\\
2 & $(2\,7\,4\,1)$ & $(3\,5\,6\,8)$ & 6 & $(6\,7\,4\,1)$ & $(2\,3\,5\,8)$\\
3 & $(3\,7\,4\,1)$ & $(2\,5\,6\,8)$ & 7 & $(1\,2\,3\,4)$ & $(5\,6\,7\,8)$\\
4 & $(4\,7\,1\,2)$ & $(3\,5\,6\,8)$ & & & \\\bottomrule
\end{tabular}
\caption{Endgame letters, round $35$: $P$ fixes $k=7$; $\cF_P\cap\Omega=\{8\}$, $\cF_{P'}\cap\Omega=\{4\}$. Seven rows.}
\label{tab:EG3}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccc@{\qquad\qquad}ccc}
\toprule
$i$ & $A$ & $B$ & $i$ & $A$ & $B$\\\midrule
1 & $(2\,4\,5\,6)$ & $(1\,3\,7\,8)$ & 6 & $(1\,2\,4\,5)$ & $(6\,3\,7\,8)$\\
2 & $(1\,4\,5\,6)$ & $(2\,3\,7\,8)$ & 7 & $(1\,2\,4\,6)$ & $(7\,3\,8\,5)$\\
3 & $(1\,2\,3\,4)$ & $(5\,6\,7\,8)$ & 8 & $(1\,2\,4\,6)$ & $(8\,3\,7\,5)$\\
5 & $(1\,2\,4\,6)$ & $(5\,3\,7\,8)$ & & & \\\bottomrule
\end{tabular}
\caption{Endgame letters, round $36$: $P'$ fixes $k=3$; $\cF_P\cap\Omega=\{7,8\}$, $\cF_{P'}\cap\Omega=\{4\}$; the options are $i\in\{1,2,3,5,6,7,8\}$. Seven rows.}
\label{tab:EG4}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccc@{\qquad\qquad}ccc}
\toprule
$i$ & $A$ & $B$ & $i$ & $A$ & $B$\\\midrule
1 & $(1\,6\,3\,4)$ & $(2\,5\,7\,8)$ & 4 & $(4\,6\,3\,1)$ & $(2\,5\,7\,8)$\\
2 & $(2\,6\,3\,4)$ & $(1\,5\,7\,8)$ & 5 & $(5\,6\,3\,4)$ & $(1\,2\,7\,8)$\\
3 & $(3\,6\,4\,1)$ & $(2\,5\,7\,8)$ & 6 & $(1\,2\,3\,4)$ & $(5\,6\,7\,8)$\\\bottomrule
\end{tabular}
\caption{Endgame letters, round $37$: $P$ fixes $k=6$; $\cF_P\cap\Omega=\{7,8\}$, $\cF_{P'}\cap\Omega=\{3,4\}$. Six rows.}
\label{tab:EG5}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccc@{\qquad\qquad}ccc}
\toprule
$i$ & $A$ & $B$ & $i$ & $A$ & $B$\\\midrule
1 & $(1\,5\,3\,4)$ & $(2\,6\,7\,8)$ & 4 & $(4\,5\,3\,1)$ & $(2\,6\,7\,8)$\\
2 & $(2\,5\,3\,4)$ & $(1\,6\,7\,8)$ & 5 & $(1\,2\,3\,4)$ & $(5\,6\,7\,8)$\\
3 & $(3\,5\,4\,1)$ & $(2\,6\,7\,8)$ & & & \\\bottomrule
\end{tabular}
\caption{Endgame letters, round $38$: $P$ fixes $k=5$; $\cF_P\cap\Omega=\{6,7,8\}$, $\cF_{P'}\cap\Omega=\{3,4\}$. Five rows.}
\label{tab:EG6}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccc}
\toprule
option $i$ & $u,v$ & $A$ & $B$ & $\supp B$\\\midrule
$1$ & -- & $(9\,10\,11\,12)$ & $(5\,6\,7\,8)$ & $\{5,6,7,8\}$\\
$2$ & $5,6$ & $(9\,10\,11\,12)$ & $(2\,1\,5\,6)$ & $\{1,2,5,6\}$\\
$5$ & $6,7$ & $(9\,10\,11\,12)$ & $(5\,1\,6\,7)$ & $\{1,5,6,7\}$\\
$6$ & $5,7$ & $(9\,10\,11\,12)$ & $(6\,1\,5\,7)$ & $\{1,5,6,7\}$\\
$7$ & $5,6$ & $(9\,10\,11\,12)$ & $(7\,1\,5\,6)$ & $\{1,5,6,7\}$\\
$8$ & $5,6$ & $(9\,10\,11\,12)$ & $(8\,1\,5\,6)$ & $\{1,5,6,8\}$\\\bottomrule
\end{tabular}
\caption{Letters of round $39$: $P'$ fixes $k=1$; $A$ is the filler cycle $\vartheta$; for $i\ne1$, $B=(i\,1\,u\,v)$ sends $i$ to $1$; for $i=1$, $B$ fixes $1$. Six rows.}
\label{tab:R39}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccc}
\toprule
option $i$ & $u,v$ & $A$ & $B$ & $\supp B$\\\midrule
$2$ & -- & $(9\,12\,11\,10)$ & $(5\,6\,7\,8)$ & $\{5,6,7,8\}$\\
$5$ & $6,7$ & $(9\,12\,11\,10)$ & $(5\,2\,6\,7)$ & $\{2,5,6,7\}$\\
$6$ & $5,7$ & $(9\,12\,11\,10)$ & $(6\,2\,5\,7)$ & $\{2,5,6,7\}$\\
$7$ & $5,6$ & $(9\,12\,11\,10)$ & $(7\,2\,5\,6)$ & $\{2,5,6,7\}$\\
$8$ & $5,6$ & $(9\,12\,11\,10)$ & $(8\,2\,5\,6)$ & $\{2,5,6,8\}$\\\bottomrule
\end{tabular}
\caption{Letters of round $40$: $P'$ fixes $k=2$; $A=\vartheta^{-1}$; for $i\ne2$, $B=(i\,2\,u\,v)$ sends $i$ to $2$; for $i=2$, $B$ fixes $2$. Five rows.}
\label{tab:R40}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccc}
\toprule
option $(\varepsilon,\bar\varepsilon)$ & $A=x_2^{\varepsilon}$ & $B=\bar x_2^{\bar\varepsilon}$\\\midrule
$(+,+)$ & $(1\,3\,2\,4)$ & $(5\,7\,6\,8)$\\
$(+,-)$ & $(1\,3\,2\,4)$ & $(5\,8\,6\,7)$\\
$(-,+)$ & $(1\,4\,2\,3)$ & $(5\,7\,6\,8)$\\
$(-,-)$ & $(1\,4\,2\,3)$ & $(5\,8\,6\,7)$\\\bottomrule
\end{tabular}
\caption{Letters of round $41$ (and of round $26$ of Section~\ref{sec:ID}). Four rows.}
\label{tab:R41}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccc}
\toprule
option $(\varepsilon,\bar\varepsilon)$ & $A=x_1^{\varepsilon}$ & $B=\bar x_1^{\bar\varepsilon}$\\\midrule
$(+,+)$ & $(1\,2\,3\,4)$ & $(5\,6\,7\,8)$\\
$(+,-)$ & $(1\,2\,3\,4)$ & $(5\,8\,7\,6)$\\
$(-,+)$ & $(1\,4\,3\,2)$ & $(5\,6\,7\,8)$\\
$(-,-)$ & $(1\,4\,3\,2)$ & $(5\,8\,7\,6)$\\\bottomrule
\end{tabular}
\caption{Letters of round $42$ (and of round $27$ of Section~\ref{sec:ID}). The row $(+,+)$ is the inert letter. Four rows.}
\label{tab:R42}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccc}
\toprule
option $(s,\bar s)$ & $A=x_s$ & $B=\bar x_{\bar s}$\\\midrule
$(1,1)$ & $(1\,2\,3\,4)$ & $(5\,6\,7\,8)$\\
$(1,2)$ & $(1\,2\,3\,4)$ & $(5\,7\,6\,8)$\\
$(1,3)$ & $(1\,2\,3\,4)$ & $(5\,6\,8\,7)$\\
$(2,1)$ & $(1\,3\,2\,4)$ & $(5\,6\,7\,8)$\\
$(2,2)$ & $(1\,3\,2\,4)$ & $(5\,7\,6\,8)$\\
$(2,3)$ & $(1\,3\,2\,4)$ & $(5\,6\,8\,7)$\\
$(3,1)$ & $(1\,2\,4\,3)$ & $(5\,6\,7\,8)$\\
$(3,2)$ & $(1\,2\,4\,3)$ & $(5\,7\,6\,8)$\\
$(3,3)$ & $(1\,2\,4\,3)$ & $(5\,6\,8\,7)$\\\bottomrule
\end{tabular}
\caption{Letters of round $43$ (and of round $28$ of Section~\ref{sec:ID}). The row $(1,1)$ is the inert letter. Nine rows.}
\label{tab:R43}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccccl}
\toprule
$i$ & $x_i$ & $x_i\circ v_1$ & $x_i\circ v_2$ & $x_i\circ v_3$ & the coset $x_i\cK_4$\\\midrule
$1$ & $(1\,2\,3\,4)$ & $(1\,4\,3\,2)=x_1^{-1}$ & $(1\,3)$ & $(2\,4)$ & $\{(1\,2\,3\,4),(1\,4\,3\,2),(1\,3),(2\,4)\}$\\
$2$ & $(1\,3\,2\,4)$ & $(1\,2)$ & $(1\,4\,2\,3)=x_2^{-1}$ & $(3\,4)$ & $\{(1\,3\,2\,4),(1\,4\,2\,3),(1\,2),(3\,4)\}$\\
$3$ & $(1\,2\,4\,3)$ & $(2\,3)$ & $(1\,4)$ & $(1\,3\,4\,2)=x_3^{-1}$ & $\{(1\,2\,4\,3),(1\,3\,4\,2),(2\,3),(1\,4)\}$\\\bottomrule
\end{tabular}
\caption{The three cosets of $\cK_4$ that contain the odd permutations of $S=\{1,2,3,4\}$ (Lemma~\ref{lem:V4}(iii)); $v_1=(1\,3)(2\,4)$, $v_2=(1\,2)(3\,4)$, $v_3=(1\,4)(2\,3)$, and in $x_i\circ v_j$ the factor $v_j$ acts first. Three rows.}
\label{tab:V4}
\end{table}

\subsection{The cube: identical centres}

The tables of this subsection are used only in Section~\ref{sec:ID}. Table~\ref{tab:classes} is the colour column of Tables~\ref{tab:NUa}, \ref{tab:NUb}. The lists of the pair rounds are given by the rule of Section~\ref{sec:ID} from the parts of Table~\ref{tab:SCH1}, and their letters by Definition~\ref{def:pairletter}; they are not printed one by one.

\begin{table}[H]
\centering\small
\begin{tabular}{ccccc}
\toprule
class & points & in $Z$ & in $S$ & in $\bar S$\\\midrule
$+x$ & $21,22,23,24$ & all four & -- & --\\
$-x$ & $17,18,19,20$ & all four & -- & --\\
$+y$ & $4,8,15,16$ & $15,16$ & $4$ & $8$\\
$-y$ & $2,6,13,14$ & $13,14$ & $2$ & $6$\\
$+z$ & $1,5,11,12$ & $11,12$ & $1$ & $5$\\
$-z$ & $3,7,9,10$ & $9,10$ & $3$ & $7$\\\bottomrule
\end{tabular}
\caption{The six colour classes of $P$, and of $P'$ pulled back by $\iota$. Six rows.}
\label{tab:classes}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccccccc}
\toprule
row & rounds ($P$, $P'$) & $k_1,k_2$ & colour & $u$ & $m$ & parts of $U=[k_1]$ & $q$\\\midrule
$1$ & $1$, $9$ & $24,23$ & $+x$ & $24$ & $4$ & $[1,8]$, $[9,16]$, $[17,24]$ & $84$\\
$2$ & $2$, $10$ & $22,21$ & $+x$ & $22$ & $2$ & $[1,22]$ & $231$\\
$3$ & $3$, $11$ & $20,19$ & $-x$ & $20$ & $4$ & $[1,7]$, $[8,14]$, $[15,20]$ & $57$\\
$4$ & $4$, $12$ & $18,17$ & $-x$ & $18$ & $2$ & $[1,18]$ & $153$\\
$5$ & $5$, $13$ & $16,15$ & $+y$ & $16$ & $4$ & $[1,6]$, $[7,11]$, $[12,16]$ & $35$\\
$6$ & $6$, $14$ & $14,13$ & $-y$ & $14$ & $4$ & $[1,5]$, $[6,10]$, $[11,14]$ & $26$\\
$7$ & $7$, $15$ & $12,11$ & $+z$ & $12$ & $4$ & $[1,4]$, $[5,8]$, $[9,12]$ & $18$\\
$8$ & $8$, $16$ & $10,9$ & $-z$ & $10$ & $4$ & $[1,4]$, $[5,7]$, $[8,10]$ & $12$\\\bottomrule
\end{tabular}
\caption{The eight pair rounds of one cluster: targets, colour, size $u$ of the unfixed set, number $m$ of its points of that colour, the parts, and the size $q$ of the list of all pairs inside one part. Eight rows.}
\label{tab:SCH1}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccccccc}
\toprule
round & $k$ & colour & $U$ & $\cF_P$ before & colour in $U$ & list & $q$\\\midrule
$17$ & $8$ & $+y$ & $\{1,\dots,8\}$ & $Z$ & $\{4,8\}$ & $\{2,3,4,5,6,7,8\}$ & $7$\\
$18$ & $7$ & $-z$ & $\{1,\dots,7\}$ & $Z\cup\{8\}$ & $\{3,7\}$ & $\{2,3,4,5,6,7\}$ & $6$\\
$19$ & $6$ & $-y$ & $\{1,\dots,6\}$ & $Z\cup\{7,8\}$ & $\{2,6\}$ & $\{2,3,4,5,6\}$ & $5$\\
$20$ & $5$ & $+z$ & $\{1,\dots,5\}$ & $Z\cup\{6,7,8\}$ & $\{1,5\}$ & $\{2,3,4,5\}$ & $4$\\\bottomrule
\end{tabular}
\caption{The one-position rounds of $P$; throughout, $\cF_{P'}=Z$. Four rows.}
\label{tab:SCH3}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccccccc}
\toprule
round & $k$ & colour & $U'$ & $\cF_{P'}$ before & colour in $U'$ & list & $q$\\\midrule
$21$ & $4$ & $+y$ & $\{1,2,3,4,5,6,7,8\}$ & $Z$ & $\{4,8\}$ & $\{1,2,3,4,6,7,8\}$ & $7$\\
$22$ & $3$ & $-z$ & $\{1,2,3,5,6,7,8\}$ & $Z\cup\{4\}$ & $\{3,7\}$ & $\{1,2,3,6,7,8\}$ & $6$\\
$23$ & $2$ & $-y$ & $\{1,2,5,6,7,8\}$ & $Z\cup\{3,4\}$ & $\{2,6\}$ & $\{1,2,6,7,8\}$ & $5$\\
$24$ & $1$ & $+z$ & $\{1,5,6,7,8\}$ & $Z\cup\{2,3,4\}$ & $\{1,5\}$ & $\{1,6,7,8\}$ & $4$\\\bottomrule
\end{tabular}
\caption{The one-position rounds of $P'$; throughout, $\cF_P=Z\cup\bar S$. Four rows.}
\label{tab:SCH4}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{lcc@{\qquad}lcc}
\toprule
round of $P$, option & $A$ & $B$ & round of $P'$, option & $A$ & $B$\\\midrule
$i=k$ & $(1\,2\,3\,4)$ & $(5\,6\,7\,8)$ & $i=k$ & $(1\,2\,3\,4)$ & $(5\,6\,7\,8)$\\
$i=1$ & $(1\,k\,2\,3)$ & $\psi_+$ & $i=5$ & $\psi_+$ & $(5\,k\,6\,7)$\\
$i=2$ & $(2\,k\,1\,3)$ & $\psi_+$ & $i=6$ & $\psi_+$ & $(6\,k\,5\,7)$\\
$i\in U\setminus\{1,2,k\}$ & $(i\,k\,1\,2)$ & $\psi_+$ & $i\in U'\setminus\{5,6,k\}$ & $\psi_+$ & $(i\,k\,5\,6)$\\\bottomrule
\end{tabular}
\caption{Letters of the one-position rounds; $\psi_+=(21\,22\,23\,24)$. Four rows for each cluster.}
\label{tab:onerule}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccc}
\toprule
option $(e,\bar e)$ & $A$ & $\supp A$ & $B$ & $\supp B$\\\midrule
$(1,1)$ & $(1\,2\,3\,4)$ & $S$ & $(5\,6\,7\,8)$ & $\bar S$\\
$(1,0)$ & $(1\,2\,3\,4)$ & $S$ & $(17\,18\,19\,20)$ & class $-x$\\
$(0,1)$ & $(21\,22\,23\,24)$ & class $+x$ & $(5\,6\,7\,8)$ & $\bar S$\\
$(0,0)$ & $(21\,22\,23\,24)$ & class $+x$ & $(17\,18\,19\,20)$ & class $-x$\\\bottomrule
\end{tabular}
\caption{Letters of round $25$, the parity round. The row $(1,1)$ is the inert letter. Four rows.}
\label{tab:V}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccccc}
\toprule
rounds ($P$ / $P'$) & $k$ & $u$ & prime $\mathfrak p$ & $\sfb=\mathfrak p-1$ & residues of the options & $Q=u^{\sfb-1}$\\\midrule
$17$ / $21$ & $8$ / $4$ & $8$ & $11$ & $10$ & $1,\dots,8$ & $8^9=134\,217\,728$\\
$18$ / $22$ & $7$ / $3$ & $7$ & $7$ & $6$ & $1,\dots,6,0$ & $7^5=16\,807$\\
$19$ / $23$ & $6$ / $2$ & $6$ & $7$ & $6$ & $1,\dots,6$ & $6^5=7\,776$\\
$20$ / $24$ & $5$ / $1$ & $5$ & $5$ & $4$ & $1,\dots,4,0$ & $5^3=125$\\\bottomrule
\end{tabular}
\caption{The four sum lists (Lemma~\ref{lem:LIST}). In the rounds of $P$ the options are $U=\{1,\dots,u\}$; in the rounds of $P'$ the shift $p\mapsto\hat p$ maps $U'$ onto $\{1,\dots,u\}$. $Q$ is an upper bound for the size of the list, attained in the second and fourth rows. Four rows.}
\label{tab:CD}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccccccccc}
\toprule
type $\sft$ & $u$ & $|\cA_\sft|$ & $|\cB_\sft|$ & $\nu_\sft$ & $\delta_\sft$ & $\tau_\sft$ & $|\cA_\sft|\,\nu_\sft=|\cB_\sft|\,\delta_\sft$ & $\ln\tau_\sft$ & $\ln\delta_\sft$\\\midrule
$\mathsf p_{24}$ & $24$ & $10626$ & $276$ & $6$ & $231$ & $46$ & $63756$ & $3.828641396$ & $5.442417711$\\
$\mathsf p_{20}$ & $20$ & $4845$ & $190$ & $6$ & $153$ & $95/3$ & $29070$ & $3.455264603$ & $5.030437921$\\
$\mathsf p_{16}$ & $16$ & $1820$ & $120$ & $6$ & $91$ & $20$ & $10920$ & $2.995732274$ & $4.510859507$\\
$\mathsf p_{14}$ & $14$ & $1001$ & $91$ & $6$ & $66$ & $91/6$ & $6006$ & $2.719100037$ & $4.189654742$\\
$\mathsf p_{12}$ & $12$ & $495$ & $66$ & $6$ & $45$ & $11$ & $2970$ & $2.397895273$ & $3.806662490$\\
$\mathsf p_{10}$ & $10$ & $210$ & $45$ & $6$ & $28$ & $15/2$ & $1260$ & $2.014903021$ & $3.332204510$\\
$\mathsf o_8$ & $8$ & $28$ & $8$ & $2$ & $7$ & $4$ & $56$ & $1.386294361$ & $1.945910149$\\
$\mathsf o_7$ & $7$ & $21$ & $7$ & $2$ & $6$ & $7/2$ & $42$ & $1.252762968$ & $1.791759469$\\
$\mathsf o_6$ & $6$ & $15$ & $6$ & $2$ & $5$ & $3$ & $30$ & $1.098612289$ & $1.609437912$\\
$\mathsf o_5$ & $5$ & $10$ & $5$ & $2$ & $4$ & $5/2$ & $20$ & $0.916290732$ & $1.386294361$\\\bottomrule
\end{tabular}
\caption{The ten covering types (Lemma~\ref{lem:REG}): numbers of states $|\cA_\sft|$ and of options $|\cB_\sft|$, the number $\nu_\sft$ of valid options of a state, the number $\delta_\sft$ of states in which an option is valid, and the ratio $\tau_\sft=|\cB_\sft|/\nu_\sft=|\cA_\sft|/\delta_\sft$. This is a tabulated input that can be checked by evaluation: the first six rows evaluate $\binom u4$, $\binom u2$, $6$, $\binom{u-2}2$, the last four $\binom u2$, $u$, $2$, $u-1$, and the double count $|\cA_\sft|\,\nu_\sft=|\cB_\sft|\,\delta_\sft$ checks each row. The logarithms are rounded to nine decimals. Ten rows.}
\label{tab:REG}
\end{table}

\subsection{The cube: named lists and the fourth scheme}

The four tables of this subsection are used only in Section~\ref{sec:named}. Tables~\ref{tab:SIZE8} and~\ref{tab:SIZE6} are the arithmetic of Lemmas~\ref{lem:SIZE8} and~\ref{lem:SIZE6}; Table~\ref{tab:ID4} collects the lists of the one-position types in the fourth scheme (Theorem~\ref{thm:ID4}), with the two short-block rules of Lemma~\ref{lem:SHORT}; Table~\ref{tab:ORDER} is the order used by pure greedy (Theorem~\ref{thm:IDnamed}), which is a convention.

\begin{table}[H]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{crrrrrrrr}
\toprule
$i$ & $(-1)^i\binom{10}i$ & $\varsigma=11$ & $22$ & $33$ & $44$ & $55$ & $66$ & $77$\\\midrule
$0$ & $1$ & $10$ & $293\,930$ & $28\,048\,800$ & $563\,921\,995$ & $5\,317\,936\,260$ & $31\,966\,749\,880$ & $142\,466\,675\,900$\\
$1$ & $-10$ & $0$ & $715$ & $1\,307\,504$ & $70\,607\,460$ & $1\,101\,716\,330$ & $8\,996\,462\,475$ & $49\,280\,065\,120$\\
$2$ & $45$ & $0$ & $0$ & $11\,440$ & $4\,686\,825$ & $163\,011\,640$ & $2\,054\,455\,634$ & $14\,783\,142\,660$\\
$3$ & $-120$ & $0$ & $0$ & $0$ & $92\,378$ & $14\,307\,150$ & $350\,343\,565$ & $3\,679\,075\,400$\\
$4$ & $210$ & $0$ & $0$ & $0$ & $55$ & $497\,420$ & $38\,567\,100$ & $708\,930\,508$\\
$5$ & $-252$ & $0$ & $0$ & $0$ & $0$ & $2\,002$ & $2\,042\,975$ & $94\,143\,280$\\
$6$ & $210$ & $0$ & $0$ & $0$ & $0$ & $0$ & $24\,310$ & $6\,906\,900$\\
$7$ & $-120$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $167\,960$\\
$8$ & $45$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $220$\\\midrule
\multicolumn{2}{c}{$n(\varsigma)$} & $10$ & $286\,780$ & $15\,488\,560$ & $57\,680\,710$ & $23\,392\,456$ & $767\,140$ & $220$\\\bottomrule
\end{tabular}
\caption{The number $n(\varsigma)$ of tuples $c\in\{1,\dots,8\}^{10}$ with sum $\varsigma$, for the seven multiples of $11$ between $10$ and $80$ (Lemma~\ref{lem:SIZE8}). The entry in row $i$ and column $\varsigma$ is $\binom{\varsigma-8i-1}9$, which is $0$ when $\varsigma-8i-1<9$; the last row is the sum of the entries of the column, each multiplied by $(-1)^i\binom{10}i$. For $i=9,10$ all entries are $0$. The seven numbers of the last row add up to $97\,615\,876$. Nine rows and the row of sums.}
\label{tab:SIZE8}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccc}
\toprule
$\beta$ & $6^{\beta-1}$ & $a_{\beta-1}$ & $a_\beta=6^{\beta-1}-a_{\beta-1}$\\\midrule
$1$ & -- & -- & $0$\\
$2$ & $6$ & $0$ & $6$\\
$3$ & $36$ & $6$ & $30$\\
$4$ & $216$ & $30$ & $186$\\
$5$ & $1296$ & $186$ & $1110$\\
$6$ & $7776$ & $1110$ & $6666$\\\bottomrule
\end{tabular}
\caption{The number $a_\beta$ of tuples $c\in\{1,\dots,6\}^{\beta}$ with sum $\equiv0\pmod7$ (Lemma~\ref{lem:SIZE6}); $a_1=0$ because no label is $\equiv0$. As a check, $a_\beta=(6^\beta+6\,(-1)^\beta)/7$. Six rows.}
\label{tab:SIZE6}
\end{table}

\begin{table}[H]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{ccccccc}
\toprule
type & rounds & $\sfb_\sft$ & $\cC_{\sft,\sfb_\sft}$ & $\tilde Q_\sft$ & short blocks & sizes\\\midrule
$\mathsf o_8$ & $17,21$ & $10$ & $\Sigma_{8,11}$ & $97\,615\,876$ & $[7]^3\times[8]^6$ ($\beta=9$); $[8]^{\beta}$ ($\beta\le8$) & $89\,915\,392$; $\le16\,777\,216$\\
$\mathsf o_7$ & $18,22$ & $6$ & $\Sigma_{7,7}$ & $16\,807$ & $[7]^{\beta}$ ($\beta\le5$) & $\le16\,807$\\
$\mathsf o_6$ & $19,23$ & $6$ & $\Sigma_{6,7}$ & $6666$ & $[5]\times[6]^4$ ($\beta=5$); $[6]^{\beta}$ ($\beta\le4$) & $6480$; $\le1296$\\
$\mathsf o_5$ & $20,24$ & $4$ & $\Sigma_{5,5}$ & $125$ & $[5]^{\beta}$ ($\beta\le3$) & $\le125$\\\bottomrule
\end{tabular}
\caption{The one-position types in the fourth scheme (Theorem~\ref{thm:ID4}). The sum list $\Sigma_{u,\mathfrak p}$ consists of the tuples of $[u]^{\mathfrak p-1}$ with sum $\equiv0\pmod{\mathfrak p}$; it is the list of Table~\ref{tab:CD}, written on $[u]$. Tuples are tuples of points of $[u]$, as in Definition~\ref{def:schemeC}. In $[7]^3\times[8]^6$ the first three columns of the block omit the point $8$, and in $[5]\times[6]^4$ the first column omits the point $6$ (Lemma~\ref{lem:SHORT}); $7^3\cdot8^6=343\cdot262\,144$ and $5\cdot6^4=5\cdot1296$; the other sizes are $8^8$, $7^5$, $6^4$ and $5^3$. Four rows.}
\label{tab:ID4}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{lll}
\toprule
options of & elements & order\\\midrule
$\cS_{\rm one}(u)$ & the points of $[u]$ & $1<2<\dots<u$\\
$\cS_{\rm pair}(u)$ & the $2$-subsets $\{x,y\}$ of $[u]$, $x<y$ & lexicographic in $(x,y)$: $\{1,2\},\{1,3\},\dots$\\
$\cS_\sft^{\beta}$ & the tuples $(o_1,\dots,o_\beta)$ of options of $\cS_\sft$ & lexicographic, $o_1$ most significant\\\bottomrule
\end{tabular}
\caption{The order $\prec_{\sft,\beta}$ in which pure greedy breaks ties (Lemma~\ref{lem:GREEDY}, Theorem~\ref{thm:IDnamed}). It is an order of the options of a type and does not refer to the indices of a round. Three rows.}
\label{tab:ORDER}
\end{table}

\subsection{The cube: the axis normal form}

Table~\ref{tab:AXIS} is used only in the proof of Theorem~\ref{thm:RATEC}: it lists the eight cases of the axis normal form.

\begin{table}[H]
\centering\small
\begin{tabular}{cccccc}
\toprule
$k_s$ & $d$ & $k_s+d\bmod4$ & $\mathrm c(k_s)$ & $\mathrm c(k_s+d)$ & change of the cost\\\midrule
$0$ & $+1$ & $1$ & $0$ & $1$ & $+1$\\
$0$ & $-1$ & $3$ & $0$ & $1$ & $+1$\\
$1$ & $+1$ & $2$ & $1$ & $2$ & $+1$\\
$1$ & $-1$ & $0$ & $1$ & $0$ & $-1$\\
$2$ & $+1$ & $3$ & $2$ & $1$ & $-1$\\
$2$ & $-1$ & $1$ & $2$ & $1$ & $-1$\\
$3$ & $+1$ & $0$ & $1$ & $0$ & $-1$\\
$3$ & $-1$ & $2$ & $1$ & $2$ & $+1$\\\bottomrule
\end{tabular}
\caption{The eight cases of the axis normal form (Step~1 of the proof of Theorem~\ref{thm:RATEC}). The entry $k_s\in\mathbb Z/4$ of an axis element is the net number of quarter turns of the slice $s$; its cost is $\mathrm c(0)=0$, $\mathrm c(1)=\mathrm c(3)=1$, $\mathrm c(2)=2$, the least number of quarter turns that give it. A further move of sense $d=\pm1$ on the same slice changes the entry to $k_s+d$ modulo $4$ and the cost by the last column, which is never more than $+1$. Eight rows.}
\label{tab:AXIS}
\end{table}

\section{How the results were checked}
\label{app:checked}

The proofs are analytic. Every result of this paper was first written as a hand proof. Each was then read by a separate referee, who wrote independent test code from the definitions, and by a separate auditor of hypotheses, ranges and arithmetic. For the exact sift for labelled centres, for the theorem for identical centres with the explicit algorithm (Theorem~\ref{thm:ID}), and for Theorems~\ref{thm:IDnamed}, \ref{thm:ID4} and Corollary~\ref{cor:metrics}, the referee wrote a derivation of its own before opening the proof. For the limit for identical centres (Theorem~\ref{thm:IDLIM}) the referee first derived its own answers from the definitions and only then read the proofs, but it knew the target value. For the lists given by rules (Section~\ref{sec:rules}) the referee wrote an outline of its own before opening the proofs. The writers, the referees and the auditors were all AI agents.

In addition, an independent group of readers, who received the first version on 11 November 2026, checked the first two versions of Sections~\ref{sec:model} to~\ref{sec:ID}, which did not contain Sections~\ref{sec:correction} and~\ref{sec:rules}. As reported to us, they read them statement by statement and found no gap and no error; one statement, Lemma~\ref{lem:COpp}, they found sound after deriving it again for themselves, since its proof was then given by reference to that of Lemma~\ref{lem:CO} (that proof has since been replaced, as said below). They recomputed the tables of Appendix~\ref{app:inputs} that those two versions contain with code of their own, without a mismatch (Table~\ref{tab:ORDER} is a convention; Table~\ref{tab:AXIS}, which belongs to Section~\ref{sec:correction}, came later and they have not checked it), and ran our algorithms on models of the cube of their own for $n=12$, $13$ and $14$, with labelled and with identical centres; every run ended in a solved position. They list what was derived by hand and read, and not run by machine: Lemma~\ref{lem:GREEDY}, the substitution argument of Theorem~\ref{thm:IDnamed}, Corollary~\ref{cor:metrics} and Remark~\ref{rem:metrics}. And they list what they did not check: the scheme of Theorem~\ref{thm:ID4} on an actual cube, whose blocks fit no cube that they can simulate; the greedy procedure on the large structures that the limit needs; the inequality~\eqref{eq:ID4} inside its range; and the proofs of the preprint~\cite{MRPD}. Sections~\ref{sec:correction} and~\ref{sec:rules} have not been checked by them. Nor have three proofs that are printed here in a shorter form, written after their check: the proof of Lemmas~\ref{lem:CO} and~\ref{lem:COpp}, which is now one argument; the proof of the second and third sentences of Lemma~\ref{lem:V4}(iii); and step~(c) of the proof of the uniform inequalities of Theorem~\ref{thm:IDLIM}(ii). Each of the three was checked by a fresh AI referee, with code of its own, and by a separate AI auditor; no statement changed.

The two limits, $\lim D_\MK(n)\ln n/n^2=\frac14\ln(24!/2)$ and $\lim D_\ID(n)\ln n/n^2=\frac14\ln(24!/24^6)$, have proofs checked in the Lean proof assistant. Those proofs were written apart from this paper, each by a route of its own to the statement; the proofs printed in this paper are not formalized. The formalized statements are the two limits displayed above, for the stickers, moves, positions, solved sets, distances and diameters of the first two subsections of Section~\ref{sec:model}. The Lean definitions of these notions were compared with those two subsections sentence by sentence, by two AI agents, one of which did not write the formalization, and they agree with them; in Lean a position with labelled centres is the permutation of the stickers made by a word, which is the reading of Step~3a of the proof of Theorem~\ref{thm:LB}, and a position with identical centres is its colouring. The proofs compile with Lean~4 and mathlib, and they depend only on the three standard axioms of Lean (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The formalization is not public at the time of writing. As far as we know, no human has completed a check of all the proofs printed here.

Computer programs were used only to test written steps, and no proof relies on a computer search. The tabulated inputs of Appendix~\ref{app:inputs} and the three matrices and the case table of Section~\ref{sec:rules} are the only finite inputs; they are printed in full, and each is a finite statement that can be checked by a Lean \texttt{decide} or by direct evaluation. What the tests covered is limited. The carry-over lemma was compared sticker by sticker with explicit words on cubes of sides $6$ to $18$. The sift for labelled centres and the rounds for identical centres were run on abstract labels, exhaustively for the last rounds. For the limit with identical centres, the covering lemma was tested on small structures only; no covering list was built at the block sizes that the theorem uses, so the existence of those lists rests on the hand proof alone. Not covered by any of these tests are: the conjugating words of up to $2145$ letters, a sift run on an actual cube, sizes near the thresholds, a large number of groups, and the cleanup phases of the cube. These rest on the hand proofs. We make no statement about the running time of our algorithms.

The statements of the Introduction about the literature rest on three web searches of our own (9 and 10 November 2026), on a search of December 2026 that found~\cite{Phal}, and on a library search made at our request by the independent readers, which found the preprint~\cite{MRPD} and no proof of either limit. The description of~\cite{MRPD} is from a reading of its two versions, the second on 12 December 2026, and that of~\cite{MRPDlean} from the page that describes the repository, read on 12 and on 13 December 2026; we have not verified their proofs. The description of~\cite{Phal} is from a reading, on 12 December 2026, of the paper in that repository and of the file that states its theorems in Lean; we have not checked its proofs, and we have not read its Lean proofs.

\end{document}